\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{amsmath,mathtools,amsthm}
\usepackage{newtxtext,newtxmath,mathrsfs}
\usepackage{microtype}
\usepackage[margin=25mm,top=24mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{fancyhdr}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{143E5A}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfauthor={Kaiwen Jin},bookmarksnumbered=true,pdfdisplaydoctitle=true}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127}
\DeclareFontShape{U}{rsfs}{m}{n}{<-6.5>rsfs5<6.5-8>rsfs7<8->rsfs10}{}

\hypersetup{pdftitle={The vortex filament conjecture for Euler flows. Existence along smooth embedded closed curves}}
\title{\textbf{The vortex filament conjecture for Euler flows}\\[3pt]
\large Existence along smooth embedded closed curves}
\author{Kaiwen Jin\thanks{\href{mailto:yui.ui.siki@gmail.com}{\texttt{yui.ui.siki@gmail.com}}}}
\date{December 27, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove the existence form of the vortex filament conjecture for Euler flows along smooth embedded closed curves. Given a binormal curvature flow on $[0,T]$, we construct smooth finite-energy solutions of the three-dimensional incompressible Euler equations for every sufficiently small $e>0$. Their initial vorticities lie within distance $Ce$ of the initial curve and have total variation tending to its length. At physical time $4\pi t/|\log e|$ the vorticities converge to the oriented curve as currents, uniformly for $0\le t\le T$ against each fixed test field. We choose the initial data as part of the construction. A high-frequency estimate reduces the correction of an approximate motion to a finite-dimensional obstruction. Oscillatory displacements remove this obstruction through their second variation.
\end{abstract}

\section{Introduction}

A vortex filament in an ideal fluid is a thin tube in which the vorticity is concentrated. The velocity of the fluid is determined by the vorticity throughout space, yet the leading motion predicted for a thin filament is local. In an arclength parameter $s$ the velocity of the limiting curve $\gamma$ is $\gamma_s\times\gamma_{ss}$. The cross product specifies the binormal direction wherever the curvature is positive and vanishes at points of zero curvature. The question is whether a prescribed motion of this kind can actually be realized by smooth solutions of the incompressible Euler equations in $\mathbb R^3$.

For a core of radius $e$ and unit limiting circulation the relevant physical time is $\tau=4\pi t/|\log e|$. The logarithm comes from integrating the leading curvature term in the Biot--Savart law over arc distances between the core and a fixed length scale. The calculation for the regularized center is given in \S\ref{sec:center}. For comparison, Jerrard and Seis \cite[\S\S 2.2--2.4]{JS} use $4\pi/|\log(e/L)|$ as their time factor for a filament of length $L$. Their Theorem~2 identifies the motion under a concentration hypothesis. Starting with a conservative weak Euler solution with small initial flat norm discrepancy and energy excess, they assume concentration at each time about a curve with length and curvature control. They estimate the distance from that curve to the smooth binormal flow.

The converse construction problem is known as the vortex filament conjecture for Euler flows \cite[pp.~1--2]{JS}, \cite[pp.~2--3]{Helix}. In special geometries the symmetry acts along the filament. Dávila, del Pino, Musso and Wei \cite[Theorems 1 and 2]{Helix} construct travelling helices and symmetric arrays of helices. For a circular ring, axial symmetry without swirl gives a scalar equation on a half-plane. Guo, Jeong and Zhao \cite[Theorem 1.1]{Ring} prove global concentration for a class of rings under bounds on the initial density, moments and energy, and obtain the leading axial speed under an additional moment condition. A general closed curve has no such reduction. Both the geometry of the sections and the velocity induced by distant sections vary along it.

We give an existence result for every smooth embedded closed binormal flow. We use the following precise form of the conjecture. The curve is prescribed, the solution is classical, and convergence is tested against the oriented line measure, uniformly over the prescribed interval. We denote the small radius by $e$ or $\epsilon$.

\begin{theorem}\label{thm:main}
Let $L>0$ and $0\le T<\infty$. For every smooth $\gamma:[0,T]\times(\mathbb R/L\mathbb Z)\to\mathbb R^3$ such that each $\gamma(t,\cdot)$ is an embedding, $|\gamma_s|=1$ and
\[
\gamma_t=\gamma_s\times\gamma_{ss},
\]
there exist $C<\infty$, $0<e_0<1$ and a family indexed by every real $0<e<e_0$ of smooth finite-energy real velocities $u^e$ on
$[0,4\pi T/|\log e|]\times\mathbb R^3$ such that, for each $e$, with a real pressure $p^e$ and $\omega^e=\nabla\times u^e$,
\[
\begin{gathered}
\partial_\tau u^e+(u^e\cdot\nabla)u^e+\nabla p^e=0,\qquad
 \nabla\cdot u^e=0,
 \\
\operatorname{supp}\omega^e(0,\cdot)
 \subseteq\{x:\operatorname{dist}(x,\gamma(0,\mathbb R/L\mathbb Z))\le C e\}.
\end{gathered}
\]
As $e\downarrow0$, this family satisfies
\[
\int_{\mathbb R^3}|\omega^e(0,x)|\,dx\longrightarrow L
\]
and, for each $\phi\in C^\infty_c(\mathbb R^3;\mathbb R^3)$,
\[
\sup_{0\le t\le T}
 \left|\int_{\mathbb R^3}\omega^e(4\pi t/|\log e|,x)\cdot\phi(x)\,dx
 -\int_0^L\gamma_s(t,s)\cdot\phi(\gamma(t,s))\,ds\right|\longrightarrow0 .
\]
\end{theorem}
The supremum is taken over the closed interval, including both endpoints, for each fixed test field chosen after the family. We use Euclidean distance to the image and closed support. The vector product uses the right-handed orientation. Smooth means $C^\infty$ through the endpoints (one-sided derivatives suffice). All PDE equalities for the final solution hold classically, with smooth pressure up to an additive function of time. Finite energy means $\int|u^e(\tau,x)|^2\,dx<\infty$ at each time. It need not be bounded uniformly in $e$. Constants may depend on the given flow, length and interval. In the zero-length time case one may construct on a positive Euler interval and restrict. No assumption of a lower curvature bound, existence of a periodic Frenet frame, fixed isotopy type, or future vorticity concentration is required.

Here $\int_0^L\gamma_s\cdot\phi(\gamma)\,ds$ is the action of the oriented curve with unit multiplicity. Thus the same solutions realize the prescribed motion at all times in the sense of currents. The construction selects the initial profile using the given trajectory on the whole interval. It gives no stability statement for an arbitrary incoming tube. In particular, the support restriction in the theorem concerns time zero.

\subsection*{Idea of the proof}
An interval of order $1/|\log e|$ is long when measured by the rotation of the core, whose natural time unit is of order $e^2$. Even an error smaller than every power of $e$ would be of little use with an exponential loss in the number of rotations. We therefore seek the whole orbit at once. We first transport a smooth vorticity in a moving tube. By adjusting the center, the sections and the twist of the vorticity lines we make the transport velocity agree with the velocity induced by the vorticity up to an error smaller than every power of $e$.

We can change both the positions of the particles and the initial vorticity. For the linearized problem a polynomial estimate at high spatial frequencies leaves only a finite-dimensional space of obstructions. Small oscillatory displacements have a useful effect on this space. Their linear errors can be made very small, while the squares of their velocities have a nonoscillatory part. The second variation pairs this part with the symmetric derivative of a displacement associated with the obstruction.

The main issue is the sign of that pairing. We prove that each nonzero normalized obstruction sees a positive contribution of at least a power of the radius. If all positive contributions were negligible, averaging over nearby trajectories would also control the negative ones. We then use the radial variation of the angular and axial velocities to recover components of the symmetric derivative. Energy estimates localize the remaining displacement to four moments on an annulus. The exterior field and the transport equations at the edge exclude these moments. The sign estimate allows a convex combination of the quadratic contributions to cancel the finite-dimensional error.

\paragraph{Organization.}
After the preliminaries we construct the approximate motion in
\S\S\ref{sec:construction}--\ref{sec:iteration}. The linear estimates and the precise observation inequality are in
\S\S\ref{sec:linear}--\ref{sec:duality}. The proof of that inequality occupies
\S\S\ref{sec:slow}--\ref{sec:boundary}. The nonlinear correction and the passage to smooth Euler solutions are in \S\ref{sec:correction}.
We take the Fourier transform with negative phase and put the factor $(2\pi)^{-n}$ in the inverse on $\mathbb R^n$. The projection $\mathbb P$ is the orthogonal projection onto solenoidal fields in $L^2(\mathbb R^3)$.

\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Scaling and analytic preliminaries}\label{sec:scales}

Write $e=\epsilon$, $H=|\log e|$, $\delta=e H$, $\eta=e^2 H$, fast Euler time $q=\tau/(2\pi e^2)$ and slow time $\sigma=\eta q$ so $\sigma=2t$ when testing. Physical and scaled space variables are related by $x=e X$, scaled Euler velocity by $U=2\pi e u^e$ and scaled vorticity by $\Omega=2\pi e^2\omega^e$. The proof gives a family in the stated class for every sufficiently small $e$, with no subsequence restriction.

\subsection{Two time scales and uniform estimates}\label{sec:units}

Fix the given trajectory. Until the last paragraph of the proof assume $T>0$. In the scaled Euler system we use
\[
q\in I=[0,Q],\quad Q=2T/\eta,\qquad
 \sigma=\eta q,\quad \eta=e^2H,\quad \delta=eH,\quad H=\log(1/e).
\]
Pressure for the scaled Euler system is $(2\pi e)^2$ times physical pressure. A time derivative in an Eulerian equation is at fixed position. A material derivative follows the particular chart flow specified in that equation. The term \emph{physical} in the chart calculations means ambient Cartesian as opposed to label coordinates, still in the scaled Euler units unless a change of units is explicitly made. Use the scalar Euclidean product and its bilinear extension for complex waves, Hermitian products for norms and energies. Write $S_V=DV+(DV)^t$ without the factor $1/2$. In a symmetric dyad the two orders are averaged.

A polynomial upper bound means $C e^{-C}$ with finite constants for each stated fixed list of orders, on every sufficiently small $e$. An inverse polynomial lower bound means at least $c e^C$. Subpower upper bounds mean $O_\alpha(e^{-\alpha})$ for every fixed $\alpha>0$. We write $O_*(e^b)$ for $e^b$ times such a bound, with fixed slow derivatives in coefficient estimates. A negligible quantity is $O_A(e^A)$ for every fixed $A$, with norms as specified. We use the same terminology on sequences tending to zero. Multiplying by any fixed polynomial preserves negligibility. If finite orders can be taken successively large, with all previously required bounds available, take descending thresholds $e_n<2^{-n}$ so that the bounds required through stage $n$ hold throughout $0<e\le e_n$ for that finite construction, absorbing constants in subpower bounds by charging a loss $1/n$ when permitted. Use stage $n$ throughout $(e_{n+1},e_n]$. Exact fixed constants in leading estimates are retained by shrinking the thresholds in the estimates with slack, as detailed at \eqref{eq:iteration-14}. This procedure yields one family and does not require continuity in $e$.

\subsection{Analytic facts used in the proof}\label{sec:basics}

All constants in local estimates are finite, may depend on the fixed interval, trajectory and fixed orders or compact subranges, and are independent of $e$ unless a cost is specified. We give details on the common background so that the sources needed in the proof are explicit.

\subsubsection{Imported statements}

The page locators count PDF pages from 1. We use the following specializations of the indicated results.

\par\smallskip\noindent \emph{Real calculus.} In Jiří Lebl, \emph{Basic Analysis I}~\cite{BAI}, 2.3.8 p.~78, 7.4.11 p.~282 and 7.4.14 p.~284 give subsequential compactness for bounded real sequences, the sequential criterion for metric compactness and compactness of closed bounded sets in finite real dimensions. By 4.2.4 p.~164 an increment of a continuous function differentiable in the interior of a compact interval equals the interval length times an interior derivative. By 5.3.1 and 5.3.3 pp.~200,202 we integrate derivatives of $C^1$ functions to increments and differentiate primitives of continuous functions to their integrands. In \emph{Basic Analysis II}~\cite{BAII} of the same edition, 8.5.1 p.~51 gives the local $C^1$ inverse of a $C^1$ map between open subsets of equal Euclidean dimension at each invertible derivative, its derivative being the inverse matrix. By 11.6.9 p.~174 pointwise bounded uniformly equicontinuous continuous complex functions on a compact metric space have a uniformly convergent subsequence. Apply this to sequences one component at a time. By 11.8.13 p.~204 the average Hermitian product over a period of two Riemann integrable $2\pi$-periodic functions is the sum of products of the corresponding usual Fourier coefficients, conjugating the same factor.
\par\smallskip\noindent \emph{Integration.} In John K. Hunter, \emph{Measure Theory}~\cite{Measure}, 2.7, 2.9, 2.11, 2.28, 2.33 pp.~18,19,21,30,33 give countably additive Lebesgue measure on the completed Borel sets, rectangle volumes and scaling of measurable volumes under invertible linear maps by absolute determinant. We use monotone convergence for increasing nonnegative functions, linearity for integrable functions, dominated convergence with integrable absolute majorant, density of compactly supported continuous functions in Euclidean $L^1$, and equality of Riemann and Lebesgue integrals on compact intervals, by 4.6, 4.9, 4.24, 4.27 and 4.28 pp.~45,47,53,55,56. By 5.18 and 5.21 pp.~65--66 on sigma finite products and on Euclidean Lebesgue spaces, finite iterated integral of the modulus suffices for integrability and interchange, and integrability implies these conclusions. For nonnegative kernels truncate on finite boxes also in value and use monotone convergence. By 7.7 p.~84 and 7.10 p.~86 use Hölder's estimate for conjugate exponents and completeness of $L^p$ for $1\le p\le\infty$.
\par\smallskip\noindent \emph{Fourier integrals.} John K. Hunter, \emph{Notes on Partial Differential Equations}~\cite{PDE}, 5.64, 5.66--68 and 5.71 pp.~174--177 give inversion on Schwartz functions in dimension $n$, the convolution formula, the dual definition on tempered distributions and the $L^2$ isomorphism with Parseval factor. We move Hunter's $(2\pi)^{-n}$ into the inverse. Thus $\widehat f(\xi)=\int e^{-ix\cdot\xi}f(x)\,dx$, $\widehat{f*g}=\widehat f\,\widehat g$, inverse phase positive, $\|f\|_2^2=(2\pi)^{-n}\|\widehat f\|_2^2$.
\par\smallskip\noindent \emph{Complex analysis.} Jiří Lebl, \emph{Guide to Cultivating Complex Analysis}~\cite{Complex}, 2.4.7 p.~49, 3.2.15 p.~69, 3.3.2 p.~73, 3.3.6 p.~77 and 5.3.2 p.~132. A holomorphic function is analytic, and one whose zeros accumulate within a connected open set of holomorphy vanishes there. At an interior point of a closed disk contained in such a set its value is the integral of the function divided by the Cauchy denominator on the positive circle with factor $1/(2\pi i)$. Interior local maxima of modulus imply constancy. A null-homologous cycle in the open region, avoiding finitely many isolated singularities and with holomorphy elsewhere there, integrates the function to $2\pi i$ times the sum of the residues with winding weights. We use circles, half-disks or rectangles with the singularities either enclosed or outside. Use Taylor expansion of the Cauchy denominator inside the circle for derivative estimates, which also shows compact-uniform limits are holomorphic.
\par\smallskip\noindent \emph{Negative norms.} Peter Lewintan, Stefan Müller and Patrizio Neff, \cite{Necas}, Theorem 2.7, (2.50), p. 18. In a bounded Lipschitz domain, for integral $m$ and $1<p<\infty$, a vector distribution whose first derivatives are in $W^{m-1,p}$ lies in $W^{m,p}$ and has norm bounded by a domain and index dependent constant times the sum of the $W^{m-1,p}$ norms of the field and its gradient. We use $m=-1,0$, $p=2$ on bounded windows. The negative norms are dual to zero boundary Sobolev spaces, as in \S\ref{sec:rigidity}.

\subsubsection{Integration rules}

We use ordinary real and complex arithmetic, the usual order and completeness of the reals, finite-dimensional algebra and the definition of a derivative. Chain and product rules follow from multiplying first-order expansions, and Taylor estimates with uniform bounds follow by iterating interval integration on line segments. For a $C^1$ diffeomorphism, change of variables with absolute Jacobian follows locally by partitioning into cubes. Specifically on a small cube after subtracting a translation and factoring the central derivative, the map differs from the identity by a map of Lipschitz norm $\alpha=o(1)$ in the maximum norm. Cube coverings bound the outer volume of images of subsets by $(1+\alpha)^n$ times their volume, since a subset of a cube maps into a cube of at most that ratio in side length. One may cover by arbitrary open rectangles split into cubes with arbitrarily small total excess. The inverse gives the lower factor $(1-\alpha)^n$ by the same argument. Borel images are Borel for the homeomorphism, null sets stay null, and the factored linear part contributes its determinant. Add over cubes on compact subdomains, refine, then exhaust the open domain. This proves the indicator formula, and hence that for integrals by simple approximation. Surface flux and integration by parts use graph charts. For a graph $x_n=f(x')$ bounding the region below, interval integration of $\partial_n$ gives the top trace, and integrating $\partial_j$ for $j<n$ gives the negative of the top trace times $f_j$ by the moving endpoint rule. This is exactly the surface vector $(-\nabla f,1)\,dx'$. A partition by smooth cutoffs normalized by their sum gives the identity on smooth bounded pieces. Edges in product windows give no term by applying the rule successively. Moving volume derivatives and the flux map $v\mapsto D X v/\det DX$ follow by differentiation of the determinant and scalar testing after change of variables. Weak equations use derivatives by integration by parts. In particular convolution with smooth compact kernels commutes with derivatives on the region where defined.

For an embedded smooth closed unit-speed curve the chord ratio for shortest arc displacements extends continuously with value one at zero. Compactness gives its positive lower bound uniformly on the prescribed interval. This persists for $C^1$ small perturbations in common parameters. Smooth orthogonal normal coordinates are invertible on a uniform small fixed width when the derivative bounds, lower speed and chord lower bound are uniform. For close points use subtraction of the orthogonal linear part and the fundamental theorem of calculus on a small parameter box, with the variation of its derivative uniformly small there. For distant points subtract twice the width from the chord bound. The local inverses therefore glue. The same estimates hold after the axial and transverse scalings used for the tubes.

\subsubsection{Hilbert spaces and evolution}

All Hilbert spaces here are realized by closed subspaces or completions in finite or countable sums of $L^2$ spaces, including ranges of the derivative graph with weak derivatives, which is closed by testing. Approximation in $L^2$ by compactly supported continuous functions follows by first truncating both domain and value and then using $L^1$ density with value truncation, which bounds squared error by a constant times first power error. Approximate those functions by convolution and by rational grid step functions. Thus these spaces are separable, including subspaces by choosing a point in each intersecting member of a countable ball base. For Hilbert projection onto a closed subspace a minimizing sequence is Cauchy by the parallelogram law at the midpoints. The residual is orthogonal by differentiation. Projecting off a functional's kernel gives its representing vector. For a continuous coercive form, its representing operator is bounded below by the coercivity constant, so has closed range, and the orthogonal complement of its range vanishes by testing a vector there against itself. This proves the inverse estimate also when only the real part is coercive. Bounded sequences have weakly convergent subsequences by diagonal extraction against a countable dense set followed by representation. Norm is weakly lower semicontinuous by testing against unit vectors.

On Banach spaces contraction iterates converge by geometric summation in a closed ball mapped to itself. Uniqueness and continuous parameter dependence under uniform contraction follow by subtraction and absorption. Use this on continuous paths in a small ball for the integral equation of a locally Lipschitz vector field with a uniform local bound and Lipschitz constant, on a time segment of length small compared with the radius divided by the bound and with inverse Lipschitz constant. Continuous integrands have norm-convergent Riemann sums by uniform continuity. Their integrals differentiate in norm by the difference quotient. The scalar integral inequality $y\le a+\int b y$, for nonnegative continuous $y,b$ and constant $a\ge0$, implies $y(t)\le a\exp(\int b)$ by multiplying the right-hand side by the integrating factor. Difference and derivative equations follow by subtraction and Taylor's formula with this inequality, successively at each derivative. One continues as long as local estimates permit a uniform step or the path tends to a point in the open domain at the endpoint. These statements also apply to $C^j$ spaces since uniform convergence of functions and of their derivatives preserves differentiation by integration. The linear propagator formula follows by differentiating the product with the backwards propagator. Holomorphic dependence for analytic finite systems on bounded segments follows by uniformly convergent integral iteration on smaller compact parameter disks with bounds $C^n/n!$, and continuation along overlapping disks.

\subsubsection{Fourier and Sobolev estimates}

Use averages for periodic Fourier coefficients, also after untwisting the fixed screw period by linear rotation. In a tube this period identifies an axial shift by one period with a fixed rotation of the transverse disk. Periodic Parseval extends by density to $L^2$. Indeed the square summability equality gives convergence of partial sums in norm by subtracting a finite projection. Apply one variable at a time, or expand in an orthonormal basis for Hilbert-valued inputs, summing squares. For the latter basis use successive orthogonalization of a dense sequence. The distribution identities for differentiation and multiplication by coordinates follow by testing against Schwartz functions. In particular if sufficiently many derivatives of a smooth polynomially bounded function decay integrably, its Fourier transform away from zero is the ordinary transform of those derivatives divided by the corresponding power of $i\xi$, also for derivatives with respect to frequency when the weighted inputs have this property. For scalar multipliers use essential sup bounds. For integral matrices use the square root of the product of the two sup absolute marginal integrals by Cauchy--Schwarz with the kernel modulus as weight and interchange. In particular $L^1*L^2\to L^2$. For Hilbert-space operators $\|A^*A\|=\|A\|^2$ by testing against pairs of unit vectors.

Write $\langle\xi\rangle=(1+|\xi|^2)^{1/2}$. Use $\langle\xi\rangle^s$ on the Fourier side to define $H^s$, with the corresponding weak derivative norm for nonnegative integers by expanding the square weight. Log-convexity is Hölder on the weighted squares. In dimension $n$ a derivative of order $j$ is bounded and continuous for $s>j+n/2$ since $|\xi|^j\langle\xi\rangle^{-s}$ is square integrable and Fourier inversion converges absolutely. Inserting $C|\xi h|^\alpha$ to bound $|e^{ih\cdot\xi}-1|$ gives the analogous Hölder conclusion with extra margin $\alpha\in(0,1)$. Density on the full space follows by truncating and smoothing the Fourier side to get Schwartz approximants, then cutting off with dilated cutoffs for integer orders. Products in $H^s$ for $s>n/2$ follow from distributing the weight between the two inputs by $\langle\xi+\zeta\rangle^s\le C_s(\langle\xi\rangle^s+\langle\zeta\rangle^s)$ and using the $L^1$ Fourier bounds. The same method bounds a product of derivatives of total order at most $m$ in $L^2$ with one $H^m$ and the other factors in a fixed $H^{s_0}$, $s_0>n/2$, summing over which frequency is largest. Smooth composition on bounded ranges in the curve estimate uses the chain rule with bounded undifferentiated coefficients and this last estimate. For example, in the center estimate \eqref{eq:center-3} below, each low increment gains $C|z|$ also in $H^2$ from the low bound. The same distribution of derivatives permits losing one derivative on each increment when estimating the quadratic tangential term. For a product of derivatives of total order $m+1$ or $m+2$ with fixed lower derivative orders on both factors, first count those lower derivatives, then distribute the rest using the same rule.

For $H^1$ on an interval with values in a Hilbert space the weak derivative gives a continuous representative by integrating the derivative, since a zero derivative is constant by convolution on compact subintervals. On a subinterval of length $l$ the trace estimate is $l^{-1/2}\|f\|_2+l^{1/2}\|f'\|_2$ by averaging the fundamental theorem. On finite intervals, balls or product windows use reflection after flattening a smooth boundary, taking a finite linear combination of reflected dilations matching all derivatives below the order in question. Distinct positive dilation magnitudes give an invertible Vandermonde system. The interval trace rule applied to derivatives and testing by parts give the weak extension first in normal slices, then for all mixed derivatives. Cutoffs and smooth coordinate changes with bounded derivatives and Jacobian bounded away from zero are bounded at integer orders by chain rule and change of variables, first on smooth interiors, then by exhaustion and local convolution. Thus extension and smooth approximation on these pieces give the embedding and product estimates there. For negative norm compactness on bounded windows, extend $L^2$ by zero into a larger periodic box. Restriction to the window bounds the dual norm against $H^1_0$ tests by the box $H^{-1}$ norm by zero extension of tests. High Fourier modes are uniformly small in this last norm, and low modes belong to finite-dimensional spaces. The same cutoff argument with extension gives lower-order compactness for nonnegative orders. Use fixed charts or rescale explicitly when a parameter enters the domain.

For $H^4$ near-identity diffeomorphisms in three dimensions on a compact support the inverse and composition estimates needed in \S\ref{sec:correction} follow by differentiating the identity. The inverse first derivative is the inverse matrix composed with the inverse map. Through order four, each higher derivative is a sum of products of these bounded matrices and composed derivatives of orders $j_i\ge2$ with $\sum(j_i-1)\le3$. At most one has $j_i>2$ and derivatives through order two are bounded. Change variables on the remaining $L^2$ factor. For composition of an $H^3$ field with this inverse, its first derivative is bounded and its higher derivatives occur with at most second derivatives of the inverse at total order three. The estimates are continuous under approximation by smooth maps and fields, using uniform convergence through twice differentiated maps and approximating each composed $L^2$ input by a continuous function with the uniform volume bound. This argument also covers a fixed smooth chart before the perturbation.

\subsubsection{Div, curl and harmonic potentials}

We use column gradients of scalar fields, $(D V)_{ij}=\partial_j V_i$ and the usual right-handed curl. The symbol $I-\xi\xi^t/|\xi|^2$ defines the orthogonal projection $\mathbb P$ onto the closed solenoidal $L^2$ space by Parseval and testing distributional divergence. For $L^2$ fields the formula
$Z=(-\Delta)^{-1}(\mathrm{curl}\,\mathrm{curl}\, Z-\nabla\mathrm{div}\,Z)$
holds by the same multiplier identity off the single zero frequency, a null set. In three dimensions the fundamental solution $G(x)=1/(4\pi|x|)$ follows by integration outside a ball with the inner flux tending to one as radius vanishes. Its derivative kernel may be used in this identity on compact sources. Indeed $(4\pi|x|)^{-1}e^{-b|x|}$, $b>0$, solves the fundamental equation with added $b^2$ by the same computation and hence has transform $(|\xi|^2+b^2)^{-1}$. Take the limit in tempered distributions by local integrability and dominated convergence against Schwartz tests. For compactly supported $L^1\cap L^2$ inputs the first derivative convolution has its low-frequency $L^2$ norm controlled by $C\|f\|_1$ since $|\xi|^{-2}$ is integrable there, and its gradient by $C\|f\|_2$. On compact distributional boundary sources evaluate away from support by testing, or smooth the sources first. Two-dimensional planar logarithmic potentials use $\Delta\log|x|=2\pi\delta_0$ by the same flux argument. Harmonic uniqueness for bounded, decaying functions uses the mean value over spheres, whose radial derivative vanishes by divergence. A distributional harmonic function with these bounds can first be convolved by a compact smooth kernel and then recovered in the limit. Local smooth cutoffs and the same argument with the averaged radial kernel give interior derivative estimates for harmonic functions by differentiating the kernel.

\subsubsection{Oscillatory and fractional integrals}

All phase transforms use the preceding Fourier convention. For a real phase with nonvanishing derivative integrate by parts with $(i\phi')^{-1}\partial_x$ on $e^{i\phi}$. Edge terms are retained on finite intervals unless the cutoff vanishes. The same argument applies in any transverse variable with a phase derivative lower bound. If $\phi''$ has one sign with $|\phi''|\ge L>0$, remove the interval $|\phi'|\le\sqrt L$, of length at most $2/\sqrt L$. Integration by parts on the remainder costs $C L^{-1/2}(\|a\|_\infty+\int|a'|)$ including boundary terms since $1/\phi'$ is monotone on each component. The quadratic integral on the line with phase $\pm l x^2/2$, $l>0$, is $(2\pi/l)^{1/2}\exp(\pm i\pi/4)$. Square a Gaussian integral at positive real parameter and use polar coordinates, continue to positive real part by the identity theorem, then take the boundary value. Integration by parts outside radius $A$ controls the damped or undamped tail by $C/(l A)$ uniformly, using the total variation of the damping. The smooth Morse variable near an isolated critical point with second derivative bounded away from zero is the displacement times the positive square root of twice the absolute phase difference divided by squared displacement. The quotient is smooth by the integral Taylor formula. This variable has nonzero derivative there and is valid with uniform derivative bounds on sufficiently small fixed neighborhoods under the stated derivative bounds. It preserves the order of points on the same interval.

For $a>0$ put $\Gamma(a)=\int_0^\infty e^{-x} x^{a-1}\,dx$. In the product integral with $a,b>0$ set $x=tv,y=t(1-v)$, with Jacobian $t$, yielding the beta integral $\Gamma(a)\Gamma(b)/\Gamma(a+b)$. Rescaling on a real positive half-line and continuing the Laplace parameter to positive real part gives the multiplier $(h+i\xi)^{-a}$ of the positive-side kernel $e^{-hx}x^{a-1}/\Gamma(a)$ there (the logarithm real on the positive axis). For the differentiated fractional integral of order $1-\lambda$, $0<\lambda<1$, letting $h$ tend down to zero therefore gives the multiplier of modulus $|\xi|^\lambda$ by dominated convergence on the Fourier side for $H^1$ inputs and by local integration for smooth compact inputs. This is the version used in \eqref{eq:powers-10}.

\subsubsection{Finite convexity and fixed points}

In $\mathbb R^m$ the convex hull of a compact set is compact. Indeed in a convex combination of more than $m+1$ points there is an affine dependence. Subtract a multiple of it from the weights until a first positive weight becomes zero, maintaining nonnegativity and the sum. Thus the hull is the continuous image of a product of finitely many compact sets and a weight simplex. For an exterior point the vector from a nearest point of the hull to that point separates it strictly, by differentiating squared distance on line segments in the hull.

For completeness, any continuous map of a closed Euclidean ball into itself has a fixed point. Enclose the ball in a simplex and precompose the map by radial projection onto the ball. For a continuous self-map of the simplex suppose no point fixed. Label each vertex of a triangulation by a barycentric coordinate that strictly decreases under the map, choosing the first such index. A zero coordinate cannot label that vertex. There are an odd number of fully labeled small simplices. In dimension zero this is immediate. In dimension $m$, count incidences with faces labeled $0,\ldots,m-1$. Each internal face counts twice and the external ones lie on the outer face missing $m$, where the inductive count is odd. A full simplex contributes once, one having exactly the first $m$ labels contributes twice, all others zero. Take iterated barycentric subdivision, obtained by coning the subdivided faces to their common center, consistently on shared faces. The diameters shrink by at least the factor $m/(m+1)$ since edges join barycenters of nested faces. Pass to the limit along fully labeled simplices by compactness. Every coordinate weakly decreases at the common limit and their sums are equal, a contradiction. A fixed point of the extended map belongs to the original ball.

\subsection{Energy of the exterior field in tube coordinates}\label{sec:metric}

A displacement in a cross-section imposes a normal flux on its boundary. The cost of continuing this flux to the exterior enters the pressure equation for the displacement. We first calculate that cost, using a coordinate change that will also fix the area convention for the construction. In this calculation $\gamma$ denotes a single fixed curve.

Use a parallel oriented normal frame $E=(e_1,e_2)$ along $\gamma(s)$, $0\le s\le L$, with $\tau=\gamma_s$, $\tau_s=E\kappa$, $E_s=-\tau\kappa^T$. On extension by $L$ the frame rotates by a fixed $U\in SO(2)$, so $(s+L,y)$ represents $(s,Uy)$. Vector components in the frame transform accordingly. Cylindrical components have azimuthal and longitudinal indices $(m,n)$, scaled axial frequency $k=\epsilon(b n-d m)$ with $b=2\pi/L$ and a signed normal holonomy per length $d$ with a bounded choice of representative. Our phase is $\exp(i m\theta+i k s/\epsilon)$, so $U$ rotates through $-dL$. Write $p=|k|$. Use $\partial_*=(\nabla_y,\epsilon\partial_s)$, $r=|y|$, and measure $dy\,ds$.

Let $\mathcal U$ be the Hilbert space of flat finite energy divergence-free fields ($\mathrm{div}_*=0$) equal outside the unit disk to the least-energy solenoidal extension with prescribed radial flux. This means an exterior harmonic gradient, with no extra circulation. The norm includes exterior energy. Equivalently specify an interior divergence-free vector and include the exterior cost in its norm. Test finite Fourier sums first. In each sector $u_r(1)$ is a well-defined trace by the divergence equation on a collar. Normal matching is distributional and Fourier truncations converge in total norm.

Set $R_*=r_*/\epsilon$ with $r_*>0$ small relative to the tubular radius and $1/(1+\sup|\kappa|)$. Put
\[
\Phi(s,y)=\gamma(s)+\epsilon E(s)F_\epsilon(s,y),\qquad
 B=(\epsilon^{-1}\partial_{y_1}\Phi,\epsilon^{-1}\partial_{y_2}\Phi,\partial_s\Phi)
\]
on $r<R_*$. The transverse gauge $F_\epsilon$ maps the unit disk onto itself and equals identity beyond $r=2$. It satisfies
\[
(1-\epsilon\kappa\cdot F_\epsilon)\det D_y F_\epsilon=1\quad (r\le1),\qquad
 F_\epsilon=y+\epsilon P_\kappa+O_{C^2}(\epsilon^2),
\]
where $P_\kappa=((7r^2-5)\kappa-2(\kappa\cdot y)y)/8$ times a smooth radial cutoff equal to one near the closed disk and zero before $r=2$. This field is tangent to the unit circle and $\mathrm{div}P_\kappa=\kappa\cdot y$ near the disk. Use the time-$\epsilon$ flow of $P_\kappa/(1-\sigma\kappa\cdot y)$ for $0\le\sigma\le\epsilon$ on its support. Differentiating the transported density proves the determinant identity. The expansion follows from the smooth ODE with parameter $s$. Rotational covariance respects the twisted identification.

For $u\in\mathcal U$ prescribe $Bu$ inside the physical tube and minimize full kinetic energy over all solenoidal whole-space extensions. Divide this minimum by $\epsilon^2$ and denote the resulting form on $\mathcal U$ by $\mathcal M_\epsilon$. The exterior carries no prescribed circulation because these are displacements or projected velocity perturbations. Existence and uniqueness follow by Hilbert projection once admissibility is shown. On the coordinate collar the Piola map $v\mapsto Bv/\det B$ preserves divergence up to factor $1/(\epsilon\det B)$ by testing against scalar potentials. Its metric for the normalized energy is
\[
M=B^T B/\det B= I+\epsilon G+O(\epsilon^2(1+r)^2).
\]
Indeed in the frame $(E,\tau)$ the blocks of $B$ are $D_yF_\epsilon$, $\epsilon\partial_sF_\epsilon$, $0$, $1-\epsilon\kappa\cdot F_\epsilon$. With $D=D_yP_\kappa$,
\[
G=\mathrm{diag}(D+D^T,-2\kappa\cdot y)-(\mathrm{tr}D-\kappa\cdot y)I_3.
\]
For $r\ge2$ this is $(\kappa\cdot y)\mathrm{diag}(1,1,-1)$. Extend this formula through the entire flat exterior. In the collar $M^{-1}=I-\epsilon G+O(\epsilon^2(1+r)^2)$ by uniform ellipticity, and on the disk $\det B=1$.

\begin{lemma}[The exterior contribution]\label{lem:metric}
On $\mathcal U$ as bounded forms, with $H=|\log\epsilon|$,
\begin{equation}\label{eq:metric-1}
\mathcal M_\epsilon=I+\epsilon\mathcal G+O(\epsilon^2 H),\quad
 \mathcal M_\epsilon^{-1}=I-\epsilon\mathcal G+O(\epsilon^2 H),\qquad
 \mathcal G(u,v)=\int u^*Gv\,dy\,ds.
\end{equation}
\end{lemma}

\subsubsection{Flat tails}

Use angular averages and normalized longitudinal measure in individual Fourier sectors. If $\psi$ denotes the flat exterior potential in one sector, its radial part $f$ is a multiple of $K_{|m|}(p r)$ at $p>0$, or $r^{-|m|}$ at $p=0,m\ne0$. At $p=m=0$ the exterior vanishes by the divergence equation and finite energy. In every other sector let $\beta_m=-f_*'(1)/f_*(1)$ for a nonzero decaying solution $f_*$. We verify its bounds below. For the given potential set $b_0=f'(1)$. Then
\[
e(r)=|f'|^2+(m^2/r^2+p^2)|f|^2,\qquad E=\int_1^\infty r e(r)dr=-\mathrm{Re}\, f'(1)\bar f(1)=|b_0|^2/\beta_m .
\]
For $j=1,2$ and $R\ge2$,
\[
\int_1^R r^{1+j} e(r)dr\le E+(j/2)|f(1)|^2+(j^2/2)\int_1^R r^{j-1}|f|^2dr .
\]
This follows by multiplying $(rf')'=(m^2/r+p^2r)f$ by $r^j\bar f$, integrating twice and dropping nonpositive endpoint terms at $R$. For $|m|\ge1$ comparison with the harmonic power $r^{-|m|}$ gives $|f(r)|\le|f(1)|r^{-|m|}$, hence $\beta_m\ge |m|$ by differentiating the bound at one. The two right sides are therefore bounded respectively by $C E$ and $C(1+\log R) E$. For $m=0,p\ge1$ the same follows from $\beta_0\ge p$ (complete the square in the energy) and $\int r|f|^2\le E/p^2$.

For $m=0,0<p<1$ we have
\[
f=-b_0 K_0(pr)/(pK_1(p)),\qquad
 |b_0|\le p\|u_z\|_{\rm int}/\sqrt2 ,
\]
by interior radial divergence. Since $p K_1(p)$ is bounded below, $K_0(p)\lesssim1+|\log p|$, and $\int_0^\infty(1+x)K_0(x)^2dx<\infty$, the two moment bounds become $C|b_0|^2/p$ and $C|b_0|^2/p^2$ respectively. These Bessel bounds also follow from $K_0(x)=\int_0^\infty e^{-x\cosh t}dt$ by splitting at $\log(2/x)$ for $x\le1$ and using $\cosh t\ge1+t^2/2$ for $x\ge1$, and $xK_1(x)=\int_0^\infty e^{-\sqrt{x^2+v^2}}dv$.

Summing gives, with $\psi$ now the full potential,
\begin{equation}\label{eq:metric-2}
\int_{r>1} r|u|^2\le C\|u\|^2,\qquad
 \int_{1<r<R_*} r^2|u|^2\le C H\|u\|^2,\qquad
 \int_{r>R_*/2}|u|^2\le C\epsilon^2 H\|u\|^2.
\end{equation}
For the last estimate sum the second bound with $R$ replaced by $2^j R_*$ on dyadic annuli. The summands cost $C(1+H+j)4^{-j}R_*^{-2}$. The analogous tail of the first moment is at most $C\epsilon H\|u\|^2$. Moreover $R_*^{-2}\int_{R_*/2<r<R_*}|\psi|^2\le C\epsilon^2 H\|u\|^2$ by the angular derivative if $m\ne0$ and $p R_*\ge b r_*$ in nonzero axial modes of $m=0$.

\subsubsection{Matching upper and lower bounds without a model condition at infinity}

Let $\chi$ be one on $r<R_*/2$ and vanish near $R_*$ with $|\chi'|\le C/R_*$. In the annulus the divergence error of $\chi u$ is $\chi' u_r$. In every sector with $m\ne0$ add angular component $-r\chi'u_r/(im)$. With $m=0,k\ne0$ add axial component $-\chi'u_r/(ik)$. Both corrections cost at most a constant times the annular norm, and the remaining zero mode is already zero. The modified field has the same interior, remains solenoidal in the scaled variables and vanishes near the outer collar. Its Piola image, extended by zero, is an admissible whole-space competitor. By \eqref{eq:metric-2} its normalized energy is at most
\[
\|u\|^2+\epsilon\mathcal G(u,u)+C\epsilon^2 H\|u\|^2 .
\]
The cutoff and correction affect only the tail, not the much larger interior. The second moment pays for the metric remainder.

For the lower bound use the exterior potential $\varphi=\epsilon\chi\psi$ transported to physical coordinates and zero farther out. For every admissible solenoidal extension $V$ one has
\[
\epsilon^{-2}\int_{\rm ext} \bar V\cdot\nabla\varphi=\int_{r>1}|u|^2.
\]
Indeed the prescribed normal trace gives the same integral as for flat $u$ against $\partial_*(\chi\psi)$ by the Piola identity. Integration by parts for the harmonic potential proves the equality, with the outward normal of the exterior pointing into the tube. The energy of $\nabla\varphi$ uses $M^{-1}$ in the collar, hence by \eqref{eq:metric-2} is, in normalized units,
\[
\int_{r>1}|u|^2-\epsilon\int_{r>1}u^* G u+O(\epsilon^2 H\|u\|^2).
\]
Use $\|V-\nabla\varphi\|_{\rm ext}^2\ge0$ and add the prescribed interior term to obtain the matching bound. All estimates pass to the full space by completion. The upper construction gives a bounded linear extension, the minimizing operator is its projection off the fixed subspace of whole-space solenoidal fields vanishing inside. Boundedness of $\mathcal G$ follows from \eqref{eq:metric-2}. Polarization and the Neumann series give \eqref{eq:metric-1}.

For clarity $\beta_m=-f'(1)/f(1)$ on a nonzero decaying solution. The lower bound by $p$ follows from $\int_1^\infty(|f'|^2+p^2|f|^2)\,dr\ge p|f(1)|^2$. For $x>0$ one can define $K_m(x)=\int_0^\infty e^{-x\cosh t}\cosh(mt)\,dt$. Differentiating under this integral and integrating twice in $t$ gives $x^2K_m''+xK_m'=(m^2+x^2)K_m$ with exponential decay for each $m$. The comparison with $r^{-|m|}$ is the scalar maximum principle at a positive interior maximum of the difference, taking the decaying factor positive. The exterior gradient is orthogonal to all finite-energy solenoidal fields of zero normal trace by integration by parts with cutoffs at large radius. At $p=0,m\ne0$ use the explicit power to pass to the limit. Thus it minimizes energy. Smooth traces and interior fields suffice for each modal calculation, or take distributional radial divergence and the one-dimensional trace on annuli as follows.

Use solenoidal interior vectors with unrestricted boundary normal trace. The full flat norm of \S\ref{sec:metric} is equivalent to the interior $L^2$ norm uniformly. For an angular/axial sector $(m,k)$ with $|m|+|k|\ge1$, apply the one-dimensional trace estimate on the final radial interval of length $1/(2(1+|m|+|k|))$ in the outer half of the disk to $r v_r$ with derivative $-im v_\theta-ikr v_z$. This gives $|v_r(1)|^2\le C(1+|m|+|k|)\|v\|_{\rm int}^2$. The exterior energy divides that squared trace by $\beta_m\ge\max(|m|,|k|)$, using the decaying radial formula or completing squares in its energy. At $m=0,0<|k|<1$ use $|v_r(1)|\le |k|\|v_z\|_{\rm int}/\sqrt2$ instead, and at the zero mode the extension vanishes. Thus $L^2$ limits and the total metric are well-defined on the distributional solenoidal subspace, including in the twisted cylinder.

\section{The center and the transported vorticity}\label{sec:construction}

In the center calculation $T$ in vector expressions denotes the unit tangent, while the $T$ in the interval $[0,2T]$ is the prescribed end time in the original curve parameter and $\ell$ is the ratio of length to $L$. The cutoff parameter $\rho$ and logarithmic integration constant $\Lambda$ there are local. The center $C$ converges smoothly to $\gamma(\sigma/2)$ and starts at $\gamma(0)$.

\subsection{Evolution of the center with a regularized kernel}\label{sec:center}

For an oriented loop $C$ in a parameter of constant speed, write $\ell=\operatorname{length}(C)/L$ and $T=C_s/\ell$. We shall allow a small forcing of its equation. The finite part of the velocity will determine which cutoff makes the circular cross-section agree with the center velocity.

The finite part $F_{\rm amb}(C,s)$ uses a signed arc displacement $z$ at $s$. Integrate
$\frac12 T(s+z/\ell)\times(C(s)-C(s+z/\ell))/|C(s)-C(s+z/\ell)|^3$
with measure $dz$ on $d<|z|<\ell L/2$, subtract
$(T\times T_s)\log(1/d)/(2\ell)$ and take $d\downarrow0$.

Use $\sigma=\epsilon^2 H q=H\tau_{\rm phys}/(2\pi)$ in $[0,2T]$, $h=1/H$. Fix a smooth $\chi$ zero up to one and one past two, between zero and one elsewhere. Put
\[
\Lambda=\int_1^2(\chi(u)-1)\frac{du}{u},\qquad a_0=\tfrac12\log 2-1/8 .
\]
For an oriented loop $C$ write $\ell=\operatorname{length}(C)/L$, $R_0=\ell^{-1/2}$, $\rho=\epsilon R_0\exp(\Lambda-2a_0)$ and define
\[
F_\rho(C,s)=\frac12\oint \frac{dC(u)\times(C(s)-C(u))}
 {|C(s)-C(u)|^3}\chi(|C(s)-C(u)|/\rho).
\]
Evolve from $\gamma(0)$ by $C_\sigma=hF_\rho$ in material parameters. Reparametrize with speed $\ell$ on a period $L$, writing $T=C_s/\ell$ in this section. This adds a tangential velocity $h d T$ specified by
\begin{equation}\label{eq:center-1}
d_s=\langle T\cdot(F_\rho)_s\rangle-T\cdot(F_\rho)_s,\quad
 \langle d\rangle=0,\quad
 \ell_\sigma=h\langle T\cdot(F_\rho)_s\rangle .
\end{equation}
Brackets denote spatial mean. Indeed differentiate the speed, and choose the arbitrary origin of the arclength parameter by integrating its translation rate. In evolving the curve this change is free. The resulting drift will enter the tube equations.

For each fixed $\epsilon$ this is locally a smooth ODE in material $C^j$ embeddings, $j\ge1$. The kernel is smooth, including at zero, and the length is a smooth functional near an immersion. The spatial velocity is a smooth function of the receiver, all of whose spatial derivatives on bounded-length sets with $\ell$ bounded below cost constants depending on $\epsilon$ and derivative order only. While length stays above and below positive constants, the ambient flow bounds preserve embedding and all material derivatives on any fixed finite interval, by the ordinary ODE and its differentiated equations. This suffices for continuation. Uniform control as $\epsilon$ decreases requires a separate argument.

\subsubsection{Normal form of the receiver derivative}

Work in the uniform-speed parameter while $\ell$ is bounded above and below, $\|T\|_{H^6}$ bounded, and a common chord lower bound $|C(s+z)-C(s)|\ge c|z|$ holds for $|z|\le L/2$. In this section $P_T$ denotes projection onto the tangent plane of the unit sphere at $T$. Put
\[
\Delta_z=T(s+z)-T(s),\quad E_z=\int_0^1\Delta_{\lambda z}\,d\lambda,\quad
 V_z=T(s)+E_z,\quad b=\ell|z|/\rho .
\]
In $(F_\rho)_s$ differentiate the receiver only before changing the source variable to $s+z$. This gives the integral with measure $dz/(2\ell |z|^3)$ of
\begin{equation}\label{eq:center-2}
\frac{\chi(b|V_z|)}{|V_z|^3}(T+\Delta_z)\times T
 +\frac{(b|V_z|)\chi'(b|V_z|)-3\chi(b|V_z|)}
 {|V_z|^5} ((T+\Delta_z)\times V_z)(V_z\cdot T).
\end{equation}
The chord bound controls the denominators. Since $T\cdot\Delta_z=-|\Delta_z|^2/2$ and $T\cdot E_z$ is the average of these quadratic expressions, all scalar coefficients differ from their values at $|V_z|=1,\ V_z\cdot T=1$ by terms with at least two increments. The coefficients and their derivatives with respect to those scalar arguments are uniformly bounded, since derivatives of the cutoff act only on a bounded range of $b$ by the chord bound. Projection of the cross product in the second term gives
\[
T\times((1+T\cdot\Delta_z)E_z-(1+T\cdot E_z)\Delta_z).
\]
Hence
\[
P_T(F_\rho)_s=(2\ell)^{-1}T\times \mathcal L T+\mathcal R,
\]
where $\mathcal L$ is the real even translation operator with integral
\[
\mathcal L T=\int_{-L/2}^{L/2}
  \frac{-\chi(b)\Delta_z+(b\chi'(b)-3\chi(b))(E_z-\Delta_z)}
  {|z|^3}\,dz.
\]
It acts componentwise, with the same formula on other functions. The remainder has at least three increments per term, including any increments under averages. The tangential component of \eqref{eq:center-2} has two increments by the determinant.

For integers $m\ge6$, with constants depending on the bootstrap bounds and $m$ only,
\begin{equation}\label{eq:center-3}
\|\mathcal R\|_{H^m}+\|T\cdot(F_\rho)_s\|_{H^{m-1}}
       +\|d\|_{H^m}\le C_m H(1+\|T\|_{H^m}).
\end{equation}
In fact the same bound for the tangential component at low fixed smoothness costs only a constant given one extra derivative, since the leading determinant involving $z T_s,z T_s/2$ vanishes. For \eqref{eq:center-3}, one high $H^m$ norm of an increment costs $2\|T\|_{H^m}$ and its sup norm costs $C |z|$. The ordinary tame product and smooth composition estimates in one dimension leave two sup factors in a cubic product. At $H^{m-1}$ each of the two increments can instead gain $|z|$ by the fundamental theorem of calculus. Terms with a high derivative on a smooth coefficient leave all the explicit factors. Integrate $|z|^{-1}$ on $|z|\ge c_1\epsilon$. All operators have zero integrand at smaller distances. Smooth factorization of the quadratic differences, if needed away from zero, follows by interpolation of $|V_z|^2$ with one through a positive segment. The estimates apply as well to averages. The bound for $d$ follows from \eqref{eq:center-1}.

Symmetric second differences give
\begin{equation}\label{eq:center-4}
\|\mathcal L f\|_{H^j}\le C H\|f\|_{H^{j+2}},\qquad
 \|[\mathcal L,g]f\|_2\le C H\|g\|_{C^2}\|f\|_{H^1}.
\end{equation}
For the latter, subtract $f(s)$ in each shifted product, and estimate the coefficient-only second difference times $f(s)$ separately. The estimates hold for averages of shifts as well. For a field $W\perp T$ there is a stronger quadratic cancellation
\begin{equation}\label{eq:center-5}
\left|\int W\cdot(T\times \mathcal L W)\,ds\right|\le C H\|W\|_2^2 .
\end{equation}
Indeed symmetrize a shift $z'$ with its negative and translate the integration variable. The resulting triple product uses $T(s)-T(s+z')$, $W(s)$ and $W(s+z')$. The component of the tangent difference along $T(s)$ is $O(|z'|^2)$, the component of $W(s+z')$ along $T(s)$ is $O(|z'|)|W(s+z')|$, and three vectors in the same normal plane have zero determinant. This yields $C |z'|^2 |W(s)||W(s+z')|$, sufficient since $|z'|\le |z|$. The estimate is real bilinear, as appropriate for the curve equation.

\subsubsection{Uniform high derivatives and continuation}

The equation is
\[
T_\sigma=\frac{h}{\ell}\left(P_T(F_\rho)_s+d T_s\right).
\]
In particular $\|T_\sigma\|_{C^0}$ is bounded under the low bootstrap, by \eqref{eq:center-3}--\eqref{eq:center-4}. For $m\ge7$ set $W=P_T\partial_s^m T$ and $\alpha=T\cdot\partial_s^m T$. Differentiating $T\cdot T=1$ gives $\|\alpha\|_{H^1}\le C_m(1+\|T\|_{H^m})$ and $\|\alpha\|_2\le C_m(1+\|T\|_{H^{m-1}})$ by the product estimates (the highest derivative in $\alpha$ has order $m-1$). When differentiating the energy of $W$, the time derivative of the projection costs $C\|T_\sigma\|_\infty\|\partial_s^m T\|_2^2$. The principal term after differentiation is bounded by \eqref{eq:center-5}, since the extra part $\mathcal L(T\alpha)$ may be replaced inside $T\times$ by $[\mathcal L,T]\alpha$ and then estimated by \eqref{eq:center-4}.

The term with exactly one derivative on the outside $T$ in $T\times\mathcal L T$ is $m T_s\times\mathcal L\partial_s^{m-1}T$. Only the component of the last vector parallel to $T$ contributes against $W$. It is bounded in $L^2$ by $C_m H(1+\|T\|_{H^m})$ by \eqref{eq:center-4} and
$\|T\cdot\partial_s^{m-1}T\|_{H^2}\le C_m(1+\|T\|_{H^m})$, again from the unit constraint. Terms with two or more derivatives on the outside factor are bounded by the same quantity without projection. Write $\partial_s^2T$ and $\mathcal L T$ as the two factors differentiated a total of $m-2$ times and use the tame product bound with \eqref{eq:center-4}. For $dT_s$ the principal term tested against $W$ reduces to transport of $W$ plus a bounded derivative of the projection. The other terms follow from \eqref{eq:center-3} by the product estimate for $d_s,T_s$ with $m-1$ derivatives. Thus
\[
\frac{d}{d\sigma}\|W\|_2^2\le C_m(1+\|T\|_{H^m}^2).
\]
Use the lower-order control of $\alpha$ to bound the full derivative and apply Gronwall inductively from the assumed $H^6$ bound. There is no dependence on the shrinking kernel cutoff in the resulting bounds.

For any family in this bootstrap with uniform smooth bounds, expanding the secant in the integral yields
\begin{equation}\label{eq:center-6}
F_\rho=\tfrac12(\log(1/\rho)+\Lambda)\,T\times\kappa_{\rm amb}
            +F_{\rm amb}(C)+O(\epsilon^2),\qquad \kappa_{\rm amb}=\partial_s T/\ell.
\end{equation}
Here the finite part uses arclength difference as defined above. Indeed the uncut kernel including the factor $1/2$ has leading term $(T\times\kappa_{\rm amb})/(4|\Delta s_{\rm arc}|)$, then an odd bounded term and an $O(|\Delta s_{\rm arc}|)$ remainder. Replacing chord by arc in the cutoff changes it by $O(\rho^2)$ on its transition region, at cost $O(\rho^2)$ after integration. These estimates hold for each fixed number of derivatives in $s$ since shifted differences are differentiated simultaneously. They give \eqref{eq:center-6} in the uniform-speed coordinates with uniform smooth bounds. Time derivatives follow successively by the equation, treating the secant as a smooth function of both parameters. By \eqref{eq:center-1} the tangential correction $d$ and $\ell_\sigma/h$ now have uniform smooth bounds because the tangential component of the derivative of $T\times\kappa_{\rm amb}$ vanishes.

Initially take the bootstrap with strict margins around the sup of the prescribed trajectory's tangent $H^6$ norm, length ratio one and minimum chord ratio on the compact interval. If a sequence exits by $2T$, use the uniform high bounds, time derivative bounds and compactness up to the limiting first exit (one may extend the paths constantly past their exits for compactness). The limiting equation by \eqref{eq:center-6} is speed one, $C_\sigma=T\times T_s/2$, with the specified initial data. Uniqueness for smooth tangents follows from the $H^1$ difference estimate for $T_\sigma=T\times T_{ss}/2$. Writing the difference equation as $2D_\sigma=T_1\times D_{ss}+D\times(T_2)_{ss}$, pair with $D-D_{ss}$, integrate by parts in the terms with a single second derivative of $D$, and use skew symmetry for the terms quadratic in $D_{ss}$ or $D_s$. This gives a Gronwall inequality. Integrate the velocity to recover the curve. Hence the limit is $\gamma(\sigma/2)$ and cannot saturate any bootstrap threshold. The continuation argument covers the entire interval for all small $\epsilon$.

In particular $C\to\gamma(\sigma/2)$ smoothly, $\ell-1=O(h)$, $\partial_\sigma\ell=O(h)$ and
\[
\begin{gathered}
C_\sigma=\tfrac12 T\times\kappa_{\rm amb}+
 h\left(P_TF_{\rm amb}+(a_0-\tfrac12\log R_0)T\times\kappa_{\rm amb}+\beta T\right)
 +O(h\epsilon^2),\\
\beta=T\cdot F_{\rm amb}+d .
\end{gathered}
\]

\paragraph{A free forcing in the center rule}

For a small Cartesian function $B_c(s,\sigma)=O_*(e)$ use
\begin{equation}\label{eq:center-7}
\begin{gathered}
C_\sigma=h(F_\rho+d_c T)+B_c+a_c T,\quad C(0)=\gamma(0),\\
(a_c)_s=\langle T\cdot(B_c)_s\rangle_s-T\cdot(B_c)_s,\quad
                         \langle a_c\rangle_s=0 .
\end{gathered}
\end{equation}
Here $h=1/H$ and $d_c$ is the adjustment $d$ of \eqref{eq:center-1} evaluated at this instantaneous curve. Thus $C$ has uniform speed $\ell$ in $s$, with $\ell_\sigma$ modified by adding $\langle T\cdot(B_c)_s\rangle_s$. Write $b_c=T\cdot B_c+a_c$. The uniform estimates of \S\ref{sec:center} still hold. Write $\omega$ for the normal connection coefficient defined in \S\ref{sec:coordinates}. In each fixed smooth norm, differences of centers, frames, $\ell,\omega,d_c$ are bounded by a constant times differences of the forcings in sufficiently many fixed smooth norms. Use the same initial frame and gluing and a common smooth convention at the initial section, for example transport in $\sigma$ there.

For fixed $e$ solve in a material parameter $\lambda$ with velocity $hF_\rho+B_c(s(\lambda),\sigma)$ and evolve the arclength coordinate by $\partial_\sigma s=-(h d_c+a_c)/\ell$ composed with that coordinate. Equivalently use the arclength integral divided by $\ell$, plus an additive rotation of the parameter, evolving that additive constant at $\lambda=0$ by this formula. The derivative in $\lambda$ of this integral has exactly the required evolution by \eqref{eq:center-1} and \eqref{eq:center-7}. This is a smooth ODE on immersed embeddings of class $C^j$, $j\ge1$, and the additive constant. The primitives in $d_c,a_c$ may be taken in $\lambda$ using the arclength density. For fixed $e$, continuation inside the geometric bootstrap of \S\ref{sec:center} follows by differentiating the parameter flow. In particular for fixed $e$, the kernel velocity at the receiver has bounded spatial derivatives at bounded length. In uniform parameters the new terms in the tangent equation are $\ell^{-1}(P_T(B_c)_s+a_c T_s)$. They obey the same estimates using the primitive and scalar transport integration by parts. The limiting equation is unchanged. The compactness and continuation argument therefore applies.

For the difference bound differentiate in a line segment of the forcing, denoting the variations of $T,\ell$ by $V,l$. Fix $m\ge7$, using the uniform higher center bounds. Since $T\cdot V=0$, the part of $\partial_s^m V$ along $T$ has $H^1$ norm bounded by $C_m\|V\|_{H^m}$. The principal part $T\times\mathcal L V$ times its scalar $O(1/H)$ coefficient is treated by \eqref{eq:center-4}--\eqref{eq:center-5}, including the single outside derivative on $T$ as in the estimate for \eqref{eq:center-5}, using the normal projection in the top energy. In the differentiated cubic remainder of \eqref{eq:center-2}--\eqref{eq:center-3}, through order $m$, the two lower increments each pay $|z|$ and one increment may be on $V$. The cost is $C_m H(\|V\|_{H^m}+|l|)$. In the quadratic tangential part through $m-1$ derivatives use one derivative gain in both increments. Differentiating the cutoff in $\ell$ preserves its scaled bounds and \eqref{eq:center-4}. The variation of $a_c$ through $H^m$ costs $C_m(\|V\|_{H^m}+\|\Delta B_c\|_{H^{m+1}})$ from its primitive. The same estimates after the factor $h$ control the variation of $d_c$ used in the equation. For the unscaled $d_c$ in the final difference estimate use \eqref{eq:center-6} with extra derivatives and cancellation of the leading tangential derivative as in that section. The scalar length equation and the remaining lower terms thus give a linear energy estimate by Gronwall, including the lower indices (the omitted parallel components are controlled in value by the preceding index). For order zero use $V$ itself in \eqref{eq:center-5}. Integrating the variation of \eqref{eq:center-7} and using higher orders bounds the additive Cartesian translation as well. Time derivatives follow by the equations after sufficiently many spatial estimates, since \eqref{eq:center-6} and the differentiated secant estimates hold also after the corresponding parameter variations. The frame construction uses ODEs with bounded smooth coefficients on bounded intervals. This proves the required continuity estimate.

\subsection{Normal coordinates and transport of the current}\label{sec:coordinates}

Take $C,\ell,T,R_0,F_\rho$ from \S\ref{sec:center}. When we use the tangential adjustment $d$ of that section below, we will identify it explicitly. Use an oriented normal frame $E$ with fixed gluing. Allow the connection
\[
E_s=-\ell T\kappa^T+\omega E R,\qquad T_s=\ell E\kappa
\]
where $\omega$ is spatially constant and smooth in $\sigma$ with uniform bounds. To construct it parallel transport along the lifted curve, choose the initial frame smoothly in time, lift the changing gluing angle over the fixed time interval, and correct the frame by a linear rotation in $s$ to keep the initial gluing. Time derivatives are uniformly controlled by the smooth center bounds and the finite time span. We do not identify a varying rotation in $s$ with a free relabeling of an existing current.

Use $R$ or $J$ for the positive planar right angle rotation when applied as a matrix. For $a=r^2$ on the unit label disk, $s$ of period $L$ and $z=s/e$, the screw period in $z$ is $L/e$. Let $X$ be the tube immersion in scaled space, $M$ its Jacobian in $(r\nu,z)$ with $\nu=(\cos\theta,\sin\theta)$. We prescribe $M$ and the winding $p$ independently of $\theta$. The $d$ in the transport equations denotes the axial label speed. Use the relative rates $r_q=0,\theta_q=W,s_\sigma=d$ independent of angle, $S=\delta d$. For the Eulerian trial velocity and assigned vorticity the conventions are
\[
b(X)=\eta X_\sigma+W X_\theta+S X_z,\quad
 \Omega(X)=\frac{2p}{M}X_\theta+\frac{2\Lambda}{M}X_z,
 \quad\Lambda=\Lambda(a).
\]
Indeed contraction into the volume form $M\,da\wedge d\theta\wedge dz/2$ gives
$da\wedge(\Lambda\,d\theta-p\,dz)$. This form is closed. The exterior derivative and volume transport with the given relative rates require
\begin{equation}\label{eq:coordinates-1}
M_\sigma+(M d)_s=0,\qquad p_\sigma+(p d)_s=\Lambda W_s/\delta .
\end{equation}
They suffice as well, by differentiating the pulled back forms along the motion. In scaled Cartesian label variables the vorticity density has polar orthonormal components $(0,2rp,2\Lambda)$. Its \emph{vector} uses the extra factor $1/M$. In physical units the current tested against $\phi$ is the integral with measure $da\,d\theta\,ds/(2\pi)$ of
$(p X_\theta+\Lambda e X_s)\cdot\phi(eX)$, and the mass uses $|p X_\theta+\Lambda e X_s|$ with this measure.

The working radius label $r$ ranges from zero to one, $a=r^2$, $s$ has period $L$, $z=s/e$ and $\theta$ has period $2\pi$ with the fixed frame gluing. An instantaneous chart is $X$ in \eqref{eq:jets-2}. The material map $Y$ in \S\ref{sec:frequencies} composes this with the chart motion. In \eqref{eq:pressure-1}--\eqref{eq:pressure-14},\eqref{eq:profiles-1}--\eqref{eq:profiles-3}, $Y$ instead denotes the inward variable $(1-a)/\delta$. The frame $E$ is oriented with the tangent. $R$ denotes positive right-angle rotation on the plane when a matrix, and section radius when a scalar. In the pressure inverse the letter $\eta$ used as a small coefficient bound is local to that inverse.

\section{Mean pressure near the boundary of the tube}\label{sec:pressure}

The axial drift and the volume of a section are coupled by the two transport equations. A boundary value for the drift has to be realized together with this coupling. We solve a pressure equation on an auxiliary half-line, then give the version that includes the axis of the disk.

\subsection{A space-time estimate on the half-line}\label{sec:model}

We first give a model inverse for an auxiliary problem on a half-cylinder in $Y$. This problem will be used with the coefficient changes in \S\ref{sec:trace} and \S\ref{sec:profiles}. No approximation of Euler by this equation is assumed.

In this model $p$ is an auxiliary time variable and $X$ is a scalar. We identify the axial rate in the moving frame in \S\ref{sec:trace}. Set $\sigma=\delta p$, $Y=(1-a)/\delta$, $\delta=\epsilon H$, $v=\delta V$, $X=1+U$. Write $\Pi$ for the scaled driving-plus-perturbation pressure for the axial equation. On the interval in $Y$ corresponding to $0<a\le1$, use $x=a+\delta\int_Y^{1/\delta}U$ and prescribe $\Pi_Y=(1-a/x)/\delta$, so
$U=-\partial_Y(a\Pi_Y/(1-\delta\Pi_Y))$.
The layer model replaces $a=1-\delta Y$ by a smooth $a(Y)$ equal to this for $0\le\delta Y\le1/3$, bounded above and below by positive constants, with all derivatives uniformly bounded. Use $Y\ge0$, $s$ periodic, with the nonconstant part of the pressure prescribed at $Y=0$. The resulting system is
\begin{equation}\label{eq:pressure-1}
U=-\partial_Y\left(\frac{a\Pi_Y}{1-\delta\Pi_Y}\right),\quad
 U_\sigma+\partial_s((1+U)V)=0,\quad
 V_\sigma+\partial_s(V^2/2+\Pi)=0 .
\end{equation}
At linear order an outer velocity of size $\epsilon$ in core units has $V=O(1/H)$ here. The boundary pressure needed for a given small smooth, zero-mean boundary velocity $V_0$ is specified by $\Pi_s(0)=-(V_0)_\sigma-\partial_s(V_0^2/2)$. If the velocity is selected by a causal solution, the same past extension of the data is needed to prescribe that trace. The radial-derivative condition at infinity is decay, not a fixed pressure constant. The nonlinear coefficient in the pressure relation, although small for narrow layers, will be retained.

For estimates choose $b=b(\sigma)$ smooth compactly supported, equal to $e^\sigma$ on the desired finite interval, and introduce weighted unknowns $p_0,v_0,u_0$ on the whole time line. Here $p_0$ denotes pressure, not the axial time $p$. On the interval $(\Pi,V,U)=e^\sigma(p_0,v_0,u_0)$. The equations become
\begin{equation}\label{eq:pressure-2}
\begin{gathered}
u_0=-\partial_Y\left(\frac{a(p_0)_Y}{1-\delta b(p_0)_Y}\right),\\
(1+\partial_\sigma)u_0+\partial_s((1+b u_0)v_0)=0,\\
(1+\partial_\sigma)v_0+\partial_s(b v_0^2/2+p_0)=0 .
\end{gathered}
\end{equation}
For linearized fields $p_1,v_1$ let
\[
d=bv_0,\quad M=1+b u_0,\quad B=a/(1-\delta b(p_0)_Y)^2,\quad
 D=1+\partial_\sigma+d\partial_s,\quad D_c=D+d_s .
\]
The subscript $c$ denotes the conservative transport. Both are inverted with decaying past semigroups, and $D_c^{-1}\partial_s=\partial_s D^{-1}$. Eliminating $v_1$ and applying $D_c^{-1}$ to continuity gives the pressure operator
\begin{equation}\label{eq:pressure-3}
Qp_1=-\partial_Y(B \partial_Y p_1)-\partial_s D^{-1}M\partial_s D^{-1}p_1 .
\end{equation}
For instance if the momentum and continuity residuals to be matched are $\partial_s f$ and $\partial_s g$, take $v_1=\partial_s D^{-1}(f-p_1)$ and $Qp_1=\partial_s D^{-1}(g-M\partial_s D^{-1} f)$. A continuity forcing $\partial_Y k$ can instead be converted by $D_c^{-1}\partial_Y k=\partial_Y D_c^{-1} k+D_c^{-1}\partial_s(d_Y D_c^{-1} k)$. The $Y$ derivatives here are Eulerian. The sign follows from $[\partial_Y,D_c]=\partial_s(d_Y\cdot)$.

\subsubsection{Fractional multiplier}

Let $d,M-1,B-a$ be smooth, supported in a fixed bounded $\sigma$ interval, and small, say of size $\eta$ in finitely many uniform smooth norms. The smallness needed in the basic estimate is independent of higher derivatives, $0<\delta\le1$, and the width of the radial domain. Use the axial particle flow $s=S(\sigma,Y,\ell)$, $S_\sigma=d(\sigma,Y,S)$ with $S=\ell$ before the support, $J=S_\ell$, $c=-S_Y/J$. In these labels
\[
D=D_0=1+\partial_\sigma,\qquad
 \partial_s=J^{-1}\partial_\ell,\qquad \partial_Y=L=\partial_Y|_\ell+c\partial_\ell.
\]
The small functions $J-1,c$ are constant in time outside the fixed interval (not necessarily the same constant on its two sides). Their derivatives of any fixed order are controlled by derivatives of $d$ through one higher order, by the flow equation. Set $P=D_0^{1/2}$ using the square root with positive real part, $P^\sharp=(D_0^*)^{1/2}$ on pulled functions, both transferred to physical coordinates when applied there. The latter is \emph{not} generally the Eulerian adjoint. Define the weak form
\[
\mathcal A(u,v)=\langle Q P u, P^\sharp v\rangle_{\rm Euler},
 \qquad E_0(u)^2=\|Lu\|_2^2+\|D_0^{-1}u_\ell\|_2^2
\]
with integrals for the last two norms in $dY\,d\ell\,d\sigma$. Use inner products linear in the first entry, homogeneous boundary value $u|_{Y=0}=0$, and interpret $Q$ in divergence form by one integration by parts against the test on each term. The claim is
\begin{equation}\label{eq:pressure-4}
\mathrm{Re}\,\mathcal A(u,u)\ \ge c_* E_0(u)^2
\end{equation}
with $c_*>0$ uniform. One may first use smooth compact test functions. The form in labels is
\begin{equation}\label{eq:pressure-5}
\langle J B L P u,L P^\sharp v\rangle+
 \langle D_0^{-1} M J^{-1}P^{-1}u_\ell,P^\sharp v_\ell\rangle .
\end{equation}
For the second term use cancellation of the measure $J$ with the test $\partial_s$ and commutation of $\partial_\ell$ with $P^{-1}$. No lower order term from the shear has been omitted.

We record elementary one-variable multiplier bounds. Use order $r$ to mean bounded from $H^t_\sigma$ to $H^{t-r}_\sigma$ at fixed $(Y,\ell)$ for any fixed finite list of exponents required below. Multiplication by a smooth bounded coefficient $h$, constant in time on the two ends, has order zero. For a local exponent $e$, commutation of $P^e=D_0^{e/2}$ or $(P^\sharp)^e$ with such a multiplier lowers its order by one, two successive commutations with multipliers lower it by two. In particular
\[
[h,P]=-\tfrac12 h_\sigma P^{-1}+R,\qquad
 [h,P^\sharp]=\tfrac12 h_\sigma(P^\sharp)^{-1}+R^\sharp
\]
with remainders of order $-3/2$. Operator bounds cost only finitely many uniform derivatives of the coefficients, linearly in each. To see this, take the Fourier transform in time. The symbol derivatives of order $j$ are bounded by $C_j\langle\omega\rangle^{e/2-j}$. Each commutation gives a finite difference, bounded by integrating one derivative over the shift. The shift factor multiplying $\widehat h$ can be replaced by $\widehat{h_\sigma}/i$, so the different constants at the ends cause no problem. A second-order Taylor remainder gives the displayed estimates. Weights between shifted and unshifted frequencies cost polynomial powers of the shifts and are paid by integrable Fourier weights of $h_\sigma$, by compact support and finitely many derivatives. Young's inequality completes these bounds. Multiplication itself is bounded by the integer product rule, duality and interpolation. Throughout the basic estimate only fixed exponents between $-5$ and $5$ and multiplier orders from $-2$ to $1$ are needed.

Put $w=Lu,\ z=D_0^{-1}u_\ell,\ z'=(D_0^*)^{-1}u_\ell$. Then $\|z\|=\|z'\|$. With $C=c_\sigma/2$ the factors in the first term of \eqref{eq:pressure-5} are
\[
L P u=P w-C P z+O_{H^{1/2}_\sigma}(\eta\|z\|_2),\qquad
 L P^\sharp u=P^\sharp w+C P^\sharp z'+O_{H^{1/2}_\sigma}(\eta\|z\|_2)
\]
where the bounds can be integrated over $Y,\ell$. The omitted terms, paired in $H^{1/2},H^{-1/2}$, cost at most $C_0\eta E_0^2$. Move $P^\sharp$ over in the remaining pairings, commuting the resulting $P$ past multiplication. Each such commutator times $P$ is of order zero with cost $O(\eta)$ (the leading $a$ is independent of time). With $B_*=JB$ one obtains, modulo $O(\eta E_0^2)$,
\[
\langle B_*D_0 w,w\rangle
 -\langle B_*C D_0 z,w\rangle
 +\langle B_*C D_0 w,z'\rangle
 -\langle B_*C^2 D_0 z,z'\rangle .
\]
In real part the middle terms cancel except for differentiation of $B_* C$, since $D_0^* z'=D_0 z=u_\ell$. The first real part is $\int (B_*-\tfrac12(B_*)_\sigma)|w|^2$. For the last term, with the local coefficient $e=B_*C^2$, integration by parts gives
$\langle e D_0 z,z'\rangle=\langle e z,D_0 z\rangle-\langle e_\sigma z,z'\rangle$,
of real part $O(\eta^2\|z\|^2)$. This is where a direct unbalanced multiplication by $D_0$ would leave an uncontrolled derivative.

The second pairing of \eqref{eq:pressure-5} is
$\langle P^{-1}(M/J)P^{-1}u_\ell,u_\ell\rangle$.
Commuting $P^{-1}$ past $M/J$ costs $O(\eta\|z\|^2)$ since the error operator has order $-2$. The main real part is $\int (M/J-\tfrac12(M/J)_\sigma)|z|^2$. This proves \eqref{eq:pressure-4}, first at fixed $Y$ at the level of the integrands (no radial integration by parts beyond the weak definition is used). In particular it holds with any radial weight multiplying both integrands of \eqref{eq:pressure-5}.

\subsubsection{A finite-regularity inverse}

We detail the estimates needed for a smoothing iteration. There is no uniformity in the number of differentiations requested. Write $\mathcal W_m$ for the sum of $L^2(dY\,ds\,d\sigma)$ norms on the half-cylinder with derivatives and weights
\[
(1+Y)^l\partial_Y^j Z^\alpha,\qquad
 Z=(\partial_s,\partial_\sigma),\qquad 2l+j+|\alpha|\le m.
\]
For integer $m$ these norms control the usual $H^m$ norms. All constants below may depend on a fixed upper index $m_*$, but are independent of $0<\delta\le1$, the radial domain length and the smoothing scale $R\ge1$. Use a large fixed base index $b_0>200$. Suppose for the finite list of orders through $m_*+100$ that
\begin{equation}\label{eq:pressure-6}
\|(d,M-1,B-a)\|_{C^j}\le C_j\eta R^{(j-b_0+10)_+},\qquad
 \|(k,g,f)\|_{\mathcal W_j}\le C_j A R^{(j-b_0)_+}.
\end{equation}
The pressure coefficient $a$ has uniformly bounded derivatives as above, and the three coefficient perturbations have the fixed time support. Here $x_+=\max(0,x)$. The linearized equations with zero trace for pressure and sources
\begin{equation}\label{eq:pressure-7}
-D_c\partial_Y(B(p_1)_Y)+\partial_s(Mv_1)=
 \partial_Y k+\partial_s g,\qquad D_c v_1+\partial_s p_1=f
\end{equation}
admit a solution with
\begin{equation}\label{eq:pressure-8}
\|((p_1)_Y,(p_1)_s,v_1)\|_{\mathcal W_m}
 \le C_m A R^{(m-b_0+100)_+}\quad(0\le m\le m_*).
\end{equation}
Only finite derivative losses enter. The proof will use $\eta$ sufficiently small depending on the fixed list of constants. Homogeneous pressure trace is used for corrections. A spatially constant pressure at infinity is allowed.

First reduce \eqref{eq:pressure-7} to $Qp_1=\partial_Y K_1+\partial_s K_2$ where
\[
K_1=D_c^{-1}k,\qquad
 K_2=D^{-1}(g+d_Y K_1-M D_c^{-1}f).
\]
The operators $D^{-1},D_c^{-1}$ cost no ordinary derivatives in these norms. In particle coordinates they are $D_0^{-1}$ and $J^{-1}D_0^{-1}J$. One can also differentiate in the original coordinates, using $[Z_i,D]=(Z_i d)\partial_s$ and $[\partial_Y,D]=d_Y\partial_s$, with the analogous density terms. For clarity on scale accounting, the coefficients of the particle transformation and its inverse, their first derivatives and $J,c$ differentiated $j$ more times cost at most $C_j R^{(j-b_0+12)_+}$, with an additional $\eta$ for a deviation from identity or zero. This follows by differentiation of the flow on its fixed time support. In differentiating composition $d(\sigma,Y,S)$, a derivative of $S$ of order $r\ge1$ uses $r-1$ differentiations beyond the first, leaving at most $j-\sum(r-1)$ for derivatives of $d$ at order $j$. Products obey
$\sum_i(r_i-c)_+\le(\sum_i r_i-c)_+$ for $r_i\ge0$, $c>0$. Gronwall only involves $\partial_s d$ for the highest order. The inverse transform follows by the same rule or the reverse flow. Consequently $(K_1,K_2)$ have the forcing bounds in \eqref{eq:pressure-6} with $b_0$ lowered by at most 16. For a direct check use the displayed conjugations and the chain rule, since each derivative falling on an argument function is accompanied by first derivatives of the map, each further derivative of a map factor costs one in the same total. The radial weights commute exactly with the transformation. No integration over the time-independent tails of $S$ is used in its sup norms.

Write the weak form \eqref{eq:pressure-5} back in Eulerian variables as
\begin{equation}\label{eq:pressure-9}
\sum_{i,j\in\{Y,s\}}\langle T_{ij}\partial_j u,\partial_i v\rangle_{\rm Euler}
 =\sum_{i\in\{Y,s\}}\langle F_i,\partial_i v\rangle_{\rm Euler} .
\end{equation}
The entries act only in $(s,\sigma)$ at fixed $Y$. The right side is $-\langle K_1,\partial_Y P^\sharp v\rangle-\langle K_2,\partial_s P^\sharp v\rangle$. Use $\partial_s P^\sharp v=J^{-1}P^\sharp(J v_s)$ and $\partial_Y P^\sharp v=P^\sharp v_Y+[c,P^\sharp](J v_s)$ in labels, and the corresponding identities for $P$. Hence the $F_i$ are finite combinations of multipliers of order at most $1/2$ on the $K_j$, with smooth coefficients as just described. In particular
\begin{equation}\label{eq:pressure-10}
\|(1+Y)^l Z^\alpha F_i\|_{H^{d_i}_{\sigma;\rm flow}}
 \le C_{\alpha,l} A R^{(|\alpha|+2l-b_0+50)_+},\qquad d_Y^{\rm ind}=0,\ d_s^{\rm ind}=1.
\end{equation}
In \eqref{eq:pressure-10} and below the index $d_i$ means $d_i^{\rm ind}$, not a derivative of the coefficient $d$. The norm takes time Sobolev regularity in the $\ell$ coordinates with $L^2$ in $\ell,Y$. To check \eqref{eq:pressure-10} apply at most two extra ordinary time derivatives to the pulled data for the half power and the output norm, use the chain rule as for $K_1,K_2$, and the bounded Jacobian for the adjoint. The representation $[c,P^\sharp]$ may here be expanded as two terms. Multiplication on the time Sobolev norms costs at most a fixed number of time derivatives at the indicated coefficient orders. These operations fit the stated loss of 50.

Here are details that prevent a hidden loss growing with $|\alpha|$ in the left side. In labels each $T_{ij}$ is a composition of multipliers, $P^{\pm1},(P^\sharp)^{\pm1},D_0^{-1}$ and their adjoints, and at most two factors $[c,P]$ or $[c,P^\sharp]$ or their adjoints. Its total order is
$r=1-d_i-d_j$.
the two factors from $L$ in \eqref{eq:pressure-5} have order $1/2$ on a $Y$ derivative and $-1/2$ on an $s$ derivative. The second term in \eqref{eq:pressure-5} contributes only to $T_{ss}$ with order $-1$. Eulerian adjoints include factors $J,J^{-1}$ of order zero. For $h\ge1$ successive commutations with members of $Z$ the result is a sum of terms
\begin{equation}\label{eq:pressure-11}
U_{h,j'}\,\partial_s^{j'},\quad 0\le j'\le h ,
 \qquad \mathrm{ord}(U_{h,j'})\le r-\mathbf1_{j'\ge1}.
\end{equation}
The time-operator bounds at exponents needed to map the input to $H^{d_i}$ cost at most
$C_h\eta R^{(h-j'-b_0+50)_+}$.
Indeed $Z$ in labels is $\partial_\sigma+e\partial_\ell$ or $e\partial_\ell$ with $e=-S_\sigma/J$ or $1/J$. It differentiates coefficients, or commutes through a time operator by $[e,T]\partial_\ell=[e,T]J\partial_s$, gaining one time order in the latter case on its first occurrence. The commutators of multiplication factors vanish. A time multiplier already commuted with $c$ gains the extra order by the double commutator estimate. Subsequent additional commutations may simply be expanded as products outside that first improved factor, preserving the gain. Differentiation of any retained commutator distributes to its coefficients without raising its order. In writing the result as \eqref{eq:pressure-11} use that Eulerian derivatives commute with $\partial_s$. Thus every term has at most $h-j'$ additional coefficient differentiations, beyond the originally present first derivatives of the flow and the undifferentiated factors $e,J,c$. Each factor needs only a fixed further number of time derivatives for the multiplier bounds, independent of $h$ since the original product has fixed orders and only one extra gain was used. For instance for the time exponents from $-5$ to $5$ and orders in the initial product the finite-difference proof above uses at most 24 extra derivatives (a shift weight of power 16 suffices, followed by two integrable powers). This fits the margin 50 by the product count above. Each commuted term contains a perturbation factor, since at the base coefficients the entries have no $s,\sigma$ dependence other than constant time multipliers. This proves \eqref{eq:pressure-11} including the $\eta$ factor.

Define $E_{m,l}$ to be the sum of $E_0((Z^\alpha u))$ for $|\alpha|\le m$ with the two \emph{integrands before squaring} weighted by $(1+Y)^l$, namely the corresponding $L^2$ norms of $(1+Y)^l L(Z^\alpha u)$ and $(1+Y)^lD_0^{-1}\partial_\ell(Z^\alpha u)$. The derivatives $Z$ are taken in Eulerian variables before pullback. Equivalently these norms control $\partial_j Z^\alpha u$ in time orders $-d_j$ with that weight, by bounded multiplication by $J^{\pm1}$. One more time order on such an input costs at most $C E_{m+1,l}$, directly by applying $1+\partial_\sigma+d\partial_s$ to the input before pullback. The factor $d$ is a bounded multiplier also in $H^{-1}_{\sigma;\rm flow}$. We claim
\begin{equation}\label{eq:pressure-12}
E_{m,l}\le C_{m,l} A R^{(m+2l-b_0+60)_+} .
\end{equation}
Use all $m+2l\le m_*+8$.

First work on $0<Y<L_*$ for arbitrary $L_*\ge1$, with the radial trial and test space $H^1(0,L_*)$ vanishing at zero and no condition at $L_*$. Cut Eulerian $s,\sigma$ frequencies to $|n|,|\omega|\le M_*$. There is no compression inside the multipliers. The form is continuous here in the ordinary $H^1_Y L^2_{s,\sigma}$ norm for fixed cutoff by \eqref{eq:pressure-5} and the time derivative estimate just given, with constants allowed to depend on the cutoff. Coercivity \eqref{eq:pressure-4} controls that norm for fixed $L_*$ by the radial Poincaré inequality, since $Lu$ is the Eulerian radial derivative. Hence an exact compressed solution exists by the coercive form theorem. Density permits \eqref{eq:pressure-4} on this space, also at nonzero outer boundary values, since its proof involved no radial boundary terms.

Apply $Z^\alpha$ to the fluxes in \eqref{eq:pressure-9}, integrating by parts in Eulerian variables, admissible because of the cutoff. The flux in direction $i$ is now
\[
\sum_j T_{ij}\partial_j Z^\alpha u+R_i^\alpha,
\]
where $R_i^\alpha$ contains commutator terms and minus the differentiated right-hand side. Its weighted norm of time order $d_i$ is bounded by \eqref{eq:pressure-10} plus sums of
\begin{equation}\label{eq:pressure-13}
C_m\eta R^{(h-j'-b_0+50)_+}
 \begin{cases}
 E_{m-h+1,l},&j'=0,\\
 E_{m-h+j',l},&1\le j'\le h
 \end{cases}\qquad(1\le h\le m).
\end{equation}
Indeed \eqref{eq:pressure-11} without a gain needs one extra input time derivative to reach the dual order, and with a gain needs none. This accounts for the full cost of the transported time derivative. At $h=1,j'=0$ and $h=j'\ge1$ the right side costs $C_m\eta E_{m,l}$. At lower indices use induction in $m+2l$, with smaller $l$ first in ties. The scale exponents in \eqref{eq:pressure-13} add to at most $(m+2l-b_0+60)_+$. When $j'=0$, the index consumed is $h-1$, otherwise it is $h-j'$. Choose $\eta$ small for all the finite indices.

Test the differentiated equation with $(1+Y)^{2l} Z^\alpha u$. The principal contribution with the weight outside the integrands satisfies \eqref{eq:pressure-4}. Pair \eqref{eq:pressure-13} with the two differentiated test components. When $l>0$, the derivative of the weight produces a further error. For the \emph{total} $Y$ flux (including $R_Y^\alpha$), its pairing with the $s$ mean of the leftover test is zero. That leftover is band limited and independent of $s$ after taking the mean, and it is the radial derivative of an admissible mean test by integrating from zero. Put weight $l$ on the total flux and estimate it in time order $-1$, using $C E_{m,l}$ for the principal part and \eqref{eq:pressure-13} for the rest. Put weight $l-1$ on the nonmean part of $Z^\alpha u$ and estimate it in time order one by $C E_{m+2,l-1}$. Indeed the latter bound controls the ordinary $L^2$ norms of the spatial derivative in $s$ and its Eulerian time derivative by the one-extra-time-order estimate. Spatial Poincaré bounds the nonmean functions themselves and their time derivatives, and adding $d\partial_s$ costs no more. A bounded factor $J$ when pairing in the transported coordinates has no effect on this duality. This proves \eqref{eq:pressure-12} by induction and absorption, using Young's inequality on the weighted error and taking the smallness threshold for the fixed range of indices.

Let $L_*,M_*$ tend to infinity. On each fixed bounded radial interval the zero trace and the derivative estimates give weak compactness of $u$ in the available tangential norms, by spending one tangential order to upgrade negative time norms when needed. Test with a smooth compactly supported radial and space-time test projected to the frequency band in Eulerian coordinates. These tests converge in every fixed tangential norm, and the operators act locally in $Y$, so passage to the weak form on the half-line follows by boundedness and weak convergence. Lower semicontinuity gives \eqref{eq:pressure-12}. Set $p_1=P u$ in the Eulerian coordinates. The test transformation by $P^\sharp$ is invertible on tests with sufficient tangential regularity and compact radial support, preserving zero radial trace. In fact its inverse is bounded on the pulled time spaces and can be approximated after change of variables in ordinary tangential and first radial norms by smooth tests, by the same differentiation formulas. Thus $p_1$ solves \eqref{eq:pressure-3} with the stated right side, with trace zero at the inner endpoint. Inverting transport gives $v_1=D_c^{-1}(f-\partial_s p_1)$.

For completeness the estimates on these recovered variables use only finitely many extra orders. In labels $(p_1)_Y=P Lu+[c,P]u_\ell$ and $(p_1)_s=J^{-1}P u_\ell$. Two extra ordinary tangential orders in \eqref{eq:pressure-12} control both in $L^2$ and after Eulerian derivatives and weights give
\begin{equation}\label{eq:pressure-14}
\|(1+Y)^l Z^\alpha ((p_1)_Y,(p_1)_s,v_1)\|_2
 \le C A R^{(|\alpha|+2l-b_0+70)_+}.
\end{equation}
One way to verify the count without commuting through $P$ is to first take all tangential derivatives of $u_Y,u_s$ in Eulerian coordinates in $L^2$, spending one index in \eqref{eq:pressure-12}. Compose with $S$, apply the formulas using at most one further tangential derivative, then compose back. The derivative count for coefficients in \eqref{eq:pressure-6} applies and any fixed powers of $J^{\pm1}$ have the same bounds. In particular the transformation costs no ordinary unweighted $L^2$ norm of the pressure itself on the half-line. The equation for $v_1$ uses $D_c^{-1}$ as above.

All higher normal orders follow directly from
\[
\begin{aligned}
 \partial_Y(B(p_1)_Y)&=-K_{1,Y}-\partial_s D^{-1}(g+d_Y K_1-Mv_1),\\
 \partial_Y(p_1)_s&=\partial_s(p_1)_Y,\\
 D_c\partial_Y v_1&=\partial_Y f-\partial_s(p_1)_Y-\partial_s(d_Y v_1) .
 \end{aligned}
\]
These are distribution identities and give the normal weak derivatives. In the first line use $\partial_Y$ \emph{once} on $K_1$, and in all three lines when differentiating further each normal derivative used on a transport inverse either differentiates its input or inserts a coefficient derivative and at most one spatial derivative between the two inverses. Equivalently apply the composition rule for $D_c^{-1},D^{-1}$ through total order $j$, valid in the weighted ordinary norms and requiring at most $j+1$ coefficient derivatives. For total order $m$ and a positive number of normal derivatives, the first two lines use only fewer normal derivatives on the solution fields, at total order at most $m$. The third can also be written $v_1=D_c^{-1}(f-(p_1)_s)$ once that order of $(p_1)_s$ is known. The product count proves \eqref{eq:pressure-8} (even the margin 80 suffices). The argument works for smooth coefficients and data with the indicated finite norms, which is the version used below.

\subsubsection{An actual small solution to \eqref{eq:pressure-1} in the reduced geometry}

For each prescribed finite regularity and finite number of polynomial radial weights, there is a small-data solution of \eqref{eq:pressure-2}, with $\Pi(0)$ prescribed on the slow interval by an arbitrary sufficiently small smooth extension. The threshold depends on finitely many norms of the extension, uniformly for $\delta\le1$. This assertion concerns \eqref{eq:pressure-1} only. We give the finite-index iteration to specify the derivative accounting.

Write $U_*=(G,W,V_*)=((p_0)_Y,(p_0)_s,v_0)$, with compatible pressure derivatives. Set $F=aG/(1-\delta bG)$, $u_0=-F_Y$. Measure the continuity defect
$C=-(1+\partial_\sigma)\partial_Y F+\partial_s((1+b u_0)V_*)$
by the pair
\[
k=-(1+\partial_\sigma)\overline F,\qquad
 g=\partial_s^{-1}(C-\overline C)
\]
where a bar is spatial mean in $s$ and the primitive is mean zero. Thus $C=\partial_Y k+\partial_s g$. Measure the last defect by
$f=(1+\partial_\sigma)V_*+b V_*\partial_s V_*+W$.
Let $\mathcal F(U_*)=(k,g,f)$. These definitions extend to triples without the gradient compatibility condition, for evaluating coefficients. The linear inverse just proved gives a correction in the compatible subspace with zero pressure trace on $Y=0$, also at such an extended base point. In fact matching $\partial_Y k+\partial_s g$ recovers both components since the mean primitive is unique in $L^2$ on the half-line, and $g$ is the zero-mean spatial primitive. This is why the inverse for general $k,g,f$ was useful.

Take an even $b_0$ arbitrarily large above 200, and set $m_*=b_0+3000$. It suffices to obtain a solution small in $\mathcal W_{b_0+4}$. Use smoothing $S_R$ on the half-line in $Y$ and on the other variables, commuting with spatial mean, with the following properties for even nonnegative input index $j$ and integer output index $m\ge0$ in the finite range used here
\[
\|S_R u\|_m\le C R^{(m-j)_+}\|u\|_j,\qquad
 \|(1-S_R)u\|_m\le C R^{m-j}\|u\|_j,\quad m\le j
\]
where the restriction $m\le j$ concerns only the second bound. One construction is finite-order extension across $Y=0$, convolution in all variables with a smooth compactly supported kernel of unit integral and vanishing moments through a sufficiently large fixed order, at scale $R^{-1}$, followed by a smooth radial cutoff equal to one for $Y\le R^2$ and zero past $2R^2$. Extension uses reflected dilations matching derivatives to the required order and moments use a finite linear combination of kernel dilations. The input indices in the iteration are $b_0,b_0+4,m_*-4,m_*$, all even. The higher derivative estimates follow by moving excess derivatives to the kernel and excess weights to the bound $1+Y\le1+2R^2$. Taylor's formula gives the low-pass error on the interior. To see the weighted count including odd intermediate derivatives, partition into unit slabs with bounded overlap. At even index $j$ the norm is equivalent on these slabs after localization and squaring and summing to the Fourier norm with symbol $(1+Y_{\rm slab}+|\zeta|^2)^{j/2}$, by the binomial expansion, where $Y_{\rm slab}$ is the slab position. This controls intermediate odd orders and half weights by the same symbol. On the cutoff tail an extra half weight therefore gains $R^{-1}$. Cutoff derivatives satisfy stronger bounds. The periodized convolution and all these operations preserve spatial means and zero means.

In these norms the first and second derivatives of $\mathcal F$ are bounded from the ball $\|U_*\|_{b_0+4}\le1$ to index $b_0$ provided $\|\delta b G\|_\infty\le1/2$, with perturbations measured at $b_0+4$. Also $\|\mathcal F(U_*)\|_{m_*-4}\le C(1+\|U_*\|_{m_*})$ there. For the high bound expand derivatives by the product and chain rules, leaving undifferentiated smooth functions of bounded fields in $L^\infty$. Put the radial weight on one differentiated field with largest derivative count, bound this factor in $L^2$ and the others in $L^\infty$ by two extra ordinary derivatives. Interpolate between indices $4,m_*$ using the even-index symbols on slabs and Hölder in the sum. For total derivative orders $r_i$ of the factors, the exponents of the high norm sum to at most one. The numerators are $(r_1+2l-4)_+$ and $(r_i-2)_+$ for $i>1$, with total count $\sum r_i+2l\le m_*$ and denominator $m_*-4$. If any numerator beyond the first is positive, $r_1\ge3$, so the bound still holds when the first is zero. Each term has a field factor, and derivatives of $a,b$ are uniformly bounded. Mean and zero-mean primitive are bounded on these spaces. This proves the asserted estimates including the rational denominator.

Start with a compactly supported-in-time extension of the prescribed weighted pressure trace lifted into a fixed smooth collar, and zero $V_*$. Choose $R_0$ sufficiently large, $R_{i+1}=R_i^{3/2}$. Maintain
\[
\|U_i\|_{b_0+4}\le\eta_0,\quad
 \|U_i\|_{m_*}\le R_i^{2000},\qquad
 \|\mathcal F(U_i)\|_{b_0}\le R_i^{-500}
\]
where $\eta_0$ is small enough for \eqref{eq:pressure-6}--\eqref{eq:pressure-12}. These hold initially with the first bound halved for sufficiently small boundary data. Solve
\[
\mathcal F'(S_{R_i}U_i)\Delta_i=-S_{R_i}\mathcal F(U_i).
\]
The smoothed coefficients satisfy \eqref{eq:pressure-6} by the three-dimensional Sobolev bound, the product count and $u_0=-F_Y$, since the low index $b_0+4$ controls more than the needed $b_0-10$ uniform derivatives. The right side satisfies \eqref{eq:pressure-6} with $A=R_i^{-500}$. Thus
\[
\|\Delta_i\|_{b_0+4}\le C R_i^{-396},\qquad
 \|\Delta_i\|_{m_*}\le C R_i^{2600}.
\]
Set $U_{i+1}=U_i+\Delta_i$. The low increments sum to less than $\eta_0/2$ by choosing $R_0$ large. The high bound follows since $2600<3000$. The new defect in index $b_0$ costs at most
\[
C\left(R_i^{-996}+R_i^{-996}R_i^{-396}+R_i^{-792}\right)\le R_i^{-750}
\]
by the smoothing tail at $m_*-4$, the coefficient smoothing error at $b_0+4$, and Taylor's formula. This closes induction. The corrections preserve compatible gradients and the imposed pressure trace, since only the base used in evaluating coefficients was smoothed. The limit solves \eqref{eq:pressure-2} by continuity, with the desired pressure obtained by integrating its normal derivative from the prescribed trace. The existence argument does not claim a particular initial trace of velocity or a unique flow for all boundary histories.

\subsection{The moving frame and the prescribed trace}\label{sec:trace}

In the auxiliary equations below $d$ is the center adjustment of \eqref{eq:center-1} and $V$ is the axial label rate denoted by $d$ in \eqref{eq:coordinates-1}. Here $v$ is the new unknown in the momentum equation. Put $Y=(1-a)/\delta$, $0\le a\le1$. Define the physical axial \emph{relative coordinate rate}
\[
V=\frac{v+(1-a)\omega/H}{\ell^2},\qquad
 b_1=\frac{\partial_Y v}{\epsilon},\qquad
 M=1+U .
\]
Choose the following reduced pressure system on the half-line, then restrict it to $0\le Y\le1/\delta$.
\begin{equation}\label{eq:coordinates-2}
\begin{aligned}
 U&=-\partial_Y\left(\frac{\alpha(Y)\Pi_Y}{1-\delta\Pi_Y}\right),\\
 U_\sigma+\partial_s((1+U)V)&=0,\\
 v_\sigma+\partial_s\left(\frac{v^2}{2\ell^2}
        +\frac{\delta Y\,\omega}{H\ell^2}v+\ell\Pi\right)&=0,\qquad
 v(0,s,\sigma)=-\ell h d .
 \end{aligned}
\end{equation}
The last line prescribes the trace at $Y=0$. At this boundary $a=1$, so $V(0,s,\sigma)=-hd/\ell$. The function $\alpha$ agrees with $a=1-\delta Y$ up to $\delta Y=1/3$ and stays uniformly smooth and positive as in \S\ref{sec:pressure}. In both equations use a smooth bounded extension of $\delta Y$ past one. The added bulk drift $(1-a)\omega/(H\ell^2)$ is independent of $s$, as is $\ell$. This drift accounts for the angular holonomy.

We record why the pressure proof applies unchanged in substance. Use the same weighting in time for $v,\Pi,U$ as in \eqref{eq:pressure-2} of \S\ref{sec:pressure} and extend $\ell-1$ and the added drift smoothly with fixed compact time support and small uniform norms. Only finitely many extensions are needed and one may use reflected dilations with matching derivatives through any specified finite order. In the weighted equations the spatially constant part of $V$ multiplies $u_0$ in the continuity flux, since its $s$ derivative vanishes. The linearized two equations \eqref{eq:pressure-7} now use
\[
d_{\rm tr}=(b v_0+\delta Y\,\omega/H)/\ell^2,\qquad
 M_{\rm lin}=(1+b u_0)/\ell^2,
\]
and $\partial_s(\ell p_1)$ in place of $\partial_s p_1$ in the momentum equation. Here $b$ denotes the time cutoff of \eqref{eq:pressure-2} there and the spatial drift is extended as specified. Using $\ell p_1$ as the new pressure unknown replaces $B$ by $B/\ell$, which is allowed in \eqref{eq:pressure-6}. No time derivative of $\ell$ is lost by this substitution because the $D_c$ in \eqref{eq:pressure-7} acts on the entire normal divergence. The spatially constant drift has no nondecaying additive contribution to either equation, and in the smoothing iteration its uniformly bounded derivatives act by multiplication. The primitive of the spatial mean in the continuity equation is unchanged. The estimates thus give a solution tending to zero in any predetermined finite set of weighted smooth norms, by choosing sufficiently high finite input regularity. In particular $M>1/2$. Below take at least 12 derivatives and radial weights through order 16, increasing them for stronger fixed estimates as desired.

For the boundary condition choose a smooth compact past and future extension of the weighted desired velocity $\exp(-\sigma)(-\ell h d)$ of mean zero and size $O(h)$ in the needed finite smooth norms. Prescribe the zero-mean boundary pressure by the weighted momentum equation on this datum, using the zero-mean spatial primitive. The solution trace minus the prescribed velocity solves a scalar equation $(1+\partial_\sigma)z+\partial_s(b_2 z)=0$ with small $b_2$ in $C^1$, and lies in space-time $L^2$. Testing with $z$ forces $z=0$, by integration with time cutoffs and passage to infinity. Also the weighted momentum equation implies the spatial mean of $v$ vanishes at each $Y$, by the same homogeneous scalar argument. Thus $b_1$ has zero mean in $s$. The spatial mean of the weighted continuity equation similarly gives $\langle U\rangle=0$.
Use a transverse map $F_s(y)$ as in \S\ref{sec:metric}, with
\[
P_\kappa^{R_0}(y)=\big[(7|y|^2-5R_0^2)\kappa-2(\kappa\cdot y)y\big]/8 .
\]
To avoid confusion $F_s$ here denotes the map at the section, not a derivative. Generate it by the auxiliary ODE of \S\ref{sec:metric} through parameter $\epsilon$, with radial cutoff equal to one on a fixed neighborhood of all the disks being used. Then
\[
(1-\epsilon\kappa\cdot F_s)\det D_y F_s=1,\qquad
 F_s(y)=y+\epsilon P_\kappa^{R_0}(y)+O_{C^k}(\epsilon^2)
\]
for every needed fixed $k$ in $y,s,\sigma$. This uses $\mathrm{div}P_\kappa^{R_0}=\kappa\cdot y$ and the uniform center bounds.

Here the flow used is generated by $P_\kappa^{R_0}(y)/(1-u\kappa\cdot y)$ at parameter $0\le u\le e$, with the cutoff understood. The continuity equation for density $1-u\kappa\cdot y$ holds on the region where the cutoff is one. Tangency to the circle of radius $R_0$ follows from the formula. See also \S\ref{sec:metric}.

A fixed number of derivatives and weights is always obtained by choosing sufficiently many at the preceding step. We use no boundary regularity of the future Euler solution.

\subsection{A radial profile with two prescribed derivatives}\label{sec:profiles}

Use the center of \S\ref{sec:center}, connection $\omega$ of \S\ref{sec:coordinates}, and $q,\sigma,\epsilon,H,\delta,\eta$ as in \S\ref{sec:scales}. Let $a=r^2$ be the reference label, $Y=(1-a)/\delta$, $G(Y)=(1+Y)^{-4}$, $\mu=H^{-1/8}$. Take $K_*=C_*\log(2+H)>100(1+\sup|\omega|)$ with $C_*$ fixed sufficiently large. Prescribe the time-independent profiles
\begin{equation}\label{eq:profiles-1}
\begin{gathered}
d_0=K_*\epsilon a/\sqrt{a+\epsilon^2}+\mu a G(Y),\qquad
 j_0=3(K_*\epsilon+\mu a G(Y)),\\
\Gamma(a)=1+\int_a^1\frac{d_0(t)}{2t}\,dt,\qquad M_0=(a/\Gamma)' .
\end{gathered}
\end{equation}
Here $\Gamma$ is a section rotation, not vorticity flux. Thus $\Gamma-1=O(K_*\epsilon+\delta\mu)=o(\delta)$ uniformly, $M_0=1/\Gamma+d_0/(2\Gamma^2)=1+O(\mu)$ and every fixed derivative costs a polynomial. The total axial velocity corresponding to $j_0$ will be $o(\delta)$, despite its derivative dominating the pressure layer.

Modify \eqref{eq:coordinates-2} of \S\ref{sec:trace} as follows. The subscript $o$ denotes the base before the angular mean correction.
\begin{equation}\label{eq:profiles-2}
\begin{aligned}
 d_*&=\delta^{-1}\int_a^1(j_0(t)+\epsilon\omega)\,dt,\qquad
 V_o=(v+d_*)/\ell^2,\qquad b_o=(j_0+v_Y)/\epsilon,\\
 U&=-\partial_Y\left(\frac{a\Pi_Y}{\Gamma(\Gamma-\delta\Pi_Y)}\right),
 \quad M_o=M_0+U,\quad (M_o)_\sigma+\partial_s(M_o V_o)=0,\\
 v_\sigma&+\partial_s\left((v^2/2+d_* v)/\ell^2+\ell\Pi\right)=0,
 \qquad v|_{Y=0}=-\ell d/H .
 \end{aligned}
\end{equation}
The last $d$ is the tangential adjustment in \S\ref{sec:center}. On the pressure half-line extend $a$ \emph{inside the pressure relation} as in \eqref{eq:coordinates-2}, and extend $\Gamma$ and $M_0$ there by smoothly cutting off their deviations from one between $\delta Y=1/3$ and $1/2$. Use the displayed true $M_0$ in the continuity equation for $0\le a\le1$ as explained below. To avoid extending the unbounded high $Y$ derivatives of the inner regularization at $a=0$, we specify exactly how transport in the inner region is recovered.

Denote the extended pressure coefficients by $\alpha,\Gamma_e,M_e$. Extend $d_*$ by integrating its $Y$ derivative $j_0+\epsilon\omega$ with $a=1-\delta Y$ in $j_0$ on $\delta Y\le1$, then cut off that derivative smoothly before $\delta Y=2$. The sup norm and each fixed derivative of the drift cost $O(\mu+K_*/H)$. The derivatives of $M_e-1,\Gamma_e-1$ in $Y$ have size $O(\mu)$ including order zero. On the half-line initially use $M_e+U$ in continuity. Use time cutoff extensions of the small parameter perturbations in the weighted variables, as in \S\ref{sec:trace}. For $M_e-1$ use it as an $s$-independent time-cutoff \emph{coefficient in the continuity flux only}, leaving $U_\sigma$ on the left. In particular it has no time derivative acting as an additive forcing. The scalar $M_0$ is independent of time on the prescribed interval. The coefficient $\Gamma_e$ may be used as a time-independent part of the background radial operator, replacing $\alpha$ by $\alpha/\Gamma_e^2$. Its fixed derivatives are uniformly bounded and it is bounded above and below. Under linearization the radial coefficient is $\alpha/(\Gamma_e-\delta\Pi_Y)^2$ before the time weighting and the change from $p_1$ to $\ell p_1$ in \S\ref{sec:trace}. The new continuity coefficient is $(M_e+b u_0)/\ell^2$ with the indicated time cutoff, and $d_{\rm tr}=(b v_0+d_*)/\ell^2$. Here $b$ denotes the time cutoff in \S\ref{sec:pressure} only. Thus the multiplier and finite loss estimates \eqref{eq:pressure-4}--\eqref{eq:pressure-14} apply. The background radial factor is independent of $s,\sigma$, and the only new nondecaying additive flux $M_e d_*/\ell^2$ has zero $s$ derivative. Products and the weighted mean primitive are unchanged with the indicated replacement of the radial flux function. The boundary trace is selected by the mean-zero primitive of the prescribed weighted momentum equation as in \S\ref{sec:trace}.

For any sufficiently large fixed finite list of derivatives and weights, we may in particular arrange
\[
\|(v,\Pi_Y,U)\|_{\rm fixed}\le C H^{-1/4}=o(\mu)
\]
in the corresponding weighted sup norms. To see the rate use the iteration in \S\ref{sec:pressure} starting at $R_0=H^{1/1000}$, with initial size $O(1/H)$. The coefficient bound \eqref{eq:pressure-6} only needs fixed smallness, supplied also by $\mu$ for small enough $\epsilon$. The low-norm increments have sum $O(R_0^{-396})$ there, and one may choose the base index high enough for Sobolev embedding with all desired weights. This estimate does not require the implicit constants to be uniform in the number of weights.

In the actual core take $M_o=M_0+U$ and correct $V_o$ by
\begin{equation}\label{eq:profiles-3}
V_o\ \longleftarrow\ V_o+
     \frac{(M_e-M_0)v}{\ell^2(M_0+U)} .
\end{equation}
Then volume transport holds exactly because the missed part of the flux is independent of $s$. The change is supported where $Y\ge 1/(3\delta)$ and costs an arbitrarily high prescribed power of $\epsilon$ in any fixed finite list of ordinary derivatives, by first taking sufficiently many weights. Indeed all coefficient derivatives there cost at most fixed powers of $\epsilon^{-1}$. We use weight choices making all such errors below $O(\epsilon^{20})$ through at least six ordinary derivatives, increasing the list if necessary. Put
\[
W_o=\ell(\Gamma-\delta\Pi_Y)-\eta\omega V_o,\qquad
 x_o=\ell^{-1}\int_0^a M_o(t)\,dt .
\]
The derivative in $Y$ of the momentum equation in \eqref{eq:profiles-2} gives
$(b_o)_\sigma=\partial_s(W_o/\eta-b_o V_o)$ up to an $O(\epsilon^{15})$ error. In fact before \eqref{eq:profiles-3} one has $\ell^2(V_o)_Y=\epsilon(b_o+\omega)$ and the extra term $\ell\Gamma/\eta$ in the rotation has no spatial derivative. Also $a/x_o=\ell(\Gamma-\delta\Pi_Y)+O(\epsilon^{15})$ with fixed derivatives by integrating the normal relation in \eqref{eq:profiles-2} where it is unmodified, since
\[
a/\Gamma+\delta a\Pi_Y/[\Gamma(\Gamma-\delta\Pi_Y)]
       =a/(\Gamma-\delta\Pi_Y).
\]
Across the remaining region the pressure tail is negligible. Through the axis use the integral average for $x_o/a$ to avoid a division loss.

In using \eqref{eq:profiles-3} below take the errors smaller than any prescribed fixed power, increasing the weights first. Alternatively, cut off the pressure as described in \S\ref{sec:pressure} before the coefficient changes, keeping errors of that size. In \eqref{eq:profiles-2} before scaling the pressure by $\ell$ its normal derivative is used, and $M_o$ has spatial mean $M_0$ by the mean equation of \eqref{eq:pressure-2} with the indicated modifications. In \eqref{eq:means-3} the pressure includes the factor $\ell$.

\subsection{The forced pressure equation on the disk}\label{sec:disk}

This is for the \emph{construction} of a trial of arbitrary finite accuracy. It uses \eqref{eq:pressure-4} and the proof of \eqref{eq:pressure-12}, not the existence of the full Euler orbit. We use the convention that $O_*(e^b)$ means $O(e^{b-o(1)})$ with each required fixed number of slow $(s,\sigma)$ derivatives. Here $e=\epsilon$, $\delta=e|\log e|$, $\eta=e\delta$. With angular dependence the fixed derivatives also include $\partial_\theta$. Orders can always be used through any prescribed finite list by first requesting sufficiently many derivatives from the previous steps. Smooth coefficients at finiteness stages can be smoothed to higher regularity later with a negligible error. A difference bound of a given order for smooth maps includes finite differences on line segments in their stated regime.

Use $y=r/\delta$, $0\le y\le R_*=\delta^{-1}$, $a=r^2$. Put $\mathcal L n=n_y+n/y$. Let $X=(\partial_s,\partial_\sigma)$, $D_c=\partial_\sigma+\partial_s(d\,\cdot)$ on the slow interval, with fixed period in $s$. Suppose $d,M_1-1,4B-1$ are small with all required fixed derivatives in $(X,\partial_y)$, smooth and even at $y=0$. In applications the coefficients are from the \emph{untapered} pressure solution of \eqref{eq:profiles-2}, independent of the new iterates. One may use \eqref{eq:profiles-3}, or neglect all sufficiently small prescribed errors from the weighted tails. For the inner part of \eqref{eq:profiles-1} derivatives in $y$ in the transition $r\sim e$ cost $O(K_*e^2(1+H)^j)$, small for every fixed $j$. The coefficients are extended with these bounds, compactly in $\sigma$ for the perturbations. We use the same notation $D_c$ with 1 added to the operator on weighted functions on the entire line. Equations to be solved are
\begin{equation}\label{eq:disk-1}
n=B(F-P_y),\qquad
 D_c\mathcal L n+\partial_s(M_1 v)=\partial_s g,\qquad
 D_c v+\partial_s P=f .
\end{equation}
Use $P=0$ at $R_*$, with $n$ radial odd and $P,v$ radial even at zero. There is no prescribed initial data on the slow interval. The trace of $v$ is made equal to a prescribed $v_b$ by choosing the otherwise free additive function of $(s,\sigma)$ in $f$, setting $f(R_*)=D_c v_b$. Extend the weighted $v_b$ and this equality to the whole line, and extend the weighted differences from the trace by a common extension in time. After solving, the difference on the trace is killed by the bounded inverse of weighted transport. Equivalently subtract a lift of $v_b$ supported in $R_*-2<y\le R_*$ before using \eqref{eq:disk-1}.

\subsubsection{Estimate}

Let $A_j\ge0$ denote bounds for the data $F,g,f$ in a unit radial block $j\le y<j+1$, enlarged by one on both sides and intersected with the domain. Use sup norms through a sufficiently large finite slow order, and a compact extension of the weighted data to a fixed $\sigma$ interval. For the following first estimate no radial derivatives of these data are used. For any fixed large $N$ the solution has
\begin{equation}\label{eq:disk-2}
|(P_y,P_s,n,\mathcal L n,v)(y)|\ \le\
 C_N\sum_j (1+|y-j|)^{-N} A_j .
\end{equation}
At zero $\mathcal L n$ is evaluated by continuity. The estimate holds with fixed slow derivatives. It holds for $v_y$ as well on adding a \emph{local} bound for $f_y$. One may replace the block bounds for $g,f$ at the right edge by the size of the data at the particular point plus their local $L^2_y$ bounds in the estimates for $\mathcal L n,v$. For $n$ near that edge the local $L^2_y$ bounds suffice. For $n$ near zero the right side in \eqref{eq:disk-2} gains the factor $\min(y,1)$.

To prove this, solve on the slow line after multiplication by $\exp(-\sigma)$ as in \S\ref{sec:pressure}. Take $D=1+\partial_\sigma+d\partial_s$ there. Eliminating $v$ and applying $D_c^{-1}$ gives
\[
-\mathcal L(B P_y)-\partial_s D^{-1}M_1\partial_s D^{-1}P
   =-\mathcal L(BF)+\partial_s D^{-1}(g-M_1 D_c^{-1} f).
\]
Use measure $y\,dy$, so $\mathcal L$ is the negative adjoint of the scalar radial derivative in the flux pairing. There is no commutation with $\mathcal L$ in this elimination. The natural radial energy is that of a radial function in a disk with zero outer value. It controls the ordinary $L^2$ norm for the finite disk, with constant allowed to depend on $R_*$. The weak equation now has \eqref{eq:pressure-5} exactly with this measure, the positive reference $B=1/4$ and $L=\partial_y+c\partial_{\ell_{\rm lab}}$ in particle coordinates (the axial particle variable is denoted by $\ell_{\rm lab}$ here). In particular the coercivity proof \eqref{eq:pressure-4} needs no radial integration by parts. Use finite tangential compression and then weak limits as in \eqref{eq:pressure-9}--\eqref{eq:pressure-14}. The commutators \eqref{eq:pressure-11} and the proof of \eqref{eq:pressure-12} work verbatim for the two derivatives $(\partial_y,\partial_s)$ in this weak equation because they are differentiated only by $X$ in Eulerian coordinates, and the common radial measure is never differentiated. For a datum supported in a block about $j$ use the weights $\langle y-j\rangle^l$ in \eqref{eq:pressure-12}, paying two additional slow derivatives per weight. The extra testing term from a weight derivative pairs the total radial flux with a residual test. Its spatial mean gives zero since that mean is the radial derivative of an admissible mean test, by integrating from the outer end. Indeed any function in $L^2(y\,dy)$ is the derivative of such a test by Cauchy--Schwarz with the integrable logarithm at zero. The nonmean part with weight $l-1$ has the same time-order-one bound as in \eqref{eq:pressure-13} by spatial Poincaré. This proves \eqref{eq:pressure-14} with any fixed number of these weights, through fixed slow orders, for the new radial measure. The radial trial functions can equivalently be completed from smooth odd/even radial fields in the relevant flux and energy spaces. Constants in these gradient estimates are independent of $R_*,j$.

Split the data by radial blocks. The resulting local $L^2(y\,dy)$ bounds in a unit block about $k$ for $P_y,P_s,v,n$ are at most
\[
C_N \sum_j(1+|j-k|)^{-N-3}\sqrt{1+j}\,A_j .
\]
The same holds for $\mathcal L n$ by continuity and for $(P_s)_y$ by the slow derivative estimate. For $k\ge1$ take ordinary one-dimensional embedding on a length-one interval, joining the last partial interval to its neighbor if needed. This gives sup bounds for $P_s,n$ by the asserted right hand side, using $\sqrt{(1+j)/(1+k)}\le 1+\sqrt{|j-k|}$. For $0<y\le 2$ the regular flux formula
\[
n(y)=y^{-1}\int_0^y t\,\mathcal L n(t)\,dt
\]
first bounds $n$ in sup norm by the local weighted $L^2$ estimate. An extra homogeneous term $1/y$ is excluded by finite energy. The equation $P_y=F-n/B$ gives the sup bound for $P_y$, hence also for $(P_s)_y$ with enough slow derivatives. Integrate the latter from the unit annulus. Recover $v,\mathcal L n$ by the weighted transport inverses pointwise in $y$, using the same slow estimates, and return to the flux formula to gain $y$ on $n$. In this argument one first takes norms on the full slow line through a sufficient number of slow Sobolev derivatives, then Sobolev embedding on the slow variables. This avoids integrating a mere sup bound in time on an infinite interval. Finally $D_c v_y=f_y-(P_y)_s-\partial_s(d_y v)$ proves the derivative assertion. The proof at the right edge for $n,P_s$ used only the block $L^2$ bounds there, and the estimates for the remaining variables follow from the equations. This proves \eqref{eq:disk-2}.

For smooth radial data of the indicated parity one recovers higher $y$ derivatives on each block from the same formulas. In particular the derivatives of $n/y$ near zero are given by the integral of $t(\mathcal L n)(ty)$ on $0\le t\le 1$ (with additional powers of $t$ after differentiation). $n_y=\mathcal L n-n/y$. First use $P_y=F-n/B$, then transport for $v,\mathcal L n$, then $n_y$. Thus the pressure solve costs fixed slow derivatives but \emph{no increase of the highest radial differentiation order} for $n,\mathcal L n,v$, given source bounds through that order. Parity follows inductively, or by reflection after obtaining ordinary weak derivatives. For a strip with data varying faster than $\delta$, each fixed additional ordinary radial derivative in the equations may be paid at the smaller strip scale, locally. No such cost propagates to the rest of the disk.

\subsubsection{Interior constant subtraction}

We give a useful refinement with all orders in the preceding sense. Let $u\ge0$. Suppose the right hand side of \eqref{eq:disk-2} is $O_*(e^{1+u})$ everywhere, including the local added $f_y$ bound when requested. Suppose on $r<2/3$ that
\[
F=F_0+O_*(e^{2+u}(e+r)),\qquad
 F_0=2rN_0/\delta,\qquad N_0=N_0^\circ=O_*(e^{2+u})
\]
where $N_0$ is smooth in $a$ with bounded derivatives at the same cost. Here $\circ$ removes the $s$ mean. Take coefficients there from the interior of \eqref{eq:profiles-2}. $d=d_b=\ell^{-2}d_*$, $M_1=M_0/\ell^2$, $B=1/(4\ell\Gamma^2)$ up to negligible tails, in the notation of \S\ref{sec:profiles}. In particular these are independent of $s$. Suppose $g,f$ there are, up to $O_*(e^{2+u}(e+r))$, independent of radius of order $O_*(e^{2+u})$. Assume $f_y=O_*(e^{2+u}(e+r))$. These hypotheses are on the core. Use extensions preserving the estimates and the leading constant subtraction on the slow interval. Then for $r<1/2$
\begin{equation}\label{eq:disk-3}
\begin{aligned}
    n&=BF_0+O_*(e^{2+u}(e+r)\min(y,1)),\\
    (\mathcal L n,v)&=(\mathcal L(BF_0),v_c)
                                     +O_*(e^{2+u}(e+r)),\\
    v_y&=O_*(e^{2+u}(e+r)),
 \end{aligned}
\end{equation}
where $v_c$ is independent of $r$, of order $O_*(e^{2+u})$.

Indeed subtract the displayed flux $BF_0$, an axial velocity $v_c$, and a pressure $P_c$ constant in $r$, with a common smooth cutoff before $r=2/3$ and identically one on $r\le 7/12$. In the core, $\mathcal L(BF_0)=4\partial_a(a B N_0)$ has zero spatial mean and differs from its center value by $O_*(e^{2+u}r)$ by the explicit formula for $\Gamma$ including the axis regularization. Its conservative time derivative has the same property, and $d,M_1$ differ from their central values by $O_*(r)$ with slow derivatives. At $r=0$ solve the second equation of \eqref{eq:disk-1} for the spatially nonconstant part of $v_c$ by spatial primitive, the mean of the last for the mean of $v_c$ by weighted time integration, and the nonconstant part of the last for $P_c$ by spatial primitive. Use the indicated constants in the data. All these fields have the claimed bounds. A precise choice on the slow line is to extend $g,f$ first and to use the formulas for $v_c,P_c$ on the whole line with the extended coefficients and the extended $N_0$. The weighted solution need not have compact time support, but has the necessary full-line Sobolev bounds, which are all that the argument for \eqref{eq:disk-2} uses. In the second equation of \eqref{eq:disk-1} the errors are spatial derivatives of the claimed orders by the zero mean of the radial flux being subtracted and spatial Poincaré. If tails not exactly zero are retained, one may use in the subtraction the $s$-independent coefficient $B$ without the tail. Use extensions of the coefficients retaining spatial independence of these leading terms in the interior. The change to $f_y$ on the inner part is of the same order by $\partial_y d=O_*(e r)$ there. Errors from the support of the cutoff cost negligible amounts by taking the weight in \eqref{eq:disk-2} sufficiently large. And neighboring blocks change $e+r$ by at most a subpower times $1+|j-k|$. This proves \eqref{eq:disk-3}. The same argument for a \emph{rougher} input $F=O_*(e^{1+u}(e+r))$, $f,g,f_y$ of that order gives those orders directly by \eqref{eq:disk-2}, without any constant subtraction. These are estimates for forced equations, not assertions about the size of the forthcoming forcing.

\section{Matching the velocity to its curl}\label{sec:matching}

Solving for the divergence and curl inside the tube leaves a harmonic field. Its boundary contribution determines the remaining conditions on the transverse sections. We compute these conditions first, including the constant in the center velocity.

The coordinate drifts are $W$ and $S=\delta d$ with $d=s_\sigma$. The corresponding vorticity density is $(0,2rp,2\Lambda)$ in orthonormal polar components, $p$ the winding coefficient, $\Lambda$ the flux cutoff, $M$ the chart Jacobian. In the interior winding convention $p=\epsilon b$, the letter $b$ is a scalar. The vector $b(X)$ denotes the ambient trial velocity.

\subsection{Interior derivatives of the boundary integral}\label{sec:jets}

We use the div-curl identity in full space. The following notation also applies to auxiliary tubes.

Let $\mathcal B$ be the bounded tube enclosed by the boundary at the chosen outer radius with physical outward normal $n$. For $y$ in its interior let $G_y(x)=1/(4\pi|x-y|)$, $g_y=\nabla_yG_y$. Define
\begin{equation}\label{eq:jets-1}
\mathcal T_y f=\int_{\partial\mathcal B}
            \big(g_y(n\cdot f)-g_y\times(n\times f)\big)\,dS .
\end{equation}
Then $\mathcal T_y a=a$ for every constant Cartesian vector $a$, while $\mathcal T_y F=0$ if $F$ is div- and curl-free throughout the exterior and decays sufficiently at infinity. Indeed
$Z=\mathrm{curl}(-\Delta)^{-1}\mathrm{curl}\, Z-\nabla(-\Delta)^{-1}\mathrm{div}\,Z$
for $Z$ equal to a constant times the interior indicator or $F$ times the exterior indicator. This follows by the Fourier formula on $L^2$, with distributional derivatives, followed by evaluating the smooth kernel away from the singular supports. The interior indicator has distributional gradient $-n\,dS$, giving the displayed sign, and the exterior has the opposite one.

\subsubsection{Geometry and tests}

Use the chart $X$ of \S\ref{sec:coordinates} in a disk $0\le r\le1$ with volume density $M$, tangent coordinates $\theta,z=s/e$, and $q$ velocity $b$ as there. Write
\begin{equation}\label{eq:jets-2}
\begin{gathered}
Q=(E,T),\qquad X=C/e+Q(P,Z),\\
P=R\nu+u,\quad R^2=\ell^{-1}m,\quad
               m(a)=\int_0^a M,\quad a=r^2 .
\end{gathered}
\end{equation}
Here $C$ has uniform speed $\ell$ in $s$, $\ell=1+o(1)$, uniform smooth bounds on the slow interval, and a uniform chord lower bound. Use the smooth constant-in-$s$ connection $\omega$ and fixed gluing of \S\ref{sec:coordinates}. $P,u$ in this section are transverse physical frame vectors and $Z$ is a scalar. Write $R_b=R(1)$, which we assume bounded away from zero, bounded with all fixed slow derivatives. The boundary deformations $(u,Z)$ are $O_*(e)$, through all fixed tangential derivatives. On the boundary they have finite angular expansions to arbitrary orders in the sense that, for every $j$ and given derivative list one may discard errors $O_*(e^j)$ and retain only a fixed finite set of harmonics. The same assumption holds for the Cartesian boundary velocity in frame components, with size $O_*(1)$ instead. All full fields and the interior charts have polynomial fixed derivative bounds, and the tube is embedded with uniformly Lipschitz charts in the scaled coordinates. We assume that the interior chart covers the inside of its boundary including its centerline and a fixed radius neighborhood. In this deduction all conditions through arbitrary orders can be understood along a diagonal sequence as in \S\ref{sec:units}.

Let $U$ be the whole-space Biot--Savart field of the smooth compact current $\Omega$, supported in this tube and divergence free as a distribution on all of space. In the application the two-form in \S\ref{sec:coordinates} has angle-independent densities and $\Lambda$ is independent of $s$. It is smooth with compact support, so $\mathrm{curl}\,U=\Omega$. Suppose $\mathrm{div}\,b$ and $\mathrm{curl}\, b-\Omega$ are negligible in the tube (sup norm and any required fixed derivatives). Write $\mathcal T$ for \eqref{eq:jets-1} at an interior point, applied to the boundary velocity $b$, outward normal convention. Let $\xi=x_1+i x_2$ be the complex coordinate at that section in the two orthonormal normals, $D_{\bar\xi}=(\partial_{x_1}+i\partial_{x_2})/2$, $b_+=b_1+i b_2$. Take the following functions of $(s,\sigma)$, writing the frame at the receiver after forming the integral.
\begin{equation}\label{eq:jets-3}
\begin{aligned}
   H_0&=T\cdot\mathcal T_{C/e} b ,\\
   H_j&=\frac{R_b^{j-1}}{(j-1)!}
      D_{\bar\xi}^{j-1}\Big[(Q^t\mathcal T_{C/e+Ex} b)_+\Big]_{x=0},
                                 \qquad j\ge1 .
 \end{aligned}
\end{equation}
\noindent The assertion is that \emph{if each fixed one of these is negligible, then $b(X)-U(X)$ is negligible throughout the tube}, including the nominal boundary. All statements are on the given slow interval. The density needed in $\mathcal T$ is just the boundary vector $X_\theta\times X_z\,d\theta\,ds/e$.

\subsubsection{Proof of the assertion}

Apply the whole-space div-curl formula of \eqref{eq:jets-1} to $b$ extended by zero outside the tube. In the interior it gives
\begin{equation}\label{eq:jets-4}
b-U=\mathcal T b+
      \mathrm{curl}(-\Delta)^{-1}\big({\bf1}_{\rm in}
                                  (\mathrm{curl}\, b-\Omega)\big)
      -\nabla(-\Delta)^{-1}({\bf1}_{\rm in}\mathrm{div}\, b) .
\end{equation}
In particular the remainder is negligible pointwise by the integrable singularity and polynomial volume, with fixed derivatives on any subregion at inverse polynomial distance from the boundary. For that version split the volume integrals by a smooth cutoff at half this distance, differentiating the data in the near part by integration by parts. Interior derivative bounds also apply in the receiver slow coordinates there since their derivatives cost polynomials.

To verify the tangential regularity needed near the surface, parameterize the interior independently of its original labels. Use
\[
Y=C/e+Q(R_b w,0)+Q D(s,w),\qquad w=t\nu,\quad 0\le t\le1 ,
\]
where $D$ is a smooth radial cutoff to the actual boundary displacement, zero for $t<2/3$ and constant on each radius near one. It has uniform $O_*(e)$ bounds through all fixed derivatives including radial ones. This chart maps onto the same tube by the small $C^1$ perturbation, the common tubular radius and the identity of boundaries. More explicitly, it is embedded by local bi-Lipschitz bounds and the chord estimate, and its connected open image lies on the same side of the common boundary since it contains the centerline. That image is a whole component of the complement of the boundary by compactness of the closed chart. On $t\le1-e^A$ for any fixed $A>0$ the following statements hold for the frame components of $\mathcal T b$.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}they are $O_*(1)$ and have finite angular expansions to any prescribed power,
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}on $t\le 3/5$ the same assertions hold with any fixed number of ordinary transverse derivatives.

Here and below the convention for Cartesian derivatives and harmonics at the axis is to take derivatives on the disk before restricting to circles. To check the statements split at $|d|=\sqrt e$, where $d=s'-s$ is the signed shortest longitudinal increment with the gluing understood, and put $l=d/e$. At $|d|\le\sqrt e$ write the separation in receiver frame as
\[
(R_b(\nu'-w),\ell l)+D_1.
\]
Its leading norm is comparable to $b_*:=|\nu'-w|+|l|$. The correction and its slow and simultaneous angular derivatives have bound $O_*(e)(1+|l|)b_*$. This follows by differentiating differences of the boundary displacement and its extension, using the zero-order matching at $w=\nu'$. The secant center error costs $O(e l^2)$, and changes of frame and radius cost $O(e|l|)$. For simultaneous angular derivatives use the generator $\partial_\theta+\partial_{\theta'}$. It commutes with integration after changing $\theta'$ to $\theta'+\theta$ in the integral. Similarly hold $d$ fixed for the slow derivatives. Thus one may Taylor expand the inverse powers about the leading norm with relative gain $O_*(e^{1/2})$ per order. The common kernel bound $C_* b_*^{-2}$ costs at most $O_*(1)$ on integration in $(l,\theta')$, including when $t$ increases to $1-e^A$, since the divergence is at most logarithmic. On the inner $3/5$ ordinary receiver derivatives cost only fixed constants at this stage. The leading denominator depends only on $\theta'-\theta$ and the radii and $l$. All other factors in the expansion have finite angular expansions to arbitrary powers. When approximating a difference of boundary deformations one retains the same truncation in both terms with its first derivatives, to maintain the factor $b_*$ near the diagonal. Hence integration preserves the finite angular conclusion.

For $|d|\ge\sqrt e$ the chord length in scaled units is comparable to $|l|$ with fixed slow derivatives bounded by $C_j|l|$. Expand about the center secant, gaining $O_*(e^{1/2})$ per bounded offset factor. The kernel majorant is $C_* |l|^{-2}$. This proves the assertions including uniform slow bounds. In particular \eqref{eq:jets-4} gives the same assertions for $b-U$ up to negligible errors. The Taylor estimates do not require the original gauge on thin layers to have uniform high-order radial derivatives. Only the boundary values enter.

Set $h=Q^t(b-U)(Y)$, and suppose it has order $b_0$ in the two assertions just proved, with all the indicated fixed derivatives. In the transverse disk the equations for $h$ have the form
\begin{equation}\label{eq:jets-5}
\mathrm{div}_w h_\perp,\quad
      \mathrm{curl}_w h_\perp,\quad \nabla_w h_3
            =O_*(e)(h,\nabla_w h,\partial_s h)+\text{negligible} .
\end{equation}
Here the right sides denote linear expressions with the specified bounds on their coefficients. This follows by the chain rule on $Y$. Its transverse derivative is $Q(R_b I,0)+O_*(e)$, the longitudinal $z$ derivative is $\ell T+O_*(e)$ and $\partial_z=e\partial_s$ in the label chart. On $1/3\le t\le1-e^A$, solve these equations for the three radial derivatives, using the two planar equations and the radial component of the last, which at zero perturbation have an invertible coefficient together. This bounds them at order $b_0$ with all tangential derivatives. Thus all three expressions on the left have order $b_0+1$ everywhere. On the inner $3/5$ this holds with transverse derivatives as well, using the hypothesis there.

Now $\partial_\xi h_+=(\mathrm{div}_w h_\perp+i\,\mathrm{curl}_w h_\perp)/2$ in the complex $w$ variable. For a Cartesian harmonic $k$ of $h_+$, its coefficient $h_k$ therefore satisfies $h'_k+k h_k/t=O_*(e^{b_0+1})$. If $k>0$ integrate from zero using the factor $t^k$.

For $k=-j\le0$ the coefficient of $t^j$ in $h_{-j}$ is $H_{j+1}$ up to the negligible volume terms of \eqref{eq:jets-4}. Indeed the chart near zero has transverse coordinate $R_b w$, so the $j$th derivative in \eqref{eq:jets-3} carries precisely the factor $R_b^j/j!$. This coefficient is negligible and the lower coefficients vanish by smoothness. The source coefficient has then a zero of order at least $j$ by Taylor expansion of the same equation (for $j=0$ boundedness suffices). Its $O_*(e^{b_0+1}t^j)$ bound follows from the inner derivative estimates. Thus $(t^{-j}h_{-j})'=O_*(e^{b_0+1})$, and integration from zero gives the same gain on this harmonic. For all these uses only finitely many indices are needed for any fixed gain, by the angular expansions. For $h_3$ integrate its gradient from zero using $H_0$. This proves the asserted gain in value and tangential derivatives.

To recover it through full transverse derivatives on the inner disk, one may either work on successively smaller fixed inner disks above radius $1/2$ and apply the interior gradient estimate to $\Delta_w h$ from \eqref{eq:jets-5}, or use the Taylor equations on the retained harmonics and the derivative versions of the expansions. In the first method, differentiate the known divergence and curl once and use the scalar Laplace interior estimate with data in every fixed transverse norm on the previous disk. This also applies to slow derivatives. Thus induction starting at $b_0=0$ gives all powers on $t\le1-e^A$ for every fixed $A$. Finally use the polynomial first derivative bound and arbitrarily large $A$ to include the boundary, and interpolation for any further fixed derivatives of the material residual. This proves the assertion.

\subsubsection{Flat part and geometric remainder}

Call the jet $H_j^0$ computed by keeping the section, its frame, normal displacement and boundary velocity fixed at the receiver $s$, integrating over all $l=(s'-s)/e$ on a straight cylinder with axial length factor $\ell$. The boundary point then has coordinates $(P,\ell l+Z)$, the area vector has transverse part $-\ell J P_\theta$ and zero axial component, where $J$ is the positive quarter turn. Integrating in $l$ removes $Z$ and gives the following formulas, with $P$ also denoting the complex boundary position and $\langle\cdot\rangle$ angular average.
\begin{equation}\label{eq:jets-6}
H_0^0=\left\langle\frac{P\cdot(-J P_\theta)}{|P|^2}\,b_3\right\rangle,
 \qquad
 H_j^0=\left\langle i R_b^{j-1}\frac{\partial_\theta\bar P}{\bar P^j}
                                      b_+\right\rangle\quad(j\ge1).
\end{equation}
Indeed in the plane the integrand with transverse input is multiplication by the complex number $(P-\xi)\overline{(-JP_\theta)}/|P-\xi|^2$, since $g(n\cdot b)-g\times(n\times b)=g(n\cdot b)-n(g\cdot b)+b(g\cdot n)$. Its expansion at zero gives \eqref{eq:jets-6}. The weights for constants are exactly one on $H_0^0,H_1^0$ and zero on the other tests by winding number and exact differentiation. At a circle, for velocity $b_+=\Omega P_\theta$ with $\Omega$ fixed, the first variation on $u=\nu w+\nu_\theta t$ at fixed $R_b$ is
\begin{equation}\label{eq:jets-7}
(H_j^0)'=\Omega\,[i(2-j)w+j t]_{-j}.
\end{equation}
The subscript denotes the polar Fourier coefficient in $e^{ik\theta}$. In fact the numerator velocity variation gives $i\Omega(1-j)(w+i t)$ and the kernel variation gives $i\Omega(w-i t)$ after one angular integration by parts. The $j=1$ row annihilates a section translation. The axial velocity variation $\Omega Z_\theta$ at constant $b_3$ has zero contribution to the axial test on a circle. All these formulas and estimates hold for the instantaneous boundary, without any radial derivatives there.

For $j=0,1$ the geometric remainder $H_j-H_j^0$ costs $O(e H)$ times the product of bounded geometric factors and the size of the velocity, and for fixed $j\ge2$ it costs $O_j(e)$ instead. The same bounds hold under simultaneous slow derivatives, or a variation of any of the arguments with their corresponding size in sufficiently many smooth derivatives. Use derivatives of the position of the center \emph{before} the division by $e$ for these variation bounds. To see this use $|d|\le c$ with fixed sufficiently small $c$ and compare directly to the straight extension at the receiver. The numerator, area, separation divided by $\langle l\rangle$, velocity and differentiated denominators all differ in the normalized kernel by $O(e\langle l\rangle)$, by first differences in $s$ and curvature for the center. The bound before this factor is $C_j\langle l\rangle^{-1-\max(1,j)}$, by the distance to the axis. The same argument applies to the differences of first variations since the secant has the same bounds. The remaining far and extended tails cost $O_j(e^{\max(1,j)})$. The only global chord estimate needed is uniform over the family of centerlines.

A second useful estimate counts angular shifts. Use a weight of order $b$ for a coefficient of size $O_*(e^b)$. Assign the moving radial, azimuthal and axial components of each boundary offset or velocity their polar Fourier indices, and call the absolute angular index the spin of that mode. Suppose each component through a fixed expansion order has weight at least its spin and the remainder has the given expansion order with tangential derivatives. Then $H_j$ has weight at least $j$ through that order. For this claim a remainder of order $p$ gives a conclusion only up to $\min(j,p)$. In \eqref{eq:jets-6} this follows immediately by expansion in the small deformations, and in the full integral it follows by averaging simultaneous transverse rotations about the receiver axis. In detail the kernel for $H_j$ transforms by the $j$-th character. The output plus-component contributes one and the coefficient of $\bar\xi^{j-1}$ contributes $j-1$. At separation $d$ the relative frame $Q(s)^t Q(s+d)$ has off-axis entries $O(|d|)$ and the part of its transverse block not commuting with planar rotations is $O(d^2)$ by the derivative of an orthogonal matrix at identity. They carry spins one and two. The transverse component of the center secant divided by $\langle l\rangle$ has spin one and size $O(|d|)$. The area vector uses also $X_z$ at the source, whose frame derivatives carry the explicit factor $e$ for a curvature direction. Use the normalized denominator at the axis for the leading circle and expand in these non-invariant entries and the small boundary factors on $|d|\le c$. The invariant transverse block is a bounded scalar times a rotation, uniformly near identity. This gives the same conclusion by Taylor's formula with remainder of order $j$ in the spin-one variables, with spin-two factors counted by their size. Equivalently use a common small parameter $e^{1-o(1)}+|d|$ with spin-two factors of squared size and keep degrees through $j-1$. Integration of the resulting bound $\langle l\rangle^{-1-j}(e^{1-o(1)}+e|l|)^j$ for $j\ge1$ loses at most a logarithm, and the far region already costs $O_j(e^j)$. The argument uses the gluing only at large separation.

\subsubsection{Calibration}

At a fixed center and frame use $R_b=R_0=\ell^{-1/2}$, the Moser gauge of \S\ref{sec:trace} on that circle, $Z=0$ and the boundary field
\[
b_{\rm ref}=\ell X_\theta+\delta C_\sigma^0-e d T,\qquad
 C_\sigma^0=h(F_\rho+dT)
\]
using the \emph{instantaneous} regularized center rule of \S\ref{sec:center}. Here $d$ is its tangential correction, $h=1/H$. The resulting $H_0,H_1,H_2$ are $O(\eta)$ with slow derivatives (and higher jets have the spin count). We give the justification to specify the precision on the second harmonic. Fill the circle by the same chart with radius $R_0 r$, $M=1$, $\Lambda=1$, and $p=-e\omega$ in the notation of \S\ref{sec:coordinates}. Use the same expression for the velocity at every radius. The assigned vorticity has a jump at the surface in this auxiliary calculation only. In the interior the divergence and curl discrepancy are $O(\eta)$ with smooth derivatives. Indeed the divergence of the constant rotation of labels vanishes and the remaining term is a section translation of size $O(\delta)$ with longitudinal derivative costing $e$. In the transverse curl the constant rotation has flat leading vorticity $2\ell$ and first correction exactly zero in the pulled-back \emph{two-form}. The averaged part vanishes by parity, and for the nonzero part one substitutes $P_\kappa^{R_0}$ as checked below. In the $\theta,z$ and radial,$z$ rows of that two-form the first correction is just $e\omega$ times the corresponding angular curl row, from $X_z$ and the rotation of the frame. Explicitly $b\cdot X_z=e\omega a+\ell T\cdot(\delta C_\sigma^0-e d T)+O(\eta)$, $b\cdot X_\theta=a+O(\delta)$, $b\cdot X_a=O(\delta/r)$. In a Cartesian disk the same derivative calculation removes the polar denominators. The translation terms in the transverse exterior derivative cancel.

For the transverse substitution write $P_\kappa^{R_0}=\nu w+\nu_\theta t$ with $w=5(R^2-R_0^2)\kappa\cdot\nu/8$ and $t=(7R^2-5R_0^2)\kappa\cdot\nu_\theta/8$. Then $w+t_\theta=-R^2\kappa\cdot\nu/4$, and
$R t_R+w_\theta-t=3R^2\kappa\cdot\nu_\theta/2$. Thus
$\partial_R(2R(w+t_\theta))-\partial_\theta(Rt_R+w_\theta-t)=0$.
These are the two terms in the angular curl row for unit rotation.

Here are the required kernel details at this constant profile. Put $\mathcal X=C/e+E F_s(R_0w)$, $|w|\le1$, with $w$ in the unit label disk. The angular density has $b_1=p/e=-\omega$. In the following computation $R$ on planar vectors denotes the positive right angle rotation. Use $r=|w-w'|$, $z$ the signed arc difference, $\lambda=z/e$. Change the section axes by parallel transport from the receiver.

\[
\frac1{2\pi}\frac{S'\times D'}{|D'|^3}\,dw'\,d\lambda ,
 \quad
 D'=\mathcal X-\mathcal X',\qquad
 S'=\frac{\epsilon}{\ell}(\mathcal X_{s'}+b_1'\mathcal X_{\theta'}).
\]
The tangent part of $S'$ is $(1-\epsilon\kappa'\cdot F_{s'}(y'))T'$. Its remaining part in the source frame is

an $O(e^2)$ term from the gauge derivative at fixed parallel label. The frame twist term is canceled by $b_1$. For small $|z|$, $|D'|\asymp r+|\lambda|$ by the local coordinates, and away from there $|D'|\gtrsim e^{-1}$ by the chord bound. Hence the error integrates absolutely to $O(e^2)$.

For the tangent term subtract the line kernel with cutoff $|z|\ge\epsilon$ at the receiver center point. More exactly subtract the same integrand with $S'=T'$ and $D'=(C-C')/\epsilon$ on $|\lambda|\ge1$. The subtracted integral is
\[
\epsilon\{F_{\rm amb}+(H/2)\,T\times\kappa_{\rm amb}\}+O(\epsilon^3)
\]
by direct expansion in arc difference, including the source area $\pi$. The far part of the \emph{difference} beyond fixed small $|z|$ is $O(\epsilon^2)$ by the kernel gradient and bounded offsets. Within that fixed interval freeze the transverse map in parallel axes to $F_s$. This changes the separation by at most $C\epsilon\delta|\lambda|$, at integrated cost $O(\epsilon\delta)$ since $\int_{\mathbb D}\int |\lambda|(r+|\lambda|)^{-3}d\lambda\,dw'$ is bounded. In the source density the same change costs $O(\epsilon^2 H)$ or less after integration. We retain the geometric variation of $T',E'$ in the separation and source.

Expand the subtracted kernel to first order in $\epsilon$ at fixed $\lambda$ and fixed radial maps $y(w),y(w')$. For $|\lambda|\le1$, every positive variation of the separation carries the factor $r+|\lambda|$ by the uniform Lipschitz bound and the mean value theorem, so the Taylor remainder integrates to $O(\epsilon^2)$. For $1\le|\lambda|\le c/\epsilon$, the second derivative of the \emph{difference} is bounded by $C/|\lambda|$. To see this, factor out $|\lambda|^{-2}$ from the kernels and use $z=\epsilon\lambda$ as variable. The reference secant is uniformly nonzero and the offsets enter divided by $|\lambda|$. Density corrections have a factor $\epsilon=z/\lambda$. The rescaled difference and its first two $z$ derivatives thus cost $C/|\lambda|$, by the smoothness in offset variables and $z$. For bounded $|\lambda|\ge1$ the lower bound follows from the axial component, even if the transverse offsets are not small. Two $\epsilon$ derivatives restore $|\lambda|^2$. This proves an integrated $O(\epsilon^2 H)$ remainder. The same bounds at derivative orders zero and one show that extending these Taylor coefficient integrals to the full line costs $O(\epsilon^2)$ for the combined expression. In these estimates one may view $F_s$ as the time-$\epsilon$ map in its auxiliary parameter with the section coefficients fixed. The actual geometry is a smooth function of the variable $z$ with uniform bounds.

The order-zero term is the planar velocity $\ell R y$ at $y=R_0 w$, since the planar kernel is $R(y-y')/(\pi|y-y'|^2)$ and the disk potential is radial with constant Laplacian. At order one the variation of that kernel in the transverse gauge gives $R P_\kappa(w)+W_P(w)$, where $P_\kappa=P_\kappa^1$. Indeed $P_\kappa^{R_0}(R_0 w)=R_0^2 P_\kappa(w)$, so scaling cancels. In the unit problem the variation of the receiver acts on the leading linear velocity, giving $RP_\kappa$. For the source variation the density derivative is $-\mathrm{div}P_\kappa=-\kappa\cdot w$ inside, with no surface part by tangency. This follows by change of variables under the gauge flow, which preserves the disk. The integrated kernel is locally integrable against this smooth density. Thus $W_P=R\nabla((2-|w|^2)\kappa\cdot w/4)$ inside, by the Laplacian $-2\kappa\cdot w$ of the potential and continuity of value and normal derivative on extension by $\kappa\cdot w/(4|w|^2)$ outside. This solves the full-space equation uniquely for the decaying velocity by the harmonic mean-value property.

The other first order term is geometric. The axial part is odd in $\lambda$. Scaling the transverse displacement and $\lambda$ by $R_0$ changes the logarithmically subtracted planar term by $-(\log R_0)R\kappa/2$. At unit scale write $x$ for the receiver, $w$ for the source and $t$ for the integration variable along the line.

With $\rho=x-w$ the finite local curvature term is
\[
V_\kappa=\frac1{2\pi}\int_{\mathbb D}\left[
 R\kappa\big(\log(2/|\rho|)-1\big)
 +\frac{(\kappa\cdot\rho)R\rho}{|\rho|^2}\right]dw.
\]
Indeed the numerator's planar correction is $t^2 R\kappa/2-(\kappa\cdot w)R\rho$, and the correction from the denominator is $3t^2(\kappa\cdot(x+w))R\rho/(2(|\rho|^2+t^2))$, before the common factor $(|\rho|^2+t^2)^{-3/2}$. Integrate the first term for $|t|<M$ and subtract $R\kappa\log M$. The two other integrals use $2/|\rho|^2$ and $2/(3|\rho|^2)$ for the respective scalar kernels. With $r=|x|$, the log potential inside the disk is $\pi(r^2-1)/2$ by its Laplacian and value at zero. Polar integration centered at $x$ gives
$\int_{\mathbb D}\rho\otimes\rho/|\rho|^2\,dw =\pi[(1/2-r^2/4)I+x\otimes x/2]$.
Indeed in direction $\nu$ the radial endpoint is $x\cdot\nu+\sqrt{1-r^2+(x\cdot\nu)^2}$ and the odd cross term in its square integrates to zero. Hence
\[
V_\kappa=(\tfrac12\log 2-3r^2/8)R\kappa
      +(\kappa\cdot x)Rx/4,\qquad
 a_0=\tfrac12\log 2-1/8 .
\]

Substitution gives
$V_\kappa+RP_\kappa+W_P=a_0 R\kappa+DP_\kappa R x$.
This is the constant $a_0$ of \eqref{eq:center-1}. Scaling back, the last term is $\ell DP_\kappa^{R_0}(y)Ry$, so \eqref{eq:center-6} gives the required interior agreement, since $\delta C_\sigma^0-e d T=e F_\rho(C)$.

Consequently the corresponding Biot--Savart velocity agrees with $b_{\rm ref}$ up to $O(\eta)$ \emph{at interior points}, with any fixed derivatives on a neighborhood of the center. For the derivative statement, in the integral with $|l|\le1$ localize to a disk strictly inside the source disk containing the receiver, and translate the local variables by the receiver label. Differences of transverse positions retain the factor given by the separation under these simultaneous derivatives. The cutoff derivatives away from the receiver are harmless. All other Taylor remainders above on the inner disk and the first-order planar coefficients admit the same bounds. In the constant profile there is no radial comparison error, and the winding term in parallel axes is zero. The leading constant is precisely $e(F_{\rm amb}+(H/2+a_0-\tfrac12\log R_0)T\times\kappa_{\rm amb})$ by \eqref{eq:center-6} of \S\ref{sec:center}. In \eqref{eq:jets-4} the volume terms for this auxiliary chart also cost $O(\eta)$ with the derivatives at the center. Localize and differentiate as above on a fixed inner ball, use the separation bound away from it and integrate $C\langle l\rangle^{-2}$ for the tail. The jump in the prescribed vorticity at the surface does not contribute a boundary measure to \eqref{eq:jets-4}. This proves the calibration. Truncating the Moser gauge after its first term changes these tests by $O(e^2)$ by \eqref{eq:jets-6} and the remainder estimate.
In the argument following \eqref{eq:jets-5}, the condition on $H_{j+1}$ fixes the missing homogeneous coefficient for $k=-j$. Fixed-order jets alone would not rule out a freely varying harmonic of the form $\bar w^{\lceil H\rceil}$ at the rim. The angular expansions rule this out.

\subsection{The section equations and their inverse}\label{sec:angular}

The order convention $O_*$ is in \S\ref{sec:disk}. All fields are real, negative angular indices of real scalar fields determine their conjugates. Use the period, slow variables and frame of \eqref{eq:jets-2}. Derivatives without an explicit changed radius are at fixed label. Write $J$ for positive transverse rotation. Put $S=\delta d$ where $d$ is the relative axial rate and $\beta=W+e\omega S$. To avoid confusion with the pressure unknown, here $P$ is the transverse \emph{position} from \eqref{eq:jets-2} and $\mathcal P=(P,Z)$. Set
\begin{equation}\label{eq:angular-1}
\begin{aligned}
 &\mathcal P_R=(P_R,Z_R),\qquad \mathcal P_\theta=(P_\theta,Z_\theta),\qquad
       \mathfrak D=\partial_s-\omega\partial_\theta,\\
 &L=e(\mathfrak D P+\omega JP+\ell\kappa Z,\
                                      \mathfrak D Z-\ell\kappa\cdot P),\\
 &A=E_2\cdot(E_1)_\sigma,\quad k=E^t T_\sigma,\qquad
    B=(P_\sigma+A JP+k Z,\ Z_\sigma-k\cdot P),\\
 &D=\eta B+S L,\qquad c=Q^t C_\sigma,\qquad e_3=(0,0,1),\\
 &b_f=Q^t b(X)=\delta c+\ell S e_3+\beta\mathcal P_\theta+D,\qquad
      Q^t(X_z-e\omega X_\theta)=\ell e_3+L .
\end{aligned}
\end{equation}
Here $\partial_R=(R_r)^{-1}\partial_r$ at fixed $(s,\sigma)$. It does not replace the fixed-label convention in $B,L$. All angular derivatives of the vectors in \eqref{eq:angular-1} are ordinary derivatives in the moving section frame. Set $F(a)=\int_0^a\Lambda(t)\,dt$, $\Omega=F/R^2$ (the scalar rotation in this calculation). Write $\alpha_i=b\cdot X_i$ in the tube, $\alpha_z^*=\alpha_z-e\omega\alpha_\theta$, $\langle\cdot\rangle$ for angular mean and $\#$ for other harmonics. The equations we impose in a section are
\begin{equation}\label{eq:angular-2}
\begin{aligned}
 {\cal J}_0&=\ell^{-1}\det(\mathcal P_R,\mathcal P_\theta/R,\ell e_3+L)-1=0,\\
 \beta&=\Omega+N,\qquad
 N=-\frac{\Omega(\langle|\mathcal P_\theta|^2\rangle-R^2)
                          +\langle D\cdot\mathcal P_\theta\rangle}
                   {\langle|\mathcal P_\theta|^2\rangle},\\
 {\cal A}&=(\alpha_z^*)^\#-
                     e\partial_\theta^{-1}\mathfrak D\alpha_\theta^\#=0,\\
 {\cal G}&=R^{-1}(\partial_R\alpha_\theta-\partial_\theta\alpha_R)^\#=0 .
 \end{aligned}
\end{equation}
The inverse of angular differentiation uses zero mean. In differentiating the one-form, the two terms containing $b\cdot X_{R\theta}$ cancel. The first derivatives of the columns occurring in the velocity remain. Thus the last row is
\begin{equation}\label{eq:angular-3}
{\cal G}=R^{-1}\Big\{\beta_R|\mathcal P_\theta|^2+
 \beta [\mathcal P_{\theta R}\cdot\mathcal P_\theta-
                             \mathcal P_{\theta\theta}\cdot\mathcal P_R]
 +\ell S_R Z_\theta+D_R\cdot\mathcal P_\theta-D_\theta\cdot\mathcal P_R\Big\}^\# .
\end{equation}
Also let
\begin{equation}\label{eq:angular-4}
T_*=\langle\alpha_z^*\rangle-\delta\ell c_3-\ell^2 S
                       -e\partial_s\int_1^a\langle\alpha_{a'}\rangle\,da',
       \qquad p=-\ell^2 S_a-e\omega\Lambda-(T_*)_a .
\end{equation}
In particular the integral here can be differentiated using a single radial derivative of the position, including for the mean time correction. The coordinate $R$ is not used as the lower limit in the slow derivative.

The first equation in \eqref{eq:angular-2} prescribes the volume $M$ since $RR_r=rM/\ell$. The second gives $\langle\alpha_\theta\rangle=F$ exactly. The third imposes the $\theta,z$ row of $d\alpha$, whose mean vanishes by independence of $F$ from $s$. The last and the angular mean impose its $a,\theta$ row. Closedness of $d\alpha$ then gives zero nonconstant harmonics of its $a,z$ row, and \eqref{eq:angular-4} gives its mean $-p$. These identities show that matching \eqref{eq:angular-2}--\eqref{eq:angular-4} verifies the curl hypothesis in \eqref{eq:jets-4} for the assigned vorticity of \S\ref{sec:coordinates}. They apply modulo negligible errors with polynomial costs for each fixed derivative. Near the origin use the smooth Cartesian fields, working first at $r\ge e^B$ for arbitrary fixed $B$ then taking the same polynomial derivative and difference estimates as after \eqref{eq:jets-5}. The divergence hypothesis is exactly volume continuity on the same chart.

\subsubsection{A regular inverse with one radial derivative}

Use the leading angular map at a circular section. At the instant of this solve take $R,\Omega$ as the radial coefficients, $\ell$ fixed, $S$ fixed. Assume $R_b,\Omega$ uniformly positive and bounded with all needed slow derivatives at fixed label. $R_r,R/r$ are bounded above and below, with the same slow upper bounds. Assume $|\Omega_R|$ bounded, with $\int_0^{R_b}|\Omega_R|\,dR=O_*(e)$. The same bounds for slow derivatives are understood after pulling the absolute integrands back to the fixed label. At zero all angular variables are interpreted as smooth disk fields. Write a variation of the position as $(\nu w+\nu_\theta t,Z)$. Impose zero angular mean on $t,Z$. The axial equation has leading part $\ell\Omega Z_\theta$. The determinant has planar leading part $\mathrm{div}_\perp u=w_R+(w+t_\theta)/R=f$. Its angular mean gives
\[
w_0(R)=R^{-1}\int_0^R x f_0(x)\,dx .
\]
Use subscript $0$ for angular mean. The leading planar operator of \eqref{eq:angular-3} is
\begin{equation}\label{eq:angular-5}
{\cal L}u=\frac1R\left\{\partial_R(2\Omega R(w+t_\theta))-
              \partial_\theta\big[\Omega(R t_R+w_\theta-t)\big]\right\}.
\end{equation}
The axial term $\ell S_R Z_\theta/R$ can be supplied as known forcing. The boundary operators on the nonzero harmonics are \eqref{eq:jets-7} at $R_b$.

Prescribe $\mathcal L u=g$ on the nonzero harmonics. On $-j$ for $j\ge1$, set $D_1=R w'-R f$ and use a prime for $d/dR$. The divergence and curl equations are precisely
\begin{equation}\label{eq:angular-6}
w'=D_1/R+f,\qquad
 D_1'=(j^2-1)w/R-(2/R+2\Omega'/\Omega) D_1+ f-g/\Omega,\qquad
                    i j t=w+D_1 .
\end{equation}
Indeed $w+t_\theta=-D_1$ and insertion into \eqref{eq:angular-5} gives \eqref{eq:angular-6} without differentiating $f$. For prescribed variation $h_j$ in \eqref{eq:jets-7} the outer condition is
\[
D_1+(j-1)w=i h_j/\Omega \quad(R=R_b).
\]
At $j=1$ we prescribe instead $w(R_b)=0$ as a gauge for this correction, and retain the \emph{output} $-i\Omega(R_b)D_1(R_b)$ in the translation equation. These formulas include the sign of the planar response to a tangential displacement. The homogeneous $j=1$ regular solution is a translation.

For clarity here is an elementary inversion. Set $x=D_1+(j+1)w,\ y=D_1-(j-1)w$. They solve
\[
\begin{aligned}
 x'&=(j-1)x/R+(j+2)f-g/\Omega-2(\Omega'/\Omega)D_1,\\
 y'&=-(j+1)y/R+(2-j)f-g/\Omega-2(\Omega'/\Omega)D_1 .
 \end{aligned}
\]
Use the bounded solution for $y$ by integration from zero with factor $(R'/R)^{j+1}$, $R'$ the integration variable. Use $x(R_b)=(ij h_j/\Omega(R_b)-y(R_b))/(j-1)$ for $j\ge2$ and $x(R_b)=y(R_b)$ for $j=1$. Integrate inward for $x$ with factor $(R/R')^{j-1}$. The terms with $\Omega'$ have operator norm $O_{*,j}(e)$ in sup norm, hence give an invertible perturbation by the geometric series. This gives
\begin{equation}\label{eq:angular-7}
\sup(|w|+|t|+|D_1|)\lesssim_j
       |h_j|+\int_0^{R_b}(|f|+|g|)\,dR
\end{equation}
where $h_1$ on the right is omitted. Pull the formulas back to $r$ before differentiating the coefficients. Slow derivatives of every ratio on an ordered integration domain are bounded by a constant times that ratio. Thus the estimate holds through slow derivatives. Equations \eqref{eq:angular-6} bound first derivatives on a fixed outer annulus using just the local values of $f,g$ and \eqref{eq:angular-7}. In particular $w'$ there does \emph{not} require the local size of $g$. The derivative of $t$ does. All these statements apply separately to any fixed finite set of harmonics.

At zero the formulas give smooth Cartesian solutions for smooth radial profiles and smooth data of the indicated scalar types. Here are details. For a smooth scalar mode $-j$ its radial coefficient is $R^j$ times a smooth function of $R^2$, by Taylor expansion and division of smooth functions on a diameter. The singular system after factoring $x=R^{j-1}\tilde x,\ y=R^{j+1}\tilde y$ has $\tilde x'=R$ times a smooth linear expression in $\tilde x,R^2\tilde y$ and the normalized forcing, and $\tilde y$ is the weighted dilation integral of such a smooth expression, since $\Omega'/R$ is smooth even. This system has a bounded solution near zero with $\tilde x(0)$ free. With variable $R^2$ eliminate $\tilde y$ by the integral, a small-norm perturbation in $\tilde y$ on a short interval, and integrate for $\tilde x$. Differentiation of the dilation integrals gives the same small perturbation at the highest order on sufficiently short intervals, and continuity or the difference quotient formulas give smoothness. To identify this solution with the bounded one above, first bootstrap $|x|+|y|$ at zero by the integral equations, since $|\Omega'|\le C R$ gains two orders up to $R^{j-1}$ in $x$ (a logarithm at equality may first be paid by any arbitrarily small power), and $y$ then has order $R^{j+1}$. This gives the finite value of $\tilde x(0)$ in the integral for $x$. The Cartesian combinations $w+i t=x/j$ and $w-i t=-y/j$ have the required orders $j-1,j+1$ respectively. The argument needs only finite smoothness for any finite list of jets.

Useful quantitative bounds through the axis follow without small denominators of order depending on the iteration number. On $e\le R\le 1/2$ the bound on $D_1/R$ and, for $j\ge2$, $w/R$ follows by integrating the displayed system after division by $R$. For $j\ge2$ the outer-to-inner kernel is then at most $1/R'$ before integrating the forcing, so only a logarithm is lost against bounded data. For $j=1$ use the equation for $y=D_1$. The $\Omega'$ terms are still absorbable in this norm using $\int|\Omega'|=O_*(e)$, and near the inner endpoint one can include $0<R\le e$ using the vanishing of each nonzero scalar mode with one derivative on the $e$ scale. For $j=1$ use $x$ itself for the translation component. Thus first Cartesian derivatives have at most this logarithm loss, with the sharper estimate given by integrating the actual data divided by $R'$ for $j\ge2$. At $R\le e$ rescale the regular disk by $e$. One direct uniform derivative estimate on this disk uses $\mathrm{div}_\perp u=f$ and \eqref{eq:angular-5}--\eqref{eq:angular-6} to solve for the transverse curl of the displacement mode.
\[
(\mathrm{curl}_\perp u)_{-j}
          =\frac{g-2\Omega f+2\Omega' D_1}{-ij\Omega}
                       .
\]
Indeed, $ij(Rt'+t+ij w)=D_1+Rf+RD_1'+w+D_1-j^2w=2Rf-Rg/\Omega-2R(\Omega'/\Omega)D_1$. In particular $D_1=-(w+t_\theta)$ is algebraic. In Cartesian variables the product $\Omega'D_1$ is smooth in the scalar equation as also seen from the dilation formulas. Ordinary scaled derivatives can be obtained directly from the regular integral equations after rescaling, with constants uniform for normalized coefficients bounded in the required orders. In the $\tilde x,\tilde y$ argument on a disk of fixed scaled size the coefficients from the scaled $\Omega'$ are small, by \eqref{eq:profiles-1} and the small scaled perturbations specified below. Normalized scalar data cost only finitely many scaled derivatives (through the fixed harmonic number). The value of $\tilde x$ at scaled radius one, and hence its value at zero, are bounded by the preceding first-derivative estimates, subtracting the constant translation for $j=1$. Away from the axis differentiated versions of \eqref{eq:angular-6} give every fixed additional derivative at the scale on which $\Omega',f,g$ vary. This inverse uses no radial transport or differentiations of a discontinuous exterior current.

\subsection{Tapering the vorticity and updating the mean}\label{sec:means}

Forcing of \eqref{eq:center-7} is treated in \S\ref{sec:center}. Now $\rho=e^4$ denotes strip width. Write
\[
B_1(d)=-d\,\theta_0(d)\sqrt{(2-d)/(d+1/20)}
\]
with smooth $0\le\theta_0\le1$, one through $1.94$ and zero from $1.97$ on. Here $0\le d\le2$.

\subsubsection{A strip correction with unchanged principal pressure operator}

In $r\le1-\rho$ use $\Lambda=1$. On the strip $1-\rho\le r\le1$ turn on $\chi$ from zero to one while retaining $\Lambda=1$, then with $\chi=1$ decrease $\Lambda$ to zero, keeping a last quarter-strip of vacuum. Use smooth monotone cutoffs over fixed fractions of the width. Put
\begin{equation}\label{eq:means-1}
M_{\rm ref}=1+\mu/2,\qquad D_b=2-2\Lambda/M_{\rm ref},\qquad
          j_{\rm inc}=\chi[-B_1(D_b)/(2r)-\Lambda j_0]
\end{equation}
on that strip, using \eqref{eq:profiles-1} and $B_1$ above. Take $j_{\rm inc}=0$ inside. Use $K_*=C_*\log(2+H)$ as in \S\ref{sec:profiles}. This is the coefficient in the interior part of $j_0$. We avoid dividing by a small $\Lambda$ by continuing an auxiliary pressure problem to the rim. Define
\begin{equation}\label{eq:means-2}
\begin{aligned}
  &W=\ell F/m+N-e\omega S,\qquad
            \widehat W=\ell a/m+N-e\omega S,\qquad
            S=\delta d,\quad d=(\hat A+J_b)/\ell^2,\\
  &D_*(a)=\delta^{-1}\int_a^1(j_0+e\omega)\,da',\qquad
        \hat A=D_*+v,\qquad \widehat p=j_0-\delta v_a-(T_*)_a,\\
  &(p_\Delta)_\sigma+\partial_s(d p_\Delta)
                =\Lambda\partial_s(W-\widehat W)/\delta,\qquad
               p_\Delta|_{\sigma=0}=j_{\rm inc},\\
  &\delta(J_b)_a=(1-\Lambda)(\widehat p+e\omega)-p_\Delta,\qquad
                         J_b|_{a=0}=0,\\
  &p=\Lambda\widehat p+p_\Delta.
 \end{aligned}
\end{equation}
Use $N,T_*$ of \eqref{eq:angular-2},\eqref{eq:angular-4}. The last two rows yield precisely the second identity of \eqref{eq:angular-4}, since $\hat A_a=-(\widehat p+e\omega+(T_*)_a)/\delta$. Both $p_\Delta,J_b$ vanish below the strip. When $D_b\ge1.97$ the initial increment is $-\Lambda j_0$, and both currents vanish at $\Lambda=0$.

We need the auxiliary transport $(\widehat p)_\sigma+\partial_s(d\widehat p)=(\widehat W)_s/\delta$ and continuity. By differentiation in $a$ these follow from
\begin{equation}\label{eq:means-3}
\begin{aligned}
  &M_\sigma+\partial_s(M d)=0,\qquad
    \Pi_a=(\ell a/m-\ell\Gamma+N^\circ)/\delta^2,\\
  &v_\sigma+\partial_s\left((v^2/2+D_* v)/\ell^2+\Pi\right)
       = f_*(a,s,\sigma),\\
  &(f_*)_a=-\partial_\sigma (T_*)_a/\delta
           -\partial_s\left(\hat A_a J_b/\ell^2+(T_*)_a d/\delta\right).
\end{aligned}
\end{equation}
In this equation $N^\circ$ removes the $s$ mean. In fact substituting $\widehat p$ into its equation and dividing by $-\delta$, the coefficient of $d$ in the flux becomes $v_a-(j_0+e\omega)/\delta+(T_*)_a/\delta=\hat A_a+(T_*)_a/\delta$. Its first part times $\hat A/\ell^2$ is the $a$ derivative of $\hat A^2/(2\ell^2)$, whose term $D_*^2$ has zero $s$ derivative. This gives \eqref{eq:means-3}. The auxiliary transport together with \eqref{eq:means-2} gives \eqref{eq:coordinates-1} for the actual $p$. The additive functions independent of $a$ in $\Pi$ and $f_*$ can implement the axial jet $H_0$ without further boundary constraints.

\subsubsection{Linear solve for the updates}

Use subscripts $b$ for the base solution of \eqref{eq:profiles-2} at zero center forcing. Put $m_b=\int_0^a M_b$, $A_b=D_{*,b}+v_b^0$, $d_b=A_b/\ell_b^2$ and $(\Pi_b)_a=(\ell_b a/m_b-\ell_b\Gamma)/\delta^2$, where $v_b^0$ denotes the base bulk solution including its interior. Adjust the free term to set $\Pi_b(1)=0$ and take \eqref{eq:profiles-3} and all tail errors below any required power. Write
\[
n=(m-m_b)/(2r\delta),\quad u_v=v-v_b^0,\quad
 B=m_b^2/(4\ell_b a^2),\quad M_1=M_b/\ell_b^2,\quad y=r/\delta .
\]
This first definition of $B$ uses $\ell_b$. The convention after \eqref{eq:means-4} transfers one term to the operator when comparing successive updates. Thus $M=M_b+\mathcal L n$. For given inputs compute
\begin{equation}\label{eq:means-4}
\begin{aligned}
 N_1={}&N^\circ+(\ell-\ell_b)(a/m_b-\Gamma)
       -(\ell-\ell_b)a(m-m_b)/m_b^2+
                    \ell a(m-m_b)^2/(m_b^2 m),\\
 g={}&-\big[M d-M_b d_b-d_b(M-M_b)-M_1 u_v\big],\\
 f={}&f_*-\partial_s\left(
       (v^2/2+D_*v)/\ell^2-
       ((v_b^0)^2/2+D_{*,b}v_b^0)/\ell_b^2-d_b u_v\right)
                 +\text{term independent of }a.
 \end{aligned}
\end{equation}
One may remove any $s$ mean in $g$. Only $f_a$ is used from the last formula. The next mean is obtained by solving \eqref{eq:disk-1} for $n,u_v,P=\Pi-\Pi_b$ using $d_b$ in $D_c$, $F_{\rm in}=2rN_1/\delta$ in place of that equation's $F$ and the displayed $f,g$. Indeed $P_y=2r(\delta^2 P_a)/\delta$, so the linear multiplier of $m-m_b$ becomes precisely $-1/B$ on $n$. At the rim $a=r=1$, hence $y=1/\delta$. Prescribe $u_v(1)$ by the update for \eqref{eq:jets-3} at $H_0$ and take $f(1)=D_{c,b}u_v(1)$ as in \eqref{eq:disk-1}. At a fixed point the construction realizes \eqref{eq:means-3}. No coefficient differentiated at the strip scale enters the operator inverse.

\emph{Convention used from \eqref{eq:iteration-5} on.} Keep the current $\ell$ in the radial operator only, that is, take $B=m_b^2/(4\ell a^2)$ and omit $-(\ell-\ell_b)a(m-m_b)/m_b^2$ in $N_1$. Keep $M_1,d_b$ unchanged. Likewise replace $1/(4\ell_b\Gamma^2)$ by $1/(4\ell\Gamma^2)$ when using \eqref{eq:disk-3} on the inner disk. This moves the indicated term to the other side exactly. It prevents an undiminished M-to-M iteration in the inner estimate, and affects the inverse only through a small spatially constant length coefficient with slow derivatives. The two formulations agree at a fixed point.

\section{A transported tube with arbitrarily small residual}\label{sec:iteration}

We now construct a single family on which the material velocity agrees with the Biot--Savart velocity up to every fixed power of the radius. The number of iterations will be fixed first. The estimates that determine the later propagation bounds must persist as this number increases.

We use \eqref{eq:disk-1}--\eqref{eq:angular-7}, \eqref{eq:center-7} and \eqref{eq:means-1}--\eqref{eq:means-4}. We retain the exact nonlinear terms in all the forcing functions. No infinite iteration at a fixed radius parameter, analyticity of the curve or convergence of a formal series is required.

\subsection{Sizes}

All symbols in this section refer to the trial. In particular $d=S/\delta$ is the relative coordinate drift and $B_c$ the Cartesian correction in \eqref{eq:center-7}. Use $O_*$ of \S\ref{sec:disk}. Let
\[
q_0=e+(1+(1-r^2)/\delta)^{-4}.
\]
It is comparable to $e$ on every fixed inner disk. Its radial integral is $O(\delta)$, and its variation from block to block in \eqref{eq:disk-2} is bounded by a fixed polynomial in the separation. We describe orders for increments by a number $b\ge0$. Multiply \emph{all} sizes in a group below by $e^b$. Absolute sizes use $b=0$. On the inner disk let $l=e+r$. All the inner assertions may be used on any fixed disk strictly inside radius one, with an arbitrarily slightly larger fixed disk available at the previous step.

\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}Group C is $B_c=O_*(e)$, giving the same increment for the center and frame data by \eqref{eq:center-7}.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}Group M consists of $m-m_b,M-M_b,u_v=v-v_b^0$, with $M=m_a$. We use
\begin{equation}\label{eq:iteration-1}
\frac{m-m_b}{a}=O_*(e^2),\qquad
       M-M_b,\ u_v-v_{\rm const},\ \delta(u_v)_r=O_*(e q_0) ,
                       \qquad v_{\rm const}=O_*(e).
\end{equation}
Here $v_{\rm const}$ depends only on $\sigma$. On the inner disk $M-M_b,u_v-v_{\rm const}$ are each functions of $(s,\sigma)$ of size $O_*(e^2)$ plus $O_*(e^2 l)$ errors, and $\delta(u_v)_r=O_*(e^2 l)$ there. The constant decompositions are part of the estimates and apply to differences too. No constraint on the initial value of $u_v$ is intended.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}Group S is $J_b$ of \eqref{eq:means-2}, supported on the strip with $J_b=O_*(e^3)$ and $\delta(J_b)_r=O_*(1)$. The subscript on $J_b$ is the one in \eqref{eq:means-2}, unrelated to the increment order.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}Separate the known section gauge. Let $Y=R\nu$, let $P^m=F_s(Y)$ be the \emph{full Moser map} of \S\ref{sec:trace} for this center, evaluated at the section $s$, and write
\[
P=P^m+U+\nu w_0 .
\]
$U$ has zero polar mean and $w_0$ is axisymmetric. $Z$ has zero mean too. Group A consists of $U,Z$ and group O of $w_0$, with estimates
\begin{equation}\label{eq:iteration-2}
\begin{array}{lll}
     U,Z=O_*(e^2),&
     |\nabla_{\rm disk}(U,Z)|=O_*(e q_0),\\
     w_0/r=O_*(e^3),&
     (w_0)_r=O_*(e^2 q_0).
 \end{array}
\end{equation}
The disk gradient is Cartesian in the label plane. In particular a first harmonic translation can have a value at zero, and angular differentiation of the Cartesian fields in \eqref{eq:iteration-2} gains $r$ against an inner first derivative bound. In group A the $-1$ radial component has zero trace at $R_b$.

In all these estimates take, as needed, further radial derivatives at scale $\delta$ off the outer strip, at scale $\rho$ on it. This means that each such additional derivative in the bounds may cost the reciprocal of the indicated scale. Near the axis the scale $e$ instead of $\delta$ only changes $O_*$ by logarithms. On $r\le C e$ use smooth Cartesian estimates in rescaled variables, so scalar even radial functions have zero first radial derivative at the origin. Decompositions into constants on the inner disk use these estimates on the remainder. The same rules hold for finite derivatives of slow variables, including variations in $\sigma$. These conventions apply to $O_*$ estimates. When an exact logarithmic bound such as $O(\eta)$ is given it will specify the derivatives needed.

\subsection{Map}

For all geometric calculations use the input center from \eqref{eq:center-7}, input $M,v,J_b$, and input shape $U,Z,w_0$. Set $W,S,\beta,N,T_*$ by \eqref{eq:angular-1}--\eqref{eq:angular-4},\eqref{eq:means-2} in their algebraic order, using $F$ as given. For group S solve the initial-value and radial equations for $p_\Delta,J_b$ in \eqref{eq:means-2} with these inputs. $p_\Delta$ need not be stored as an iterate. For group M solve \eqref{eq:disk-1},\eqref{eq:means-4} with axial trace as specified below. For the shape update, write $U=\nu w+\nu_\theta t$ in the following nonzero-mode formulas. Take the sources
\begin{equation}\label{eq:iteration-3}
\begin{aligned}
 f_A&=\mathrm{div}_\perp(U+\nu w_0)-{\cal J}_0,\qquad
 g_A={\cal L}U-{\cal G},\\
 Z'&=Z-(\ell\Omega)^{-1}\partial_\theta^{-1}{\cal A},\\
 h_j&=\Omega_b^\partial [i(2-j)w+j t]_{-j}(1)-H_j
                    +{\bf1}_{j=1}\,\delta(E^t B_c)_+,\qquad j\ge1,
 \qquad \Omega_b^\partial=\Omega(1).
\end{aligned}
\end{equation}
The plus sign means complex transverse component. Use \eqref{eq:angular-6} with $f_A,g_A$ to compute $U'$ for each nonzero retained harmonic, using $h_j$ as boundary value for $j\ge2$. The term $\ell S_R Z_\theta/R$ in \eqref{eq:angular-3} is evaluated on the input $Z$. The mean of $f_A$ gives $w_0'$ by the indicated integral. A prime on a group denotes the \emph{new iterate}. On the first harmonic let $h_1^{\rm out}=-i\Omega_b^\partial D_1^{\rm new}(R_b)$ denote the induced output from the new solution of \eqref{eq:angular-6}, where the new $D_1$ is evaluated at the rim $r=1$, or $R=R_b$. Update the Cartesian forcing and the axial trace by
\begin{equation}\label{eq:iteration-4}
B_c'=\delta^{-1}E(h_1-h_1^{\rm out}),\qquad
                    u_v'(1)=u_v(1)-(\ell/\delta)H_0 .
\end{equation}
Identify the complex number in the forcing formula with a real two-vector. This prescription has no tangential component in the input frame. At a fixed point it gives $H_1=0$, also when the frame changes in the iteration. The trace formula uses $\ell S=(\delta/\ell)(D_*+v+J_b)$ at the rim.

For a given finite target order, retain a sufficiently large but \emph{fixed} harmonic cutoff. The angular expansions and error of doing so are addressed below. The map produces regular Cartesian fields at the axis. For example the axial angular primitive is an integral of Cartesian scalars against rotations with a bounded zero-mean kernel. $\alpha_\theta$ is smooth since $\partial_\theta$ is a smooth vector field on the disk. The averaged quotient with denominator $\langle|\mathcal P_\theta|^2\rangle$ extends in $r^2$ by subtracting the center value from the paired field before dividing. The determinant and \eqref{eq:angular-3} are scalar Cartesian area densities in the reference transverse $Y$ coordinates. Coordinates in $r$ and $R$ are related by a smooth positive radial scaling. These observations give the indicated parities for \eqref{eq:disk-1},\eqref{eq:angular-6}. In particular they do not assume that $\partial_a$ is a bounded Cartesian derivative.

\subsection{Increment estimates}

A gain below means one full extra power in the $O_*$ sense. In estimating a variation in one group we give its sizes for input order zero. Multiply by $e^b$ at order $b$. All the estimates are on the regime \eqref{eq:iteration-1},\eqref{eq:iteration-2} and the corresponding C,S bounds, \emph{not} on arbitrary rough inputs. They use finitely many more derivatives of that regime. We will obtain the following pattern for the terms that need not gain.
\begin{equation}\label{eq:iteration-5}
\begin{array}{c|ccccc}
    \text{output} &{\rm C}&{\rm S}&{\rm A}&{\rm O}&{\rm M}\\ \hline
    \text{possible inputs without gain}&
       -&-&{\rm S}&{\rm A}&{\rm C,A,O}
 \end{array}
\end{equation}
In particular none can feed back at the same order indefinitely. We do not use smallness by logarithms to iterate toward an arbitrary power.

\subsubsection{Radius and metric bounds}

At fixed input $R/r,R_r$ are uniformly bounded above and away from zero. They equal $1+o(1)$ and have bounded slow derivatives. With $R_0=\ell^{-1/2}$,
\begin{equation}\label{eq:iteration-6}
\begin{aligned}
 R/r-R_0,\ \Omega-\ell,\ R_s/r,\ S &=O_*(e),\\
 \Omega_R,\ S_R,\ R_r-R_0,\ R_{rs}&=O_*(q_0),\\
 |R_\sigma|/r+|R_{r\sigma}|&=O(1).
 \end{aligned}
\end{equation}
Here $\Omega_R$ is uniformly bounded with slow derivatives, by $\Omega=\ell F/m$, the bounds on $F_r$ on the strip and the estimates below. For a general group S input use only the indicated subpower bound on $S_R$ on the strip. Indeed $\ell^2 R_r S_R=-2r(j_0+e\omega)+\delta v_r+\delta(J_b)_r$, with $\delta(J_b)_r=O_*(1)$. Each use of this derivative in the power estimates up to and including the strip update either retains the factor explicitly or uses it in an $O_*$ estimate. We prove a uniform bound for the generated inputs at the strip update before using exact constants in \eqref{eq:iteration-14}. In the interior $r\le1-c$,
\[
\Omega_R=O_*(e),\quad S_r=O_*(e\, r)+O_*(e^2 l),\quad
             R_s/r,\ R_{rs}=O_*(e^2).
\]
These follow from \eqref{eq:profiles-1}--\eqref{eq:profiles-3} and \eqref{eq:iteration-1}, using $R_r=rM/(\ell R)$ and $F-a=O(\rho)$, $(F-a)_r=O(1)$ supported on the strip. In particular $a/m_b-\Gamma$ and its slow derivatives are a rapidly decaying term $o(\delta\mu)$ in the layer, negligible on fixed inner disks. The regularization $e a/\sqrt{a+e^2}$ in \eqref{eq:profiles-1} costs at most $O_*(e)$ in a single $r$ derivative. For the variation in M, $R/r,\Omega$ change by $O_*(e^2)$ and $R_r,\Omega_R$ by $O_*(e q_0)$. To check the latter at small $r$, the spatially varying constant part in \eqref{eq:iteration-1} cancels in $(m/a)_r=2(M-m/a)/r$, and the remainder gives $O_*(e^2)$ down to $r=e$, with the same result at the axis by the scaled smooth bounds. For C variations $R,\Omega$ and their first derivatives have $O_*(e)$ change, with $O_*(e q_0)$ for changes in $\Omega_R$ (only a length scaling) and in $R_r-R_0$. For either C or M variation, $S$ changes by $O_*(e^2)$ and $S_R$ by $O_*(e q_0)$, using spatial constancy of $v_{\rm const}$ for radial derivatives. For S variation the corresponding changes are $O_*(e^4)$ and $O_*(1)$ supported in the strip. All these calculations commute with the indicated additional scaled derivatives.

The gauge $P^m-Y$ starts with $eP_\kappa^{R_0}(Y)$ of \S\ref{sec:trace}, its first transverse derivative is $O(e r)$ and the remaining terms are $O(e^2)$ in every fixed smooth norm of the independent variables $(s,\sigma,Y)$. Its mean azimuthal component vanishes by reflection across the curvature axis (use the rotation-equivariant Moser flow with this reflection symmetry). At zero curvature it is the identity. For instance one may use the Moser velocity $P_\kappa^{R_0}(Y)/(1-\lambda\kappa\cdot Y)$ at parameter $\lambda$ on a sufficiently large fixed disk, since $\mathrm{div}\,P_\kappa^{R_0}=\kappa\cdot Y$. Put $V=P-Y$. Then
\[
V=O(e),\qquad \nabla_{\rm disk}V=O(e r+e^2)+O_*(e q_0).
\]
The non-gauge terms in $V$ have size $O_*(e^2)$ and $V_\theta/R$ for them is $O_*(e^2)$, by the inner first derivative estimate and the outer values. In particular $P_\theta/R$ has norm bounded below. From \eqref{eq:angular-1},
\begin{equation}\label{eq:iteration-7}
\begin{array}{ll}
 L_\perp=e R_s\nu+O_*(e^2),&
 L_3=-e\ell R\,\kappa\cdot\nu+O_*(e^2),\\
 D=O_*(e^2),& \partial_r D=O_*(e^2+e q_0).
 \end{array}
\end{equation}
For $L_\perp$ the remainder and its radial derivative cost $O_*(e^2)$. The derivative uses $e(V_r,Z_r)$, bounded by this size. For $L_3$ the derivative of the remainder uses $e(\mathfrak D Z_r-\ell\kappa\cdot V_r)$ with the same bound. For $D_\perp$ the sharper derivative $O_*(e^2)$ holds by \eqref{eq:iteration-6}. In its inner part the $s$-frame derivative of the radial component has the stronger $R_s/r,R_{rs}$ estimates of \eqref{eq:iteration-6}. The constants in estimates for $D$ do not require radial derivatives of $M$ or of $S_R$ without scaled weights.

\subsubsection{Angular and axial means of the one-form}

Write $\lambda(x)=\langle|P^m_\theta|^2\rangle/x-1$, $x=R^2$. By angular averaging, $\lambda=O(e^2)$ in smooth norms of the independent argument, through zero. Indeed $P^m_\theta/R=D F_s(R\nu)\nu_\theta$, so the coefficient linear in $e$ of the squared norm averages to zero by oddness in $\nu$. The smooth radial average is even in $R$ and hence smooth in $x$ to every fixed order, with that same bound, by even Taylor expansion with differentiated remainder. The average of $2Y_\theta\cdot U_\theta$ vanishes. Therefore, using $\delta c$ and $\ell S e_3$ only against zero averages,
\begin{equation}\label{eq:iteration-8}
\begin{aligned}
 N&=N_0+O_*(e^3),\qquad
 N_0=-\ell\,\lambda(a/\ell)-\eta A ,\\
 |N_r|&\le O_*(e^2)\quad(r\ge1/2),\qquad
 r\partial_r(N-N_0)=O_*(e^3)\quad (r\le1-c),\\
 T_*&=O_*(e^3),\qquad (T_*)_r=O_*(e^2 q_0).
 \end{aligned}
\end{equation}
The $N_0$ shown here is not projected to mean zero. The errors in the first row and last row satisfy the same bounds under variations of any one group. Under variation in M \emph{alone}, the value errors and $r\partial_r$ of the inner $N$ error gain a further power, and $(T_*)_r$ gains a further power. Under S variation the errors of $N$ in value and of $T_*$ in value have that extra gain, and $(T_*)_r$ retains its size on the strip and is zero off it. The change in $N_0$ under C variation is $O_*(e^3)$ and is smooth in $a$.

Here are details of the cancellations and the differentiated bounds. In the denominator of $N$ divide by $R^2$. Terms besides $1+\lambda$ are $2 w_0/R$, products of $O(e)$ with $U_\theta/R$, and quadratic shape errors, with the asserted bounds. After a radial derivative on the outer half these new terms cost $O_*(e^2 q_0)$. For example, the differentiated $U_\theta/R$ costs $O_*(e q_0)$ and still has its gauge factor $e$. Near zero $r\partial_r$ keeps their orders by \eqref{eq:iteration-2}. For the spin terms divide $\langle B\cdot\mathcal P_\theta\rangle$ by $R^2$ after subtracting its angularly constant input $B(0)$. The leading term is $A$ since $R_\sigma\nu$ is perpendicular to $Y_\theta$. The remainder costs $O_*(e)$ and has bounded derivative on the exterior half. In $\langle L\cdot\mathcal P_\theta\rangle/R^2$ the leading size is $O_*(e^3)$. The terms $R_s\nu\cdot V_\theta$ and $R\nu_\theta\cdot(\mathfrak D V+\omega JV)$ vanish upon averaging by zero azimuthal mean. The products left involve $e$ times two corrections, or $e Z$ times the leading angular vector in the $k$ or $\kappa$ directions, with $Z=O_*(e^2 r)$ by its zero mean. At the axis constant terms in $L$ have zero angular integral against $\mathcal P_\theta$. The surviving terms obey the same estimates by subtracting the values at zero. A radial derivative of this last ratio on the outer half costs at most $O_*(e^2)$, and $r\partial_r$ on inner disks keeps the value orders. This gives the angular assertions including replacement of $\Omega,R^2$ by $\ell,a/\ell$ at the indicated cost by \eqref{eq:iteration-6}.

For the axial estimate the terms before the radial integral in \eqref{eq:angular-4} are exactly
\[
\ell\langle D_3\rangle
  +(\delta c+\ell S e_3)\cdot\langle L\rangle
  +\beta\langle\mathcal P_\theta\cdot L\rangle+\langle D\cdot L\rangle .
\]
Here $\langle D_3\rangle=-\eta k\cdot\langle P\rangle-e\ell S\kappa\cdot\langle P\rangle$ and $\langle L\rangle=O_*(e^2)$ since $\langle P\rangle=O(e)$. These mean position and $L$ bounds also hold for one radial derivative by \eqref{eq:iteration-2},\eqref{eq:iteration-6}. Use $\langle Y\rangle=0$. The angular product was just estimated. More precisely
\[
|\partial_r\langle\mathcal P_\theta\cdot L\rangle|
          \le O_*(e^3)+O(e)\,|Z_r|_*
\]
where $|\,\cdot\,|_*$ on the right includes the finitely many angular and slow derivatives needed. Indeed $e$ times the radial derivative of the product of two $V$ terms costs $O_*(e^3)$, and the derivative of $e Z$ against a leading vector costs the second term. The other products with $S_r$ cost at most $O_*(e^2)|S_r|_*$. The product $\langle D\cdot L\rangle$ has the same bound plus $O_*(e^3)$ by \eqref{eq:iteration-7}. In the integral use
\[
\langle\alpha_r\rangle
 =\delta c\cdot\langle\mathcal P_r\rangle+
     \beta\langle\mathcal P_\theta\cdot\mathcal P_r\rangle+
                                  \langle D\cdot\mathcal P_r\rangle .
\]
The middle term has no contribution linear in $V$ by the same azimuthal cancellation. Thus each term costs $O_*(e^2)$, and there is a further $e$ in \eqref{eq:angular-4}. This proves \eqref{eq:iteration-8}, with the useful refinement
\begin{equation}\label{eq:iteration-9}
|(T_*)_r|\le O_*(e^3)
                           +O_*(e^2)|S_r|_*+O(e)|Z_r|_* .
\end{equation}

For the variations claimed after \eqref{eq:iteration-8}, M alone changes $R/r,\Omega$ by $O_*(e^2)$, $R_r,\Omega_R$ by $O_*(e q_0)$ and the corrections $P^m-Y$ in value by $O_*(e^3)$, in first derivative by $O_*(e^2 q_0)$. Thus in each product with the leading $\lambda$ or a term containing the factor $\eta$ the asserted improvement holds. Where only $S$ or $S_r$ changes, use $O_*(e^2),O_*(e q_0)$ respectively in place of $O_*(e),O_*(q_0)$. In the $L$ products a variation of $e R_s\nu$ or its radial derivative against the leading angular and correction terms still vanishes in the angular product by zero azimuthal mean. In the mean integral use the absence of linear terms in $V$, and note that a change of $D$ from $S L$ costs $O_*(e^3)$ in value. These estimates yield the gain in \eqref{eq:iteration-8}, also after one $r\partial_r$ on the inner $N$ error when applied to ratios, since all varied factors $R/r,\Omega$ have that same $O_*(e^2)$ bound after this derivative there. Variation in S replaces $S$ by a strip-supported $O_*(e^4)$ increment and $S_r$ by $O_*(1)$. In $T_*$ the integral without $S_r$ costs an additional strip width. Thus the other asserted gains follow. All product estimates after further scaled derivatives use the displayed once differentiated formulas as starting point.

\subsubsection{Angular data}

We record the following bounds on the argument of the section inverse, with the effect of variations in parentheses.
\begin{equation}\label{eq:iteration-10}
\begin{array}{ll}
 f_A=O_*(e^2 q_0)
   &(\text{same for A, extra power otherwise, subject to S below}),\\
 g_A=O_*(e q_0)
   &(\text{extra power for all groups}),\\
 Z'=O_*(e^2),\quad\nabla_{\rm disk} Z'=O_*(e q_0)
   &(\text{extra power except for the strip derivative from S}).
 \end{array}
\end{equation}
For $f_A$ there is no S contribution, since the determinant uses positions only. To see its estimate, at $P=P^m,Z=0$ the volume condition holds exactly. The transverse determinant of the Moser map cancels $1-e\kappa\cdot P^m$, even with the slope $R_s$. Its first transverse variation differs from the planar divergence by coefficients of size $O(e)$ times the first derivatives and by $O(e)$ times the values, the latter from the axial curvature factor. Its axial variation uses $e\mathfrak D Z$, or one transverse derivative of $Z$ times $O_*(e^2)$ from $L_\perp$. The remaining terms are bounded products with at least two varied factors, of order at least $e^2 q_0^2$ in value. Formula \eqref{eq:iteration-2} gives the bound, including the gain for O. Under a change of the radius or the center the terms zero on the gauge and the identity divergence still cancel \emph{before} variation. The coefficients and $1/R_r,r/R$ have variations of at least one higher power in the smooth leading terms. A variation in $L_\perp$ times $Z_r$ also has that gain relative to $e^2 q_0$, using $L_\perp=O_*(e^2)$. This proves the first row.

For the second row first set $\beta=\Omega$ in the two rotation terms of \eqref{eq:angular-3}. For the constant-in-$R$ part the linear term in $eP_\kappa^{R_0}$ vanishes by the calculation in \S\ref{sec:jets}. In fact the nonconstant angular harmonics of the \emph{entire} expression at $\beta$ constant for the full gauge start at order $e^2$ with smooth Cartesian coefficients, including with fixed slow derivatives. The extra term from $\Omega_R$ is
\[
\Omega_R (|P^m_\theta|^2)^\#/R
     =2e\Omega_R (Y_\theta\cdot\partial_\theta P_\kappa^{R_0})/R
                                      +O(e^2 R)|\Omega_R|_* .
\]
Its displayed leading piece has only the first harmonics, size $O(e R^2)|\Omega_R|_*$. Thus it costs $O_*(e q_0)$, and the variation costs $O_*(e^2 q_0)$ by \eqref{eq:iteration-6}. The constant-in-$R$ part at order two gains a power on varying C or M. $e^3=O(e^2 q_0)$. At the unwarped section the linear terms in $U$ cancel against \eqref{eq:angular-5}, and those in $\nu w_0$ have no nonconstant harmonic. The cross terms with the gauge use a correction of size $O(e)$ on at least one column. All terms remaining cost $O_*(e^2 q_0)$ by the gradient bounds. The same holds for the quadratic terms in $Z$. These statements can be seen directly from \eqref{eq:angular-3}. Divide each angular column up to its differentiated angular versions by $R$, paying only a first Cartesian derivative. $\mathcal P_{\theta R}$ needs only a first transverse derivative with an angular derivative. The term with $\beta_R$ retains one factor $R$. The change to $\beta=\Omega+N$ uses $N=O_*(e^2)$ with $R N_R=O_*(e^2)$ by \eqref{eq:iteration-8}. Its nonconstant part requires one angular deformation, costing another power. The axial term $\ell S_R Z_\theta/R$ costs $O_*(e^2 q_0)$. No division by an axial vorticity has been made.

For the last two terms of \eqref{eq:angular-3}, the contribution from $\eta B$ at $Y,0$ is axisymmetric. The planar part is a combination of $\nu$ and $\nu_\theta$ with angle-independent coefficients and the axial part does not pair. The change from $Y,0$ requires a differentiated correction of order at least one, producing $O_*(e^3)$. Use $B_\theta/R=O(1)$, since a constant in the angle differentiates to zero. The terms from $SL$ include $S_R$ times $L_\perp=O_*(e^2)$ or $L_3 Z_\theta/R=O_*(e^3)$. In $S L_{\perp,R}$ the term $e S R_{sR}\nu$ is perpendicular to the leading angular vector, and its size alone is $O_*(e^2 q_0)$. In $S L_{\perp,\theta}/R$ use $e S R_s/R=O_*(e^3)$ and the correction bound of \eqref{eq:iteration-7} after the angular derivative. All terms from the axial row on $Z_R$ or $Z_\theta/R$ have at least the asserted size gain. Thus every residual besides the first two gauge terms just analyzed is $O_*(e^2 q_0)$, already the required variation bound. These computations prove the second row.

For $Z'$ isolate $\ell\Omega Z_\theta$ in
\[
\alpha_z^*=\delta\ell c_3+\ell^2 S+\ell\beta Z_\theta+
     \ell D_3+(\delta c+\ell S e_3+\beta\mathcal P_\theta+D)\cdot L .
\]
All remaining nonconstant harmonics have size $O_*(e^2)$, including $e\partial_\theta^{-1}\mathfrak D\alpha_\theta^\#$ since $\alpha_\theta^\#=O_*(e)$ by \eqref{eq:angular-1}. In the term with $\mathcal P_\theta\cdot L$, the contribution $Y_\theta\cdot e R_s\nu$ vanishes pointwise. Upon a radial derivative, all terms still cost $O_*(e^2)$ except for the differentiated $\ell S L_3$ and the same term in $\ell D_3$. Indeed $L_{\perp,r}=e R_{sr}\nu+O_*(e^2)$, and $\partial_r\alpha_\theta^\#=O_*(e)$ since the first slow radial derivatives of all angular columns are bounded, the leading radius contribution is axisymmetric and $S_R$ pairs with $Z_\theta$. More explicitly the bound after a radial derivative on $\mathcal P_\theta\cdot L$ uses $|V_\theta|_*=O(e)$, $|V_{\theta,r}|_*+|Z_{\theta,r}|_*=O_*(e)$, and the differentiated leading perpendicular pairing is zero. The two exceptional terms cost $O(e)|S_r|_*$. Angular primitives have the same estimates. At the axis the $1/r$ times angular derivative is bounded by the corresponding disk gradient, or by integrating the radial derivative of a nonzero mode from zero. This proves the estimate and the refinement
\begin{equation}\label{eq:iteration-11}
|(Z')_r|_*\le O_*(e^2)+O(e)|S_r|_* .
\end{equation}
For its gains consider changes of $\ell,k,\kappa,A,c$ or the coefficient radii in the leading $e^2$ terms. Each gains a power from \eqref{eq:center-7},\eqref{eq:iteration-1},\eqref{eq:iteration-6}. The first derivatives of $R_s$ in M change by $O_*(e q_0)$ and are still paired against the extra gauge factor. A change of $U,w_0,Z$ enters at order $e^2$ in values and at order $e q_0$ in derivatives. The leading $\ell\Omega Z_\theta$ is already removed. The other appearances have an extra factor at least $e$, by the formula for $L$, the factor $e$ in front of $\mathfrak D\alpha_\theta^\#$, or the small factors in $D,N$. In the exceptional terms the $S_r$ variation costs $O_*(e q_0)$ for C,M and $O_*(1)$ for S, while $S$ changes by $O_*(e^2)$ or less. This gives the last row of \eqref{eq:iteration-10}, including the gradient gain. In particular a variation of S need not improve the pointwise $Z_r$ on the strip.

\subsubsection{Rim data and section solve}

Use \eqref{eq:jets-6}--\eqref{eq:jets-7} and the calibration of \S\ref{sec:jets}, reevaluated at the current instantaneous center. We obtain
\begin{equation}\label{eq:iteration-12}
\begin{aligned}
 h_j&=O_*(e^2),\qquad \Delta h_j=O_*(e^3)\quad (j\ge1),\\
 u_v'(1)&=O_*(e),\qquad
     \Delta u_v'(1)=O_*(e^2) \quad\hbox{except on C variations}.
 \end{aligned}
\end{equation}
Here each $j$ is fixed. In comparing remainders $H_j-H_j^0$ use the estimates following \eqref{eq:jets-7}. The reference and actual boundary data and their slow derivatives differ by $O_*(e)$. The changes in \emph{these differences} under any of the groups are $O_*(e^2)$, since $R_b-R_0=O_*(e)$ varies by $O_*(e^2)$, $\Omega(1)-\ell$ likewise, and the frame is the same in the comparison. The estimates use derivatives with respect to the parameters of these smooth kernel formulas. A simultaneous change of the center itself by $O_*(e)$ in the two remainders thus gains a power as well, by the same second variation estimate on the chord and separation. The reference calibration and its differentiated version supply $O(\eta)$ with variation $O_*(e^3)$, since \eqref{eq:center-6} of \S\ref{sec:center} and the fixed-interior comparison used there can also be differentiated in a smooth center parameter. This avoids any estimate of the error in the leading logarithmic line term by an absolute spatial derivative of its integrand.

For the flat test constants contribute only in their corresponding components of $H_0^0,H_1^0$. The difference of transverse translations is $\delta(E^t B_c)_+$, exactly removed in \eqref{eq:iteration-3}. In the axial component the constant difference is
\[
\delta b_c+e(d_c-\ell_b d_{c,b}/\ell)
                         +(\delta/\ell)(u_v(1)+J_b(1)).
\]
Its $u_v(1)$ term cancels in \eqref{eq:iteration-4}. The change of the gauge swirl from $R_0$ to $R_b$ costs $O_*(e^2)$ with variation $O_*(e^3)$ because the flat pure-circle jet vanishes for every radius and rate and the gauge perturbation costs $O(e)$ with radius derivatives. The term linear in $U$ at rate $\Omega(1)$ cancels by \eqref{eq:jets-7}. A mean radial motion in the boundary shape gives no variation of the flat circular swirl test, and its product with the gauge costs at least $O_*(e^4)$. Shape quadratics and the mixed correction with the gauge cost $O_*(e^3)$ or less. In $H_0^0$ the nonconstant axial variation $\beta Z_\theta$ has zero mean for the circle, so the same $O_*(e^3)$ estimate applies. The direct velocity $D$ costs $O_*(e^2)$ and gains a power on variation by \eqref{eq:angular-1},\eqref{eq:iteration-6},\eqref{eq:iteration-7}, using only the \emph{values} of the boundary shape and its tangential derivatives. The change from $\beta-\Omega=N$ times the swirl of the circle gives zero. The other terms have the required gain. This proves \eqref{eq:iteration-12}.

Apply \eqref{eq:angular-6}--\eqref{eq:angular-7} to \eqref{eq:iteration-10} and \eqref{eq:iteration-12}. On all fixed nonzero modes,
\[
\int (|f_A|+|g_A|)\,dR=O_*(e^2)
\]
and every variation of this forcing term has integral norm $O_*(e^3)$ (for the varied data, not merely the variation of the norm). On fixed inner disks the data are $O_*(e^2)$ and their variations $O_*(e^3)$. Near zero the scaled estimates of \eqref{eq:angular-7} apply. This gives \eqref{eq:iteration-2} for the output in the nonzero planar modes with the extra power on \emph{all} variations. To check coefficient variations in this inference use the integral formulas pulled back to $r$. Ratios and leading weights change by a relative $O_*(e)$, and the term in $\Omega'$ has $L^1$ variation $O_*(e^2)$ by \eqref{eq:iteration-6}. The differentiated local equations give the same first derivative gains, paying an extra $O_*(e)$ times the original local data for coefficient variations. Near zero the scaled proof with the constant translation separated gives the same bounds. In particular $h_1^{\rm out}$ has the first-line bounds of \eqref{eq:iteration-12}, proving the C row of \eqref{eq:iteration-5}. For the mean $f_A$ use the radial integral directly. Its $L^1(dR)$ norm is $O_*(e^3)$ and its inner bound $O_*(e^3)$. This yields the group O estimate, with an extra power on all variations except those from A. Together with \eqref{eq:iteration-11} this proves the first, third and fourth columns of \eqref{eq:iteration-5}.

\subsubsection{Strip update}

The right side of the transport in \eqref{eq:means-2} is supported on the strip with size $O_*(\rho/\delta)$ or smaller because $W-\widehat W=\ell(F-a)/m$. All changes in $d$ cost at least $O_*(e)$ in value and slow derivatives, and the input bound is $o(1)$ there. Characteristics on a fixed slow interval give bounded $p_\Delta$ with bounded slow derivatives, its variations $O_*(e)$, and for $D_b\ge1.97$ these bounds have an extra factor $\Lambda$. The same estimates without this factor persist with strip-scaled derivatives including through both endpoints. Use the differentiated equation, with $\rho\partial_r d=O_*(\rho/\delta)$. On the strip $\widehat p=j_0+o(\mu)$ with slow derivatives of the error by \eqref{eq:profiles-2},\eqref{eq:iteration-1},\eqref{eq:iteration-8}. Each variation of $\widehat p$ costs $O_*(e)$ there. Hence the radial integration gives $J_b'=O_*(\rho/\delta)$ with $\delta(J_b')_r=O_*(1)$ and the same bounds with an extra power on every variation. This proves the S column of \eqref{eq:iteration-5}. In fact the absolute estimate after this update is sharper. From \eqref{eq:means-2}, $\delta(J_b')_r=2r((1-\Lambda)(\widehat p+e\omega)-p_\Delta)=O(1)$ with each fixed number of slow derivatives. Here $\widehat p=j_0+o(\mu)$. To make the constant independent of diagonal stage, $j_0,j_{\rm inc}$ are bounded independently and have no slow variation. The drift and forcing in the transport of $p_\Delta$ are $o(1)$ with the fixed slow derivatives, so differentiated transport along characteristics gives $p_\Delta=j_{\rm inc}+o(1)$ with those derivatives. As for the other finite-order estimates one lowers the stage threshold so that each of these errors tends to zero. The initial zero increment satisfies the stronger bound directly. Consequently $S_R$ is uniformly bounded with slow derivatives for the generated inputs by the identity following \eqref{eq:iteration-6}. Differences for general strip inputs retain the $O_*$ convention.

\subsubsection{Pressure update and the constant modes}

Use the convention after \eqref{eq:means-4} with $B=m_b^2/(4\ell a^2)$, omitting the corresponding mixed length term from $N_1$. Otherwise that term is $O_*(e^3)$ and after division by $\delta$ does not give a full gain on the inner part of \eqref{eq:iteration-1} for variation of M. The new operator satisfies \eqref{eq:disk-1}--\eqref{eq:disk-3} with precisely the same proof. Write $G_8=(1+(1-a)/\delta)^{-8}$. We verify the sizes used below, also with the scaled radial derivatives from \eqref{eq:iteration-1}. On the core every occurrence of $G_8$ coming from the unmodified pressure solution can use arbitrarily many weights.

First consider the angular source. Subtract the known flux
\[
n_0=(4\ell\Gamma^2)^{-1}(2r/\delta) N_0^\circ
\]
from \eqref{eq:disk-1}, using \eqref{eq:iteration-8}, leaving the pressure unchanged. It contributes $\mathcal L n_0=4\partial_a(a(4\ell\Gamma^2)^{-1} N_0^\circ)$ to the density, of order $O_*(e^2)$ with zero $s$ mean, constant at the center up to $O_*(e^2 r)$. Its contribution to continuity is therefore minus the spatial primitive of its conservative time derivative in $g$, with the same bounds and center variation (up to the change in $d_b$ of order $O_*(r)$). The change of $n_0$ under C variations gains a power, and the other groups do not change it. Use the same subtraction in the weighted equations with the corresponding time extensions. For the remaining flux source we have
\begin{equation}\label{eq:iteration-13}
\widehat F=2rN_1/\delta-n_0/B
           =O_*(e^2 r+e r G_8).
\end{equation}
Indeed $B-(4\ell\Gamma^2)^{-1}=O_*(eG_8)$, by the formula for $m_b/a$, and $(\ell-\ell_b)(a/m_b-\Gamma)=O_*(e^2G_8)$. The quadratic term of \eqref{eq:means-4} is $O_*(e^4)$. Formula \eqref{eq:iteration-8} shows the remaining error is $O_*(e^3)$ before the factor $r/\delta$. Under M or S variations \eqref{eq:iteration-13} gains a power. For C difference of the inverse, move the coefficient change to the right in the equation for the subtracted flux, namely as a bounded multiple of $\Delta B$ times the previous subtracted flux, which satisfies the bound obtained by \eqref{eq:disk-2} below. This does not affect the C column. In particular the coefficient difference is used \emph{after} removing $n_0$.

There are two constant adjustments on the axial data. First prescribe the trace $b_*=u_v'(1)$ from \eqref{eq:iteration-12}. With $f(1)=D_{c,b} b_*$, subtract $v_{\rm const}'=\langle b_*\rangle_s$ from the unknown velocity. This term of order $O_*(e)$ gains a power for all variations except C. The adjustment in $g$ is $-M_1 v_{\rm const}'$ modulo its spatial mean, which is $O_*(eG_8)$, and the adjustment in $f$ is $-D_{c,b} v_{\rm const}'$. Second, the remaining $f(1)$ has zero spatial mean, and any $s$-nonconstant term in $f$ independent of radius may be removed over the interior by subtracting its spatial primitive from pressure with a cutoff identically one except within two $y$ units of the outer edge, vanishing at that edge. The additional flux data have size at most $O_*(e)$ supported on these last two units, gaining a power for M,S variations. One can equivalently subtract an axial trace lift as in \eqref{eq:disk-1}. Use the trace relation on the slow line. Extend the trace and the radial differences of the data in time, forming the constant adjustments with the extended coefficients. In particular there is no unremoved $O_*(e)$ mean velocity forcing reaching the polar axis.

Here is the detailed accounting for the bulk data after the adjustments.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}Put $c_d=D_*/\ell^2-D_{*,b}/\ell_b^2$, independent of $s$ of size $O_*(e)$. The expression inside the minus sign in $g$ of \eqref{eq:means-4} is
\[
M_b\left[c_d+(\ell^{-2}-\ell_b^{-2})(v_b^0+u_v)
                             +J_b/\ell^2\right]+(M-M_b)(d-d_b).
\]
Its spatially varying terms cost $O_*(eG_8+e^2 q_0+e^3)$, using the weighted estimates of \eqref{eq:profiles-2} on $M_b-M_0,v_b^0$. The last product and the $u_v$ term use the fact that $v_{\rm const}$ is independent of $s$, and so $M_b v_{\rm const}$ contributes only through $M_b-M_0$ modulo mean. Under M,S variations the bound is $O_*(e^2 q_0+e^3)$. In particular the surviving terms on any inner disk are $O_*(e^3)$ with no need for a radial Taylor expansion. The larger $O_*(e^2)$ contribution to $g$ there from $n_0$ is treated by constant subtraction as above.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}In $f$ the quadratic difference inside the spatial derivative equals
\[
(\ell^{-2}-\ell_b^{-2})(v_b^0)^2/2+c_d v_b^0
       +[(\ell^{-2}-\ell_b^{-2})v_b^0+c_d]u_v+u_v^2/(2\ell^2).
\]
Its nonconstant part has exactly the bound just obtained for $g$, including the M,S variation gains. So does its $y$ derivative. $\partial_y c_d$ is $O_*(e q_0)$, the base $v_b^0$ has weighted $y$ derivatives, and $\partial_y u_v=\delta(u_v)_r$ satisfies \eqref{eq:iteration-1}. The correction $-\partial_s(d_b v_{\rm const}')$ uses only the decaying part of $d_b$ and has the same leading bound. These $s$ derivatives of the differences have zero spatial mean. If using $f(1)$ to fix the additive constant, remove the difference of the constant values of these terms and the trace datum by the pressure cutoff just described. The $y$ derivative of each resulting cutoff term has the same estimates in its support.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}The remaining part $f_*$ can be taken by integrating its derivative from the rim. In radius,
\[
\partial_y f_*=-\partial_\sigma(T_*)_r-
                   \partial_s\big[\delta\hat A_r J_b/\ell^2+(T_*)_r d\big].
\]
This is $O_*(e^2 q_0)$ by \eqref{eq:iteration-8}, with the $J_b$ part $O_*(e^3)$ on the strip only. Therefore its integral in $y$ is $O_*(e^2)$ everywhere and varies by $O_*(e^2 r)$ from its central value on an inner disk. For M alone both bounds gain a power. The S variation has a derivative contribution $O_*(e^2)$ confined to the narrow strip, whose integral is $O_*(e^2\rho/\delta)$, and zero derivative elsewhere. Thus the value and inner-variation bounds gain a power in this case too. Its pointwise $y$ derivative is still $O_*(e^2 q_0)$, sufficient for the desired improvement on the outer strip. No factor $\rho^{-1}$ has entered $f_*$.

Thus the data for $n-n_0$ and $u_v'-v_{\rm const}'$ in \eqref{eq:disk-1} have size $O_*(e q_0)$, including the needed additional $f_y$ bound and the flux change at the rim. The spatially independent lifts are understood in this statement. They have an extra power for M,S variations. The convolution in \eqref{eq:disk-2} preserves these weights at subpower cost.

On fixed inner disks use \eqref{eq:disk-3} on the \emph{subtracted} system with zero $F_0$. For the input $u=0$ in that estimate, $\widehat F=O_*(e^2 l)$ there. $g,f$ have size $O_*(e^2)$ and are constant up to $O_*(e^2 l)$, and $f_y=O_*(e^3)$ there. For the M and S variations, corresponding to $u=1$, the required bounds are $\widehat F=O_*(e^3 l)$, $g,f$ of order $O_*(e^3)$ constant in radius up to $O_*(e^3 l)$, and $f_y=O_*(e^3 l)$. We do not require a uniform fourth power on $f_y$ there. Here and in this verification all residuals after subtraction obey the same estimates with any prescribed fixed extra scaled radial derivatives.

To check these statements, denote by $\mathcal C_j$ the functions of order $O_*(e^j)$ independent of radius up to $O_*(e^j l)$, with the scaled derivative convention on the error. The product of members of $\mathcal C_j,\mathcal C_k$ belongs to $\mathcal C_{j+k}$ by expansion. Projection off the spatial mean and slow differentiation preserve these estimates. Up to tails below any required order, $M_b=M_0$ is spatially constant in $\mathcal C_0$ and $v_b^0=0$. Also $c_d$ is spatially constant in $\mathcal C_1$, with $(c_d)_y=O_*(e^2 r)$ before additional scaled derivatives. Indeed $D_*(a)-D_*(0)=-(3K_* e+e\omega)a/\delta-3\mu\delta^3\int_0^a t(1+\delta-t)^{-4}\,dt$. On a fixed inner disk the integral is $O(a^2)$ and its derivative is $O(a)$ with all higher fixed derivatives bounded. It is the same for both center choices. Also $D_*(0)=O(1)$ with the difference of the two values $O_*(e)$, since only the term involving $\omega$ changes in this primitive. Multiplying by the respective inverse squared lengths and subtracting gives $c_d(a)-c_d(0)=O_*(e a)$ and $\partial_a c_d=O_*(e)$ with all fixed additional inner $a$ and slow derivatives of this last bound, proving the asserted estimates. In particular the explicit profile tail here is kept. These estimates include the regularization in $M_0$, using $\Gamma-\Gamma(0)=O_*(e r)$ and $d_0=O_*(e r)$ at the scale $e$ around zero and on the larger scales of \eqref{eq:iteration-1}.

Write $u_v=v_{\rm const}+\widetilde v$, with $\widetilde v,M-M_b$ in $\mathcal C_2$ by \eqref{eq:iteration-1}. Then $d-d_b\in\mathcal C_1$. The surviving inner terms of the expression for $g$ in the preceding decomposition are in $\mathcal C_3$. The first bracket leaves only $(\ell^{-2}-\ell_b^{-2})\widetilde v$ against $M_0$ modulo spatial constants, and the last product has orders two and one. The spatially nonconstant part of the quadratic momentum difference there comes from $(c_d+v_{\rm const}/\ell^2)\widetilde v+\widetilde v^2/(2\ell^2)$. This is in $\mathcal C_3$ and its $y$ derivative costs $O_*(e^3 l)$ by \eqref{eq:iteration-1}. The same assertions apply to their M and S variations by subtraction, with the factor $e^b$ for increments of order $b$ retained by the product rule. The trace adjustments have negligible spatially varying terms in the interior after the indicated pressure subtraction. The $n_0$ term does not vary in M,S.

For $f_*$ the M variation of the displayed derivative in the formula for the radial source is $O_*(e^4)$ on the inner disk by \eqref{eq:iteration-8} and the variation of $d$. The S variation of that derivative vanishes there. Integrating from the center costs the factor $r/\delta$ for a value difference, and the center values of the variations are $O_*(e^3)$ by the full integral estimates. The flux follows from \eqref{eq:iteration-13} with the gain and $r\le l$.

Thus \eqref{eq:disk-3} applies with $u=1$ to these differences and with $u=0$ to the original data. For C differences the extra flux coefficient times the previous residual is controlled by first applying the absolute estimate. The interior error bounds with scaled derivatives use $\delta\partial_r r=\delta=O_*(l)$, using the $e$ scale at the origin. This completes the inner verification.

This proves \eqref{eq:iteration-1}, including $(m-m_b)/a=2n/y$. On inner disks the residual $n-n_0$ gains $\min(y,1)$ and $n_0/y=O_*(e^2)$, while on the exterior half $1/y=O(\delta)$. For the inner bound on $\mathcal L n$ include $\mathcal L n_0$ and its variation about zero noted above. Thus M variations and S variations give group M increments with a full power gain. The same linear solve with the unchanged bounds on the data handles the three other inputs. This proves the last column of \eqref{eq:iteration-5}.

For the differentiated interpretation, products above involving one radial derivative of $\Omega,S,R,N,T_*$ retain their displayed sizes with extra derivatives at the scales in \eqref{eq:iteration-2}. For \eqref{eq:disk-1} use the local recovery following \eqref{eq:disk-2}. For $n/y$ near the axis use that same integral formula for $n/y$. The interior constant subtraction leaves errors with the required bounds after these additional derivatives because $\delta\partial_r l$ costs only a subpower relative to $l$, and the bounds on the initial profile have this property including through the origin. For instance the $j$-th derivative of a centered difference at radius $O(e)$ measured using $e^j$ has its variation bound by the product rule on rescaled smooth functions. At the strip scale only the source data change faster, and their scaled derivatives have the same estimates. No differentiated strip data enter the estimates for undifferentiated quantities on other blocks. For the angular inverse use \eqref{eq:angular-6} away from zero, differentiating the ratios with the same scales, and use the regular scaled solution at zero. This entails finite derivative loss. If a particular accuracy and derivative list are required, all preceding steps are run through a sufficiently large \emph{finite} list. In particular no limit in the number of derivatives is used in \eqref{eq:iteration-5}.

\subsection{Spin count and arbitrary finite accuracy}

Start at the base inputs ($B_c=J_b=u_v=n=U=Z=w_0=0$). Fix a harmonic cutoff $m_*$ and any finite number of iterations. All coefficients from rotation-equivariant operations admit finite expansions through order $m_*$ as in \S\ref{sec:jets}. We detail the order count since mere smallness of the first deformation is insufficient for the uses of \eqref{eq:turning-2}. In rotating components the coefficients of $U,Z$ and their first disk derivatives, with the slots also rotated, at $|j|>0$ cost $O_*(e^{|j|})$. The part of $P^m-Y$ at each order has at most that many angular shifts. The generator given above is a homogeneous curvature polynomial at each order of its expansion in $e$, and rotations of the curvature vector act by simultaneous rotations on the domain and range. These assertions also hold with tangential derivatives. We use the count for the \emph{relative} frame matrix, removing $Q$ and the rotation of the polar columns. Plain derivatives of Cartesian vectors in angular direction, expressed back in rotating components, commute with the spin count.

Indeed at the start the assertion for the unknown corrections is trivial. In \eqref{eq:angular-1} factors $e\kappa,\eta k$ pay at least one power for any shift. The moving frame derivatives have the same property, and the constants $\delta c$ have it too. Axisymmetric coordinate changes, even with large higher radial derivatives, enter through uniformly bounded first columns or quantities like $S_R,\Omega_R$. Angular columns divided by $R$ obey the same count as first derivatives, including in \eqref{eq:angular-3}, by differentiating in independent $Y$ coordinates. The axial equation for $Z'$ uses no transverse derivatives of positions before obtaining its first derivative bound. Angular primitives are bounded on these finite modes. At zero the terms with an angular derivative of a scalar divided by $R$ are estimated by its first derivative, since that mode vanishes at zero. Thus $f_A,g_A$, and $Z'$ with first derivatives have the asserted orders. Equations \eqref{eq:jets-3},\eqref{eq:jets-6} and the spin calculation of \S\ref{sec:jets} show that the planar boundary data have them too. In applying \eqref{eq:angular-7} the integral and derivative estimates preserve the count up to subpowers. At the axis for these statements one uses the same bounds on each fixed number of \emph{additional} derivatives rescaled by $e$. For the vanishing of the data of \eqref{eq:angular-6} as $R^j$ use Taylor division on $R/e\le1$ after rescaling, with no new cost in $e$ on that disk. This proves the induction. A remainder above the cutoff in \eqref{eq:angular-2} has order at least $m_*+1$ in the sup norm with the same tangential derivatives by the corresponding finite-order Taylor estimates. To see this for the whole remainder expand the Moser map with a smooth bounded remainder, apply the ordinary product bounds to the finite polynomials and the remainder, and use that all the other quotients here are by angle-independent coefficients. The boundary field itself has the same finite expansion property in rotating components. An additional fixed rotation back to Cartesian components just shifts the finite indices.

In \eqref{eq:iteration-5} every path of four successive updates has at least one gain. Even a path S to A to O to M must gain on its next edge. Hence for every fixed $p$ the difference of consecutive iterates has order at least $p$ in every group after sufficiently many \emph{finite} updates depending on $p$. This follows by telescoping differences of individual groups between adjacent iterates, using the input-order version of the estimates. The algebraic bounds, characteristic solves and pressure inversions can be used on small segments of inputs with their stated estimates. Constants may depend on the finite update count. Use fixed bounded time extensions of coefficient perturbations and data in \eqref{eq:disk-1}, with the specified lift conventions, common for those iterations. For example extend through any prescribed finite time order by finite reflection sums with matching derivatives followed by a compact cutoff, and impose the indicated relations outside the interval by the displayed formulas. Spatially constant or projected terms and radial primitives can be extended consistently by the same operations. Thus no additional inhomogeneous data change under a difference. The very small initial tails in \eqref{eq:profiles-2} can either be left as fixed residuals or paid at a sufficiently high prescribed order. The estimates in \eqref{eq:iteration-5} therefore give arbitrarily accurate fixed-point equations, including through any chosen finite order of derivatives. To obtain unscaled derivatives pay fixed powers per derivative from the $\delta,\rho,e$ scales. Recovering a fixed number of $a$ derivatives at zero uses Taylor division on the $e$ scale. In particular the \emph{exponents} for ordinary derivatives through each given order are bounded independently of the accuracy requested. The number of input derivatives used in producing these bounds need not be independent of accuracy.

Choose cutoff and update order increasing sufficiently slowly as $e$ decreases, and similarly take the initial regularity, tail weights, number of derivative estimates and the accuracy required from the final fixed-point comparisons. This means that for each positive integer $p$ take the finite choices giving errors smaller than $e^{2p}$ through the first $p$ derivatives, decreasing the upper threshold for $e$ as necessary, and enforce all fixed size bounds through that stage with the arbitrary power losses tending to zero. For bounds at exact logarithmic rates use the uniform low-mode estimates below. The result is one family with the following properties. In particular, \eqref{eq:angular-2}--\eqref{eq:angular-4},\eqref{eq:means-2}--\eqref{eq:means-3} hold modulo negligible errors in every fixed derivative. \eqref{eq:jets-3} is negligible for every fixed jet. And the boundary data and first columns have finite harmonic expansions to every order with uniform weights in the sense used there. For the last statement with increasing cutoffs, at stage $p$ absorb all constants in the estimates for the harmonics $j\ge3$ through the cutoff, including those for the discarded remainder, in at most $e^{-1/p}$ for any prescribed finite derivative list, also absorbing the number of modes if using summation. Use the sharp estimates below for the lower modes. This is possible at each finite stage by using $O_*$ estimates with smaller losses first and then decreasing its threshold for $e$. For fixed orders beyond the retained accuracy one does not use a diagonal bound until that order has been reached.

\subsection{Sharper low harmonics}

Here and in the application below use
\[
Q_d=K_* e+\mu(1+(1-a)/\delta)^{-4}
                              +{\bf1}_{r\ge 1-\rho}.
\]
It is bounded, with $L^1(dr)$ norm $o(\delta)$. The sharper bounds are
\begin{equation}\label{eq:iteration-14}
\begin{aligned}
 |U|+|Z|+|U_\theta|/r+|Z_\theta|/r&\le C\eta,\\
 |U_r|+|Z_r|&\le C(\eta+e Q_d),\\
 |(U_r,Z_r)_{|j|\ge2}|&\le C\eta,
 \end{aligned}
\end{equation}
with fixed slow and angular derivatives. The first row uses the derivative of the Cartesian components in the frame. In the last row the index for $U$ is in rotating components. Constants for each fixed derivative count can be taken independent of stage by decreasing thresholds as above.

First, $|\Omega_R|+|S_r|\le C Q_d$, $|S|+|R_s|+|R/r-R_0|+|\Omega-\ell|\le C\delta$ including these derivatives, by \eqref{eq:profiles-1}--\eqref{eq:profiles-3},\eqref{eq:iteration-1}, \eqref{eq:iteration-6} and the generated-input bound in the strip update. $|L_\perp|\le C\eta$, $|L_3|\le C e$ and $|D|\le C\eta$ by \eqref{eq:angular-1}, since $V=P-Y$ and its slow derivatives have size $O(e)$. The same bounds for terms that vanish at the axis after division by $r$ in the angular equation follow either directly by \eqref{eq:angular-1} or by the derivative bounds on an inner disk. To check the latter without circular use of \eqref{eq:iteration-14}, on an inner disk $|V_r|\le C e$ by \eqref{eq:iteration-2}, $\partial_r L_\perp=e R_{rs}\nu+O(e^2)=O(e^2)$, $|L_{3,r}|\le C e$ and $|S_r|\le C K_*e$. Thus $|D_r|\le C\eta$ there, and the proof of \eqref{eq:iteration-11} bounds $Z',Z'_\theta/r$ by $C\eta$ on that disk. On the exterior half no division by small radii is needed. The same proof in value gives $|Z'|+|Z'_\theta|\le C\eta$ as $\alpha_\theta^\#=O(\delta)$ and the remaining terms in \eqref{eq:iteration-10} use only $O(\eta)$ coefficients.

On the first planar mode, $\int(|f_A|+|g_A|)\,dR\le C\eta$. The leading term with $\Omega_R$ costs $C e\int Q_d$, the pure gauge has smooth error $O(e^2)$ at constant spin, and all the other terms $O_*(e^2 q_0)$ have integral $O_*(e^3)$. The estimate $|h_2|\le C\eta$ follows from \eqref{eq:iteration-12} using the $C e$ rather than $C e H$ bound on the geometric difference at $j=2$, boundary changes of size $C\delta$, and the calibration. The flat pure swirl difference costs $C e\delta$, the correction from $U$ after the linear cancellation costs only $O_*(e^3)$, and $D$ costs $C\eta$ as just verified. The nonconstant gauge part of $g_A$ involving $\Omega_R$ at this second mode costs $O(e^2 Q_d)$. Thus \eqref{eq:angular-7} gives the first-row value bound on these two modes. On the interior for $j=1$, the gauge derivative contribution costs $C e^2 K_*$ in sup norm there and the remaining terms $C e^2$. For $j=2$ all these terms are $O(e^2)$ there. The respective bounds also hold on additional rescaled derivatives at $r=O(e)$ by regularity of the gauge and \eqref{eq:profiles-1},\eqref{eq:iteration-1},\eqref{eq:iteration-2}. Use the derivative estimate of \eqref{eq:angular-7}, with no logarithm on $j=1$ and at most $1+H$ on $j=2$. This proves the first row for the low planar modes. In particular the gauge of zero boundary radial correction for $j=1$ is compatible with that bound.

Now \eqref{eq:angular-6} gives $|U_r|\le C e$ on the entire outer half already from \eqref{eq:iteration-10}, since $e^2 q_0$ with subpower losses is $o(e)$ and the only larger term costs $C e Q_d$. The same $C e$ estimate holds for $Z_r$ by \eqref{eq:iteration-11} and the input bound $|S_r|\le C Q_d$. Reuse these coarse derivative bounds in \eqref{eq:iteration-10}. In the axial calculation the remainder in \eqref{eq:iteration-11} is now $O(\eta)$. $e(V_r,Z_r)=O(e^2)$, terms with $\eta$ use bounded derivatives, the differentiated radial slope in $L_\perp$ against $Y_\theta$ is zero, and $\alpha_\theta^\#$ with one derivative is $O(\delta)$. In the exceptional term only $-e\ell R S_r\kappa\cdot\nu$ in $S_r L_3$ is larger than $O(\eta)$, and it has just the first harmonics. For the determinant $|f_A|\le C e^2$, using the same first derivatives. In the remaining terms of $g_A$, each correction times a gauge derivative or a second correction now costs $O(e^2)$, and the axial input $\ell S_R Z_\theta/R$ costs $C\eta$ by the first row. The terms from $D_\perp$ have first derivatives bounded by $C\eta$, including $S_R L_\perp$. For the axial part its first derivative is paired against $Z_\theta/R$, and $D_{3,\theta}/R$ against $Z_R$. This proves the exterior bounds of \eqref{eq:iteration-14} by \eqref{eq:angular-6}. In this argument earlier low-mode bounds used in later ones are available either by taking enough iterations or directly using the negligible difference of consecutive iterates. All estimates used in the low modes apart from the explicit constants have positive spare powers, or were the exact bounds for a fixed small number of modes applied to the explicit base coefficients. The modes $|j|\ge3$ can everywhere be estimated in sum by $O_*(e^3)$ by the diagonal spin convention. This proves the uniformity claim for \eqref{eq:iteration-14}.

\subsection{Reconstruction of an actual trial}

For fixed $e$ first smooth the finite-regularity inputs of the diagonal construction as follows. Use $W,d$ on the disk, the initial values of $M,p$, and the full positions $X$ as inputs. Initial $p$ can be kept in the form $\Lambda\widehat p+j_{\rm inc}$, smoothing only the regular factor. Use mollification after finite extensions of the relevant regularity, with compatibility at the gluing by using untwisted vector components or the screw-periodic convolution. Preserve rotation invariance of scalars by averaging or smoothing scalar functions of $a$. Position corrections use Cartesian disk variables for smoothness at the center. Approximate to a sufficiently high prescribed power in each prescribed finite derivative list by taking the scale sufficiently small. As the lists increase, every fixed derivative keeps its previous polynomial bound independently of the smoothing scale. Preserve the cutoffs exactly. Exact kinematics on slow time are recovered as follows.

\par\noindent\textit{1.}\enspace Transport the smoothed initial $M,p$ by $d$ according to continuity and \eqref{eq:coordinates-1} with the smoothed $W$ and fixed $\Lambda$. These equations have bounded slow transport derivatives at fixed label and a polynomial additional cost at every fixed ordinary derivative. In particular the forcing for $p$ is $\Lambda W_s/\delta$. The factor $\Lambda$ persists from the initial condition at the vacuum end. The exact transported data differ negligibly from the diagonal solution by the equations already proved, integration along $s$ characteristics and ordinary differentiated estimates. No radial flow occurs in these coordinates. The corrected $M$ is positive, angle independent and uniformly close to one.
\par\noindent\textit{2.}\enspace Let $\mathcal M(w,s,\sigma)$ be the actual volume determinant of the smoothed position in Cartesian label and $z$ coordinates, and adjust the \emph{position only} along each label radius by $w\mapsto \lambda(w,s,\sigma)w$ to impose
\begin{equation}\label{eq:iteration-15}
\lambda^2\int_0^1\mathcal M(t\lambda w,s,\sigma)t\,dt
                 =\int_0^1 M(t^2|w|^2,s,\sigma)t\,dt .
\end{equation}
This is smooth at zero. The derivative of the left side in $\lambda$ is $\lambda\mathcal M(\lambda w,s,\sigma)$, so the root differs from one negligibly with every fixed derivative by \eqref{eq:angular-2} and implicit differentiation. The identity imposes the desired determinant by radial differentiation. To evaluate \eqref{eq:iteration-15} just outside the original disk one may use an extension of the smoothed chart to an inverse polynomial width, preserving a uniform positive volume bound. For example extend through finite order initially and mollify also on that collar, chosen sufficiently thin from the polynomial bounds on first and second derivatives. A width $e^J$ with $J$ fixed sufficiently large works since the second derivatives have a fixed polynomial cost, even at high stages, on taking the extension as described below. The extension does not touch the cutoffs in the exact scalar data. The correction to $X$ is negligible. The angular and axial rates and the assigned densities remain functions on the \emph{unchanged} labels.
\par\noindent\textit{3.}\enspace Use $b$ defined by these new rates on the corrected chart. All estimates \eqref{eq:angular-1}--\eqref{eq:angular-4} and the fixed jet errors persist modulo negligible quantities by bounded derivatives, the integral distance to the axis in \eqref{eq:jets-3}, and the polynomial bounds. In the exact curl identity at the axis use the Cartesian argument following \eqref{eq:angular-4}. Hence $b$ is volume preserving and has transported assigned current $\Omega$, and $b-U$ is negligible by \eqref{eq:jets-3}--\eqref{eq:jets-5}. In particular for $U$ itself the ordinary derivatives needed for interpolation have polynomial costs. For the compact source $\Omega$ with polynomial derivatives and polynomial support volume apply ordinary integration by parts in the Biot--Savart formula to its smooth zero extension, using the integrable $|x|^{-2}$ singularity. If the symbol $X$ is still used for both charts on the two sides of a negligible replacement, the $U$ and the tests are always those of the corrected data.
\par\noindent\textit{4.}\enspace The material flow in the chart solves $s_\sigma=d$, $\theta_\sigma=W/\eta$ at fixed radius. Its transition maps and inverses have polynomial bounds through every fixed derivative on all subintervals by the triangular equations with bounded $d_s$ and the fixed gluing. At the axis this is a smooth rotation by an angle depending on $a,s$. Thus the negligible errors still have that size in material variables. The hypothesis on the error in \eqref{eq:observation-4} holds to every fixed power in particular. A fixed inverse polynomial vacuum collar for the cutoffs $\chi_0,\psi,\chi$ is available in the actual motion. For \eqref{eq:laboratory-1} it is convenient to have $\chi_0=1$ on the entire nominal disk. To arrange this, prolong the motion a sufficiently small inverse polynomial distance beyond that disk by the extension procedure below and continue $p,\Lambda$ by zero. On that outer prolongation the residual is needed only to a prescribed finite power if the width is chosen accordingly, but one may instead designate a \emph{slightly smaller nominal disk} in the existing vacuum quarter-strip, of radius $1-\rho/8$. All estimates on the disk in the observation argument use this latter nominal edge, so the residual is known throughout a neighborhood of the cutoffs with exponents independent of accuracy. The boundaries where \eqref{eq:jets-3} was imposed were the original ones at $r=1$.
\par\noindent\textit{5.}\enspace For regularity on collars, a finite reflection extension with matching jets through the order of the construction and an exterior cutoff in a fixed-width parameter annulus suffices before smoothing. At each finite stage the constants depending on the order of this extension in the lower norms may be absorbed in subpower costs by decreasing the threshold. Retain the uniform approximation on the actual boundary by choosing the smoothing scale sufficiently small even relative to these constants. This supplies \eqref{eq:iteration-15}. If an extension to a working torus is needed beyond the original rim, use the same smooth chart locally on such a small width, keeping $d_s$ bounded there by first checking the boundary bound and then using the fixed polynomial derivative estimates. A continuation across farther empty radii is unnecessary when all the cutoffs are inside the original disk. In the vacuum the displacement principal operator acting on an initial label has zero current factor. Volume and pullback formulas on the region of use employ the corrected time-independent material determinant.
\par\noindent\textit{6.}\enspace The initial scaled support stays at bounded distance from $\gamma(0)/e$ by \eqref{eq:jets-2},\eqref{eq:center-7}. For the mass and the uniform weak current test after returning to physical units use the vector $p X_\theta+\Lambda e X_s$ in measure $da\,d\theta\,ds/(2\pi)$ exactly as in \S\ref{sec:coordinates}. Pair with $\phi(eX)$ for the current and take the vector norm for the mass. On the disk $e X_s=\ell T+O(e)$ through fixed slow orders, $|X_\theta|\le C r$ by the transverse Cartesian derivative bound, $\ell\to1$, and the contribution of $r|p|+|1-\Lambda|$ integrated in radius tends to zero by \eqref{eq:profiles-1}--\eqref{eq:profiles-3},\eqref{eq:means-2},\eqref{eq:iteration-1},\eqref{eq:iteration-8}. Indeed for $p$ in the vector density it suffices to bound $r|p|$. The contraction at the axis uses $2r(T_*)_a=(T_*)_r$ and $\delta (u_v)_r$ from \eqref{eq:iteration-1}. Integrating the absolute value of the vector density uses injectivity, and the uniform current limit follows by convergence of the centers from \eqref{eq:center-7}, the mean value bound on the smooth test and integration. No future mass condition was assumed in Theorem~\ref{thm:main}.

\subsection{Support and cutoffs}\label{sec:margins}

Let $X$ denote the reconstructed instantaneous chart and $Y=X\circ F_q$ its material version, where $F_q$ is the flow of step 4 and $\sigma=\eta q$. In particular $\mathcal R=Y_q-U\circ Y$ is negligible in all required fixed norms on the original disk, for $U=\mathrm{curl}(-\Delta)^{-1}\Omega$. After \eqref{eq:iteration-15} use the nominal radius $r_b=1-\rho/8$, $\rho=e^4$, and make all material cutoffs of \S\ref{sec:observation} inside the original radius one, with $\chi_0=1$ on a neighborhood of the nominal disk and inverse polynomial gaps. For example choose successively nested cutoff transitions on three separate closed subintervals in $(1-\rho/8,1)$ of lengths and mutual and endpoint distances fixed positive multiples of $\rho$. The exterior of the vorticity support includes the outer quarter of the strip.

\section{The principal dynamics of a displacement}\label{sec:linear}

The time interval has length $2T/\eta$ in the fast variable. A direct Gronwall estimate with an order-one coefficient would lose the smallness just obtained. We first bound the propagation of high spatial frequencies by a polynomial in $1/\epsilon$.

Here $c$ in the principal projected law is the density. In \eqref{eq:primitive-1} it is the vector, with the factor $1/M$. On the taper $d_1$ denotes $D_b$ of \eqref{eq:means-1}, not a second prescribed gradient. In selecting an interior region $\mathcal D_*$ use $\Lambda\ge e^{D_0}$, equivalently to within bounded factors use $2-d_1$ there. We use strict positive thresholds in the monotone part chosen strictly decreasing for $0<\Lambda<1$. The tilt and metric estimates for this family are those of \eqref{eq:iteration-14} and \S\ref{sec:coefficients}.

\subsection{Variation of the transported current}\label{sec:variation}

For a smooth orientation-preserving chart $X$ and a compactly supported divergence-free density $c$ independent of the perturbation, set $\Omega_X(X)=DX c/J_X$, $J_X=\det DX$, zero outside. Put $U_X=\mathrm{curl}(-\Delta)^{-1}\Omega_X$.

For a smooth variation $d=DX\,\xi$ set $d_e=d\circ X^{-1}$ on the tube. In distributions
\[
\delta\Omega=\mathrm{curl}(d_e\times\Omega_X),\qquad
 \delta U=\mathbb P(d_e\times\Omega_X).
\]
Vary the test pairing with $DX c$, integrate the $Dd\, c$ term by parts and use the antisymmetric part of the test derivative. Fourier projection gives the second identity including variation of the support boundary.

Equivalently, testing against $\phi$ the differentiated current is
$\int ((Dd)c)\cdot\phi(X)+(DXc)\cdot D\phi(X)d$. Integrate along $c$ and the two terms combine to $\int (d_e\times\Omega_X)\cdot\mathrm{curl}\,\phi$. Compact support removes the boundary. In material variables the pulled sampled residual $\mathcal R=X_q-U_X\circ X$ varies by
\begin{equation}\label{eq:variation-1}
(DX)^{-1}\delta\mathcal R=\dot\xi-(DX)^{-1}(\delta U)\circ X+
                  (DX)^{-1}(D\mathcal R)\xi .
\end{equation}
Here the prefactor is fixed in the variation. Indeed $D X_q$ in $\partial_q d$ cancels $((\nabla U_X)\circ X)DX$ up to $D\mathcal R$. The same first variation holds for the additional current supported in the initial tube in \S\ref{sec:quadratic} by linearity.

\subsection{Projection and composition with the flow}\label{sec:projection}

For smooth compactly supported fields $T$ use $D_T=T\cdot\nabla$.

\[
B_T=(\mathrm{div}\,T)I-DT,\quad C_T=(DT)^T .
\]
Here $DT$ is the ordinary Jacobian. For $w=\mathbb P f$, $D_T w+B_T w$ is divergence free and $(D_T+C_T)(f-w)$ is a gradient. Thus
\begin{equation}\label{eq:projection-1}
[D_T,\mathbb P]f=\mathbb P(B_T w+C_T(f-w))-B_T w .
\end{equation}
In the smooth case this follows by the two first-order identities, or differentiation of the volume-density and covector pullbacks under the flow of $T$. It holds distributionally for $L^2$ data with $D_T f\in L^2$ by approximation. For example convolution regularization commutes up to an error tending to zero in $L^2$ by writing the commutator with $T$ as a convolution with $\nabla\rho_h$ times $T(x)-T(w)$ plus the divergence term, uniformly bounded on $L^2$ by the Lipschitz estimate, and using density of smooth data. For piecewise $H^1$ input tangency kills the boundary distribution.

Let $A$ be the base chart of a transported compact solenoidal current $\Omega_A$. For a small compact displacement $\eta$ in space set $\psi=I+\eta$ and $W=U'\circ\psi$ with $U'$ the Biot--Savart velocity of the transported current under $\psi$.

\begin{equation}\label{eq:projection-2}
\mathrm{curl}\,W=\Omega_A+\mathcal B(D\eta)\nabla W,\qquad
 \mathrm{div}\,W=\mathcal C(D\eta)\nabla W .
\end{equation}
Indeed the curl of the pulled-back covector $(D\psi)^T W$ equals $\Omega_A$ by the transported current identity, with terms involving $D^2\psi$ canceling by symmetry. The divergence of the Piola field $(\det D\psi)(D\psi)^{-1}W$ vanishes, with the coefficient divergence zero. Both coefficient maps are polynomials without constant term. The formulas also hold weakly by change of variables or approximation, as $\psi_\#\Omega_A$ lies in $L^1\cap L^2$ and the decaying Biot--Savart velocity belongs to $H^1$.

When a current is added before pushforward, include it in $\Omega_A$.

\subsection{The interior ray equation}\label{sec:rays}

Use polar and longitudinal orthonormal components of the reference cylinder, radius $r=\sqrt a$, scaled coordinate $z=s/\epsilon$, and fast time $q$. Consider an embedding $\mathcal X$, rates $(0,rW,B)$ in this chart independent of $\theta$, and curl current as in \S\ref{sec:coordinates}. Here $B=S$. With $G=(D\mathcal X)^t D\mathcal X$ in these components, put
\[
c=(0,2rp_{\rm cur},2\Lambda),\quad
 h=(rW_r,B_r),\quad t=(rW_z,B_z).
\]
The interior displacement operator in chart variables has transport part $\partial_q+[W\partial_\theta+B\partial_z,\cdot]$. For the projected part the covector before projection is $u\times c$. Indeed, the Jacobian cancels in the triple product since $\Omega=D\mathcal X c/\det D\mathcal X$. Thus its frozen highest frequency law on a covector $\xi$ takes $u$ to the vector $d$ determined by
\[
\xi\cdot d=0,\qquad v\cdot Gd=v\cdot(u\times c)\quad(v\perp\xi).
\]
These are the algebraic div and curl equations (the subtracted pressure gradient is parallel to $\xi$). We study this law exactly as an ODE along interior rays. No assertion about the boundary operator or a remainder in a parametrix is implicit.

Along $\dot\theta=W$, $\dot z=B$, $\dot r=0$ the phase covector in the polar frame and the solenoidal amplitude satisfy
\begin{equation}\label{eq:rays-1}
\begin{gathered}
\xi=(p,n,k),\quad \dot n=0,\quad \dot k=-t\cdot(n,k),\quad
 \dot p=-h\cdot(n,k),\\
\dot u=(0,h u_r+t u_z)+d,\quad \xi\cdot u=0.
\end{gathered}
\end{equation}
Here the notation $(0,v)$ concatenates the radial component and a two-vector. These formulas follow by differentiating transport of a phase and expressing the Lie bracket in the polar frame. They preserve the constraint. We use precisely \eqref{eq:rays-1}. A general added matrix preserving the constraint could couple the second component of the allowed plane into the first even at size $O(\eta)$, which would not preserve \eqref{eq:rays-5}. The trajectories are on any subinterval of $[0,2T/\eta]$, $\eta=\epsilon^2H$, $H=\log(1/\epsilon)$.

Suppose on each ray, uniformly in all directions and positions, that
\begin{equation}\label{eq:rays-2}
\begin{aligned}
 G&=G_0+\epsilon r\,G_1(\theta)+O(\eta),\qquad
 G_0=I+o(1),\quad |\dot G_0|\le C\eta,\\
 &G_1(\theta)=G_c\cos\theta+G_s\sin\theta,\quad
 |G_c|+|G_s|\le C,\quad |\dot G_c|+|\dot G_s|\le C\epsilon,\\
 & W=1+o(1),\qquad |\dot W|\le C\epsilon,\quad |t|\le C\eta.
 \end{aligned}
\end{equation}

A dot on a coefficient of $G_1$ does not differentiate its sine and cosine. The estimates below concern \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2}, in which the first harmonic of the metric has size $O(e r)$ modulo $O(\eta)$, and the shear parameter $U$ means the fixed-on-each-ray $D$ or $D_b$ specified there. Our goal is polynomial growth in both time directions. Here $|c|\le C$, and $U\le\eta$ implies $|h|+\epsilon r\le C\eta$ by \eqref{eq:coefficients-1}. The $p$ in $\xi$ is the radial frequency, distinct from the current coefficient $p_{\rm cur}$.

\subsubsection{Elementary reduction}

If $(n,k)=0$, $u_r=0$ and $d=0$ since $c$ is tangent. The bound follows from that for $t$. For $U\le\eta$ use the energy $u^*G_0 u$. Indeed $\epsilon r\le C\eta$ and the exact projected term has $\mathrm{Re}\,u^*Gd=0$, $|d|\le C|u|$. All remaining terms in the derivative cost $C\eta|u|^2$. At the axis the polar statement can also be interpreted by a limit or in a rotating Cartesian frame.

In the other cases write
\[
\begin{gathered}
N=(n^2+k^2)^{1/2},\quad (\nu,\beta)=(n,k)/N,\\
F=h\cdot(\nu,\beta),\quad J_h=h\cdot(\beta,-\nu),\quad
 L=2(\Lambda\beta+r p_{\rm cur}\nu),\\
\rho=p/N,\quad a_*=(1+\rho^2)^{1/2},\quad \psi=\arctan\rho.
\end{gathered}
\]

By \eqref{eq:rays-2} $N$ is comparable to its initial value, $\dot\rho=-F-\rho\dot N/N$, $|\dot N/N|+|\dot\nu|+|\dot\beta|\le C\eta$. In the applications $|\dot F|+|\dot J_h|+|\dot L|\le C\eta$. The basis vectors of $\xi^\perp$ are

\[
e_1=(\cos\psi,-\sin\psi\,(\nu,\beta)),\qquad e_2=(0,\beta,-\nu).
\]
The derivative of the basis in its own plane has size $O(\eta)$, since the $\dot\psi$ term is normal. Let $v$ be the two amplitude components and $P$ the inverse of the restriction of $G$ in this basis. With $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ the equation becomes
\begin{equation}\label{eq:rays-3}
\dot v=\begin{pmatrix}-F\sin\psi&0\\ J_h&0\end{pmatrix}v\cos\psi
        + L P J v\cos\psi+O(\eta)v .
\end{equation}
In fact $c\cdot(e_1\times e_2)=L\cos\psi$. The upper left coefficient including $\cos\psi$ equals $\dot a_*/a_*+O(\eta)$.

Write $P=P_0+\epsilon r P_1(\theta)+O(\eta)$, with $P_0$ the inverse of the restriction of $G_0$ and $P_1$ still a first harmonic by the inverse matrix expansion. All depend smoothly on $\psi\in[-\pi/2,\pi/2]$ with uniform derivatives. At fixed $\psi$ the dot derivatives of $P_0$ are $O(\eta)$ and those of the coefficients of $P_1$ are $O(\epsilon)$, also after two $\psi$ derivatives. Separate the scalar expansion by putting $z_*=a_*^{-1/2}v$. Then
\begin{equation}\label{eq:rays-4}
\begin{gathered}
\dot z_*=\cos\psi\,[J S+\epsilon r L P_1(\theta)J]z_*+O(\eta)z_*,
 \\
S=L\begin{pmatrix}(P_0)_{22}&-(P_0)_{12}\\-(P_0)_{12}&(P_0)_{11}\end{pmatrix}
   +\begin{pmatrix}-J_h&-F\sin\psi/2\\-F\sin\psi/2&0\end{pmatrix}.
\end{gathered}
\end{equation}
On the whole interval $a_*(q)/a_*(q')\le C(1+1/\eta)$ for any two times by the equation for $\rho$ and comparison of $N$. This scalar factor costs at most a polynomial.

There is an exact first row because $v_1=a_* u_r$ with no shear term on $u_r$. In fact $u_r$ is $\cos\psi$ times the first component on the plane, and the same holds for the projected vector $d$. Differentiating $a_* u_r$ in \eqref{eq:rays-1} gives
\begin{equation}\label{eq:rays-5}
\dot v_1=(\dot a_*/a_*)v_1+L\cos\psi\,(P J v)_1.
\end{equation}
On intervals where $|F|\ge c U$ of fixed sign the identity

\[
(\operatorname{arsinh}\rho)'=-F\cos\psi+O(\eta)
\]

gives $\int U\cos\psi\,dq\le C H$. Indeed the endpoint change of $\operatorname{arsinh}\rho$ is $O(H)$ by the two-sided ratio bound for $a_*$ if the signs agree. If the signs differ, use the same ratio bound from a zero. Also $\int|\dot\psi|\,dq\le C H$ by $\dot\psi=-F\cos^2\psi+O(\eta)$.

On intervals where $|F|$ is sufficiently small, suppose $S$ is uniformly definite up to sign and $2\cos\psi\sqrt{\det S}$ is separated from one. We give a quantitative energy estimate, also specifying its dependence on the gap for use after rescaling.

\begin{equation}\label{eq:rays-6}
\int F^2\cos^2\psi\,dq\le C,\quad
 \int |F\dot\psi|\,dq\le C,\quad \epsilon\int|\dot\psi|\,dq\le C .
\end{equation}
For the first integrate $-F\dot\psi$ by parts, using bounded $\psi$, $\int|\dot F|\le C$ and the $O(\eta)$ error in $\dot\psi$. The second follows from the same identity in absolute value for $F\dot\psi$. For the third use Cauchy--Schwarz and $\epsilon/\sqrt\eta\le1$.

To remove the harmonic, put $M=\cos\psi J S$, $N_1(\theta)=r L\cos\psi P_1(\theta)J$. Solve $W\partial_\theta X-[M,X]=N_1$ on the two harmonics by inverting $\pm iW-\mathrm{ad}_M$. Their inverses are bounded with smooth coefficient dependence on the compact range for small $\epsilon$ since the eigenvalues of $\mathrm{ad}_M$ are $0,\pm 2i\cos\psi\sqrt{\det S}$. Substitute $z_*=(I+\epsilon X(\theta))w$. The new equation is
\[
\dot w=Mw+Ew,\qquad |E|\le C(\eta+\epsilon|\dot\psi|),
\]
by the coefficient derivative bounds and \eqref{eq:rays-2}. Thus $\int|E|\le C$. This uses no smallness of the total number of angular periods.

The instantaneous form $D=\operatorname{sign}(S_{11})S/\sqrt{\det S}$ is positive with determinant one. Choose a symmetric $R$ smoothly and uniformly so that
\[
R J S+(J S)^t R=\partial_\psi D.
\]
Indeed conjugate the equation by $D^{-1/2}$ on both sides. The operator in the new unknown $D^{-1/2} R D^{-1/2}$ is commutation with $\operatorname{sign}(S_{11})\sqrt{\det S}\,J$, since $D^{1/2} J D^{1/2}=J$. This is invertible on trace-free symmetric matrices, and the right side has zero trace by differentiating the determinant. At fixed $\psi$, the coefficients of $D,R$ have derivatives $O(\eta)$ along the ray.

Use the form $D+F\cos\psi R$, still uniformly positive for sufficiently small $|F|$. The derivative of $D$ gives $-F\cos^2\psi\,\partial_\psi D+O(\eta)$, canceled by pairing $M$ against the correction. The derivative of the correction costs at most $C(\eta+|F\dot\psi|)$, integrable by \eqref{eq:rays-6}. The error $E$ is integrable as well. Gronwall in both directions gives a fixed bound for $w$, proving the claim after undoing the scalar and harmonic transformations and joining the intervals.

\subsection{Energy estimates through the taper}\label{sec:taper}

These computations give the limiting frozen coefficients used in \eqref{eq:coefficients-2}. Suppress $o(1)$ perturbations in the calculation with $\Omega=1$, $0<d\le2$, $\zeta=2-d$, $B=B_1(d)$ of \S\ref{sec:means} and $h=\Omega(-d,B)$, $c=\Omega(0,-B,\zeta)$. First freeze the tangent frequencies, setting $t=0$. Then

\begin{equation}\label{eq:taper-1}
F=\Omega(-d\nu+B\beta),\quad J_h=\Omega(-d\beta-B\nu),\qquad
 L=\Omega(\zeta\beta-B\nu),\quad L-J_h=2\Omega\beta .
\end{equation}
In particular $F,J_h,L$ are constant in $q$. Equations \eqref{eq:rays-3} and \eqref{eq:rays-4} before the expansion of $P$ are exact with zero errors. $a_*=\sqrt{1+\rho^2}$, $\rho=\rho(0)-F q$, $\psi=\arctan\rho$. Thus $\int|\dot\psi|\le\pi$ and the scalar growth from removing the trace is polynomial. The principal projection is still the inverse restricted metric times the scalar skew matrix $L\cos\psi J$. We check even the directions where the radial drift vanishes.

First suppose $\zeta\ge.03$. At zero drift, the squared frequency in the flat metric and at $\rho=0$ is $L(L-J_h)$, or in units of $\Omega^2$,
\begin{equation}\label{eq:taper-2}
K_0=\frac{2d(d(2-d)-B^2)}{d^2+B^2}.
\end{equation}
It is bounded above by $.13$ and below by $.001$ for small $\epsilon$. Indeed omitting the last radial factor, when $\theta_0=1$ this equals $2(2-d)/41$ exactly. In the transition it is between this value and $2(2-d)\le.12$ by monotonicity in $B^2$.  At zero drift $|\beta|=d/\sqrt{d^2+B^2}$ is bounded below. By compactness in $(d,B/d,\nu,\beta)$ there is a fixed $c_0>0$ so small that for $|F|\le c_0 d$ the product $L(L-J_h)/\Omega^2$ stays between $.0005$ and $.14$. The same holds with a slightly wider range after subtracting $(F\sin\psi/(2\Omega))^2$. This proves uniform definite sign of the matrix $S$ of \eqref{eq:rays-4}, positive or negative, and $2\cos\psi\sqrt{\det S}<.85\Omega$ for small $\epsilon$ by \eqref{eq:rays-2}. Apply the first-harmonic transformation of \S\ref{sec:rays} and the instantaneous positive form $\pm S$. Its derivative costs $O(|\dot\psi|+\eta)$, integrable here directly by monotonicity. The result is a bounded evolution after the scalar transformation.

For $|F|\ge c_0 d$ use \eqref{eq:rays-3} and measure in the restricted $G_0=P_0^{-1}$. The term $L P_0 J$ is skew in this form. The remaining leading terms cost $O((d+\epsilon r)\cos\psi+\eta)$ and the form derivative $O(|\dot\psi|+\eta)$. The integral of $|F|\cos\psi$ is $O(H)$ by the $\operatorname{arsinh}$ identity of \S\ref{sec:rays}. For this drift estimate we use $\epsilon r\le C d$, as in the application with $d_*$ below. Thus $(d+\epsilon r)\cos\psi\le C|F|\cos\psi$, and growth is polynomial. This argument for drift does not require smallness of $|h|$.

Finally suppose $\zeta\le.03$, so $B=0$. Put $w=\max(\sqrt{\zeta},\eta)$ and rescale the two components in \eqref{eq:rays-3} to $(v_1,w v_2)$. Now $L=\Omega\zeta\beta$. All off-diagonal entries of the rescaled generator before the $\cos\psi$ factor are $O(w)$, and the diagonal entries are $O(w+|F|)$. The expansion of the projected term in $P$ has a first harmonic of size $O(\epsilon w)$ and error $O(\eta w)$ because $|L|/w\le Cw$. When $w=\eta$ or $|F|\ge c_1 w$ for a small fixed $c_1>0$, integrate these bounds directly using the same $\operatorname{arsinh}$ identity. Otherwise $w=\sqrt\zeta$ and $|\nu|\le C c_1 w$, $|\beta|$ is close to one. After removing the scalar trace the new Hamiltonian matrix in \eqref{eq:rays-4} uses
\[
S_w=\begin{pmatrix}w S_{11}& S_{12}\\S_{12}& S_{22}/w\end{pmatrix}.
\]
For the identity metric the diagonal entries are $2w\Omega\beta,w\Omega\beta$ while $S_{12}=-F\sin\psi/2$. Consequently $S_w/w$ has uniform definite sign and $2\cos\psi\sqrt{\det S_w}\le .6\Omega$ for small $c_1,\epsilon$, since $\zeta\le.03$ and the metric errors in $S_w/w$ are $o(1)$. Its time derivative after division by $w$ costs $O(\eta+|\dot\psi|)$, by the factor $L=\Omega w^2\beta$ on every metric term. The first-harmonic transformation and energy estimate therefore apply as before, now in the scaled components. Undoing the scaling costs at most $\eta^{-1}$. This proves the asserted uniform polynomial bound all the way to the exterior collar, including $\zeta=0$.

Here is the application with variable coefficients away from the vacuum edge. Use the actual density $\tilde c=(0,2rp,2\Lambda)$ and \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2} of \S\ref{sec:coefficients}. In the notation below $d_1=D_b$, with $2-d_1\ge.028$ on the main transition under consideration. The ratio for $B_1(D_b)$ at small $D_b$ is interpreted in absolute value.

Here are details that give uniform bounds in all regions. On $d_0\le\eta$ use the small-radius argument in \S\ref{sec:rays}. On the remaining inner region before the strip, let $d_*=d_0$ just for this argument. On the blending part use $d_*=\mu$, and on the main transition with $2-d_1\ge.028$ use $d_*=d_1$. On each ray $d_*$ is constant. One has $|h|\le C d_*$, $\epsilon r\le C d_*$, $|t|\le C\eta$, and
\[
|\dot h|+|\dot{\tilde c}|\le C\eta,\quad
 |\dot h|\le C\eta d_*,\quad |\dot F|\le C\eta d_* .
\]
The bounds are from \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2} and \eqref{eq:coordinates-1}, since on the blending strip $d_0/\mu\to1$. Here $F=h\cdot(\nu,\beta)$, with $(\nu,\beta)$ defined in \S\ref{sec:rays} from the tangential covector, and $\dot\nu,\dot\beta=O(\eta)$. Therefore $F/d_*$ has uniformly bounded total variation. For a sufficiently small fixed $\gamma_*>0$, use intervals switched at $\gamma_*$ and $2\gamma_*$ in $|F|/d_*$ by bounded variation. There are a bounded number of such intervals. On the drift ones the preceding proof using the $P_0^{-1}$ metric applies directly. $\int |F|\cos\psi\le CH$ with fixed sign, $\int|\dot\psi|\le CH$ and the sizes of all shear and harmonic terms are $O(d_*)$ before the $\cos\psi$ factor.

On the intervals with $|F|/d_*\le2\gamma_*$, $S$ in \eqref{eq:rays-4} has uniform definite sign with doubled frequency separated from the first harmonic. For the inner and blending regions $h_1/d_*\to-1$, $h_2/d_*$ is negative with magnitude between $5.6$ and $6.5$ for small $\epsilon$, and $\tilde c\to(0,0,2)$, using \eqref{eq:coefficients-1} and the limiting ratio $\sqrt{40}$ for $B_1(d)/d$ in magnitude. Thus when $F/d_*=0$ one has $.14\le|\beta|\le.19$ in the limit, and the limiting $S=2\beta I$. A sufficiently small fixed $\gamma_*$ preserves the required gap. On the main transition $\tilde c=(0,-B_1(d_1),2-d_1)+o(1)$, and $h=(-d_1,B_1(d_1))+o(d_1)$ by \eqref{eq:coefficients-2} on this main transition. The compact bounds \eqref{eq:taper-2} therefore give the assertion, since $W=1+o(1)$ and the small $F$ term in $S$ does not close the gap. Use \eqref{eq:rays-6} in \S\ref{sec:rays}, which needs only the stated variation bounds. The derivative of $P_1$ at fixed $\psi$ is small as before. The harmonic removal and determinant-normalized energy argument in that section prove the polynomial bound in these intervals without assuming monotonicity of $\rho$ there (here $\rho=p_{\rm radial}/N$ in the ray notation).

\subsection{Propagation for the constructed family}\label{sec:coefficients}

We check the hypotheses of \eqref{eq:observation-1}--\eqref{eq:observation-3} and the residual equation \eqref{eq:observation-4} on the family of \eqref{eq:iteration-15}. The comparison velocity is denoted by $b$, the scalar drift by $d$, and the vorticity vector in chart coordinates by $(0,2rp/M,2\Lambda/M)$. In formulas in which the right side is a cross product in reference volume use the density $(0,2rp,2\Lambda)$, without the division by $M$. This distinction changes some bounded factors $1+o(1)$ in the principal estimates in the untapered calculation and we use the density in \eqref{eq:rays-5}. We work on the disk of radius $r_b=1-\rho/8$ where a fixed inverse polynomial margin remains in $\chi_0=1$, and have the principal estimate on the entire larger working disk. Estimates below with nominal outer radius 1 use $r/r_b$ if needed, or integrate to $r_b$. Both the Jacobian and changes in length due to this convention have relative size $1+O(\rho)$ for the label rescaling. The cutoff shifts and support distances are those in \eqref{eq:iteration-15}. An $O_*$-estimate allows arbitrarily small power losses, while little-oh statements include the indicated fixed slow derivatives at fixed label. All the power and little-oh bounds below concern a single diagonal family. For the base pressure norm choose its diagonal thresholds so that every fixed weighted norm used is eventually at most $H^{-1/5}$, by \eqref{eq:profiles-2}. Retain $K_*=C_*\log(2+H)$, as in \S\ref{sec:crossings}.

\subsubsection{Coefficients of the principal problem}

Outside the strip of \eqref{eq:means-1}, recall from \eqref{eq:profiles-1} that $Y=(1-a)/\delta$, $G=(1+Y)^{-4}$, $D=d_0=K_*\epsilon a/\sqrt{a+\epsilon^2}+\mu a G(Y)$ and $j_0=3(K_*\epsilon+\mu a G(Y))$. Then
\begin{equation}\label{eq:coefficients-1}
\begin{array}{ll}
 D\le\eta:& |h|+e r=O(\eta),\\
 D\ge c\eta:& (h_1,h_2,2rp)=D(-1,-6,6)+o(D),
                 \qquad t_1=o(\eta D),\\
 \text{all}:& |t|=o(\eta),\quad W=1+o(1),\quad
       M=1+o(1),\quad (R_r,R/r,\ell)=(1,1,1)+o(1).
\end{array}
\end{equation}
Here $h=(rW_r,S_r)$, $t=(e r W_s,e S_s)$ and the constant $c>0$ is arbitrary and fixed. Slow derivatives of constant leading terms of course vanish. On the strip the all-region row still holds. With $D_b,\chi$ of \eqref{eq:means-1}, there
\begin{equation}\label{eq:coefficients-2}
\begin{aligned}
 h_1&=-(1+o(1))D_b,\quad t_1=o(\eta\mu),\\
 h_2&=-6(1-\chi)\mu+\chi B_1(D_b)+o(\mu)+o(1)|B_1(D_b)|,\\
 2rp&=-h_2+o(\mu)+o(1)|B_1(D_b)|,\\
 2\Lambda\le .029:\qquad
 2rp&=o(\mu)\Lambda,\qquad
                     h_2=o(\mu)\Lambda+O_*(e^3).
\end{aligned}
\end{equation}

Indeed $r N_r=O_*(e^2)$ from \eqref{eq:iteration-8}, with $O(e^2 r^2)+O_*(e^3)$ in the inner disk. We have the \emph{sharp} $rN_r=O(e^2)$ on the outer half too. Use \eqref{eq:iteration-14} in the proof of \eqref{eq:iteration-8}. The additional differentiated denominator terms there are $O(e^2)$ since $(w_0)_r=O(e^2)$ by the determinant equation \eqref{eq:iteration-10} with first derivatives at most $C e$ on the corrections. This follows directly from the $O(e)$ change of its linear coefficients and the quadratic bound. In the spin term paired against the leading angular column, the remainder in the ratio after one radial derivative costs $O(e)$, by the first derivative bounds on the corrections including slow derivatives and the perpendicular radial cancellation. In the $L$ term use $O(e^3)+O(e)|Z_r|_*$ as in \eqref{eq:iteration-9}, allowing $O_*(e^3)$ for the first term. Also $|(T_*)_r|\le C\eta$ from \eqref{eq:iteration-9}, \eqref{eq:iteration-11} and the proof of \eqref{eq:iteration-8}, since the $O_*(e^2)$ coefficient on $S_r$ there is $O(e^2)$. In detail, its terms are $O(e)|\langle P\rangle|$, $\ell|\langle L\rangle|$, and products $L\cdot L$, with $|\langle P\rangle|\le C e$ and $|\langle L\rangle|\le C e^2$. Other terms with a single field derivative cost $O_*(e^3)+O(e)|Z_r|_*$, including in $\beta_r$ times the undifferentiated angular product. This verifies the two sharp derivative bounds.

On the inner disk $M-M_b$ has its constant part cancelled in $(m/a)_r$ and $r\partial_r((m-m_b)/a)=O_*(e^2(e+r))$. On the outer half $r\partial_r((m-m_b)/a)=O_*(e q_0)$, hence $o(D)$ off the strip. For $r\ge1/2$ this last comparison follows from $D\gtrsim K_* e+\mu G$ and $q_0=e+G$. Formula \eqref{eq:profiles-2} for the base $m_b$ and \eqref{eq:means-2} now give the angular gradient in \eqref{eq:coefficients-1}, since the term with $(\Pi_b)_{YY}$ costs $o(\mu)G^2$ and $e S_r$ is harmless. Here and below $\Pi_b$ in the pressure convention \eqref{eq:means-3} incorporates the length. For the axial row use $S_r=-(2r/\ell^2)(j_0+e\omega-\delta v_a)$ off the strip with \eqref{eq:iteration-1}, and use \eqref{eq:angular-4} for $p$. For $D\ge c\eta$ one has $r/e\to\infty$ uniformly, $r j_0/(3D)\to1$, and $e r=o(D)$ since $K_*\to\infty$. For $D\le\eta$ one has $r\le C e H/K_*$ and $K_* e r=O(\eta)$. This proves the first shear bounds.

For $W_s$ use
\[
W_s=\delta^2\Pi_{as}-e\omega S_s+
                   (\ell(F-a)/m)_s
\]
since $\omega$ is independent of $s$. On inner disks $(v-v_{\rm const})_s=O_*(e^2)$ and $v_a=O_*(e)$, by \eqref{eq:iteration-1} including axis regularity, and $D_{*,a}=O_*(1)$. Also $(T_*)_a=O_*(e^2)$ even at the origin by \eqref{eq:iteration-8} and rescaled evenness. Differentiating momentum \eqref{eq:means-3} in $a$ now gives $W_s=O_*(e^3)$. On the outer half $v,v_Y=o(\mu)G^2+O_*(e)$, with $v_Y$ denoting $-\delta v_a$, and $D_{*,Y}=O(K_* e+\mu G)$. The $T_*$ and $J_b$ terms from $(f_*)_a\delta^2$ cost $O_*(e^3)$ by \eqref{eq:iteration-8} and \eqref{eq:means-2}, and $F-a=O(\rho)$. Thus
\[
W_s=O_*(e^3)+o(\delta\mu)G^2.
\]
This gives the required $t_1$ bounds. For $t_2$ just use $d_s=o(1)$, by \eqref{eq:profiles-2},\eqref{eq:means-2},\eqref{eq:iteration-1}.

On the strip $M=1+\mu/2+o(\mu)$, $m/a=1+o(\mu)$ by the same estimates. Thus $r\Omega_r=2\ell a\Lambda/m-2aM\Omega/m=-(1+o(1))D_b$. The current initially has the displayed values up to $o(\mu)$ errors by \eqref{eq:means-1}--\eqref{eq:means-2}. In the last region where $B_1=0$ its initial error is $o(\mu)\Lambda$. Transport by \eqref{eq:coordinates-1} preserves these bounds since $d_s=o(\mu)$, $W_s=o(\mu\delta)$ on the strip and the displayed main data are independent of $s,\sigma$. Use \eqref{eq:angular-4} for $h_2$. In the last region \eqref{eq:iteration-9},\eqref{eq:iteration-11} give
\[
|S_r|_*\le o(\mu)\Lambda+O_*(e^3)+O_*(e^2)|S_r|_{**}.
\]
The larger subscript may use a finite additional number of slow derivatives, uniformly bounded a priori from \eqref{eq:means-2},\eqref{eq:iteration-1},\eqref{eq:iteration-2}. Substituting once more therefore suffices. Smoothing and reconstruction preserve these estimates, including the factor $\Lambda$ on $p$, by the initial choice in \eqref{eq:iteration-15} and transport. This proves \eqref{eq:coefficients-2}.

\paragraph{Principal estimate up to the vacuum}

The metric \eqref{eq:rays-2} follows directly from \eqref{eq:angular-1},\eqref{eq:iteration-14}. The relative matrix of $DX$ in rotating components has diagonal $(R_r,R/r,\ell)$ plus the axisymmetric twist $e\omega R$ in the angular component of its last column. It has first harmonics of order $O(e r)$ from the gauge and axial curvature, and an additional first harmonic of size $O(e Q_d)$ confined to the radial column up to $O(\eta)$. On inner disks $e Q_d=O(\eta)$. In the axial column the size $e|R_s|=O(\eta)$ follows from \eqref{eq:profiles-2},\eqref{eq:iteration-1}. These assertions include slow derivatives, and the same bounds hold for the induced metric and inverse, with first-harmonic contributions in one radial row or column for the extra term. Use \eqref{eq:iteration-14} also for the uniform $O(\eta)$ error at small $r$. The entries in rotating components, their inverses and resulting normalized forms admit the spin bounds of \S\ref{sec:iteration}. In particular a shift by $j$ costs $O_*(e^{|j|})$ through each prescribed finite cutoff and higher tails have the corresponding power bound.

Apply \eqref{eq:rays-1}--\eqref{eq:rays-4}, \eqref{eq:rays-5}, \eqref{eq:rays-6} and \eqref{eq:taper-1}--\eqref{eq:taper-2} with the density as above. The non-edge regions of \S\ref{sec:taper} apply by \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2}, with $2\Lambda\ge .029$ on the main transition in this case. Since $2-D_b=2\Lambda/M_{\rm ref}$ we may decrease the positive lower endpoint in \eqref{eq:taper-2} slightly. For instance on $2\Lambda\ge .029$ we eventually have $2-D_b\ge .028$, which gives $2(2-D_b)/41>.0013$ in the transition bound. The comparisons of $h$ and density to the limiting values have precisely the required little-oh sizes, including slow variations. On the part with $\chi$ varying the limiting gradient ratio lies between $6$ and $\sqrt{40}$. Use the drift and low-drift switches there and on \eqref{eq:coefficients-1} as in \S\ref{sec:taper}. As in \eqref{eq:rays-5} no unscaled upper-right error from moving frames is present.

On the remaining edge put $w=\max(\sqrt{2\Lambda},\eta)$. Here $L=2\Lambda(\beta+o(1)\nu)$, $h_1=-(1+o(1))D_b$ and $|h_2|\le Cw^{7/5}$ with the same slow derivative bound. The term $O_*(e^3)$ in \eqref{eq:coefficients-2} is $O(w^{7/5})$ since $w\ge\eta=e^2H$. Rescale to $(v_1,w v_2)$ as in \S\ref{sec:taper}. By \eqref{eq:rays-5} the first off-diagonal entry is $L\cos\psi\,P_{11}/w=O(w\cos\psi)$. There is no error of order $\eta/w$. By \eqref{eq:rays-3} the second row has entries $O(w\cos\psi)+O(w\eta)$ and $O(w^2\cos\psi)+O(\eta)$, since $L=O(w^2)$. Integrals of the diagonal $F\sin\psi\cos\psi$ can be removed by the scalar trace rule for the Hamiltonian part, or bounded using the following cases. Since $\nu$ has fixed sign and its magnitude varies by at most a constant ratio (or vanishes identically), either $|\nu|$ dominates the possible $|h_2|$ by a sufficiently large factor throughout the interval, or $|\nu|+|F|+\mathrm{TV}(F)\le Cw^{7/5}$. In the first case $F$ has fixed sign with bounded ratio, so the edge estimate of \S\ref{sec:taper} applies. If $\min |F|$ is at least a small fixed multiple of $w$, use absolute integration as there. Otherwise the bounded ratio gives uniformly small $|F|/w$ for this choice of multiple. For $w>\eta$ use the definite scaled form there with $\int|\dot\psi|\le CH$ by signed drift, sufficient for polynomial growth. For $w=\eta$ absolute integration still suffices. If $w$ stays bounded below and is not small enough for the second alternative to imply $|F|\ll w$, use instead $h_2=o(1)$ uniformly there, with $\mathrm{TV}(h_2)=o(1)$, splitting at a sufficiently small fixed threshold in $|\nu|$. This gives either the signed-drift argument or the low-drift argument below with bounded $w^{-1}$.

For the second case and $w$ small, if $w=\eta$, integrate absolutely over $O(1/\eta)$ time. Otherwise $|F|\ll w$. In the scaled \eqref{eq:rays-4} the matrix $S_w/w$ is uniformly definite up to sign and has a uniform doubled-frequency gap by \S\ref{sec:taper}, since $|\nu|$ is small and the changes relative to that calculation are $o(1)$ in the metric and in the density ratio, and $O(|F|/w)$ in the mixed entry. It and its $\psi$ derivatives have bounded variation in slow parameters at fixed $\psi$ with derivative $O(\eta)$ in $q$. The harmonic elimination costs $O(\eta+e|\dot\psi|)$ integrated as in \eqref{eq:rays-6}, with bounded inverses. Use $D$ and $R$ of the normalized symmetrizer calculation following \eqref{eq:rays-6}, with $S_w$ in place of $S$. Then $R=O(1/w)$, $\partial_\psi R=O(1/w)$ and the fixed-$\psi$ derivative is $O(\eta/w)$, by that same two-dimensional inverse. As $F/w$ is small the corrected form remains positive. The added derivative errors integrate to a constant because
\[
\int |F\dot\psi|\le C(\|F\|_\infty+\mathrm{TV}(F))
\]
by \eqref{eq:rays-6} with its actual right side, and $\mathrm{TV}(F)+\|F\|_\infty=O(w^{7/5})$. This proves the principal propagator bound through the edge in both time directions. Polynomial control after reverting scalar, frame and chart changes follows as before. Thus \S\ref{sec:frequencies} applies with uniform exponents at all the fixed orders under consideration. In particular \eqref{eq:frequencies-2}--\eqref{eq:frequencies-3} hold.

\subsection{The estimate at high spatial frequencies}\label{sec:frequencies}

For the comparison of \eqref{eq:iteration-15} let $Y=X\circ F_q$, where $F_q$ carries initial labels to chart labels by $s_\sigma=d,\theta_\sigma=W/\eta$ at fixed $r$. Set $I=[0,2T/\eta]$.

The order of the ordinary chart arguments in this section is transverse first. Untwist the reference cylinder by a linear-in-$z$ rotation compatible with the gluing, and rescale the period from $L/\epsilon$ to $2\pi$ in the parameter. This is a fixed time-independent change on the reference. We use coordinates $\ell$ on the resulting product, with the transverse disk embedded well inside a larger period cell. Below all Sobolev and Fourier norms are on this fixed flat three-torus, with a fixed linear transverse rescaling if needed. The map $Y$ is used only on a chart containing the support, and $c_0$ denotes the current density in these reference coordinates. Thus in the original cylindrical coordinates at time zero it is $(0,2rp,2\Lambda)$ from \S\ref{sec:coordinates} and in the reparametrized torus it includes the inverse Piola change. Write $J_Y=\det DY$. Every fixed number of derivatives of $Y,DY^{-1}$ (meaning inverse matrices), $c_0$ and $1/J_Y$ has a bound by a polynomial in $1/\epsilon$ on a fixed slightly enlarged disk. This follows from \eqref{eq:iteration-15}. In particular $F_q$ and its inverse have such bounds even though $q=O(1/\eta)$. The smooth radial coefficients are interpreted in Cartesian coordinates at zero. The untwisting adds an angular speed proportional to $\epsilon S$ in the untwisted coordinates, with the same bounds.

For a torus vector field $u$ define
\[
A(q)u=\chi (DY)^{-1}
     [\mathbb P f]\circ Y.
\]
To spell out the cross product without any convention, the definition of the input is exactly
\begin{equation}\label{eq:frequencies-1}
f(Y(\ell))=(DY\,u)\times(DY\,c_0/J_Y)=(DY)^{-t}(u\times c_0),
 \qquad f=0\text{ off the chart}.
\end{equation}
In particular a vector cross product is \emph{not} pushed forward as a vector here. In these formulas $\chi$ is a smooth output cutoff equal to one on the disk, supported in the slightly enlarged chart. Extend by zero to the rest of the torus. Use the nominal disk of \eqref{eq:iteration-15} with cutoffs in the vacuum. The operator $\mathbb P$ is the actual Leray projector on all of $\mathbb R^3$. On the tube, $\partial_q-A$ is the pullback by $Y$ of the Eulerian displacement derivative from \S\ref{sec:variation}. This follows from differentiating $Y$ along trajectories. The time derivative of $DY$ cancels the stretching in the bracket, and \eqref{eq:frequencies-1} is the exact variation of the current velocity. There is no influence of output values in the cutoff region on the interior equation. We do not yet include the residual term of the sampled derivative in \eqref{eq:variation-1} of \S\ref{sec:variation}.

Use $\mathcal D=\partial_q-A$ or the formal space-time adjoint $\mathcal D^*=-\partial_q-A^*$. We will prove, for either of these, denoting it by $D_*$, that for every fixed real Sobolev index $s$ and positive integer $j$
\begin{equation}\label{eq:frequencies-2}
\|1_{|n|>N}u\|_{L^2_I H^s}
 \le P_{s,j}(1/\epsilon)
       \left(\|D_*u\|_{L^2_I H^s}+ N^{-j}\|u\|_{L^2_I H^s}\right),
 \qquad N\ge1,
\end{equation}
for smooth $u$ with zero initial trace for the forward operator or zero terminal trace for the adjoint. Here and below $n$ is the \emph{entire} spatial Fourier multi-index, not the single angular wavenumber of \S\ref{sec:rays}. $P_{s,j}$ stands for some polynomial and may change between bounds. We make no uniform claim in $s,j$. In particular a unit norm adjoint obstruction with residual smaller than every power cannot have substantial mass at arbitrarily large polynomial spatial frequencies relative to the fixed losses in \eqref{eq:frequencies-2}.

\subsubsection{Symbol and matrix bounds}

The principal action $A_0(q,\ell,\xi)$ at a real nonzero covector $\xi$ is the map to $v$ with $\xi\cdot v=0$ and
\[
h\cdot(DY)^t DY\, v=h\cdot(u\times c_0)\qquad(h\perp\xi).
\]
Define it to be zero outside the current support, and zero at frequency zero. All fixed derivatives in position and in unit directions have polynomial bounds by elementary inversion on the plane. This claim needs no choice of a global frame. Use the inverse of the full quadratic form restricted by orthogonal projections on both sides plus the complementary orthogonal projection on the normal line. The same symbol convention will be used for its ordinary transpose adjoint.

We give some details of elementary torus operator estimates. For a degree-zero symbol $a(\ell,n)$ as above write
$\operatorname{Op}(a)u=\sum_n e^{in\cdot\ell}a(\ell,n)\widehat u(n)$. A uniformly smooth value may be prescribed separately at zero. Its matrix at row $m$, column $n$ is bounded by $P_J(1/\epsilon)\langle m-n\rangle^{-J}$ for any fixed $J$ by integration by parts. Thus it is bounded on every fixed $H^s$ with polynomial cost by the weight inequality and the summable convolution kernel. Products in this convention differ from quantization of the product by maps $H^{-1}\to L^2$ with polynomial bounds. Indeed replacing the symbol at intermediate frequency $n+l$ by that at $n$ gains $C\langle l\rangle/\langle n\rangle$, including all needed position derivatives, by smoothness on the sphere when $2|l|<|n|$ and the crude bound otherwise. Sum the two rapidly decreasing shift kernels with this factor. The same proof with a single shift gives the corresponding adjoint error for changing to the matrix adjoint symbol. All these estimates persist for any fixed number of commutators with coordinate derivatives, which multiply each matrix entry by the corresponding shift component.

For the true projector we claim $A-\operatorname{Op}(A_0):H^{-1}\to L^2$ with polynomial bound. Write $v_0=\operatorname{Op}(A_0)u$ and on the chart form the physical test velocity $V(Y)=DY\,v_0$, extending by zero, which is smooth across the cutoff. We have
\[
\|\operatorname{div}V\|_{H^{-1}(\mathbb R^3)}
 +\|\operatorname{curl}(V-f)\|_{H^{-1}(\mathbb R^3)}
 \le P(1/\epsilon)\|u\|_{H^{-1}} .
\]
In the divergence the derivative on the exponential gives exactly $i n\cdot v$ for the symbol output. In curl the corresponding term is the cross product of $(DY)^{-t}n$ with $DY v-(DY)^{-t}(\widehat u(n)\times c_0)$, zero by the defining equation of the symbol. All remaining terms differentiate coefficients only and are bounded on $H^{-1}$ by the shift argument. Transfer across the compact chart to physical $H^{-1}$ uses duality and the $H^1$ chain rule with cutoffs and polynomial coefficient bounds. The zero frequency needs no cancellation. Both errors are supported in a ball of polynomial radius. For such a distribution $g$ its $\dot H^{-1}$ norm is bounded by a polynomial times its $H^{-1}$ norm. In $|\xi|\le1$ pair with a cutoff plane wave and use local integrability of $|\xi|^{-2}$ in three dimensions. At higher frequencies the two weights are comparable. Thus whole-space div-curl reconstruction gives $\|V-\mathbb P f\|_2\le P(1/\epsilon)\|u\|_{H^{-1}}$, proving the claim by pullback. The same bound into $L^2$ holds after multiplying the output by a fixed smooth coefficient.

For passage to adjoints and arbitrary indices a half-order gain will suffice. All iterated commutators of $A$ with coordinate derivatives have polynomial $L^2$ bounds. Indeed represent the derivative on the physical region by $D_T$ where $T$ is the pushforward of the reference coordinate vector, cut off smoothly on a slightly larger chart and extended by zero. On the input and output supports it is exactly the desired derivative. The coefficients and all fixed derivatives have polynomial bounds. Commute using \eqref{eq:projection-1} of \S\ref{sec:projection} on whole-space smooth functions, which expresses the commutator using only bounded multipliers and $\mathbb P$. Iteration uses the product rule, the same identity and polynomial bounds on derivatives of the multipliers. Cutoffs are chosen with room on both sides for the whole finite computation, and derivatives of compactly supported coefficients do not enlarge their support. This proves the assertion. Consequently for the error $R=A-\operatorname{Op}(A_0)$,
\[
|R_{mn}|\le P_J(1/\epsilon)
      \min(\langle m-n\rangle^{-2J},\langle n\rangle^{-1}).
\]
Taking the geometric mean gives $P_J\langle m-n\rangle^{-J}\langle n\rangle^{-1/2}$. The same estimate holds with $\langle m\rangle^{-1/2}$ by spending one extra shift power. Thus both $R$ and $R^*$ map $H^{s-1/2}$ to $H^s$ with polynomial bounds, for each fixed $s$. In particular the exact generator and its adjoint have rapidly decreasing shift matrices with polynomial bounds, without the negative-frequency power on the full generator.

\subsubsection{From rays to the operator}

Let $S(q,\tau,\ell,\xi)$ solve the finite-dimensional equation $\partial_q S=A_0(q) S$ with $S(\tau,\tau)=I$. Its norm is polynomially bounded for all pairs of times. To see this on $\xi^\perp$, undo the fixed change of coordinates and push the reference amplitudes forward by $DF_q$ and covectors by $(DF_q)^{-t}$. The latter solve the covector equation of \eqref{eq:rays-1}, as follows by differentiating the inverse transpose in polar components. Differentiating $DF_q$ acting on the amplitude gives the shear matrix of \eqref{eq:rays-1}, with the polar frame rotation subtracted on both sides. The defining principal projection pushes forward to precisely its law in \eqref{eq:rays-1} since the oriented current is preserved. Equivalently use the identity $(Bv)\times(Bw)=\det(B)B^{-t}(v\times w)$ at each of the coordinate changes, transforming the current as a density and the wave covector as a covector. The polynomial bounds in \S\ref{sec:coefficients} now give the assertion because both change-of-variable matrices have polynomial bounds. Outside the support $A_0=0$. On the line parallel to $\xi$ the longitudinal output of $A_0$ vanishes, so a constant longitudinal input gives only forcing on the perpendicular plane. Variation of constants over $|I|=O(\epsilon^{-2})$ still costs a polynomial. In particular a gauge restriction to divergence-free initial displacements is unnecessary here.

All fixed numbers of derivatives in $\ell$ and unit direction of $S$ also satisfy polynomial bounds. Differentiate the ODE and use the two-time estimate just proved for each forcing, inducting on the order. The same holds with the adjoint generator $-A_0^*$, since the fundamental matrix is then $S(\tau,q)^*$. At zero frequency put $S=I$.

For smooth $u$ vanishing initially,
\[
u(q)=\int_0^q \operatorname{Op}(S(q,\tau))\mathcal D u(\tau)\,d\tau+
 \int_0^q [\operatorname{Op}(S(q,\tau)) A(\tau)
        -\operatorname{Op}(S(q,\tau) A_0(\tau))]u(\tau)\,d\tau .
\]
This is the fundamental theorem of calculus on the product of the quantized matrix with the actual input, using $\partial_\tau S=-S A_0(\tau)$. The composition estimate and the half-order gain give
\begin{equation}\label{eq:frequencies-3}
\|u\|_{L^2_I H^s}\le P_s(1/\epsilon)
       (\|D_*u\|_{L^2_I H^s}+\|u\|_{L^2_I H^{s-1/2}}).
\end{equation}
For $D_*=\mathcal D^*$ integrate backwards from the terminal endpoint, using the corresponding adjoint bounds. The factor $|I|$ from the time integral is allowed. No evolution estimate for the full generator has been inserted in this argument.

Take a smooth spatial Fourier cutoff $Q_N$ equal to zero for $|n|\le N/2$ and one for $|n|\ge N$, with Lipschitz constant $C/N$. The commutator with either generator on inputs $|n|>N/4$ has $H^s$ norm at most $P_s/N$ times their norm by the shift bounds. On $|n|\le N/4$ the cost is $P_{s,J}N^{-J}$ times the norm for every fixed $J$, since a shift at least $N/4$ is necessary. The negative half-order term in \eqref{eq:frequencies-3} applied to $Q_Nu$ costs at most $C_s N^{-1/2}$ times $\|1_{|n|>N/4}u\|_{L^2_I H^s}$. Thus
\[
\|1_{|n|>N} u\|\le P_{s,J}
    (\|D_*u\|+ N^{-1/2}\|1_{|n|>N/4} u\|+N^{-J}\|u\|).
\]
All norms are in $L^2_I H^s$. Iterate $2j$ times with $J=j$ to obtain \eqref{eq:frequencies-2}, treating bounded $N$ by enlarging the constant.

\section{The finite-dimensional obstruction}\label{sec:duality}

Both the initial position of the tube and its initial curl can vary. The linearization then has a small singular subspace in the dual variables. On its complement we can solve by a linear estimate. On the subspace itself we will use the second variation. We state the exact sign and size needed for the latter argument here.

The $T$ in $Q=2T/\eta$ is still the end time for the curve. As an operator $T$ means \eqref{eq:observation-1}, $J$ is the material Jacobian on a fixed torus and $\ell$ a torus label. No smallness or nondegeneracy hypothesis on the dual fields beyond the low spectral construction and \eqref{eq:observation-2} will be used.

\subsection{The observation inequality and the correction problem}\label{sec:observation}

Keep the smooth comparison setting of \S\ref{sec:iteration}. Denote the material embeddings by $Y$, with time-independent Jacobian $J>0$, and the initial label current \emph{density} by $c_0$. All data, changes of coordinates on the working chart, their inverses where applicable, extension collars and cutoffs have polynomial bounds through each required fixed number of derivatives, as in \S\ref{sec:frequencies}. Collar widths are at least inverse polynomial. The current $\Omega$ is exactly transported by $b=Y_q\circ Y^{-1}$, and $U=\mathrm{curl}(-\Delta)^{-1}\Omega$. There is no assumption that $b$ agrees with $U$ outside the material core. All time intervals are $I=[0,Q]$ with the given $Q=2T/\eta$, $T>0$. Use a fixed spatial torus as in \S\ref{sec:frequencies}. Choose nested smooth material cutoffs $\chi_0,\psi,\chi$ with $\chi_0=1$ on a neighborhood of the current support in labels, $\psi=1$ on a neighborhood of $\operatorname{supp}\chi_0$, and $\chi=1$ on a neighborhood of $\operatorname{supp}\psi$, with polynomial separation. They have values in $[0,1]$. All are supported in the working chart. We require a small residual only on a neighborhood of $\operatorname{supp}\psi$. This may be inside the nominal edge, using the vacuum collar of \S\ref{sec:iteration}. Extra initial currents in $\operatorname{supp}\chi_0$ are allowed. Their support must be within a bounded scaled distance of the required initial curve and the collars chosen accordingly.

Use real spaces and the following definitions,
\[
B w=\chi(DY)^{-1}[\mathbb P ((DY)^{-t}\chi w/J)]\circ Y,\qquad
 C u=J(u\times c_0),\qquad D=\partial_q-B C .
\]
In $\mathbb P$ the input is sent to the physical chart and zero extended. Write $s=4$, $Z=L^2_I H^s$, $X=H^1_I H^s\oplus H^s$. All spatial Sobolev norms are on the fixed label torus except where specified. For the derivative
\begin{equation}\label{eq:observation-1}
T(u,p)=D u-B\chi_0 p
\end{equation}
the covector perturbation corresponds to adding the curl of $\chi_0 p/J$ to $c_0$. Coefficients and operators have the polynomial derivative and shift bounds used for \eqref{eq:frequencies-2}, and we assume the two-time principal propagator estimate on the full chart, hence \eqref{eq:frequencies-2}--\eqref{eq:frequencies-3}. Multiplication by smooth coefficients and $B$ itself have the same rapid shift bounds, by the last commutator argument in \S\ref{sec:frequencies}. In this section $\Lambda=(1-\Delta)^{1/2}$ denotes a Sobolev multiplier. The flux cutoff will reappear in the tube formulas.

Here is the additional \emph{observation hypothesis} in the flat dual pairing. We impose it only on the smooth low spectral subspace defined below. For constants $m_0,a_0$ and each real $w\in H^1_{0,I} H^{-s}$ with $\|w\|_{L^2_I H^{-s}}=1$, let
\begin{equation}\label{eq:observation-2}
r(w)=\|\dot w-CB w\|_{L^2_I H^{-s}}
       +\|\chi_0\textstyle\int_0^Q B w\,dq\|_{H^{-s}}.
\end{equation}
For $r(w)\le\epsilon^{m_0}$ set $v(q)=\int_0^q Bw\,dq'$ and $V\circ Y=DY v$. At some label $\ell$ within the neighborhood where $\chi_0=1$ and at inverse polynomial distance from its edge, some unit covector $\xi$ and perpendicular initial label amplitude $u_0$, $|u_0|\le1$, take
\[
u'=A_0(q,\ell,\xi)u,\quad u(0)=u_0,\qquad
 y(q)=DY(q,\ell)A_0(q,\ell,\xi)u(q).
\]
Here the prime denotes $q$ derivative and $A_0$ is \eqref{eq:frequencies-1}'s principal symbol. With $S_V=DV+(DV)^t$, the hypothesis is
\begin{equation}\label{eq:observation-3}
\frac14\int_0^Q
       J(\ell)\, S_V(q,Y(q,\ell)):y(q)\otimes y(q)\,dq
                         \ \ge\ \epsilon^{a_0}.
\end{equation}
Require a uniform polynomial distance bound for these labels. The sign for every $w$ also tests $-w$. This is a single-fiber condition, not a condition on actual initial- or boundary-value solutions of the linearized PDE.

\begin{proposition}[Correction under a signed observation bound]\label{prop:correction}
Under these bounds there is a finite $M$ such that if $\mathcal R=Y_q-U\circ Y$ is at most $\epsilon^M$ in $L^\infty_I C^{s+1}$ on the prescribed neighborhood, there is an exact Euler orbit with polynomially small changes to the chart and initial density, on the full interval. One may prescribe the power for the small change by increasing $M$. For the application to Theorem~\ref{thm:main} the family of high-order approximations must have uniform polynomial exponents at the finite orders used below, or one must check the resulting numerical threshold on a specific family. A separate choice of trial with no bound on the change in losses as accuracy increases does not suffice.
\end{proposition}

\subsubsection{The small spectral subspace}

Conjugate \eqref{eq:observation-1} by $\Lambda^s$ on every space and denote the resulting closed operator on the unweighted spaces by $T_0$, with domain $H^1_I L^2\oplus L^2$. Its adjoint $T_0^*$ has domain $H^1_{0,I}L^2$ since the two endpoints in the first component of the input are free. It acts on $w_0=\Lambda^{-s}w$ by the two terms of \eqref{eq:observation-2} after application of $\Lambda^{-s}$ and reversal of the displayed signs. Thus the graph norm is equivalent up to polynomial factors to the first time derivative norm. Let $W$ be the space spanned by all the form eigenvectors of $T_0T_0^*$ on $[0,\kappa^2]$ for $\kappa>0$ at most a sufficiently small inverse polynomial.

More explicitly, write $A=T_0^*$ and $a(z,z)=\|Az\|^2$ on $H^1_{0,I}L^2$, a form eigenvector at $\lambda$ meaning $a(z,\varphi)=\lambda(z,\varphi)$ for all such $\varphi$. Here $B^*=B$ by the physical change of measure $J$ and orthogonality of $\mathbb P$, and $C^*=-C$, justifying the signs in \eqref{eq:observation-2}. These statements use flat duality, so the conjugation by $\Lambda^s$ transforms the output witness by $\Lambda^{-s}$. Formula \eqref{eq:frequencies-3} at index $-s$ bounds $\|z\|\le P(\|Az\|+\|\Lambda^{-1/2}z\|)$. The last term is compact for bounded graph norm at fixed $e$, by truncating in space then using finite-dimensional $H^1$ compactness in time. The estimates \eqref{eq:frequencies-2}--\eqref{eq:frequencies-3} extend by approximating in the graph norm, using the zero traces.

Take $\kappa<1/(2P)$. Every normalized form-minimizing sequence on the complement of finitely many orthonormal eigenvectors at infimum $\lambda\le\kappa^2$ attains that infimum in the limit along a subsequence. Indeed take a weak limit $z$ in graph norm. For the weakly null differences the preceding estimate gives asymptotic form at least $P^{-2}$ times their squared norm. The form and squared norm decouple in the limit by weak convergence. Since $a(z,z)\ge\lambda\|z\|^2$, this forces strong convergence in norm. The minimizer is an eigenvector by differentiation, testing also against the excluded ones. This procedure stops in polynomial dimension as follows.

First, $\dim W$ is polynomially bounded independently of how small $\kappa$ is. Indeed by \eqref{eq:frequencies-2} at index $-s$ a unit vector of $W$ has less than $1/4$ norm in spatial frequencies above some polynomial if $\kappa$ is sufficiently small. The time derivative is polynomially bounded, so by extension as a periodic function on $I$ the same bound holds above some polynomial number of time modes. The common finite projection is injective there.

On the orthogonal complement we therefore have $a(z,z)\ge\kappa^2\|z\|^2$. For $g\perp W$ solve $a(z,\varphi)=(g,\varphi)$ there by coercivity in graph norm. The identity holds also for all form tests. Thus $h=T_0^*z$ satisfies $T_0h=g$ by the weak derivative definition in the first component, with no endpoint conditions on $h$. It is linear in $g$, $\|h\|\le\|g\|/\kappa$, and the time derivative of its first component is bounded by $P\|g\|/\kappa$ by \eqref{eq:observation-1}. This is the right inverse used below after conjugation back. The inverse bound contains the explicit loss $1/\kappa$. Its polynomial prefactor $P$ is independent of the further choice of $\kappa$.

For every fixed $j$ the vectors of the unit ball of $W$ have bounds $P_j$ in $H^1_I H^j$. We give details since this avoids a circular frequency choice for the test waves. The base bound from \eqref{eq:frequencies-3} is
\[
\|z\|\le P(\|T_0^* z\|+\|\Lambda^{-1/2}z\|).
\]
Work on unit eigenvectors $z$ with eigenvalue $\lambda\le\kappa^2$. Let $M_N$ be the selfadjoint multiplier $\langle n\rangle^j\vartheta(n/N)$ for a smooth compact cutoff, one near zero. Move it through the adjoint, using it on both output spaces, and write $K=[T_0^*,M_N]$ in the input-to-output sense. The rapidly decreasing shift bounds give
\[
\|K z\|\le P_j\|z\|_{L^2 H^{j-1}},
 \qquad \|K^*h\|\le P_j\|h\|_{H^{j-1}\text{ in space}} .
\]
Indeed the difference of multiplier values is bounded by $\langle n\rangle^{j-1}$ times a fixed power of the shift by a mean value bound or a crude bound for large shifts. This holds on either side, uniformly in $N$. Time integration in the second component costs at most $\sqrt Q$. Use the form eigen-equation tested against $M_N^2 z$.
\[
\|T_0^* M_N z\|^2
   =\lambda\|M_N z\|^2
      -\langle K^* T_0^* z,M_N z\rangle
      +\langle T_0^* M_N z,K z\rangle .
\]
Induct by steps of $1/2$, starting with the graph bound at zero. The lower-order factors are bounded by polynomials by induction. The base estimate applied to $M_N z$ and $\kappa P<1/2$ give uniform polynomial bounds on $M_N z,T_0^*M_N z$. Pass to the limit and use the commuted equation for the derivative bound. Polynomial dimension costs only a further polynomial on linear combinations. The proof applies to any prescribed finite list of orders. By interpolation, any specified finite number of space derivatives of the two errors in \eqref{eq:observation-2} therefore have norms at most $P\kappa^{1/2}$ in the corresponding $L^2_I$ or spatial norm. This last statement is for $w=\Lambda^s z$, including combinations of unit norm.

\subsection{Negation of the uniform estimate}\label{sec:sequence}

We prove the observation bound for our tube before proving Proposition~\ref{prop:correction}. The latter proof is in \S\ref{sec:correction}. The material cutoffs used here are those in \S\ref{sec:margins}.

To specify the quantifiers, first fix the polynomial regularity constants from the low spectral analysis independently of the eventual choice of the small cutoff $\kappa$. If no uniform thresholds in \eqref{eq:observation-2}--\eqref{eq:observation-3} work even restricting the label search to $r\le r_b$, for every increasing integer $j$ there is some $0<e<2^{-j}$, an admissible low spectral space at such a radius and a real unit vector in the dual norm with $r(w)\le e^j$, and with every positive observation at most $e^j$ on that disk. The admissible label-to-edge distance has a uniform inverse polynomial lower bound there. Work along such a sequence. The bounds for \eqref{eq:observation-2} give negligible errors after interpolation at every fixed required order. Multiplying an observation by a fixed power of $e^{-1}$, as for unnormalized launch data or the normalization of \S\ref{sec:transfer}, preserves the one-sided estimate. Test waves are chosen by the arguments on individual labels, with no regular spatial variation of the initial wave required by \eqref{eq:observation-3}. Spatial variation is introduced separately for the averages.

\subsection{The displacement primitive and its temporal frequencies}\label{sec:primitive}

Consider a sequence of the tests of \eqref{eq:observation-2} on which $r(w)$ is negligible, with unit dual norm and the polynomial regularity of \S\ref{sec:observation}. Use negligible to mean smaller than any power, and use interpolation to take any fixed necessary number of space derivatives of the errors. Let $V$ be the \emph{physical} displacement primitive of \S\ref{sec:observation}, and use $z=s/\epsilon$, scaled polar angle and $r=\sqrt a$ as in \S\ref{sec:coordinates}, with disk radius one. To avoid a conflict of notation use $S$ for the axial chart speed, so
\[
D_q=\partial_q+W\partial_\theta+S\partial_z,\qquad
    h=(rW_r,S_r),\qquad t=(rW_z,S_z).
\]
In chart formulas the tildes on the final tapered coefficients are suppressed. Denote the instantaneous physical chart by $X$ and $M=\det DX$, both in the Cartesian version of these cylindrical coordinates. All polar matrices refer to orthonormal components for the reference cylinder. Set
\[
u=(DX)^{-1}(V\circ X),\qquad
   \mathcal P f=(DX)^{-1}\,[\mathbb P(DX f)]\circ X .
\]
The input to $\mathbb P$ in this convention is pushed forward and zero extended from the indicated disk. Follow \eqref{eq:observation-2} and write $c$ for the \emph{vector} current in the chart, $\Omega\circ X=DX c$. On the disk
\begin{equation}\label{eq:primitive-1}
D_q u=h u_r+t u_z+\mathcal P J_c u+E,\quad
        J_c u=(DX)^{-1}[(DX u)\times(DX c)],
\end{equation}
with a zero radial row in the shear terms. The errors are negligible in space-time. Indeed the material pushforward by the flow in the chart produces the ordinary Lie bracket correction $h u_r+t u_z$ in polar components. The divergence constraint holds in the physical image, including in a curl-free collar, because $\chi=1$ there. The initial trace is zero and the terminal trace negligible on any material region where $\chi_0=1$.

Choose $\chi_0$ in \S\ref{sec:observation} equal to one on the curl support including up to the start of the vacuum collar. For a large fixed $D_0$ let $\mathcal D_*$ be the core ending at $\Lambda=\epsilon^{D_0}$ in the monotone transition of \eqref{eq:means-1}. In size estimates we use $2-d_1=2\Lambda/M_{\rm ref}$, comparable to $\Lambda$. It is material, with radius between $1-\rho$ and 1 where $\rho=\epsilon^4$. Use norms on $I\times\mathcal D_*$ in measure $dq\,r\,dr\,d\theta\,dz$. The Jacobian $M=1+o(1)$ including after pulling by the chart flow, in the sense that its volume transported from time zero gives $M(q)$, so either use of the flat measure is uniformly equivalent with ratio $1+o(1)$.

By \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2}, on the full disk the frame $DX$ is orthogonal up to $o(1)$, and the following estimates hold uniformly.
\begin{equation}\label{eq:primitive-2}
\begin{gathered}
  |W-1|+|S|=o(1),\quad |h|\le 2+o(1),\quad
  |h e_r^t+J_c|\le2+o(1),\quad |t|=o(1),\\
  |\partial_z(h,t,J_c)|=o(1),\qquad
  |\partial_\theta J_c|=o(1),\qquad
  |W_r|+|S_r|\le C,\quad |W_z|+|S_z|=o(1).
 \end{gathered}
\end{equation}
Here $h$ is embedded in three components with first entry zero. For the operator bound, in the small-shear part $c=(0,0,2)+o(1)$ and $h=o(1)$. In the main taper $c=(0,-B_1,2-d_1)+o(1)$ and $h=(-d_1,B_1)$ to leading order as in \eqref{eq:coefficients-2}, using $B_1^2\le d_1(2-d_1)$. The angle derivative on matrices takes polar components. The leading orthogonal rotation of all three factors in $J_c$ cancels, and only the small metric derivatives remain. The axial derivative bounds use $\partial_z=\epsilon\partial_s$ at fixed labels, the bounded slow derivatives and the shear interpolation. $W_r$ stays bounded also at the axis by the inner formulas of \eqref{eq:coefficients-1}. In addition $\dot u$ below refers only to the material derivative. In particular no uniform bound on the radial derivative of $h$ is being used.

To see the negligible forcing explicitly integrate \eqref{eq:observation-2}. As $C$ is constant in material time and $w(0)=0$, $w=Cv+$ negligible, so $\dot v=BCv+$ negligible. This identity and the error estimates also hold in $L^2$ time in any fixed spatial norms by the preceding spectral bounds. The density in \eqref{eq:rays-1} is $M c$ for the $c$ in \eqref{eq:primitive-1}. In \eqref{eq:primitive-2} the limiting shear-plus-cross matrix has first column $(0,-2,0)$ and first row $(0,2-D_b,B_1(D_b))$ in the transition, proving the claimed bound.

Put $\mathcal U=u$. Its norm on $\mathcal D_*$ is at least inverse polynomial. Indeed $w=Cv+\text{negligible}$ in the notation of \eqref{eq:observation-2}, so the norm of $V\times\Omega$ in the full disk is at least inverse polynomial by the coordinate bounds. On its complement relative to $\mathcal D_*$ the chart components of the current have size $O(\epsilon^{D_0})$, by \eqref{eq:coordinates-1} with the factor $\Lambda$ retained. Choose $D_0$ sufficiently large that contributions of that part of the disk to the right side of \eqref{eq:primitive-1} are $o(1)$ times the lower bound just obtained. Here spatial derivatives of $u$ on the whole disk and all coefficient costs required are bounded by polynomials independent of $D_0$.

To bound $D_q u$ in space-time $L^2$, put $a=DX h u_r$, $g=DX J_c u$ on $X(\mathcal D_*)$, zero outside. Then $a+\mathbb P g=(1-\mathbb P)a+\mathbb P(a+g)$, a sum of orthogonal fields, each with norm at most $(2+o(1))\|u\|$. Restriction to the core and the inverse coordinate changes cost $1+o(1)$. With negligible forcing and the small term involving $t$,
\begin{equation}\label{eq:primitive-3}
\|D_q u\|\le(2\sqrt2+o(1))\|u\|.
\end{equation}
Only this order-zero version is used.

\section{Slow tests in the laboratory coordinates}\label{sec:slow}

The primitive comes from a covector that nearly solves the adjoint equation and is nearly invisible to changes of initial vorticity. We will show that the primitive has negligible pairing with every test that is slow in time and along the center. The transverse dependence of the test may be arbitrary in $L^2$.

Here $P$ is a projection pressure. The letter $U$ may denote nonzero angular components, and $Y$ a flux. The axial twist of these components is included.

\subsection{The inverse on a circular section}\label{sec:shape}

Fix a disk of radius $R$ bounded above and below. Let $U=(\Omega(r) R_\perp y,W(r))$, with $R_\perp$ the positive quarter-turn, and $\zeta=2\Omega+r\Omega'$. Assume $0<c\le\Omega\le C$, $\Omega'$ and $W'$ bounded, profiles smooth inside and up to the boundary, with a continuous irrotational exterior having constant axial drift. The planar displacement $v$ is divergence free, with free edge, and the axial displacement is $z$. They are independent of axial position. The raw variation at a steady column in physical displacement variables, dropping time derivative, is
\[
\mathscr R(v,z)=[U,(v,z)]-\mathbb P\big((v,z)\times\mathrm{curl}\,U\big)
\]
restricted inside, the argument of $\mathbb P$ extended by zero outside. This follows from \S\ref{sec:variation} or directly by varying the material velocity and subtracting the Eulerian Biot--Savart variation and the sample variation. The projection uses the full transverse plane in its two horizontal components and identity in the axial one. Since $\mathrm{curl}\, U=(-R_\perp\nabla W,\zeta)$, the axial output simplifies \emph{exactly} to $\Omega\partial_\theta z$. The term $-v\cdot\nabla W$ occurs twice and cancels. The horizontal contribution of $z$ is $-\mathbb P_\perp(z\nabla W)$, so for every nonzero mode $m$ first solve for $z$ by division by $im\Omega$, then solve the horizontal equation with right side $f_{\rm prescribed}+\mathbb P_\perp(z\nabla W)$.

Here is a uniform inversion of the remaining planar map. Use complex polar components in mode $m\ne0$, write $g=r v_r$, so $v_\theta=-g'/(im)$ and take $F=r f_r/(im)$ for the prescribed solenoidal planar output $f$. Let $R_\perp\nabla\psi=\mathbb P_\perp(-\zeta R_\perp v)$ on the plane. Taking curl gives $\Delta\psi=-v\cdot\nabla(\zeta 1_{r<R})$ in distributions. Therefore
\[
\begin{gathered}
Q_m(\psi,t)=\int_0^R \zeta' g\,\bar t\,dr-\zeta(R)g(R)\bar t(R),\\
Q_m(u,t)=\int_0^R(r u'\bar t'+m^2u\bar t/r)\,dr+|m|u(R)\bar t(R).
\end{gathered}
\]
The boundary term of $Q_m$ is the exterior harmonic energy. The radial bracket satisfies $r[U,v]_r=im\Omega g$, hence the equation is $F=\Omega g+\psi$. Test it in $Q_m$ against $\Omega t$. Integrating by parts, using $\zeta'=3\Omega'+r\Omega''$, yields the positive identity
\begin{equation}\label{eq:shape-1}
\begin{aligned}
 Q_m(F,\Omega t)={}&\int_0^R r\Omega^2(g'-g/r)\overline{(t'-t/r)}\,dr\\
 &+(m^2-1)\int_0^R\Omega^2g\bar t/r\,dr
 +(|m|-1)\Omega(R)^2 g(R)\bar t(R).
 \end{aligned}
\end{equation}
For verification the bulk before completing the square is $r\Omega^2g'\bar t'+(m^2\Omega^2/r+2\Omega\Omega')g\bar t$ and the boundary coefficient is $(|m|-2)\Omega(R)^2$. The apparently large second radial derivative has disappeared. The cancellation includes the jump. Ignoring it would give a different inverse.

For $|m|\ge2$ the form is coercive in $Q_m$ by the lower bound on $\Omega$ and the identity with $\Omega=1$, or by completing the square. At $|m|=1$ restrict to $g(R)=0$. Then the first term alone controls $Q_m(g,g)$ and the full kernel is spanned by $g=r$, the transverse translations. The only compatibility condition is
\[
Q_m(F,r\Omega)=0 .
\]
It can be imposed uniquely by subtracting a translation of the planar output. $Q_1(r,r\Omega)=2R^2\Omega(R)$ by integration. Thus arbitrary nonzero angular data are solvable up to the two real center rates, with zero boundary translation as a gauge. Multiplication by $\Omega$ is bounded and invertible in $Q_m$ uniformly for $|m|\ge1$, and $Q_m(r v_r,r v_r)$ is equivalent to $m^2$ times the interior energy for a solenoidal planar field. The interior trace inequality used in \S\ref{sec:metric} proves the latter. The inverse controls the interior displacement norm by $C/|m|$ times the data norm after the stated projection, with the same estimate for the triangular axial solve. No smallness assumption involving $\Omega''$ enters.

\subsection{The projection equation and sectional moments}\label{sec:laboratory}

Use \eqref{eq:primitive-1} on the family of \eqref{eq:iteration-15}. The time in this calculation is $\sigma=\eta q$, the axis coordinate $s=\epsilon z$, and the polar radius $r$ is a material coordinate. The volume is $M\,r\,dr\,d\theta\,ds$ up to a constant with $M$ independent of angle. All pressure symbols in this section refer to the \emph{linearized displacement}. The base pressure in \eqref{eq:profiles-2} has a different role.

We may use the diagonal version of that family. In preparing it let the number of slow coefficient bounds, weighted estimates, and the finite orders retained before smoothing go to infinity sufficiently slowly. For each fixed order the perturbations small in \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2} are small in that order and the other slow derivatives are bounded. This follows by choosing the smallness threshold in the construction successively at each finite stage. A uniform bound on the centers in any fixed order already follows from \S\ref{sec:center}, and we choose all other slow perturbations tending to zero in every fixed order whenever they tend to zero in the finite construction. At any fixed number of ordinary spatial derivatives there are still polynomial bounds. Unweighted radial differentiations in the pressure part cost powers of $\delta^{-1}$, in \eqref{eq:profiles-1} powers of $\epsilon^{-1}$, in the strip powers of $\rho^{-1}=\epsilon^{-4}$ and in the winding equation at most an additional $\eta^{-1}$. At stages beyond this fixed order convolution can use the initial finite bounds through that order instead of differentiation of the mollifier. The same two-time principal and finite-order estimates apply.

\subsubsection{A weak order notation}

Set $e=\epsilon$. For a field with at most polynomial growth, use $\mathcal V(b)$, $b$ real, to mean that on testing against \emph{any} family bounded by $e^{-o(1)}$ in every fixed ordinary $(s,\sigma)$ Sobolev norm, using the transverse Hilbert space $L^2(r\,dr\,d\theta)$, the result is $O(e^{b-o(1)})$. Equivalently allow every arbitrarily small fixed power loss, with constants. No smoothness in the transverse variables is requested. Time extensions are zero for the field, and smooth tests may use a fixed larger interval or the line. Negative orders in the definition of the bound $b$ are permitted. Write $\mathcal V(\infty)$ for all powers. Use the same convention for simpler fiber spaces. Work throughout along a sequence of \eqref{eq:observation-2} with negligible residual and polynomial bounds as in \S\ref{sec:observation}. Every component of the primitive has at least some common finite lower order $b$. Division by angular/radial weights is not available in this convention without an operator bound.

Weak derivatives in the two slow variables preserve order, as do multipliers and operators whose adjoints preserve the test bounds. This includes time transport inverses with a fixed positive exponential weight and small $C^j$ transport coefficients on the line (compact in slow time). One proof is to pass to characteristics, apply convolution with a one-sided exponential, and return. It includes operators bounded in spatial $L^2$ with all fixed derivatives of their simultaneous translates in $s$ and their coefficient time derivatives bounded by subpowers. The rules apply to operators between different spaces as well. With uniformly polynomial full norms, compressed smooth testing can be used in place of $\mathcal V(b)$ provided the frequency growth allowed in the tests remains subpower. Derivatives on zero extensions include endpoint distributions. Those in \eqref{eq:primitive-1} are negligible because of the primitive traces. If necessary subtract a negligible smooth interpolation before making extensions. Here we take the entire disk, using the choice of cutoffs and the vacuum collar described below.

\subsubsection{The mean and the nonzero modes}

Write $d=S/\delta$, $D=\partial_\sigma+d\partial_s$, $D_c=D+d_s$,
\[
\begin{gathered}
j=2\Lambda,\quad k=2rp+j\epsilon r\omega,\\
H_r^*=rW_r+\epsilon r\omega B,\quad B=S_r=\delta d_r,\qquad
 L=r W_s/\delta+\epsilon r(\omega_\sigma+\omega d_s).
\end{gathered}
\]
Here $p$ is the angular density of \eqref{eq:coordinates-1}. Use the corresponding unmodified values before the strip. In particular $D_c k=jL$, $D_c M=0$. For the reconstructed section in \eqref{eq:jets-2} write $x=R^2=m/\ell$, $R=\sqrt{x}$, $g=DX^t DX$, $c=(0,k-j\epsilon r\omega,j)/M$. Put
\[
y=(\eta D+W\partial_\theta)u-(0,rW_r,B)u_r-(0,\epsilon rW_s,\eta d_s)u_z.
\]
Up to negligible errors this equals the projected term in \eqref{eq:primitive-1}. In identities with solenoidality take the actual projected term. Thus on the disk
\begin{equation}\label{eq:laboratory-1}
g y=M(u\times c)-\nabla_* P_{\rm full},\qquad
    {\rm div}_*(M y)={\rm div}_*(M u)=0 ,\qquad
          \nabla_*=(\partial_r,r^{-1}\partial_\theta,\epsilon\partial_s).
\end{equation}
The pressure is the gradient part of the whole-space projection, and can be taken decaying in the exterior. Its constant in $s,\theta$ will never matter. The second divergence equation follows by the solenoidal primitive on the transported chart. More explicitly, the primitive is the time integral of solenoidal increments pushed along a divergence-free transport. For this use choose $\chi_0=1$ on the whole closed nominal disk. The strip with zero current can be extended a further fixed multiple of $\rho$ with the same formula. The zeroth-order matching survives there by the same strip estimate, and none of the ray and high-frequency estimates \eqref{eq:rays-1}--\eqref{eq:rays-6}, \eqref{eq:taper-1}--\eqref{eq:taper-2} and \eqref{eq:frequencies-1}--\eqref{eq:frequencies-2} imposes a restriction on the rates in a collar where $c=0$. Thus \eqref{eq:laboratory-1} is available up to the nominal boundary, with the needed endpoint estimates.

Let $U$ denote all the nonzero polar harmonics of $u$, and subscript $0$ the angular mean. Use the scaled unknowns
\[
(l,\tau,w)=\delta (u_{0,r},\,u_{0,\theta}+\epsilon r\omega u_{0,z},\,u_{0,z}),
               \qquad P=\delta(P_{\rm full})_0 .
\]
If $w,\tau,U\in\mathcal V(b)$ then $l\in\mathcal V(b+1)$ by
\begin{equation}\label{eq:laboratory-2}
l=-\frac{\epsilon}{rM}\partial_s I(Mw),
       \qquad I f(r)=\int_0^r t f(t)\,dt .
\end{equation}
In fact $l/\epsilon$ here admits testing against transverse $L^1(r\,dr)$ rather than just $L^2$. The kernel for $I/r$ has bounded $L^2$ norm. This applies also to slow derivatives of the output, in the distributional sense. The exact component identities are
\begin{equation}\label{eq:laboratory-3}
y_{0,r}/\epsilon=D l,\quad
 (y_{0,\theta}+\epsilon r\omega y_{0,z})/\epsilon
        =D\tau-H_r^* l/\eta-Lw,\qquad
 y_{0,z}/\epsilon=(D-d_s)w-B l/\eta.
\end{equation}
Here and below negligible errors are suppressed. To avoid differentiating $U$ in angle in weak norms, $y_\#$ (nonzero modes) may first be viewed by \eqref{eq:laboratory-1} as an order-zero projection with $U$ as input plus the projected mean. The order statements for it will be proved next.

\subsubsection{Exterior form and the solenoidal equation}

Use the space $\mathcal H$ of interior solenoidal fluxes in \S\ref{sec:metric}, with the fixed gluing and $s$-frequency $n$ in its corresponding angular sector, so the axial derivative is $i\epsilon n$. Its norm is equivalent uniformly to the interior norm by the trace estimates of \S\ref{sec:metric}. For an interior flux $Z$, write $\mathcal E_f Z$ for its minimizing exterior in the flat metric
\[
g_f={\rm diag}(1/\ell,1/\ell,\ell/R_0^2),\quad R_0=\ell^{-1/2}.
\]
That is, use the exterior of \S\ref{sec:metric} with frequency $|k|=\epsilon |n|R_0/\ell$ and the corresponding diagonal Piola change. The exterior bilinear form is diagonal, with symbol on the radial normal flux $1/(\ell\beta_m(|k|))$ for $(m,n)\ne (0,0)$. The zero pair has zero flux. This follows by the constant scaling of radius and length in that problem. Denote the exterior part of the true metric on the fluxes by $\mathcal N$, so that, for $Y=M y$,
\begin{equation}\label{eq:laboratory-4}
\int M(u\times c)\cdot Z=\int (g/M)Y\cdot Z+\mathcal N(Y,Z)
                           \qquad(Z\in\mathcal H).
\end{equation}
We use real pairings, or the corresponding Hermitian forms. Formula \eqref{eq:laboratory-4} follows by testing the projected field against the minimizing solenoidal extension of the test. The projected field itself is minimizing on the exterior since it is a gradient there. No source occurs outside the disk.

Here are the exterior estimates we need. In these estimates the cost of a bounded form is also valid for any fixed number of slow coefficient derivatives, including \emph{simultaneous} $s$ translations on its two arguments. Write $Z^f=\mathcal E_f Z$, and similarly for $Y$. Use $R_b=\sqrt{x(1)}$ and $\alpha=\ell(R_b^{-2}-R_0^{-2})=O(\delta)$ including slow derivatives. There is a decomposition
\begin{equation}\label{eq:laboratory-5}
\begin{aligned}
  \mathcal N(Y,Z)={}&\mathcal N_f(Y,Z)
     +\int_{\rm ext}\alpha\,Y_z^f Z_z^f
     +\epsilon\int_{\rm ext}(G_\kappa+G_\omega)Y^f\cdot Z^f\\
    &+\mathcal B(Y,Z)+\mathcal C(Y,Z),\\
 \|\mathcal B\|&\le C\eta,\qquad
 |\mathcal C(Y,Z)|\le C\big(\delta^2\|Y_z^f\|\|Z_z^f\|+
     \delta\sqrt\eta[\|Y_z^f\|\|Z\|+\|Z_z^f\|\|Y\|]\big).
\end{aligned}
\end{equation}
It is enough to have the bound on $\mathcal C$ by a sum of products of operators, each factor indicated by an exterior axial norm being a bounded map applied to $Y_z^f$ or $Z_z^f$. Derivatives allow the corresponding differentiated axial extensions. $G_\kappa$ has only angular shifts one and minus one, $G_\omega$ is the off-diagonal $\theta,z$ correction $r\omega/\ell$ and its transpose, with coefficients constant in $s$. On $r>1$ both matrices are bounded by $C r$. Thus the first-order forms use the first moment of \eqref{eq:metric-2} in \S\ref{sec:metric} and are uniformly bounded. For a slow test in $m=0$ the square root of the exterior first moment is $O(e^{1/2-o(1)})$ by that proof. For $|m|=1$ or any $|m|\ge1$ the flat axial norm of a slow test is $O(e^{1-o(1)})$. Indeed for a single mode the potential is bounded by $|f(1)|r^{-|m|}$, and at large radii use the exterior energy tail at $1/e$. Multiply the potential by $|k|$ on the remainder. These bounds on tests also hold with slow derivatives.

Here are details of \eqref{eq:laboratory-5}, in particular for the uniform derivative assertion. Use the outer coordinates \eqref{eq:jets-2} with $y=R_b r\nu$ out to $r_*/\epsilon$, returning to just the normal frame beyond a fixed radius by compact cutoff of all shape and tilt corrections. In this paragraph $r$ outside the disk is the exterior radial variable. The collar is an embedding with uniformly elliptic Piola metric. On its inner boundary only the actual position and the flux matter. One need not match the radial derivative of the interior chart. Relative to $g_f$ the metric has the pointwise expansion
\[
g_f+\alpha e_z e_z^t+\epsilon (G_\kappa+G_\omega)
                    +O(\eta r+\epsilon^2 r^2).
\]
For the unwarped map, the derivative in the normal frame has transverse block $R_b I$, axial column with transverse part $\epsilon(R_b\omega r\nu_\theta+(R_b)_s r\nu)$ and longitudinal part $\ell(1-\epsilon R_b r\kappa\cdot\nu)$. Take its Gram matrix divided by its determinant. The transverse metric at order zero is independent of radius. The $O(\delta)$ change of $R_b$ in the first-order coefficients and the slope cost $O(\eta r)$. The gauge correction in a compact annulus is linear in $\kappa$ to first order, hence has just the asserted shifts by the covariance of $P_\kappa^{R_0}$. All bounds persist after slow parameter derivatives. Use a fixed rotation-equivariant radial cutoff there.

Construct the flat cutoff flux $U(Z)$ and the cutoff exterior potential $\varphi(Z)$ as in \S\ref{sec:metric}, in these collar coordinates. They have prescribed normal flux and interior trace of the potential, respectively. Outside a smaller collar they vanish. For the actual exterior metric $G$, the difference
\[
G U(Z)-d\varphi(Z)
\]
is a sum of an operator of norm $O(\sqrt\eta)\|Z\|$ and the cut-off term $\alpha Z_z^f e_z$, with bounded cutoff factors. This follows from the uniform second moment, the tail and the cutoff costs in \S\ref{sec:metric} (the covector differential uses the scaled axial derivative). In flat coordinates $g_f Z^f$ is the exact potential differential. Also the true flux form evaluated on $U(Y),U(Z)$ differs from the first three terms of \eqref{eq:laboratory-5} by $O(\eta)\|Y\|\|Z\|$ using the same moment bounds, including the first moment on the tail for the linear terms. The true minimizing form subtracts the pairing of these two displayed residuals through the inverse metric restricted to solenoidal variations with zero normal flux in the exterior. This follows by orthogonal minimization since a gradient pairs to zero on that space. The inverse is uniformly bounded in the flat collar norm on such inputs. Expanding the two factors proves the decomposition.

For the derivative statement, on a neighborhood of any fixed slow time and translation parameter identify the exterior by a smooth ambient diffeomorphism whose expression agrees with the two collar maps on a slightly smaller collar containing these cutoff supports. The bounds needed are on its differential and inverse, with slow parameter derivatives. To construct it, integrate the parameter velocity of the new chart at fixed labels, cut off in the unused outer part of the collar and extend by zero farther out. One may first do this for time and then for translation. Equivalently use a straight parameter segment in a small neighborhood. In coordinates scaled back by $\epsilon$ the unperturbed large collar and its outer cutoff have fixed size. In the inner part the frame, shape and radius maps have uniformly bounded spatial \emph{first} derivatives in the scaled chart with all slow parameter derivatives. On the exact part this gives the claimed bounds directly by composing the two charts. The transition is in the fixed-size outer region with ordinary smooth bounds, so the ODE there gives them too. Translation derivatives here correspond to shifting all coefficients by the same amount, with the center and frame taken at the shifted arguments. This transports the exterior zero-flux space by the divergence-preserving Piola isomorphism. Differentiating the inverse restricted metric by the inverse rule therefore costs bounded factors. In the collar the expressions for the residuals are just the differentiated coordinate expressions above.

For completeness the flat tail and moment estimates remain valid through such differentiations in $\ell$. One direct check, for $p=|k|>0$, uses the expression $K_m(pr)$ with the Neumann denominator. For bounds uniform in angular index use instead the variational equation on the fixed exterior with $p^2$ multiplied by a constant close to one. Its repeated logarithmic parameter derivatives have uniformly bounded full energy by the energy test. More explicitly the differentiated radial potential $f_j$ has homogeneous Neumann data for $j>0$, with right side a bounded sum of $p^2 f_i$, $i<j$. The weighted estimates for $m=0$ follow immediately from the integral representation in \S\ref{sec:metric}. $(x\partial_x)^j K_0(x)$ and its $x$ derivative multiplied by $x$ are bounded by $C_j(1+|\log x|)$ for $0<x\le1$ and decay exponentially for $x\ge1$, and $p K_1(p)$ has bounded logarithmic derivatives at small $p$ and positive lower bound there. For $p\ge1$ the weighted radial energy test with $r^l$, $l=1,2$, uses $p^2\ge1$ to bound the extra derivative-of-weight terms by lower moments and absorbs the forcing by induction. The $p=0$ solutions are elementary powers. The remaining nonzero angular sectors at $0<p<1$ can be bounded as follows.

Allow $p^2$ to vary in a complex disk of radius $p^2/2$. The variational problem is holomorphic there by the Neumann series, in full energy. The modulus of its solution is at most $|b_0| r^{-|m|}/|m|$ for normal trace $b_0$. Indeed in the equation for the modulus the gradient-square remainder has the subsolution sign and the real part of the mass is positive. This can be proved by differentiating $\sqrt{|f|^2+\tau^2}$ and passing to the limit in the resulting inequality on compact sets. Inward flux at one is at most $|b_0|$ in absolute value. Comparison on an exterior interval uses the positive part of the difference, then decay at infinity (or a constant offset tending to zero). For $p\le1$, $|b_0|^2/|m|$ is bounded by a constant times the original energy by the unit-Dirichlet variational test $r^{-|m|}\exp[-(r-1)]$. The weighted real energy calculation of \S\ref{sec:metric} now applies with $\mathrm{Re}\,p^2$ for the variable mass, using the modulus bound in its last term. Cauchy estimates give all asserted estimates for real logarithmic derivatives, including the axial bound and the tails. The same complex argument without the modulus test works for $p\ge1$ by the weighted calculation above. This also handles the derivative of the potential cutoff by the angular term or the axial gap. No change in the twist lattice occurs when differentiating the constant flat metric here.

\subsubsection{First consequences}

Use $\mathcal H_0,\mathcal H_\#$ for its orthogonal angular parts. A form on these fluxes with $O(\epsilon^b)$ bounds through slow derivatives sends tests to tests at that cost. For this purpose a functional from integration against a test can be represented by its orthogonal projection in the flat \emph{interior} $L^2$ norm onto the specified divergence-free space, since that space is closed and its projection commutes with $s$ translations. The exterior trace of a slow mean test costs an extra $\epsilon$ by \eqref{eq:laboratory-2} in flux variables. Restricted to $\mathcal H_\#$, the metric of \eqref{eq:laboratory-4} is uniformly positive and bounded with all required derivatives, by \eqref{eq:laboratory-5}, the chart and uniform interior ellipticity. Its inverse has the same bounds. The mixed block from $\mathcal H_0$ to $\mathcal H_\#$ is $O(\epsilon)$. The interior polar shifts start at $\epsilon$ and the exterior uses \eqref{eq:laboratory-5}. The $\alpha$ term preserves angular indices.

For $w,\tau,U\in\mathcal V(b)$, \eqref{eq:laboratory-3} initially gives $Y_0\in\mathcal V(b)$ even without a derivative estimate on $U$. The nonzero part of \eqref{eq:laboratory-4} then gives $Y_\#\in\mathcal V(b)$ since $M c$ is angle independent and bounded with slow derivatives. Thus $\partial_\theta U\in\mathcal V(b)$ by the defining equation of $y$. Taking the mean angular component in \eqref{eq:laboratory-1} and using \eqref{eq:laboratory-3} gives
\begin{equation}\label{eq:laboratory-6}
D\tau-L w= -A l/\eta-f,\qquad A=j r^2/R^2-H_r^*,
\end{equation}
where $f$ includes all metric errors after using $(R/r)^2(y_{0,\theta}+\epsilon r\omega y_{0,z})$ for the averaged $\theta$ component on the left of \eqref{eq:laboratory-1} and dividing by $\epsilon (R/r)^2$. In particular its nonzero-input term is
\[
f_\#=\frac{r^2}{\epsilon R^2}(g y_\#)_{0,\theta}.
\]
All terms are in $\mathcal V(b)$ because the raw metric errors are at most $O(\epsilon)$. We have $A=2+o(1)$ with perturbation small with slow derivatives. This is true through the strip by \eqref{eq:coefficients-2} since $2\Lambda=(2-D_b)(1+o(1))$. The coefficient $L$ is bounded by \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2} and \eqref{eq:coordinates-1}. Therefore
\begin{equation}\label{eq:laboratory-7}
l/\eta\in\mathcal V(b),\qquad Y_0/\epsilon\in\mathcal V(b).
\end{equation}
In particular the feedback from the mean into the nonzero projection in \eqref{eq:laboratory-4} has weak order $b+2$ already. The contribution to $f$ from errors on the mean input is now in $\mathcal V(b+1)$.

\subsubsection{The column comparison on slow tests}

In the interior put a prime on vectors after adding $\epsilon r\omega$ times their axial component to the angular one. Divergence and scalar gradient use $\epsilon N$ with $N=\partial_s-\omega\partial_\theta$. On the first harmonics $b_r=b\cdot\nu$, $b_\theta=b\cdot\nu_\theta$ this uses $\nabla b=b_s+\omega\mathsf R b$, where $\mathsf R$ is the positive quarter turn. Keep the original normal flux in every exterior term. In primed variables
\[
g'=\operatorname{diag}(A_1^2,A_2^2,\ell^2)+\epsilon G_1+G_2,\qquad
 A_1=R_r,\quad A_2=R/r,\quad M=\ell A_1 A_2 .
\]
$G_1$ is uniformly bounded with angular shifts $\pm1$, block diagonal between planar and axial except for the additional term described in \S\ref{sec:labgeometry}, and $G_2=O(\eta)$ with slow derivatives. Indeed $R_s/r=o(\delta)$ by \eqref{eq:profiles-2}, \eqref{eq:iteration-1}. The primary gauge contributes $DP_\kappa^{R_0}$ in the transverse block, curvature modifies the axial scale by $-\epsilon\ell R\kappa\cdot\nu$, and the rest except for that additional term in \eqref{eq:iteration-14} is of order $\eta$. Rotation of the frame is removed to first order by the change of components. The angular current density becomes $k$.

For each section let
\[
F(r)=\int_0^r t j(t)\,dt,\quad \Omega=F/R^2,\qquad
 \zeta=2\Omega+R\partial_R\Omega=j/(A_1 A_2).
\]
In this calculation $\Omega$ denotes rotation rate. This defines a column with axial length scale $\ell$ and physical axial speed derivative $\ell B_c/A_1$, $B_c=-k/\ell^2$. Its angular shear in the chart is $r\Omega_r$. From \eqref{eq:angular-2}--\eqref{eq:angular-4} and the estimates of \S\ref{sec:labgeometry}
\begin{equation}\label{eq:laboratory-8}
W^*=W+\epsilon\omega S=\Omega+O(\eta),\qquad
 H_r^*-r\Omega_r=O(\eta),\quad B-B_c=O(\eta)\quad(r\le1-\rho).
\end{equation}

All three errors in \eqref{eq:laboratory-8} are in fact $O(\eta)$ throughout, including after fixed slow derivatives, by \eqref{eq:iteration-8} with the sharp bounds in \S\ref{sec:labgeometry}. We use

\begin{equation}\label{eq:laboratory-9}
\begin{gathered}
\|k\|_{L^2_r}+\|B\|_{L^2_r}=O(\sqrt\delta),\quad
 \|k\|_{L^1_r}+\|B\|_{L^1_r}=O(\delta),\\
\|M-1\|_{L^2_r}=O(\sqrt\delta),\quad
 \|S\|_\infty=O(\delta),\quad
 \|R/r-R_0\|_\infty=O(\delta).
\end{gathered}
\end{equation}
These follow from \eqref{eq:profiles-1} and the pressure majorants, also with fixed slow derivatives. Use $r\,dr$ for these norms.

Write $\mathscr R_c$ for the zero-axial-frequency displacement operator of this column on primed nonzero angular components, with no divergence constraint on its input. Its transport part is
\[
T_c U'=\Omega\partial_\theta U'-(0,r\Omega_r,B_c)U_r .
\]
The projected part has planar solenoidal flux $M y_\perp$ and unrestricted $y_z$. It uses the diagonal interior metric above and exterior normal symbol $1/(\ell |m|)$, precisely the planar projector at physical radius $R(1)$. For a transverse vector $b=b(s,\sigma)$ put
\[
D_b=(b_r/A_1,b_\theta/A_2,0),\qquad Y_b=M T_c D_b .
\]
Then $\mathscr R_c D_b=0$ by \eqref{eq:shape-1} or direct calculation.
\begin{equation}\label{eq:laboratory-10}
(Y_b)_\perp=M(\Omega b_\theta/A_1,-(\Omega+R\Omega_R)b_r/A_2),
 \qquad (Y_b)_z=-M B_c b_r/A_1 .
\end{equation}
The planar potential is $\phi_b=R\Omega b_\theta$, with edge value $(Y_b)_r(1)/\ell$.

There are bounded coefficient maps $\mathcal T,\mathcal A$ preserving angular sectors (translations identified with $|m|=1$) such that
\begin{equation}\label{eq:laboratory-11}
U'=D_{\mathcal A U'}+\mathcal T\mathscr R_c U'.
\end{equation}
Here $\partial_\theta\mathcal T$ is bounded too. Indeed solve for the axial input as in \S\ref{sec:shape}. In planar flux variables the solenoidal space is fixed. The full transport bracket $im\Omega I-(0,r\Omega_r)e_r^t$ has explicit inverse of norm $C/|m|$ by nilpotence of the second matrix. It and its inverse preserve planar solenoidality since divergence of the forward map on fluxes is $im\Omega$ times divergence. Lift the prescribed planar output by the explicit inverse and solve for the remaining solenoidal part by \eqref{eq:shape-1}, projecting off the two compatibility conditions. The difference on the right of \eqref{eq:laboratory-11} is a translation, from which bounded moments recover its coefficients. This takes no trace on arbitrary inputs. All bounds hold with slow derivatives. Use the uniformly elliptic change to $R$, the column projection by the diagonal flux form, and \eqref{eq:shape-1} on the fixed complement after pulling back to $r$, differentiating bounded forms on the fixed energy space. High radial derivatives of the shear are not used.

\paragraph{Applying the comparison}

Use $\mathbf b=\mathcal A U'$, distinguishing it from the order $b$. We claim with one angular derivative
\begin{equation}\label{eq:laboratory-12}
\begin{aligned}
 U'&=D_{\mathbf b}+\mathcal V(b+1),\\
 \left.U'_z\right|_{|m|=1}&=-\epsilon R(\nabla\mathbf b)_r/\ell^2
                                          +\mathcal V(b+3/2),\\
 U'|_{|m|=2}&=\epsilon\,\mathcal L_2\mathbf b+\mathcal V(b+3/2).
 \end{aligned}
\end{equation}
The operator $\mathcal L_2$ on $s$ has uniformly bounded $L^2$ norm with all slow coefficient derivatives, in particular no unbounded differentiation in $s$.

Here are details about the first-order expansion used in \eqref{eq:laboratory-12}. In primed components parametrize nonzero solenoidal tests by planar solenoidal flux and unrestricted axial flux, adding
\begin{equation}\label{eq:laboratory-13}
-\epsilon r\partial_\theta^{-1} N Z_z
\end{equation}
in the angular component. Use the same subtraction from the actual $Y'$ to get its planar solenoidal part. In these operations the $\epsilon$ buys one weak order. The angular inverse is bounded and cancels the angle derivative. Edge fluxes are unchanged. For a nonzero-mode planar solenoidal flux the squared normal trace in sector $m$ divided by $|m|$ is bounded by the interior norm squared, by pairing with the harmonic power. Replacing $\beta_m(|k|)^{-1}$ by $|m|^{-1}$ therefore loses at most a term of order two on slow tests. Indeed with boundary value one the Dirichlet energy is at least $|m|$. Testing with $r^{-|m|}$ cut off between $1/|k|$ and $2/|k|$ gives an excess bounded by $C k^2(1+|\log |k||)$ when $0<|k|\le1/2$, uniformly for $|m|\ge1$ (the cutoff cross cost follows by harmonicity). For larger $k$ use the bounded relative difference. The same bounds with slow time derivatives follow from the variational equation. Every load differentiated in the mass coefficient is bounded by a constant times the axial energy square root, and this energy is at most the excess. No gap uniform in the angular index is needed. Use $\lambda$ for the actual signed longitudinal frequency on the screw cylinder, so $|k|=e|\lambda| R_0/\ell$ with $\lambda=b n-dm$ in the lattice notation of \S\ref{sec:metric}. For $0<x=|k|\le e$, $x^2(1+|\log x|)\le e^2(1+H)$ by monotonicity. For $e\le x\le1/2$ this expression is at most $C e^2(1+H)|\lambda|^2$. The bounded relative error for $x>1/2$ is absorbed by $C e^2|\lambda|^2$. At $x=0$ the symbol is exact. Division by the two Dirichlet energies, each at least $|m|$, gives the inverse-symbol error with these bounds relative to $1/|m|$. For differentiated estimates the variational derivatives with zero Dirichlet trace have energy norm at most a constant times the undifferentiated axial energy norm by induction, since each mass derivative is a bounded multiple of the same mass. The first derivative of the minimum energy pairs the mass derivative with the minimizing function twice, since its variations have zero trace. Further derivatives therefore also cost the squared axial energy norm by the preceding bound. This proves the same relative error after inversion and any fixed number of slow derivatives, including the smooth scalar factor $1/\ell$. The factor $1+|\lambda|^2$ costs only two slow derivatives in the diagonal pairing. These estimates include arbitrarily small nonzero frequencies. Only for a specified finite set of angular indices, such as $m=0,\pm1$, may one use the positive minimum of the nonzero absolute longitudinal frequencies in that finite union of shifted lattices.

Using \eqref{eq:laboratory-13} in \eqref{eq:laboratory-4}, the $\alpha$ term costs order at least two on slow tests, by the axial bound for the exterior. One may estimate on the test side only for this step. The twist term with $\epsilon G_\omega$ does too, or at least order $3/2$ as needed below. To see the stronger estimate, it is diagonal in $m,n$ and the integral pairs axial and azimuthal components with a factor $r$, giving a multiple of $m k \int_1^\infty r |f|^2 dr$ on a scalar exterior potential $f$, with bounded scale factors. For $|m|=1$ this costs $C |k|(1+|\log |k||)$ on unit normal flux, by the harmonic majorant to $1/|k|$ and the tail bound there, or the Bessel formula. For $|m|\ge2$ the integral is bounded by $C|f(1)|^2/(|m|-1)$ and $|f(1)|\le|b_0|/|m|$. The same holds after slow derivatives by the complex estimate for \eqref{eq:laboratory-5}. On $|m|=1$ one may use the tail at $1/e$ instead, with the fixed frequency gap. The remaining remainder of \eqref{eq:laboratory-5} costs order two. The only exterior contribution needed at first order is $\epsilon G_\kappa$ on the flat extensions, uniformly bounded with simultaneous translates. The corresponding interior term is $\epsilon G_1$. Both shift the angular index by one in either direction. All these estimates hold by testing the bilinear forms with slow functions, moving slow differentiations onto the tests. When needed the normal trace of the planar solenoidal part is taken through the bounded planar trace map, not from the general interior $L^2$ space.

It follows that the projected part in the column computation on $U'$ differs from $y'_\#$ by terms of order $b+1$ from \eqref{eq:laboratory-13}, the two metric shifts and the already smaller feedback \eqref{eq:laboratory-7}. To check this directly, subtract the variational equations on the product of the planar and axial spaces, after inserting \eqref{eq:laboratory-13} in both arguments. The zeroth-order column metric is uniformly invertible there, with slow derivatives. The term involving the test correction differentiates only known right sides or tests. The difference in the transport part between $y'_\#$ and $T_c U'$ has order $b+2$ except for coefficient multiplication by the two shear differences of \eqref{eq:laboratory-8}. Indeed priming gives the advective derivative
\[
\eta\partial_\sigma+W^*\partial_\theta+\epsilon S N ,
\]
and axial-column shear and the time derivative of the priming change are $O(\eta)$. When applying \eqref{eq:laboratory-11}, the two shear differences in the strip times $U_r$ can first be moved to the left on $U'-D_{\mathbf b}$. These operators have norm $o(1)$ with bounded slow derivatives, hence their identity perturbation has an inverse of the required class. On $D_{\mathbf b}$ the same terms have order $b+2$ by \eqref{eq:laboratory-8}. This proves the first line of \eqref{eq:laboratory-12}, with its angular derivative. In particular
\begin{equation}\label{eq:laboratory-14}
Y'_\#=Y_{\mathbf b}+\mathcal V(b+1)
\end{equation}
since the shear errors on the translation itself cost order two.

For the second harmonic, only the two metric shifts can contribute to order one on the translation. Terms \eqref{eq:laboratory-13} preserve angular index. Use \eqref{eq:laboratory-14} in the shift terms, solve the column projection and apply \eqref{eq:laboratory-11} and the small strip inverse just described, \emph{retaining} that inverse in $\mathcal L_2$. These are uniformly bounded operators as asserted. For the first harmonic axial equation, \eqref{eq:laboratory-13} on a purely axial test gives precisely $-\epsilon N\phi_{\mathbf b}$ in the projected covector, modulo order $b+2$. In fact the planar defect in the covector at the translation is $\nabla_\perp\phi_{\mathbf b}$. Pair it with \eqref{eq:laboratory-13} and integrate in angle and $s$. The metric shifts have no first harmonic on the translation. The direct axial identity is consequently
\[
\ell^2\Omega\partial_\theta U'_z
    =-\epsilon N\phi_{\mathbf b}+
          \ell^2(B-B_c)U_r+\mathcal V(b+2)\quad (|m|=1).
\]
The strip coefficient times the order-one \emph{error} in $U_r$ requires care. Its $L^2$ bound alone would not provide another power. But the radial first harmonic of $U'$ is bounded in the transverse sup testing sense on $r\ge1/2$, by $\operatorname{div}_*(M u)=0$, the angular bound and the one-dimensional $H^1$ estimate for $rM U_r$ there. Explicitly the radial derivative is the sum of $-M\partial_\theta U'_\theta$ and $-\epsilon r N(M U'_z)$. One may use the bounded integral operator from the derivative and a radial moment to the continuous representative. Hence this strip term in the first harmonic has order $b+2$. Since $N\phi_{\mathbf b}=R\Omega(\nabla\mathbf b)_\theta+O(\delta)\mathbf b$ and $\Omega$ is bounded below, the axial line of \eqref{eq:laboratory-12} follows, even with remainder of order $b+2$. In particular
\begin{equation}\label{eq:laboratory-15}
(Y_z)_{|m|=1}=-M B_c\mathbf b_r/A_1
       -\epsilon M\Omega R(\nabla\mathbf b)_\theta/\ell^2
                 +\mathcal V(b+3/2).
\end{equation}
For this last bound use that the radial error $U_r-\mathbf b_r/A_1$ in the first harmonic has order $b+1$ also in the sup testing sense on the outer half. The radial divergence argument applies to the difference because $M(D_{\mathbf b})_\perp$ is planar solenoidal. Multiply by $B$ using \eqref{eq:laboratory-9}, and on the inner half use $\|B\|_\infty=O(\epsilon)$. The same sup argument works for individual higher fixed angular indices if needed.

\subsubsection{Mean stress at a translation}

The pressure on the edge in the mean equation satisfies
\begin{equation}\label{eq:laboratory-16}
\delta^{-1}\partial_s P(1)\in\mathcal V(b+1/2).
\end{equation}
To see this take a mean flux test with $Z_z=2g_*(s,\sigma)$ and $Z_r=-\epsilon r\partial_s g_*$, $Z_\theta=0$. The exterior pairing in \eqref{eq:laboratory-4} is the boundary pressure pairing, by \eqref{eq:laboratory-1}. The flat mean term has two factors of order $\epsilon$ by the radial trace and \eqref{eq:laboratory-7}, allowing a logarithm. The mixed first-order curvature term has an extra half power by \eqref{eq:laboratory-5} on the mean test. The twist and $\alpha$ terms preserve the mean and each has at least order one on top of \eqref{eq:laboratory-7}. The remainder has order two. Dividing by $\epsilon$ proves \eqref{eq:laboratory-16}, constants in $s$ being irrelevant. The same reasoning shows that the exterior feedback on a first harmonic transverse test from $Y_0$ through that first-order curvature term has order $b+5/2$, using \eqref{eq:laboratory-7} and the half power on a slow test in the mean space. In this application the operators are transposed. For precision, the form on the mean slot has norm gain on slow frequencies, so after applying the adjoint to a slow test in the other slot we need the gain for the resulting slow \emph{mean} test. This follows by splitting the mean output at $|n|=e^{-a}$ with any small fixed $a>0$. On the low part the first moment gains $e^{(1-a)/2}$ by \eqref{eq:metric-2}. On the high part all fixed derivatives are bounded by the uniform first-order operator and its translate bounds on smooth inputs. Taking arbitrarily many derivatives there and then $a$ arbitrarily small yields the stated order, including all fixed slow derivatives of the transpose.

From the radial and the corrected axial component of \eqref{eq:laboratory-1}, using \eqref{eq:laboratory-3}--\eqref{eq:laboratory-15},
\begin{equation}\label{eq:laboratory-17}
\begin{aligned}
 P_r &= j\tau-k w+\mathcal V(b+2),\\
 \ell^2(D-d_s)w&=-\delta^{-1}\partial_s P +\mathcal V(b+1/2).
 \end{aligned}
\end{equation}
For the first line use the size $\delta\epsilon$ of the averaged radial errors. In the second, the shear mismatch $(k+\ell^2 B)l/\eta$ costs order $b+1$ even in the strip, by \eqref{eq:laboratory-2} in the sup testing norm and its width. The contribution of $G_1$ is the first harmonic of $Y_z$, of order $b+1/2$ by \eqref{eq:laboratory-9},\eqref{eq:laboratory-15}, since the projection error is divided by $\epsilon$. The remaining metric terms cost $O(\eta/\epsilon)$ on the nonzero input, and at most order $\epsilon$ on $y_0/\epsilon$. This explains the importance of removing the constant frame rotation.

For a bounded smooth radial function $a$ with $a=O(r)$ at zero, independent of $s,\sigma$, we have
\begin{equation}\label{eq:laboratory-18}
\int_0^1 a(r)(Y'_0)_\theta\,r\,dr/\epsilon
      =\mathcal B_a\mathbf b+\mathcal V(b+1/2),
\end{equation}
where $\mathcal B_a$ is bounded on $L^2_s$ with bounded slow coefficient derivatives. To prove this note first that on these moments one may omit $M-1,H_r^*,L$ from \eqref{eq:laboratory-3}, at cost $\mathcal V(b+1/2)$ by \eqref{eq:laboratory-7},\eqref{eq:laboratory-9} and the pressure majorants for $W_s/\delta$. The latter has order $O(\epsilon)$ plus a decaying layer term on the core and is bounded with slow derivatives on the strip. Thus we need the moment of $D\tau$.

The moment of $\partial_s\tau$ with weight $a$ or $a d$ has order $b+1/2$. Indeed replace $2\tau$ by $P_r$ against these weights at that accuracy using \eqref{eq:laboratory-17}, \eqref{eq:laboratory-9} and the support of $j-2$, also after the $s$ derivative. Integrate by parts in $r$, using \eqref{eq:laboratory-16} and $\partial_s P\in\mathcal V(b+1)$ from \eqref{eq:laboratory-17}. The derivative of $r a d$ divided by $r$ has $L^2_r$ norm $O(1+1/\sqrt\delta)$ by $d_r=B/\delta$. This proves the claim, using no boundary value at zero. It follows by the bounded zero-mean primitive in $s$ that the only contribution to the moment of $D\tau$ at this accuracy comes from the spatial mean of $\partial_\sigma\tau$. Take now the $s$ mean of the moment of \eqref{eq:laboratory-6}. In $A l/\eta$ replace $A/M$ by $2\ell$ to this accuracy by \eqref{eq:laboratory-7}, \eqref{eq:laboratory-9}, \eqref{eq:laboratory-8} and $A_2=R_0+O(\delta)$. The remaining mean is zero by \eqref{eq:laboratory-2}. The term $f$ is a bounded operator on $\mathbf b$ to this accuracy by \eqref{eq:laboratory-14} and the expression after \eqref{eq:laboratory-6}. This proves \eqref{eq:laboratory-18}. The potentially large factor $\delta^{-1}$ in the original mean tangential displacement is therefore absent from the first-harmonic feedback. Allowing a general slow derivative loss on that feedback, even if accompanied by $1/H$, would not give this conclusion.

\subsubsection{The regular translation equation}

Test \eqref{eq:laboratory-4} with $Z_f=((Y_f)_\perp,0)$ for a smooth normal test $f=f(s,\sigma)$, in the notation \eqref{eq:laboratory-10}. It is solenoidal in three dimensions. In the planar diagonal interior term replace the covector of $Z_f$ by
\[
(j f_\theta/A_2,-j f_r/A_1)-\nabla_\perp\phi_f
                     =:C_\perp D_f-\nabla_\perp\phi_f .
\]
Combining with the zero-frequency exterior term $1/\ell$ on first-harmonic fluxes, the gradient contributes exactly
\begin{equation}\label{eq:laboratory-19}
\epsilon\int (N\phi_f)Y_z .
\end{equation}
Indeed the boundary terms cancel by the trace formula, and the otherwise missing axial part of the gradient gives \eqref{eq:laboratory-19} by solenoidality. Under the angular integral
\[
\int C_\perp D_f\cdot M(T_c U')_\perp
       = \int (j U'_\theta,-j U_r)\cdot (Z_f)_\perp .
\]
This holds even without planarity of $M U'_\perp$, by integrating by parts in angle and using $r\Omega_r/A_1=R\Omega_R/A_2$. Thus the corresponding part of the left of \eqref{eq:laboratory-4} cancels and leaves $+\int k U'_z(Z_f)_r$ on the right.

Use normalized angular measure and $r\,dr$ in the section. The resulting equation on $\mathbf b$ has the form
\begin{equation}\label{eq:laboratory-20}
\eta\,\ell F(1)\,\mathsf R\,\partial_\sigma\mathbf b
  +\eta\,a(s,\sigma)\,\mathsf R\,\nabla\mathbf b
  +\eta\,\mathcal D(\sigma)\mathbf b
  +\eta\,\mathcal B(\sigma)\mathbf b\ \in\ \mathcal V(b+5/2).
\end{equation}
Here $a$ is real scalar, bounded with all fixed slow derivatives. $\mathcal B$ has bounded $L^2_s$ norm with those coefficient derivatives (simultaneous translates for $s$). $\mathcal D$ is a real selfadjoint translation-invariant multiplier commuting with $\mathsf R$ of order at most two uniformly with time derivatives. Use the fixed gluing of the transverse vectors throughout. We give the error accounting to distinguish this equation from a formal low-frequency expansion.

\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}In $\int C_\perp D_f\cdot M(y'_\#-T_c U')_\perp$ the term $\eta\partial_\sigma D_{\mathbf b}$ gives the first term of \eqref{eq:laboratory-20} plus a bounded term with factor $\eta$. Indeed $f_\theta \mathbf b_r-f_r\mathbf b_\theta=f\cdot\mathsf R\mathbf b$ and $M=\ell A_1 A_2$. The term $\epsilon S N D_{\mathbf b}$ likewise gives a real scalar times $\eta\mathsf R\nabla\mathbf b$ plus a bounded term. Both replacements by the translation cost order $b+3$ by \eqref{eq:laboratory-12}. The angular and shear differences \eqref{eq:laboratory-8} are bounded terms after the same replacements. In the strip, the radial error in $U_r$ has the extra sup estimate proved after \eqref{eq:laboratory-15}, so its product with the shear difference costs order $b+3$ as well. The remaining local priming terms on $U'_z$ cost order $b+3$.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}In $+\int k U'_z(Z_f)_r$ substitute \eqref{eq:laboratory-12}. The derivative gives a real scalar coefficient times $\eta f\cdot\mathsf R\nabla\mathbf b$ since the angular mean of $f_\theta(\nabla\mathbf b)_r$ is half that expression, and $\epsilon\int |k|r\,dr=O(\eta)$. The error costs order $b+5/2$ by \eqref{eq:laboratory-9} and the stronger order-two remainder after \eqref{eq:laboratory-14}. In \eqref{eq:laboratory-19} use \eqref{eq:laboratory-15}. The part on $B_c$ contains $(\nabla f)_\theta\mathbf b_r$ and lower order terms, with coefficients $O(\eta)$ by the same integral bound. Transfer the derivative onto $\mathbf b$ and the bounded coefficient. The other part gives
\[
-\epsilon^2 c_*(\sigma)\int \nabla f\cdot\nabla\mathbf b
                           +\mathcal V(b+5/2),\qquad
     c_*=\frac{1}{2\ell^2}\int_0^1 R_0^2 r^2\ell^2\,r\,dr.
\]
Here the coefficient $M R^2\Omega^2$ in the integral can be replaced by $R_0^2 r^2\ell^2$ by \eqref{eq:laboratory-9} and $\Omega-\ell=O(\delta)$. $R_s$ and $\Omega_s$ are $O(\delta)$ with slow derivatives. This term belongs to $\eta\mathcal D$. In particular there is no uncontrolled variable second-order term at the retained accuracy.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}The part of the first interior shift $\epsilon G_1$ acting on $Y_0$ uses only the planar components. Its radial input has order $b+2$ by \eqref{eq:laboratory-3}, \eqref{eq:laboratory-7}, before the factor $\epsilon$. On the angular component the moment \eqref{eq:laboratory-18} applies, because the coefficient of $Y'_{0,\theta}$ after including $Z_f$ and removing $\epsilon$ differs by $O(\sqrt\delta)$ in radial $L^2$ from a smooth multiple of $r$ with bounded slow derivatives. In fact $G_1$ uses $DP_\kappa^{R_0}(R\nu)$ in the transverse block and its leading expression is linear in $R\nu$. Use \eqref{eq:laboratory-8},\eqref{eq:laboratory-9} in the other factors, including $\zeta$ whose deviation from $2\ell$ has the same radial bound (the strip term is harmless). Hence this contribution belongs to $\eta\mathcal B$ plus order $b+5/2$. The mixed exterior term on $Y_0$ has already been estimated after \eqref{eq:laboratory-16}. The remaining first shifts, interior and exterior, see only the second harmonics. By \eqref{eq:laboratory-12}, the corresponding flux is $\epsilon$ times a bounded operator with coefficient derivatives on $\mathbf b$ plus order $b+3/2$. For the normal trace here and in \eqref{eq:laboratory-14} use the planar solenoidal part obtained with \eqref{eq:laboratory-13}. For the second harmonic the correction \eqref{eq:laboratory-13} costs order $b+2$ since its axial input has order $b+1$. Its remaining planar coefficient may be projected onto the fixed planar solenoidal space before taking the normal trace. This gives a bounded operator into the boundary norm and preserves the weak remainder. Consequently the first shifts contribute bounded terms after division by $\eta$, with the stated remainder. The full $G_2$ and $\mathcal B$ of \eqref{eq:laboratory-5} use only $Y_{\mathbf b}$ to this accuracy by \eqref{eq:laboratory-14}. On the exterior take just its transverse flux, since the actual normal trace differs at order $b+1$. These terms have bounded coefficient derivatives with the cost $O(\eta)$.

\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}In the exterior, the $\alpha$ and $\mathcal C$ parts of \eqref{eq:laboratory-5} cost at least order $b+3$ using the flat axial gains on the two first harmonics. For $\mathcal C$, only one such gain is necessary in terms with one $\delta\sqrt{\eta}$. When it is on the input instead of the test side use the frequency splitting of \eqref{eq:laboratory-16} on its transpose. Equivalently replace $Y$ there by its first harmonic translation flux by \eqref{eq:laboratory-7},\eqref{eq:laboratory-14} since the coefficient cost without that gain is of order two. For $\alpha$ the other angular sectors vanish and the full two gains can be used, one on each slot. The remaining diagonal flat exterior correction $1/(\ell\beta_1)-1/\ell$, and the twist correction with $\epsilon G_\omega$, see just the first harmonic normal fluxes. They are selfadjoint real forms invariant under translations and constant transverse rotations, with symbols on those traces bounded by $C\eta(1+n^2)$ including slow time derivatives, by the estimates following \eqref{eq:laboratory-13}. Replace each trace by $\ell^2 R_0$ times the corresponding $b_\theta$ or $f_\theta$ at the boundary, at cost order $b+3$ by \eqref{eq:laboratory-10},\eqref{eq:laboratory-14},\eqref{eq:laboratory-9}. This gives the rest of $\eta\mathcal D$. For clarity, evaluating the rotation-invariant exterior scalar form on the two angular projections intertwines the transverse rotations with angular shifts, so the resulting matrix multiplier commutes with $\mathsf R$. One does not need an even scalar symbol on the twisted lattice.

All operators grouped in $\mathcal B$ can be taken at fixed $\sigma$, with no derivatives of the unknown in time. Terms that differentiate a weak error in time are included in that error by duality. This proves \eqref{eq:laboratory-20}.

Multiply \eqref{eq:laboratory-20} by $-\mathsf R/(\eta\ell F(1))$. The multiplier part becomes skew, commutes with differentiation in $s$, and the first-order part is a real scalar transport up to a bounded term. The adjoint terminal-value equation on a bounded slow interval for this operator has a smooth test solution with subpower bounds at every fixed order for every such forcing. Indeed project onto a finite translation-invariant Fourier cut, solve backwards, and estimate in each integer spatial Sobolev norm by pairing the leading scalar derivative and integrating it once by parts. The multiplier contributes zero, and all differentiated bounded operators are bounded by the simultaneous-translate estimates. The constants in the resulting Gronwall inequalities are uniform. Higher time derivatives follow from the equation and the uniform order-two bound. Weak compactness in all the fixed norms supplies a solution. A smooth extension to a larger interval with cutoff can be used in the test on the zero-extended primitive. Equivalently extend coefficients by smooth extensions preserving the skew, scalar and bounded decompositions and solve on a slightly larger interval. Derivatives at glued endpoints can be matched by a bounded half-line extension at all orders. Coefficients depending on the unknown have not been used in this adjoint solve. Testing \eqref{eq:laboratory-20} proves
\begin{equation}\label{eq:laboratory-21}
\mathbf b\in\mathcal V(b+1/2),\qquad
                         U\in\mathcal V(b+1/2).
\end{equation}

\subsubsection{Pressure gain for the entire mean}

In particular $f$ of \eqref{eq:laboratory-6} now has order $b+1/2$. Set $p_0=P-P(1)$ and $Z=Mw$. Differentiate $P_r$ along $D$ in \eqref{eq:laboratory-17}. The two terms $j L w$ and $-(D_c k)w$ cancel, leaving
\[
D P_r=-j A l/\eta-k(D-d_s)w+\mathcal V(b+1/2).
\]
In $\partial_r D p_0$ add $d_r P_s$ and subtract $d_r\partial_s P(1)$. The last term has order $b+1/2$ by \eqref{eq:laboratory-16}. The combination with \eqref{eq:laboratory-17} uses $k+\ell^2 B$. Its error on the strip is acceptable since $P_s/\delta$ has order at least $b-1$ in the sup testing convention on the outer half by \eqref{eq:laboratory-16},\eqref{eq:laboratory-17} and radial integration. Thus the strip error costs order $b+1$ in $L^2_r$ by width. Similarly we can replace $j$ by 2 on $l/\eta$ using \eqref{eq:laboratory-2}. In particular \emph{no} division by the vorticity at the outer edge occurs. With
\[
D=\partial_\sigma+d\partial_s,\quad B_0=M/(2 A),\qquad
     A_0=M/\ell^2,
\]
we get
\begin{equation}\label{eq:laboratory-22}
\begin{aligned}
 B_0\partial_r D p_0&=\frac{1}{r\delta}\partial_s I Z+E_1,\\
 D Z&=-A_0\partial_s p_0/\delta+E_2,\qquad
                    E_1,E_2\in\mathcal V(b+1/2).
 \end{aligned}
\end{equation}
Here $D(Mw)=M(D-d_s)w$ exactly. The pressure itself with trace subtracted has polynomial bounds by $P_r$ and the radial Poincaré inequality, and its endpoints are negligible by \eqref{eq:laboratory-1} on the compact primitive. In these formulas one can absorb all endpoint terms from negligible interpolations. Weak derivatives of compact polynomial fields also suffice. Extend $d,B_0-1/4,A_0-1$ in slow time with compact support, small in all fixed slow derivative norms and in $\delta$ times the corresponding first radial derivative norms of $d$. The latter follows from $B=\delta d_r=o(1)$ \emph{outside the thin strip only}. Inside the main transition, $B$ is not small. We address this qualification next.

\paragraph{Flattening the negligible-width drift for the pressure estimate}

Take $\widehat d$ equal to $(D_*+v)/\ell^2$ from \eqref{eq:means-2} also in the final strip. Its difference from $d$ costs $C\rho/\delta$ there with slow derivatives, and $\delta\partial_r\widehat d$ is uniformly small everywhere. Use $\widehat D=\partial_\sigma+\widehat d\partial_s$ in \eqref{eq:laboratory-22}. The change in the first equation uses
\[
(d-\widehat d)\partial_s(p_0)_r+
            (d_r-\widehat d_r)\partial_s p_0 .
\]
The first term costs order $b+3$ by \eqref{eq:laboratory-17}. For the second use the same sup estimate as above on the strip with the $\delta^{-1}$ factor included. This gives order $b+1$. In the second equation the change of drift is already small as an operator on slow testing. This is the drift used in the pressure estimate below. No smallness of $\partial_r B_0$ or $\partial_r A_0$ is needed, and both $B_0-1/4,A_0-1$ are uniformly small with slow derivatives even on the strip, by \eqref{eq:laboratory-6},\eqref{eq:laboratory-8}. The compact extension requirements in the preceding paragraph are applied with this replacement.

\paragraph{The transposed estimate}

Multiply the two unknowns and errors in \eqref{eq:laboratory-22} by $e^{-\sigma}$ on the interval and use zero extensions. Write $\mathfrak D=1+\widehat D$, and retain $p_0,Z,E_i$ for the weighted fields. Then $H_0=\mathfrak D p_0$ has trace zero at one, and the form for $H_0$ on test $\psi$ with trace zero at one is
\begin{equation}\label{eq:laboratory-23}
\begin{aligned}
  \langle B_0 \partial_r H_0,\partial_r\psi\rangle
  +\langle\mathfrak D^{-1} A_0\,\delta^{-1}\partial_s\mathfrak D^{-1}H_0,
                       \delta^{-1}\partial_s\psi\rangle
  =\langle E_1,\partial_r\psi\rangle+
       \langle\mathfrak D^{-1}E_2,\delta^{-1}\partial_s\psi\rangle .
 \end{aligned}
\end{equation}
Use $r\,dr$ throughout. In particular the $I Z$ term has been integrated in $r$ before moving $\partial_s$ onto the test, with no edge term.

For any slow test $g_*$ as in the definition of $\mathcal V$, the adjoint equation for testing $\partial_r H_0$ admits a solution $\psi$ with both $\partial_r\psi,\delta^{-1}\partial_s\psi$ in the same slow test class. Here are details to justify the uniformity claimed from the argument of \S\ref{sec:pressure}. Pass to axial particle labels as in \eqref{eq:pressure-4} for the drift $\widehat d$, write $J$ for the axial Jacobian, $c$ for the change in radial derivative, $\widehat L=\partial_r+c\partial_\ell$ in particle labels (here $\ell$ in $\partial_\ell$ is the particle label), $D_0=1+\partial_\sigma$ in those labels and $P_*=D_0^{1/2}$. Substitute $H_0=P_*u,\ \psi=P_*^\sharp v$, with the adjoint root in label time. The left side of \eqref{eq:laboratory-23} is
\[
\langle J B_0\widehat L P_*u,\widehat L P_*^\sharp v\rangle
 +\langle D_0^{-1}(A_0/J)P_*^{-1}\delta^{-1} u_\ell,
                                     P_*^\sharp\delta^{-1} v_\ell\rangle .
\]
This is exactly \eqref{eq:pressure-5}, with $\widehat L$ in place of $L$, $\delta^{-1}\partial_\ell$ in place of $\partial_\ell$, and $\delta c$ in place of $c$ in every commutator after the rescaling. All derivatives in $(\sigma,\ell)$ of $\delta c$ are small, including order zero, by the smallness of $\delta\widehat d_r$. The reference coefficient $1/4$ only changes the positive constants, so \eqref{eq:pressure-4} gives coercivity in
\[
\|\widehat L u\|_2^2+
                    \|D_0^{-1}\delta^{-1}u_\ell\|_2^2 .
\]
The weight $r$ multiplies both integrands and is independent of time and axial labels. The weighted radial Sobolev space with zero trace at one controls the interior $L^2$ norm by integrating from one, using $\int_0^1 r|\log r|\,dr<\infty$.

For the adjoint, use right side $\langle\partial_r(P_*u),g_*\rangle$. In Eulerian variables it is a sum of two fluxes against $\partial_r u,\delta^{-1}\partial_s u$. Their slow derivatives and time orders zero and one respectively cost only fixed derivatives of $g_*$ as in \eqref{eq:pressure-10}, since $[\delta c,P_*]$ has order $-1/2$. The adjoint coefficients of the form have precisely the bounds \eqref{eq:pressure-11} for the same indices, since transposition exchanges the two derivative indices and preserves the time orders. In detail the two Eulerian derivatives used in the commutations are \emph{unscaled} $\partial_s,\partial_\sigma$. The two derivatives in the flux form are $\partial_r,\delta^{-1}\partial_s$ and commute with them. All multipliers and adjoints in the flux coefficients have bounded fixed derivatives except that $c$ there occurs only as $\delta c$. If $d_r^{\rm ind}=0,d_s^{\rm ind}=1$, a coefficient on indices $i,j$ has time order $1-d_i^{\rm ind}-d_j^{\rm ind}$. A commutation either differentiates a coefficient, with smallness, or introduces an unscaled $\partial_s$ and gains one time order by the commutator, also with smallness. Further commutations preserve the first gain as in \eqref{eq:pressure-11}. Thus for a fixed number $m$ of unscaled slow differentiations the differentiated flux errors paired in the energy bound cost $o(1)$ times the sum of energies through $m$ in norm, plus subpower data bounds. In the no-gain case the single extra time derivative needed uses at most the one slow derivative not on the unknown. In the other cases the number of added unscaled $s$ derivatives does not exceed the number of commutations. This proves the absorption exactly as in \eqref{eq:pressure-12}, without radial weights other than the common measure. Use the same finite frequency compression in the unscaled Eulerian variables. The coercive form theorem applies also to the transpose. Pass to a weak limit with these estimates. The argument concerns only finitely many orders at once. Equivalently along the sequence choose the maximum controlled order increasing slowly so that every fixed bound holds at subpower cost. If using a finite-regularity solution as test, convolve in $(s,\sigma)$ at scale $e^{B'}$ for sufficiently large fixed $B'$. Convergence through the finite orders used by the polynomial fields costs $O(e^{B'-o(1)})$ and all fixed slow derivative test bounds persist along the diagonal. Fixed derivatives beyond any one Sobolev order control the half powers and the extra time order in returning to $\partial_r\psi,\delta^{-1}\partial_s\psi$. This proves the test assertion.

Apply this assertion to \eqref{eq:laboratory-23}. We get $\partial_r H_0\in\mathcal V(b+1/2)$ and hence $H_0\in\mathcal V(b+1/2)$ by the bounded radial primitive. To recover $Z$ without losing $\delta^{-1}$, also test $H_0$ by the functional
\[
\langle \mathfrak D^{-1} A_0\,\delta^{-1}\partial_s
                          \mathfrak D^{-1} H_0,g_*\rangle .
\]
After $H_0=P_*u$ this uses the scaled axial flux derivative of $u$ with a slow right-hand side, because $\partial_s=J^{-1}\partial_\ell$ in labels and the root commutes with $\partial_\ell$. The same transpose estimate applies. Thus $Z,w\in\mathcal V(b+1/2)$. By the first equation of \eqref{eq:laboratory-22} and \eqref{eq:laboratory-2} now $l/\eta$ has this order too. Equation \eqref{eq:laboratory-6} with \eqref{eq:laboratory-21}, followed by scalar transport inversion, gives $\tau\in\mathcal V(b+1/2)$. Iterating \eqref{eq:laboratory-21} and this implication from a finite lower order gives
\begin{equation}\label{eq:laboratory-24}
u\in\mathcal V(\infty).
\end{equation}
This uses the spatially compact control of the terminal primitive, not just the adjoint equation for $w$ in \eqref{eq:observation-2}.

\subsection{The metric terms for the constructed family}\label{sec:labgeometry}

Use the actual metric in \eqref{eq:laboratory-1}. No assumption on the second transverse derivatives of the shape enters \eqref{eq:laboratory-4}--\eqref{eq:laboratory-24}. Here are the changes required for the family \eqref{eq:iteration-15}.

\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}The identities for $M,j,k,D_c,L$ and \eqref{eq:laboratory-1}--\eqref{eq:laboratory-4} are exact up to the same negligible errors. In \eqref{eq:laboratory-5} put the true correction to the boundary position into the compact extension, at fixed boundary angle and axial variable. By \eqref{eq:iteration-14} its value and tangential derivatives after subtracting the Moser gauge are $O(\eta)$, so the collar expansion and exterior estimates are unchanged. For the nominal radius $r_b$, use the radial scaling indicated above, matching the true edge radius $R(r_b)$. In unscaled label coordinates the zero-axial-frequency harmonic trace ratio is $r_b/(\ell|m|)$ on normal flux, the boundary integral uses $r_b\,d\theta$, and $\phi_f(r_b)=r_b(Y_f)_r(r_b)/\ell$. Thus the cancellation in \eqref{eq:laboratory-19} is exact. In all bounded remainders the radius variation $O(\rho)$ may simply be charged. Constants depending on the length perturbation are treated as in \S\ref{sec:laboratory}.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}In \eqref{eq:laboratory-8} the three differences are $N,rN_r,-(T_*)_r/\ell^2$ respectively, all $O(\eta)$ \emph{throughout}, by \eqref{eq:iteration-8} and the sharp versions above. In particular the strip inverse need not be used. The integrals \eqref{eq:laboratory-9} follow from \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2} and \eqref{eq:profiles-1}--\eqref{eq:profiles-3},\eqref{eq:iteration-1} (with $K_*e=o(\delta)$). On a fixed inner half $\|B\|_\infty=O(K_*e)$, sufficient for its weak order in \eqref{eq:laboratory-15}. The bounds used on $W_s/\delta$ follow from the proof of \eqref{eq:coefficients-1}. In \eqref{eq:laboratory-6} we have $A=2+o(1)$ also at the edge by the exact $\Omega=F/R^2$ formula and $F/a=1+O(\rho)$.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}The primed metric has in addition to $G_1$ of \S\ref{sec:laboratory} a first harmonic after division by $e$, including possible axial coupling, uniformly bounded and of size $O(\sqrt\delta)$ in $L^2_r$ with fixed slow derivatives. This follows from the radial-column bound $O(Q_d)$, $\int Q_d^2 r\,dr=O(\delta)$ and \eqref{eq:iteration-14}. In $f_\#$ of \eqref{eq:laboratory-6} it just adds a bounded operator on $Y_\#$. On mean inputs a first harmonic has no mean. Its order-one contribution in \eqref{eq:laboratory-12} shifts angular index, hence as before only the second harmonic receives one from the translation among the nonzero modes. The first axial harmonic has the same stronger order-two remainder. In \eqref{eq:laboratory-17} the new axial row evaluated on $Y_{\mathbf b}$ costs order $b+1/2$ after removing $e$, by the radial $L^2$ bound and the uniform pointwise bound of \eqref{eq:laboratory-10} on the coefficient of $\mathbf b$. On the difference in \eqref{eq:laboratory-14} its operator norm suffices. Nothing changes in the proof of \eqref{eq:laboratory-18}, where $f$ is only required to have a bounded coefficient on $\mathbf b$ with the indicated error. In \eqref{eq:laboratory-20} the additional mean feedback including on $Y_{0,z}$ costs order $b+5/2$ directly, testing against the pointwise bounded coefficients of $Z_f$ and using \eqref{eq:laboratory-7} with this $L^2_r$ bound. The shifted second harmonic uses the same bounded-operator argument for $\mathcal L_2$. In particular no extra derivative in $s$ is introduced in any term absorbed into $\eta\mathcal B$. These arguments use no regularity of weak tests in the transverse variables.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}For \eqref{eq:laboratory-22}--\eqref{eq:laboratory-23} flatten $d$ to $\widehat d=(D_*+v)/\ell^2$ using \eqref{eq:means-2}. The difference is $O_*(e^3)$ on the strip and vanishes elsewhere, and $\delta\widehat d_r=o(1)$ by \eqref{eq:profiles-1}--\eqref{eq:profiles-3},\eqref{eq:iteration-1}. Its effect is covered by the same width and radial integral estimates. Thus \eqref{eq:laboratory-24} holds for \eqref{eq:iteration-15}.

\section{Velocity measurements along a material trajectory}\label{sec:fiber}

The quadratic form in \eqref{eq:observation-3} involves the symmetric derivative of the primitive. To determine which components it sees, we first keep a material label fixed. The zero-pairing limit gives a particularly simple class of velocities. Constant shear then allows an explicit calculation of the polarizations. We return to the sign of the measurements for moving trajectories in \S\ref{sec:launch}.

In these sections $d$ or $d_*$ used as a shear scale is distinct from the axial coordinate rate. A velocity written as $Y$ on a single fiber denotes a wave velocity.

\subsection{A family of projected covectors and the radial drift}\label{sec:drift}

In \eqref{eq:observation-3}, fix a material point. Write $M=DY$ in Cartesian label components, $c=c_0\ne0$ the initial density and $J=\det M>0$. For linearly independent label covectors $e,f$ perpendicular to $c$, take the direction $\xi=p e+f$. A limit of principal displaced velocities after rescaling is
\begin{equation}\label{eq:drift-1}
y_p(q)=\mathbb P_{(M^{-t}\xi)^\perp}\,M^{-t} e .
\end{equation}
For the proof use $\xi_t=\xi+t c/|c|^2$, $u_0=(\xi_t\times e)/t$. The projected covector input at this displacement is exactly $e$ modulo $\xi_t$, by the triple product. At $t=0$ the generator $A_0$ vanishes on $\xi^\perp$. On the changed plane its norm is bounded by $P |t|$ by the restricted skew form. The solution starting at $u_0$ changes by at most $P Q$ on the interval when $P Q|t|\le1$, by variation of constants applied to the increment. Applying $A_0$ to that increment costs $P' |t|$. Thus its physical velocity differs from \eqref{eq:drift-1} by an arbitrarily small prescribed inverse polynomial at polynomial cost, whenever the norms, inverse direction bounds, $1/|c|$, $|p|$ and the time are polynomial. Normalize $\xi_t$ to use the degree-zero symbol. Normalize the displacement if necessary, paying the square of the size factor in the observation. This is an approximation in the actual plane-wave tests of \eqref{eq:observation-3}, not an assertion about an independently forced velocity.
There is a uniform drift estimate for this particular family, even through the taper. Use the chart's initial cylindrical coordinates before any fixed torus rescaling. Let $e=e_r$ and $f=(0,1,-c_\theta(0)/c_z(0))$. Here $c$ denotes the chart current vector of \S\ref{sec:coordinates}, at a material label with $c_z>0$ (take a polynomial lower bound when the polynomial costs are needed). Its direction agrees initially with that of the density used for \eqref{eq:drift-1}. The frozen-in law and advection of covectors imply that the current chart covector at time $q$ is
\begin{equation}\label{eq:drift-2}
(p+\rho(q),\,1,\,-c_\theta(q)/c_z(q)),\qquad
           \rho'=-h_1+h_2\,c_\theta/c_z,\quad \rho(0)=0 .
\end{equation}
Indeed its angular entry is fixed since $r$ is constant and the coefficients are independent of angle. Its pairing with the transported current stays zero. Insert the resulting axial entry in \eqref{eq:rays-1}. $\rho(q)$ is independent of $p$.

On the region of \eqref{eq:coefficients-1} with $d_0>\eta$, on the blending strip, and on the main transition take $d_*=d_0,\mu,d_1$ respectively. In all these regions,
\begin{equation}\label{eq:drift-3}
c_*d_*\le \rho'\le C d_*,
             \qquad 1\le \sqrt{1+(c_\theta/c_z)^2}\le C .
\end{equation}
For the first two cases the current ratio is $O(d_*)$ and $h_1=-(1+o(1))d_*$, $|h_2|\le C d_*$. For the main transition with $2-d_1\ge.03$ use \eqref{eq:coefficients-2}. The ideal expression for $\rho'$ is
\[
d_1-B_1(d_1)^2/(2-d_1)\ \ge\ d_1\,\frac{.05}{d_1+.05}.
\]
The change is $o(1)d_1$ since $h_2=O(d_1)$ and the ratio error is $o(1)$ in this range. On the edge $2\Lambda\le.029$ the sharper estimate \eqref{eq:coefficients-2} gives a small ratio, while $h_2=o(1)$. In the overlap of the thresholds use the first argument down to $2-d_1=.028$. This covers arbitrarily small positive $c_z$ there. At small radii where $d_0\le\eta$ we do not claim \eqref{eq:drift-3}.

Here $d_1=D_b$ and the actual threshold for the second case is $2\Lambda=.029$.

\subsection{The frozen shear equation}\label{sec:waves}

The following explicit frozen calculations concern a local velocity equation, including its continuous extension to zero pairing. We use them only for the indicated frequency rows. The large argument calculation is written for $0<\omega\le3$. In a smaller or larger open inclination interval retain $t>1/4$ with $\omega t<1$, with fixed margins, as specified in the applications. Use positive shear ratio $5.5\le k\le6.5$ when discussing small $d>0$. Take $h=(-d,-kd)$ and $c=(0,kd,2-d)$ in \eqref{eq:rays-1} with identity metric and $t=0$ there. The following elementary polarization property is useful. For $0\le c_*<1$, $s_*=(1-c_*^2)^{1/2}$ and $m=c_*e_r-s_*e_z-i e_\theta$,
\begin{equation}\label{eq:waves-1}
Z\mapsto (m^t Zm)_{\theta\in I}
\end{equation}
is injective on the complex symmetric traceless matrices for every open azimuth interval $I$. Indeed the harmonics $0,\pm1,\pm2$ have as coefficients nonzero constant multiples of $Z_{zz}$, circular combinations $Z_{xz}\pm i Z_{yz}$, $Z_{xx}-Z_{yy}\pm 2iZ_{xy}$ times, respectively, $s_*^2,s_*(1\pm c_*),(1\pm c_*)^2$, by expansion. A trigonometric polynomial zero on an interval is identically zero by multiplying by a power of the phase and counting roots.

\subsubsection{Exact velocity formula}

Write $F=-d(\nu+k\beta)$, $L=(2-d)\beta+kd\nu$. Use only $\nu+k\beta\ge c_*>0$. The radial covector satisfies $\dot\rho=-F$. In the orthonormal ordered frame $e_r$, $n=(0,\nu,\beta)$, $e=(0,\beta,-\nu)$ put
\[
Y=(u_1,-\rho u_1,u_2),\quad D=1+\rho^2,\quad
       a=L/F,\qquad b=2\beta/F.
\]
The new $u_1,u_2$ are velocity entries. With primes denoting derivatives in $\rho$, the system is
\begin{equation}\label{eq:waves-2}
(D u_1)'=-b u_2,\qquad u_2'=a u_1 .
\end{equation}
Indeed in the moving two-plane basis of \eqref{eq:rays-3} the velocity components are $L D^{-1/2}J v$ if $v$ denotes the displacement components there. They are also $(D^{1/2}u_1,u_2)$. Differentiating and using $L-J_h=2\beta$ gives \eqref{eq:waves-2}. Conversely solutions yield principal displacements by this inversion whenever $L\ne0$.

For any such real velocity profile $Y(\rho)$, consider the observation as a function of initial radial frequency $p$,
\[
f(p)=\int_0^Q S(q):K(p-Fq)\,dq,\qquad K=Y\otimes Y .
\]
We also allow the symmetric product of two solutions, real or complex, of the same equation \eqref{eq:waves-2}. It is a fixed linear combination of real squares by polarization. With $\widehat K(l)=\int e^{-il\rho}K(\rho)\,d\rho$ interpreted as a tempered distribution,
\begin{equation}\label{eq:waves-3}
\widehat f(l)=\widehat S(Fl):\widehat K(l).
\end{equation}

Here $S$ is a compactly time-supported symmetric traceless tensor in $L^2$ and $Q$ the interval length. Use $l>0,\omega=-Fl,\lambda=\omega/d$.

\subsubsection{Small and bounded frequencies}

Fix any large numerical $\lambda_*$ and suppose $0<\lambda\le\lambda_*$. A finite number of explicit waves suffice. Use
\[
\alpha=1-(1+k^2)d/2,\qquad a=\alpha b-k,\qquad
 \beta/\nu=-d b/(2+k d b),\quad \nu>0 .
\]
These follow from the definitions. For $j=0,1,2$ choose $a b=-j(j+1)$, taking $b=0$ for $j=0$ and both roots of $\alpha b^2-k b+j(j+1)=0$ for the other two. All roots are uniformly bounded, distinct within each pair, with $a$ bounded away from zero. Write
\[
P_0=1,\quad P_1=\rho,\quad P_2=\rho^2+1/3,\qquad
  Q_j=P_j\arctan\rho+R_j,\qquad (R_0,R_1,R_2)=(0,1,\rho).
\]
Then $(D P_j')'=j(j+1)P_j$ and the same equation holds for $Q_j$ by substitution. Use the mixed velocity dyad with first solution $y=(P_j',-\rho P_j',aP_j)$ and second solution formed the same way from $Q_j$. Up to polynomial terms, its matrix in the $(e_r,n,e)$ frame is
\[
y y^t\arctan\rho+\frac{P_j}{2D}(y z^t+z y^t),\qquad
       z=(1,-\rho,0)^t .
\]
For another row take $a=0$ and $u_1=1/D,\ u_2=0$ in \eqref{eq:waves-2}, using its square. The zero value of $L$ will be removed by a small change after the estimate.

For $l>0$, divide each Fourier row by $\pi e^{-l}$. For the mixed rows replace $\rho^m\arctan\rho$ by
\[
-i(-i)^m\sum_{j'=0}^m
        \frac{m!}{(m-j')!}\,l^{-1-j'}
\]
and $\rho^m/D$ by $(-i)^m$. This follows from $\widehat{1/D}=\pi e^{-|l|}$ by differentiation and $\partial_\rho\arctan\rho=1/D$. For twice the last square row the radial and $n$ block after division is
$\left(\begin{smallmatrix}1+l&i l\\i l&1-l\end{smallmatrix}\right)$,
by differentiating the transform of $1/(c^2+\rho^2)$ in $c$ at one. All polynomial terms have support at $l=0$ in frequency.

Here is an explicit determinant computation for the resulting rows. Use the limiting frame at $d=0$, $n=e_\theta,\ e=-e_z$, expressing a complex traceless symmetric test in coordinates
$(S_{rr}, S_{nn}, -i S_{rn}, -i S_{re}, S_{ne})$. Transform each row back to this common frame, a fixed linear operation depending smoothly on the angle, and put $l=\lambda/(\nu+k\beta)$. In each pair $j=1,2$ replace the two mixed rows by the constant and linear coefficients of their affine interpolant in $b$. In order, take the twice-square row, the $j=0$ mixed row, both interpolated rows of $j=1$, and the constant interpolated row of $j=2$. At $d=0$ the determinant of these five rows is
\begin{equation}\label{eq:waves-4}
-64 k\frac{(\lambda+2)
            (\lambda^4+9\lambda^3+27\lambda^2+27\lambda+9)}
                   {\lambda^{10}}.
\end{equation}
For the algebra, the first row is $(1+\lambda,1-\lambda,-2\lambda,0,0)$. Each mixed row, writing $T$ for the matrix after the substitutions above, is
$(T_{11}-T_{33},T_{22}-T_{33},2iT_{12},2iT_{13},2T_{23})$. In the pairs reduce $b^2$ to $k b-j(j+1)$ after substituting $a=b-k$. Expanding along the first row gives \eqref{eq:waves-4}.

\subsubsection{Large frequencies}

For $\lambda\ge\lambda_*$ choose $\beta=\omega t$, $\nu=\sqrt{1-\beta^2}$ with $t$ in the closed interval $[.27,.30]$. Then $\nu$ is bounded below, $l=\lambda/(\nu+k\beta)\asymp\lambda$, $b=-2t l$, $a=b+O(1)$, and
\[
\mu=\sqrt{a b-1/4}=2 t l+O(1).
\]
The latter estimates also hold after one or two derivatives in $t$ at fixed $\omega,\lambda$ for the differences shown. In \eqref{eq:waves-2} put $s=\operatorname{arsinh}\rho$ and $u_2=(\cosh s)^{-1/2}z(s)$. Then
\[
z''+(\mu^2-\tfrac14\operatorname{sech}^2s)z=0,\qquad
 D^{1/2}u_1=\frac{(\cosh s)^{-1/2}}{a}(z'-\tfrac12\tanh s\,z).
\]
Take $z(0)=1,z'(0)=i\mu$. Write $z=A_+e^{i\mu s}+A_-e^{-i\mu s}$ with $z'=i\mu(A_+e^{i\mu s}-A_-e^{-i\mu s})$. Variation of constants gives $|A_+-1|+|A_-|\le C/\mu$ and $|A_\pm'|\le C\operatorname{sech}^2s/\mu$ on the entire line, by integration in either direction. With $e_1(s)=\operatorname{sech}s\,e_r-\tanh s\, n$, this yields
\begin{equation}\label{eq:waves-5}
\begin{gathered}
K(\rho)d\rho=Y Y^t d\rho
    =\left[e^{2i\mu s}m(s)m(s)^t+
       \sum_{j=-1}^1 e^{2ij\mu s}E_j(s)\right]ds,\\
m=e-i e_1(s),\quad
       \|E_j\|_\infty+\|E_j'\|_1\le C/\lambda .
\end{gathered}
\end{equation}
We are squaring a complex solution without conjugation. This is permitted by the polarization in \eqref{eq:waves-3}. In particular \eqref{eq:waves-5} contains no nonoscillating contribution of order one.

After multiplication by $e^{-i l\sinh s}$, the integrals of the $E_j$ terms are $O(1/\lambda)$ uniformly. On a fixed bounded interval use the sup bound. Outside a sufficiently large such interval integrate by parts, since the phase derivatives there are bounded below by $c\lambda\cosh s$ with second derivatives at most $C\lambda\cosh s$. This also bounds the tails for the main term by $O(1/\lambda)$ and identifies the improper integrals with the distributional transform on the positive frequency neighborhood in question, by locally uniform convergence.

For $c=2\mu/l$ we have $c=4t+O(\lambda^{-1})$ bounded away from one on the high side. The main integral has two nondegenerate stationary points $s_\pm=\pm\operatorname{acosh}c$. With $\Phi(c)=c\operatorname{acosh}c-\sqrt{c^2-1}$ the result is
\begin{equation}\label{eq:waves-6}
\widehat K(l)=\left(\frac{2\pi}{l\sqrt{c^2-1}}\right)^{1/2}
     \sum_{\pm}e^{\pm i(l\Phi(c)-\pi/4)}
                 m(s_\pm)m(s_\pm)^t+O(\lambda^{-1}).
\end{equation}
For clarity, localize in disjoint fixed-size neighborhoods of these points, applying integration by parts off them. By Taylor expansion and a smooth change of variable with uniformly bounded derivatives and inverse derivatives one writes the phase as its critical value plus or minus $l x^2/2$. The Jacobian at zero is $(c^2-1)^{-1/4}$. Subtract the amplitude at zero times a cutoff equal to one there. The remainder is $x$ times a uniformly smooth compactly supported function and costs $O(l^{-1})$ by one integration. The cutoff quadratic integral differs from the full Fresnel value by $O(l^{-1})$ by integration on its tails. This proves the stated uniform form.

The derivative in $t$ of $\Phi(4t)/(\nu+k\omega t)$ is uniformly positive. Indeed $4\Phi'(4t)> \Phi(4t)/t$ and the logarithmic derivative of the denominator is at most $1/t$. Both strictness and bounded denominators hold on the entire closed parameter region, including $\omega=0$. Thus the squared norm after contracting \eqref{eq:waves-6} with a fixed complex symmetric traceless test $W$ and integrating in $t$ against a smooth nonnegative cutoff positive on the interior has its interference term bounded by $C|W|^2/\lambda^2$ by one integration by parts. The error from the remainder after squaring is $O(|W|^2\lambda^{-3/2})$.

The two diagonal terms have sum at least $c_2 |W|^2/\lambda$ for a uniform $c_2>0$ and large enough $\lambda_*$. To see this, replace $c$ by $4t$ with relative scale error $O(1/\lambda)$ in the dyads and weights (absolute on unit matrices). Already on the positive branch the unit covector has components
\[
\left(\sqrt{1-(4t)^{-2}},\ \nu/(4t),\ \omega/4\right)
\]
in the fixed frame $(e_r,e_\theta,e_z)$. The azimuth varies over an open interval. The complex polarization is a circular polarization on its orthogonal plane, differing from the one in \eqref{eq:waves-1} at most by a phase or conjugation with the choice of orientation constant. Thus $m^t Wm$ cannot vanish on that interval unless $W=0$, by the five harmonic coefficients used for \eqref{eq:waves-1}. Compactness of the parameter region $0\le\omega\le3,\ 5.5\le k\le6.5$ and the unit sphere of complex tests gives a uniform lower bound. Choose $\lambda_*$ once so the errors are absorbed. This proves that some $t$ gives a lower bound $c\lambda^{-1/2}|\widehat S(-\omega)|$ for \eqref{eq:waves-3}.

\subsection{Energy and analytic continuation of the measurements}\label{sec:energy}

For real solutions of \eqref{eq:waves-2}, $F\ne0$, write $K=Y\otimes Y$. They satisfy
\begin{equation}\label{eq:energy-1}
F\partial_\rho |Y|^2=2Y_r\, h\cdot Y.
\end{equation}
Indeed $|Y|^2=D u_1^2+u_2^2$, so its derivative times $F$ is $-2F\rho u_1^2+2(L-2\beta)u_1u_2$, which is the required expression.

Suppose a holomorphic function on a fixed complex neighborhood of $[-2,10]$ has a bound polynomial in $R\ge2$. Negligible here means $O_N(R^{-N})$ for every $N$ if $R$ tends to infinity and tending to zero if $R$ is bounded.

A holomorphic function with these bounds that is negligible on $[-2,-1]$ is negligible on all of $[-2,10]$. Here are details of the quantitative step. Start with a small fixed disk centered at $-3/2$ of radius $r$ inside the neighborhood, and interpolate on $m$ equally spaced points of the diameter segment of radius $r/8$. On the disk of radius $r/8$ the interpolation polynomial is bounded by $C^m$ times the segment sup by the factorial denominators of the Lagrange products. The remainder from the Cauchy integral on the circle of radius $r$ is at most $C(2/7)^m$ times the larger bound, by comparing the products on the two circles. For a prescribed final power take $m$ a sufficiently large multiple of $\log R$ and use the negligible segment bound. For bounded $R$, take a limit first for each fixed $m$ then let $m$ grow. This gives negligibility on a disk. Propagate to the desired compact segment by finitely many overlapping disks and the three-circles inequality with fixed radii, at each step retaining negligibility against polynomial bounds.

The three-circles inequality follows by applying the maximum modulus bound to $f^n z^m$ on annuli centered at zero, choosing integral $m$ so that $m/n$ tends to the exponent equalizing the two boundary bounds. Take $n$th roots. If a boundary maximum vanishes the conclusion follows by identity. This proof applies unchanged to fixed disk chains on an analytic continuation and, by Cauchy's formula, gives the derivative estimates on smaller disks. It also applies to subpower global bounds and power smallness with an attenuated strictly positive exponent, by taking the number of interpolation points a sufficiently small fixed multiple of the logarithm of the large parameter.

\subsection{Continuation of the velocity products}\label{sec:continuation}

For \eqref{eq:waves-2} the rows solve a finite system with polynomial coefficients after using $\omega\partial_\omega$. Indeed $X=(u_1,\rho u_1,u_2)^t$ satisfies
\[
(1+\rho^2) X'=(B\rho+C)X,\qquad
       (B\rho+C)X=
       \begin{pmatrix}-2\rho X_1-bX_3\\
                      X_1-\rho X_2-b\rho X_3\\
                      a X_1+a\rho X_2\end{pmatrix}.
\]
The tensor square obeys the same form with $B_2=B\otimes I+I\otimes B$ and similarly for $C_2$. For $Z=\widehat{X\otimes X}$, $\mathcal L=l\partial_l$, Fourier transformation gives
\[
\mathcal L^2 Z=l^2 Z-(I+B_2)\mathcal L Z+i l C_2 Z .
\]

The same calculation applies by polarization. On the real $\rho$ axis the coefficient matrix for $X$ on changing the independent variable to $\operatorname{arsinh}\rho$ is bounded by $C(1+|a|+|b|)$. Thus on compact parameter sets all solutions have polynomial growth with a common power. Every extra $\rho$ derivative at infinity saves one power by the equation. The transformation to \eqref{eq:continuation-1} below is justified also off zero by taking sufficiently many derivatives before Fourier transformation. In particular
\begin{equation}\label{eq:continuation-1}
(\mathcal L Z,\mathcal L^2 Z)
     =(\mathcal L Z,(l^2+i l C_2) Z-(I+B_2)\mathcal L Z) .
\end{equation}
This first-order log-frequency system is entire in $\log l$ for fixed coefficients, by iterating its integral equation on bounded disks.

\subsection{Spanning at positive scaled frequencies}\label{sec:spanning}

Use \eqref{eq:waves-2} with $0<d\le2$, $k\ge0$, $\alpha=1-(1+k^2)d/2\ge0$, and either $\alpha>0$ or $k=0$. Put
\[
\begin{gathered}
D_b=(1+kdb/2)^2+(db/2)^2,\quad
 \nu=(1+kdb/2)/\sqrt{D_b},\quad \beta=-db/(2\sqrt{D_b}),\\
F=-d/\sqrt{D_b},\quad a=\alpha b-k,\quad l=\lambda\sqrt{D_b}.
\end{gathered}
\]
Here $b$ is real initially and $\lambda>0$ is fixed. Use $n=(0,\nu,\beta),e=(0,\beta,-\nu)$, and $Y=u_1(e_r-\rho n)+u_2 e$. The two real solutions are initialized by $(u_1,u_2)=(1,0),(0,1)$ at $\rho=0$. Include the three square and mixed Fourier rows at argument $l$. \emph{Claim.} As $b$ ranges over any nonempty open interval these rows span the dual of the complex traceless symmetric matrices. This refers to the velocity ODE even at $L=0$ and the limit $d=2,k=0$. In actual wave applications sufficiently close nonzero $L$ is required for realization with a polynomial displacement.

Indeed off Fourier argument zero the rows are analytic in complex $b$ and on the logarithmic cover of complex $l\ne0$. Before the changes of frame and substitution of $l$, this follows from the ODE in \S\ref{sec:continuation} in \eqref{eq:continuation-1}. At fixed positive $l$ the data and their first log derivatives are holomorphic in $b$ on each bounded region. On the real $\rho$ axis the ODE in $\operatorname{arsinh}\rho$ of \S\ref{sec:continuation} gives uniform polynomial bounds there and the original equation gives decay by one power per derivative in the tails. Integrate enough derivatives to define the Fourier transforms on compact positive-frequency intervals. Continue these data by the regular analytic ODE with polynomial matrix in $l,b$ there. This continuation is joint, so differentiating in the parameters commutes with it.

Suppose a fixed traceless symmetric $S$ annihilates the rows on the interval. Continue to $b_0=k/\alpha$ if $\alpha>0$, $b_0=0$ otherwise, with $a=0$. A loop in $b$ around just one simple nonreal zero of $D_b$ gives a second identity at this same parameter with
\[
(n,e,l)\longmapsto(-n,-e,-l).
\]
Both direction signs are important. In what follows use the original $n,e,l$ at $b_0$ when denoting components of $S$ and the value of $l>0$.

At $a=0$,
\[
Y_1=(e_r-\rho n)/(1+\rho^2),\qquad Y_2=e-b\rho Y_1 .
\]
The first square divided by $\pi e^{-l}$ gives
\[
(S_{rr}+S_{nn})/2+l(S_{rr}-S_{nn})/2+i l S_{rn}=0.
\]
Together with the continued identity this gives $S_{rr}=S_{nn}=E$, $S_{rn}=iE/l$. The mixed row divided by the same scalar gives $S_{re}+iS_{ne}+b S_{rn}=0$ since multiplication by $\rho$ differentiates the first Fourier row by $i\partial_l$ \emph{before} substituting $l$. The continued equation gives $S_{ne}=0$, $S_{re}=-b S_{rn}$. Thus
\[
S= E\{I-3ee^t+i(e_r h^t+h e_r^t)/(l F)\},
                \qquad h=(0,-d,-kd)=F(n-b e)\quad\text{at }b_0.
\]
The rows for \emph{all} $b$ annihilate $I+i(e_r h^t+h e_r^t)/(l F)$, by \eqref{eq:energy-1} and polarization, since the product $l F=-d\lambda$ is constant. This holds on continuation by analyticity. Consequently $E\ne0$ would require that $e e^t$ alone, with $e$ fixed at its original value at $b_0$, annihilate all the rows.

Differentiate the mixed equation for this fixed tensor in $b$ at $b_0$. Write $c_*=(\partial_b n)\cdot e=d/(2D_b)>0$ there. The derivative of its scalar integrand is
\[
\alpha\arctan\rho-c_*\,\rho/(1+\rho^2).
\]
Indeed $e\cdot Y_1=0$, $e\cdot Y_2=1$ at the point, and $\partial_b u_{2,1}=\alpha\arctan\rho$ follows by integrating \eqref{eq:waves-2}. There is no term from varying $l$ since the undifferentiated scalar integrand is identically zero. On the other sheet both $e\cdot Y_2$ and the differentiated first factor reverse sign, so the same expression is used at $-l$ with analytic continuation. Since the transform is $i\pi e^{-l}(c_*-\alpha/l)$ on the positive axis, the two identities give $c_*-\alpha/l=c_*+\alpha/l=0$, impossible. This proves the claim. In particular any compact parameter set within these hypotheses, with $\lambda$ in a compact subset of $(0,\infty)$, has a positive uniform spanning bound using finitely many inclinations by continuity. For weak shear tending to zero use \eqref{eq:waves-4} on bounded positive scaled frequencies, since the branch points of $D_b$ escape to infinity.

\section{Recovering both signs of the measurements}\label{sec:averages}

A bound from above on each quadratic form leaves open the possibility of a large negative value. An average over neighboring trajectories can be tested by the preceding laboratory estimate. The angular averaging in the presence of oscillatory crossings requires a separate argument.

\subsection{Low inclinations}\label{sec:launch}

Here we use the weak laboratory result \eqref{eq:laboratory-24}. The consequence is on the actual moving fibers. Parameterize a sequence of material points in the disk with $r$ and $c_z$ at least inverse polynomial. These lower bounds can later be chosen with arbitrarily large fixed exponents. We may pass to subsequences. Use $D_*=d_*$ of \eqref{eq:drift-3}, or $d_0$ in the inner part. Use the following regimes for the tangential entries $(n,k)$ of the covector in \eqref{eq:rays-1}, given at one time with size bounded above and below.
\par\noindent\textit{1.}\enspace $D_*/\eta$ is bounded or at most subpower, and $|k|\le\eta e^{-o(1)}$ (here $e=\epsilon$).
\par\noindent\textit{2.}\enspace $D_*/\eta$ grows at least as a fixed inverse power, and on the trajectory $|h\cdot(n,k)|\ge c D_*$ of one sign, with $|\tilde c\cdot(0,n,k)|\le D_* e^{-o(1)}$. One may shrink the fixed positive constant $c$.

\begin{lemma}[Two-sided estimates]\label{lem:launch}
Under failure of \eqref{eq:observation-3}, \emph{every} such observation and every polarized observation is negligible in absolute value, for polynomially bounded initial radial frequency and polynomially bounded displacements. If $\tilde c\cdot(0,n,k)$ is at least inverse polynomial in modulus this permits arbitrary real initial velocities in the plane at polynomial cost. The statement extends by continuity to the velocity equations at zero pairing. The scope includes fixed bounded $b$ in \eqref{eq:waves-2} with $F$ bounded away from zero relative to $d$ in the limiting strong or weak model, provided the corresponding direction in the weak-shear region is chosen with axial entry $O(D_*)$. We distinguish the letters $e=\epsilon$ and $e$ for a direction by context.
\end{lemma}

Here are the details. For estimates on the prescribed sequence one may take small neighborhoods of the radius of inverse polynomial width, and time extensions a little beyond the endpoints. Use the rates in \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2}, in particular $W$ uniformly positive, and extend their slow coefficients with fixed derivative bounds, retaining the small bounds through each fixed order. For example extend $W,S/\delta$, their radial derivatives by the same linear extension in $\sigma$, keeping constant terms, extend the chart or its metric coefficients similarly and evolve the two transport densities. The spatially constant rotational and axial biases can be kept throughout. On these neighborhoods the tangential covector and its transport enjoy the following stability. $n$ is constant, $k$ changes by $o(1)(|k|+D_*+\eta)$ in the indicated regimes, and its fixed slow parameter derivatives at fixed elapsed angle are bounded by $C_j(|k|+D_*+\eta)$, by the triangular equation in \eqref{eq:rays-1} and the small estimates on $t$. Specifically $|t_2|=o(\eta)$, $|t_1|=o(\eta)(D_*+\eta)$ by the $rW_s$ formulas of \S\ref{sec:coefficients} (in the innermost disk use $rW_s=O(\eta r)$ and $r\lesssim \epsilon H$ when $d_0\le\eta$). The relative size of $h$ changes by $o(1)$ in regime 2, using the slow perturbations there and the fact that the leading strip coefficients are independent of slow variables. Thus the drift of regime 2 persists on a sufficiently small extension, including for all axial and angular positions at emission with the indicated fixed tangential entries. The vorticity bound there persists as well, by the small coefficients and \eqref{eq:coordinates-1}. When $D_*$ is subpower the bound is automatic. In regime 1 use $|h|+|\tilde c_\theta|=O(D_*+\eta)$, also with slow derivatives. All required radial derivatives of the extended data have polynomial bounds, with exponent for a fixed radial order independent of the number of slow derivatives by the construction of \S\ref{sec:laboratory}. In taking an inverse polynomial radial neighborhood across a regime boundary one can simply preserve these inequalities by the derivative bounds with a margin. Only a common positive shear scale at the central radius is used in this argument.

For each ray of regime 2 choose its emission time either at the zero of its radial frequency, if that zero occurs on a fixed smaller extension, or at an arbitrary interior time in the other case. In the latter case $|p(q)|\ge c' D_*/\eta$ on a still smaller extension containing the prescribed interval, and $|p(q)|$ there is comparable to $|p_*|$, its emission value. In taking an ensemble of emissions in this second case, restrict the emission times to a sufficiently small fixed slow neighborhood of the chosen time so this lower bound persists. This is possible because the drift differs from its constant leading value by $o(D_*)$ over the whole interval. For regime 1 use an arbitrary emission time, since the maximum variation of the radial frequency is at most subpower.

Take the two basis solutions at emission, parameterized smoothly as in \eqref{eq:rays-3}. Use the volume measure of the material labels and a smooth nonnegative cutoff in slow emission time, identically one near the selected time, with support in the chosen extension. Include a radial cutoff equal to one on a smaller neighborhood, vanishing outside the chosen neighborhood, with polynomial radial derivatives. Fix the polar frequency entries at emission to those of the selected ray. Every observation from this ensemble is bounded above by a negligible quantity, because transporting emissions to time zero costs a polynomial. For this last fact on the extension one may use directly the following estimates.

At a \emph{laboratory} receiver of this ensemble change its integration variable from emission time to elapsed angle $v$ $v=\int_{q_*}^q W\,dq$, with density $\eta/W_*$ in place of $d\sigma_*$ in absolute value, since the history at fixed receiver is independent of the chosen emission time $q_*$. At fixed $v$ all the slow variables along the ray are differentiated by the ODE with right side $\eta(1,d)/W$, $d=S/\delta$, on intervals $|v|\lesssim1/\eta$. They have uniformly bounded fixed slow derivatives. Angle dependence at an intermediate point is exactly the receiver angle minus the intermediate backward angle. On the rays emitted at zero radial frequency, $|p|\asymp D_* |v'|$ at elapsed angle $v'$ from emission, and the slow derivatives are $O_j(D_* |v'|)$. On rays with no nearby crossing use the uniform lower bound above and the corresponding derivative bound $C_j D_*/\eta$. In regime 1 use the subpower derivative bound even if a crossing occurs. It follows that $\cos\psi$ and the inverse radial scale in \eqref{eq:rays-3} have relative derivative costs bounded by subpowers. In regime 2 with $D_*\to0$, $|k|\le D_* e^{-o(1)}$ follows from the hypothesis and $\tilde c_z$ bounded below there. In all cases each fixed slow derivative of the amplitude matrix in the angle clock has \emph{integrated norm} at most subpower, by \eqref{eq:rays-3}, the preceding bounds and
\[
\int D_* \cos\psi\,dq\le C(1+H)
\]
on regime 2. This remains valid for one angular derivative. A radial derivative instead permits a fixed additional polynomial. No fast-time derivative of the metric oscillations is taken here.

For the undifferentiated propagator, using the positive $P_0^{-1}$ energy in \eqref{eq:rays-3} makes the $L P_0 J$ part skew, with metric variation bounded by $C(\eta+|\dot\psi|)$, of integral $O(1+H)$ on drift rays. The first harmonic metric perturbation is $O(\epsilon r+\eta)=O(D_*)$ there. In regime 1 use $O(D_*+\eta)$ for that perturbation and shear. For regime 1 when $D_*/\eta$ is unbounded subpower, use the same drift estimate. $h_1/D_*\to-1$, $k$ small, $|n|$ bounded below, by \eqref{eq:coefficients-1}. Thus on all regimes the energy growth has an exponential majorant with exponent the \emph{integral of one nonnegative function of total size $O(1+H)$}. Fixed slow derivatives by the variational equations cost that same exponential times subpower factors. Indeed the iterated propagations are on successive disjoint subintervals, and integrals of fixed products of derivatives of the generator are bounded by products of their integral bounds. With one transverse derivative an extra polynomial cost remains independent of the number of slow derivatives. These bounds apply as well to velocity amplitudes by projection and the algebraic metric. If $L$ is small it is not necessary to divide by it here.

After the change to elapsed angle the smooth emission cutoff has the same slow derivative bounds and eliminates moving endpoints. Integrate against $\eta\,dv/W_*$, extending the cutoff by zero. The resulting squared velocity tensors pushed to each instantaneous chart have bounds through one transverse derivative and every fixed slow derivative with \emph{one common polynomial exponent}. One may extend and cut off in receiver time on a slightly larger interval for testing. In \eqref{eq:observation-3} the spatial label measure with factor $J$ becomes $M$ times chart volume. Testing the averaged tensor against $S_V$ therefore costs only one derivative by integration by parts on the compact transverse support and periodic axis. The derivatives of the moving frame, coefficients and cutoffs used in this formula respect the same type of bounds, using $1/r$ polynomial. It follows from \eqref{eq:laboratory-24} after dividing by a common polynomial that the ensemble integral of the observations is negligible. Since the positive part is negligible uniformly, so is the integrated negative part. All evaluations have polynomial Lipschitz constants in emission parameters and labels by the derivative estimates and the polynomial input bounds of \eqref{eq:observation-2}. A value with either sign of inverse polynomial size would persist on a set of inverse polynomial measure. This proves the absolute assertion on the two diagonal observations. Apply it also to their sum or use the one-sided matrix bound for polarization.

Here we take interior radial cutoffs separated from the disk boundary by at least an inverse polynomial. This covers the stated radii since the current vanishes on the last quarter-strip. The argument does not require any regularity estimates as the selected radius goes to the axis beyond the stated lower bound. For velocity data at zero pairing, the restricted displacement generator is the pairing times an invertible rotated metric on the two-plane. Differentiation of this relation after dividing out the transported pairing gives the continuous velocity extension. Equivalently use an emission displacement proportional to the reciprocal pairing for a nearby nonzero pairing and take the limit, as in \eqref{eq:drift-1}. The pairing at different times is in fixed ratio given by volume factors because covectors and current are transported. The displacement propagation and its fixed parameter derivatives are polynomial even at the zero pairing. Thus arbitrary inverse polynomial accuracy in applying this extension costs only a polynomial.

\subsection{Oscillatory crossings in the moving interior}\label{sec:crossings}

We extend \S\ref{sec:launch}, using \eqref{eq:laboratory-24}. Here we assume
\begin{equation}\label{eq:crossings-1}
D=d_0\le\epsilon^a,\qquad
 \mathcal L=D/\eta\ge\epsilon^{-a},\qquad
       \beta/D\ge\epsilon^{-a}
\end{equation}
for some fixed $a>0$ (one can decrease it). The launch with radial frequency zero has positive tangential entries $(\sqrt{1-\beta^2},\beta)$, $\beta$ bounded away from one and $\beta<.98$. On an open interval of limiting $\beta$ away from certain finitely many values specified below, or on relative intervals for $\beta$ tending to zero, both diagonal and mixed observations are negligible in absolute value if \eqref{eq:observation-3} fails. It is enough that the interval avoid the indicated values on its closure. The choice need not contain any prescribed inclination. The measurement frame uses open intervals. The result here uses the angular clock and launch times in a fixed small extension of the interval. Retain \eqref{eq:observation-2} and the nontrivial polynomial bounds of \S\ref{sec:launch}. We spell out the averaging since merely taking energy bounds for derivatives of a WKB solution in the axial and time variables can lose a power \emph{at every derivative}.

\subsubsection{Variables}

Average in launch time and a smooth positive density on the indicated interval of $\beta$, applying the sign test with a positive definite covariance of amplitudes. For each receiver use the angular clock $t$ and the scaled age $x=D(t-t_*)$. One may take $D$ constant across the small inverse polynomial radial neighborhood as in \S\ref{sec:launch}. We use $x\ge0$ below. For negative ages reverse the orientation of time on the segment, reversing the phase signs and the sign of $p$. The measure is $\eta\,dx/(D W_*)$. At fixed $x$ the launch angle is $\theta-x/D$ relative to the receiver angle $\theta$. Parameterize the intervening evolution by age $\tau\in[0,x]$ so the angle is $\theta+(\tau-x)/D$. The other coordinates change on scale $\mathcal L$ and all their fixed slow derivatives are bounded. In \eqref{eq:rays-3} use the two component displacement and remove the scalar growth by dividing by $(1+\rho^2)^{1/4}$. This substitution also removes the leading real trace term. Scalars of order $\eta$ may remain. The physical velocity recovery has norm $O(\beta/\sqrt{\langle\tau\rangle})$ in the normalized components by \eqref{eq:rays-3} and the projected velocity formula before \eqref{eq:waves-2}. It has the same estimate with derivatives in the slow variables at fixed angular phase.

In fact the pair at age $\tau$ has first entry constant and second entry $\beta+o(1)\beta$, with all fixed relative derivatives in $b=\beta/\beta_*$ on closed intervals where $\beta_*$ is the inclination scale, by \eqref{eq:coefficients-1} and $k'=-t_{\rm shear}\cdot(n,k)$. Also
\begin{equation}\label{eq:crossings-2}
\frac{p(\tau)}{\tau}=\sqrt{1-\beta^2}+k_* \beta+o(1),
\end{equation}
where the limiting weak ratio $k_*$ can be taken as 6 by choosing $K_*\to\infty$ as in \S\ref{sec:launch}. This convention is used here. With fixed $K_*$ there can be a slow change of that ratio in the inner disk, so the same limiting expression should not be presumed for the argument below. The increasing choice, for example, $K_*=\log(2+|\log\epsilon|)$ times a sufficiently large fixed constant, retains \eqref{eq:profiles-1}--\eqref{eq:profiles-3} and \eqref{eq:coordinates-1}. The $K_*/H$ bounds replace $1/H$ in the size of the drift, still $o(\mu)$, and all the additional $K_*\epsilon$ terms meet the same bounds. The uniform ratio estimate for $d_0>\eta$ uses $r/\epsilon\to\infty$ since $H/K_*\to\infty$. The small-radius estimate uses $K_*\epsilon r$ bounded by $C(\eta+K_*\epsilon^2)$ there. The smooth coefficient and polynomial estimates in \S\ref{sec:laboratory} are unchanged.

The errors in \eqref{eq:crossings-2} tend to zero with derivatives in $b$ and in slow receiver arguments, and with $\langle\tau\rangle\partial_\tau$ on the segment. These assertions follow by integration of the scaled drift using smoothness in $\tau/\mathcal L$, the lower drift bound and the small relative variations in \eqref{eq:coefficients-1}. Near $\tau=0$ use the integral average. With $x$ a parameter at fixed receiver position the additional $x$ dependence of all \emph{slow coefficients} on the segment is through starting at the point a slow time $O(x/\mathcal L)$ earlier, so the $x$ derivative on such coefficients at fixed $\tau$ costs $O(1/\mathcal L)$. In the angular clock no angle occurs in the trajectory rates. Fixed angular and transverse derivatives are permitted as in \S\ref{sec:launch}, allowing a further fixed polynomial for one radial derivative independent of slow differentiation count. For \eqref{eq:crossings-2} shrink the radial neighborhoods so the estimates at the central $D$ persist.

Use the positive square root of the two-plane slow energy metric in \eqref{eq:rays-3} to convert its leading skew rotation to a constant quarter turn times $\Lambda/2$. In the angular clock the doubled positive frequency is
\begin{equation}\label{eq:crossings-3}
\Lambda(\tau)=
       \frac{4\beta}{\sqrt{1+F^2\tau^2}}(1+o(1)),\qquad
                        F=\sqrt{1-\beta^2}+6\beta.
\end{equation}
Indeed take $\tilde c\cdot(0,\nu,\beta_{\rm current})\,\cos\psi$ times the square root of the determinant of the slow inverse restricted metric, with the factor two and division by $W$. It has the stated estimates since $D/\beta$ is small. All derivatives specified for \eqref{eq:crossings-2} are valid in \eqref{eq:crossings-3}. The remaining terms in the displacement equation in $\tau$ have order $C/\langle\tau\rangle$, with symbol bounds in $\tau$ on the slow amplitudes. For the basis derivatives use $\dot\psi=O(D/(1+\tau^2)+\eta)$, and for the harmonic perturbation use $\epsilon r+\eta\lesssim D$ in \eqref{eq:crossings-1}. More precisely the harmonic coefficients after division by $D$ have expansions with finitely many harmonics to arbitrary accuracy, by the Taylor argument of \S\ref{sec:powers}. This uses that only the angularly varying metric, not its fast derivative, enters \eqref{eq:rays-3}.

On the three-dimensional complexified space of symmetric covariances the diagonal generator in $\tau$ has entries $i m \Lambda(\tau)/D$, $m=-1,0,1$. Use the circular basis and the identity covariance as the zero state. The remainder is a smooth periodic matrix in angle with the indicated order and bounds. The leading diagonal zero-harmonic entries of this remainder can be propagated at bounded cost. In the two-dimensional equation the symmetric traceless part has zero diagonal in a circular basis, the skew correction is imaginary on that diagonal, and half the trace has total variation cost $O(1)$ in the real exponential. The trace assertion follows by differentiating the scalar normalization in \eqref{eq:rays-3}, which removes $-F\cos\psi\sin\psi$ (using the notation there), and integrating the logarithmic derivative of the slow determinant and the $O(\eta)$ errors. Harmonic corrections to a projected cross product have trace zero. Even a fixed polynomial bound would suffice below provided the common exponent does not grow with the number of slow derivatives.

\subsubsection{Reduction to finitely many transitions}

On $\tau\ge C_0$ with a fixed large $C_0$ all nontrivial denominators
\[
\langle\tau\rangle((m-m')\Lambda+j)
\]
are bounded away from zero by $c\beta$ (zero shift between identical states is excluded). We may therefore eliminate all but the diagonal zero-harmonic coefficients to any fixed power there. Here are details. Work in $\operatorname{arsinh}\tau$ with bounded slow symbols and periodic angle derivative $\langle\tau\rangle/D$. For an off-diagonal or nonzero harmonic entry $b_{m m' j}$ solve its homological equation by division by $i\langle\tau\rangle((m-m')\Lambda-j)/D$, choosing the sign so that the commutator with the large diagonal minus the fast derivative cancels the entry. Use an identity plus that matrix as the change of basis. The matrix and all fixed \emph{slow} symbol derivatives cost $O(D/\beta)$ on bounded inputs. Derivatives of the inverse denominators satisfy the same bounds by \eqref{eq:crossings-3}. In the transformed equation multiplication by the inverse and the slow derivative cost at most the next power of $D/\beta$ on the remaining error. This follows also by writing the equation as $A(I+C)-(I+C)A_{\rm diag}-C'$ before multiplying by $(I+C)^{-1}$, so the large terms in $C$ occur only in the solved homological equation. Iterate with a smooth cutoff zero before $C_0$, one after $2C_0$, leaving all terms on the transition region in the compactly supported remainder. Products and inverses are Taylor expanded to any required power. Retain diagonal zero harmonics exactly to that accuracy. Respect conjugation on real covariance matrices by pairing conjugate entries. At $\tau=0$ the transformation is identity. All errors can be made negligible through any prescribed finite number of ordinary derivatives. The evolution has a common polynomial bound from the skew leading matrix and the integral norm of the remainder, and each parameter derivative costs at most a polynomial by the variation equations. Increase the expansion order first for each such estimate.

If $\beta\to0$, use this construction on the entire interval with no cutoff. At launch take the inverse image in the original variables of the pure zero state of the diagonal system (that is, apply the near-identity basis map to the identity covariance). It is uniformly positive definite in the normalized basis. The emitted tensors may depend on emission angle through the periodic coefficients, with uniformly controlled slow derivatives at fixed angle. The zero branch propagates with the required bounds and the receiver changes of basis have no fast phase in the laboratory variables. Consequently integration in the emission time and inclination gives the slow tensor test of \eqref{eq:laboratory-24}. An equivalent way to use finite-order approximations is to choose orders increasing sufficiently slowly along the sequence, so the covariance uniformly dominates a fixed fraction of the identity and the integrated tests satisfy every fixed required derivative bound. This proves the sign assertion in this range exactly as in \S\ref{sec:launch}.

Otherwise restrict $\beta$ to an open interval with compact closure in $(0,.98)$ avoiding $4\beta$ equal to a positive half-integer. Start in the zero state and expand the compactly supported off-diagonal or nonzero harmonic terms by iterated integration after removing the exact diagonal propagation. On the bounded central segment the primitive of each interaction-picture entry is $O(\sqrt D)$ uniformly on every subinterval. Its phase derivative multiplied by $D$ is $(m'-m)\Lambda+j$, which is bounded away from zero except near finitely many simple roots by \eqref{eq:crossings-3} (at zero age use the excluded thresholds). Divide the interval into those parts and use the second derivative oscillatory estimate or split off windows of width $\sqrt D$ and integrate by parts on the rest. The nonoscillatory coefficients and their first derivatives are bounded there. In the Volterra expansion each two successive integrations gain this factor in sup norm by switching order and integrating the outermost entry over the interval from the next insertion to the terminal argument. In particular the tail after sufficiently many interactions is negligible to any required power, including after the bounded-power costs of the outside propagation. For differentiated estimates the same proof applies by distributing a fixed number of derivatives on a longer finite remainder, charging a polynomial to each differentiated insertion and using the bound on derivatives of the final solution by variation of constants. Terms due to differentiating moving endpoints can be bounded the same way, losing at most the corresponding number of integrations. Alternatively interpolate the sup error with polynomial bounds of double the requested derivative order. The exponents for the finite iterated terms at fixed derivative order are independent of the number of insertions, since their supports are bounded and the number is fixed when taking the limit.

\subsubsection{Angular averaging of the finite terms}

The emission integral includes a smooth weight on slow emission time equal to one on a fixed smaller extension of the prescribed interval, and a smooth density supported in the selected open interval of $\beta$. For a term with insertion ages $0\le t_1\le\cdots\le t_N\le x$, put $t_0=0,t_{N+1}=x$ and let $m_l$ be the state between $t_l,t_{l+1}$ with $m_0=0$. Harmonic $j_i$ at $t_i$ contributes a factor with angle $\theta+(t_i-x)/D$. Thus the total phase multiplied by $D$ is
\begin{equation}\label{eq:crossings-4}
\Phi=\sum_{l=0}^N\int_{t_l}^{t_{l+1}}(m_l\Lambda(t;x)-J_l)\,dt,
                  \qquad J_l=\sum_{i\le l}j_i .
\end{equation}
A reversal of time changes the overall sign. Receiver harmonics themselves are harmless. Amplitudes are smooth with all fixed slow bounds on compact segments after factoring the phases. Higher diagonal corrections retained in the normal form have only slow phases and logarithmic or bounded total size with derivatives. We show that the integrals over this ordered domain and $\beta$ have common polynomial bounds for all fixed slow receiver derivatives, with an additional fixed polynomial for one transverse derivative. It is not sufficient simply to bound a derivative of \eqref{eq:crossings-4} by $C/D$ in the exponential.

On bounded ages first freeze to the limiting \eqref{eq:crossings-3}. On any face merge equal ages, including the two endpoints. Eliminate nodes with zero net transition (both integers unchanged) by ordinary integration of amplitudes if they are free variables. Stationarity in every internal free time on that face requires a nontrivial net transition to be at $\Lambda=l$, $l$ a positive half-integer below 4, and the same applies at $x$ if the final edge has nonzero phase derivative. This includes collapsed terminal edges by using the edge immediately to their left. For a stationary point with no terminal derivative term the terminal edge has zero phase. At the origin fixed jumps contribute no action. Since the limiting frequency is strictly decreasing at positive ages, distinct resonances occur only once. The stationary value is a sum of
\[
a_l\,T_l(\beta),\quad
  T_l=\frac{4\beta\,\operatorname{arcosh}(4\beta/l)-
                   \sqrt{16\beta^2-l^2}}{\sqrt{1-\beta^2}+6\beta},
             \qquad a_l\in\{-2,-1,0,1,2\}.
\]
The coefficient is the jump of the gyro index (left minus right) at that point, taking a zero state after the terminal edge. This follows by telescoping, and the critical time derivatives vanish, so the derivative in $\beta$ of the action is also the derivative of this sum. No nonzero such sum is constant. Take the largest $l$ present, and use its genuine branch term of order $3/2$ at $\beta=l/4$ while smaller-index terms and the denominator are analytic there. There are only finitely many sums. On compact subintervals away from the thresholds, avoid the discrete zeros of all their nonzero derivatives by selecting open intervals with closure disjoint from the zeros. This leaves an open dense set of admissible inclinations. No condition depending on the truncation order of the expansion is needed.

Here is a precise use of this stationary test, including colliding ages. Integrate by parts with the ambient gradient in the free variables on a given face wherever it stays nonzero. Boundary terms are integrals over faces with the restricted phase. Repeating gives arbitrary powers of $D$ off critical points if all face gradients there are nonzero. At a critical point \emph{of the current face in its ambient free variables}, possibly at its boundary, each free jump must individually have zero phase derivative. For the limiting phase, a cluster of coincident times then has each jump at the same resonance, with total gyro jump zero by the just-proved $\beta$ criterion, including the terminal jump when that endpoint is also in the cluster. Free jumps at the origin are excluded by the threshold choice. Terminal points lying at the origin with zero phase on their final free edge pose no issue. A jump already fixed at the origin after taking a face is omitted when counting resonances. Nodes with no transition on that face may be integrated out. Alternatively integrate them between the neighboring bounds, which have no phase dependence through that node. The terminal variable $x$ is retained even with zero terminal edge because the history depends on it.

Near a zero-net cluster define a common coordinate for all its free ages by the signed square root of twice the decrease of
\[
\Psi_l(t;x)=\int_0^t(\Lambda(z;x)-l)\,dz
\]
from its local maximum. This is smooth with strictly positive $t$ derivative by Taylor's formula and the simple critical point. The order inside the cluster is preserved. If the terminal variable is a member of that cluster use the same function at $t=x$ as the new terminal variable, invert it first, then transform other nodes. Its derivative is still bounded below by closeness on compact segments to the frozen expression. If $x$ is free and not in any cluster, a zero terminal edge is mandatory at a remaining critical point and the variable may be left unchanged. The phase on this neighborhood is now a signed sum of fixed multiples of squares, \emph{exactly independent of the receiver parameters}. Indeed all constant actions evaluated at the actual maxima cancel in each cluster, since the net coefficients are zero. The only nearby faces impose fixed order inequalities in the new coordinates. Different clusters are separated. This argument applies to the actual coefficients, which are close in every fixed derivative on bounded ages. Take a finite partition near limiting ambient critical points and use integration by parts on their complement, recursing on faces with smooth amplitudes. For a given number of derivatives take enough integrations for the interior remainders, differentiating the resulting expressions only after the changes of variables. This handles the corner contributions even when a stationary zero-net cluster on a lower face was not stationary in the parent face.

For unbounded $x$ all remaining transitions are supported below $2C_0$ by the normal form. If $m_N\ne0$, then for sufficiently large $x$ integrate by parts in $\beta$. In the far interval the $\beta$ derivative of $\int_{2 C_0}^x\Lambda$ is bounded below by $c\log(x/(2C_0))$ up to a fixed constant, by \eqref{eq:crossings-2}--\eqref{eq:crossings-3} and $(\beta/F)'>0$. All earlier actions have bounded derivatives, independently of $x$. If $m_N=0$ and $J_N\ne0$, integrate by parts in $x$ since its derivative is $-J_N+O(1/\mathcal L)$, using the smooth emission cutoff on the far end. All fixed derivatives of the bounded-age integrals with respect to $x$ are controlled by slow variation of the start. For $m_N=J_N=0$ apply the bounded-age cluster argument with $x$ merely a parameter. The early limiting coefficients are evaluated at the start, and the same bounds hold uniformly, since \eqref{eq:crossings-2}--\eqref{eq:crossings-3} hold throughout. Smooth partitions avoid any hard cutoff at the join with the compact case. The integrations across the large interval cost at most a common polynomial. All slow amplitude derivatives on the tail have at worst logarithmic factors on top of a common polynomial, and the age length itself is polynomial. In differentiated nonstationary remainders choose the number of integrations large using \eqref{eq:crossings-1}. One radial derivative costs a further fixed polynomial by the trajectory and coefficient bounds. Possible differentiated phases on the critical neighborhoods are removed by the same exact change of variables. This establishes the asserted slow estimates for the integrated stress.

Apply \eqref{eq:laboratory-24} now as at the end of \S\ref{sec:launch}. The averaged measurements have negligible signed integral and the positive part is negligible. Pointwise polynomial continuity and uniformly positive emission covariance force both polarizations and all mixed observations to be negligible. In using a positive density only on the specified subinterval one restricts the conclusion to smaller closed subintervals within its positive set. For relative intervals at small inclinations the density and its reciprocal there cost at most a polynomial. This proves the stated signed-to-absolute result \eqref{eq:crossings-1}. Its distinction from a frozen calculation is essential. The phase cancellation used the common \emph{actual} action on each cluster and the laboratory orthogonality. It is not an inverse on the strain yet. The estimate explicitly leaves aside radii with $d_0/\eta$ only subpower or smaller.

\section{Inversion at small frequencies and near the taper}\label{sec:powers}

We next recover strain components from the signed estimates. A change in the time parameter of a wave gives a relation among the measurements. Removing this direction leaves a system in which the far behavior of the waves determines the low frequencies. The calculation for a current tending to zero is completed in \S\ref{sec:edgecurrent}.

Throughout use a sequence of individual material fibers, with the polynomial restrictions on positions in \S\ref{sec:launch}. Use $e=\epsilon$. This section first treats shear scales $d_*$ of \eqref{eq:drift-3} with $d_*^{-1}=e^{-o(1)}$ (strong or subpower shear). A fixed physical time frequency band refers to fast time $q$ in this section. The angle clock
\[
t=\int^q W,\qquad t_q=1+o(1)
\]
can replace $q$ on these bands, allowing any fixed enlargement of the band. Outside the enlarged interval the transform of a test times a smooth cutoff on a larger slow interval has nonstationary phase. Each integration by parts costs a factor $\eta$ with polynomial losses for the support and harmless inverse-frequency decay, since $W$ is slow on a material path. For the wave equations the clock also makes all angular harmonics pure exponentials.

\subsection{A quotient for the tensor}

Use $G=DX^t DX$, $B=(0,h)e_r^t+(0,t_{\rm shear})e_z^t$ for the shear matrix of \eqref{eq:rays-1} in $q$ time. For a wave let $y$ be the chart velocity and $g=G y$ its covector (before the change of clock). The physical velocity is $DX\, y$. The equations, including a multiple of $\xi$ for the pressure, are
\begin{equation}\label{eq:powers-1}
\dot\xi=-B^t\xi,\qquad
 \dot g+B^t g=M(y\times c)+\chi_p\xi,\qquad \xi\cdot y=0.
\end{equation}
Indeed $g=M(u\times c)$ modulo $\xi$, and $u'=Bu+y$, $c'=Bc$, $\dot M=-M\,\mathrm{tr} B$. Differentiating the triple product against a vector transported by $B$ proves \eqref{eq:powers-1}. It is regular at zero pairing. Thus
\[
(g^t G^{-1}g)'=-g^t E g,\qquad
                 E=G^{-1}(\dot G+B^tG+GB)G^{-1}.
\]
In this formula prime is still the $q$ derivative. Put $Q=G^{-1}DX^t S_V DX G^{-1}$, with the strain sampled along the trajectory. It satisfies $\mathrm{tr}(G Q)=0$. A factor of $1/W$ applies to the entire measurement if using $t$. We can replace $Q$ by
\begin{equation}\label{eq:powers-2}
Q^*=Q+f'G^{-1}-f E,\qquad
                    \mathrm{tr}(G Q^*)=3 f'.
\end{equation}
For any compact scalar $f$ the observation is unchanged, by the preceding identity and the time-independent label weight. The trace formula uses $\det G=M^2$. All fields in this argument and any fixed fast time derivatives have a common polynomial bound on the sequence, allowing different constants. For $Q$ it suffices instead to arrange the same property up to negligible errors. To verify this for \eqref{eq:observation-2}, use \eqref{eq:primitive-1} or the integral equation \eqref{eq:observation-2} differentiated along the flow. In chart components, material time differentiations of a spatial derivative of $u$ must not be estimated by repeatedly losing spatial derivatives. The following argument gives the needed uniform exponents.

Use the projected equation with the negligible errors dropped only after taking the required derivatives. Pull back along material chart evolution on a local interval of fast length one starting at the evaluation time. The ambient projection in this representation and all its fixed time derivatives have bounded $L^2$ norms. The short material transitions have uniformly bounded first spatial derivatives with those time derivatives by \eqref{eq:coefficients-1}, \eqref{eq:coordinates-1}, \eqref{eq:iteration-14}--\eqref{eq:iteration-15}, and are uniformly invertible. This also follows by extending the transition velocity with bounded Lipschitz norm to a fixed-width collar, or by the Piola argument below. Their higher spatial derivatives of any fixed order have polynomial bounds with exponents independent of the number of time derivatives. In the material chart the ambient projection can be differentiated in Sobolev norms even at the edge \emph{on smooth sources vanishing in the vacuum collar}. Here is a precise construction. At a fixed base time extend the short flow maps, in physical space, to identity plus a displacement of small Lipschitz norm on a sufficiently short interval of fixed length. A collar of fixed width is available by continuing the rates with bounded first physical derivatives. Continue the geometry by its smooth unwarped coordinates and the boundary radial warp with bounded first derivatives, and extend the displacement by reflection across the smooth boundary surface. A finite-order linear reflection through that surface, followed by a fixed-width cutoff, suffices for each fixed Sobolev order, and commutes with time differentiation. The base surface is uniformly regular through fixed orders by \eqref{eq:iteration-14}--\eqref{eq:iteration-15} and the slow bounds on $R_b$. On the core, uniform first spatial bounds of the transition derivatives follow by differentiating the rates in the chart once and composing with $X$ (the radial factor $R_r$ is bounded, its time derivatives at fixed $r$ are bounded). In Cartesian coordinates at the axis the angular velocity gradient occurs multiplied by $r$. This gives a small Lipschitz displacement on the required interval since its value at zero time is zero.

Pull back the full projection by this extension in flux variables. The inverse of its kinetic form on fixed whole-space solenoidal fields is uniformly bounded with all fixed time derivatives on $L^2$. For any fixed integer spatial order take derivatives of the variational equation on this constant solenoidal space. The highest derivative has the same bounded inverse. Lower orders are multiplied by derivatives of the metric. The polynomial exponent can be chosen independent of the number of time differentiations, since differentiating a fixed spatial order only uses products with at most that many factors of positive spatial derivative order, and arbitrary time derivatives of order-zero factors are bounded. Equivalently apply the Leibniz formula to these commutator equations after inverting the undifferentiated spatial block. This gives the same triangular estimates on short material intervals for the actual order-zero evolution. In a fixed spatial order the term acting on the highest spatial derivative has bounded coefficients with all time derivatives. All other terms have a positive spatial derivative on a coefficient and a lower spatial order on the field. Use the physical base coordinates for this assertion, extending the source by zero. The curl coefficients vanish on a collar, and their differentiated bounds have the same uniform-exponent property by transport. Time differentiation at the base point and induction on spatial order give the assertion, using Sobolev embedding of a fixed order for $S_V$. The linearized equation errors in \eqref{eq:observation-2} have negligible fixed derivatives when needed for the small spectral spaces of \S\ref{sec:observation}. The weighted adjoint errors have small $L^2$ norm and polynomial fixed time and space derivative bounds by the eigen-equation (differentiate the order-two time equation with smooth bounded spatial operators at each fixed Sobolev order). Interpolation then gives negligibility, with no uniform exponent required for the errors. In particular all endpoint jets of the zero-extended fields can be treated as zero modulo negligible quantities since the primitive traces are negligible. One may modify on a fast collar of length one by a smooth cutoff there. By \eqref{eq:primitive-1} in short material coordinates the negligible trace and forcing give negligible fields there by Gronwall in $L^2$ and interpolation. We use this convention in \eqref{eq:powers-2}.

Now $E_{r\theta}$ has modulus comparable to $d_*$ by \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2} and \eqref{eq:coordinates-1}, because the leading metric is diagonal up to small relative errors and the angularly varying correction has size $O(\epsilon)$, smaller than this shear scale. $G^{-1}_{r\theta}=O(\epsilon)$, also through fixed fast derivatives. Thus one can make $Q^*_{r\theta}$ negligible by a finite expansion to any prescribed order of
\begin{equation}\label{eq:powers-3}
f_0=Q_{r\theta}/E_{r\theta},\qquad
          f=\sum_{a\ge0}\left((G^{-1}_{r\theta}/E_{r\theta})
                                  \partial_q\right)^a f_0.
\end{equation}
Use a diagonal truncation tending to infinity sufficiently slowly, since each additional factor gains $e^{1-o(1)}$ at each fixed derivative with a common starting polynomial. The partial sums and their fixed derivatives still have common polynomial bounds. Below, dropping the negligible $r\theta$ component of $Q^*$ is understood.

Finally, if $Q^*$ has negligible $L^2$ projection onto every fixed frequency interval then so do $f', f$ and $Q$. Indeed on the trajectory $G$, $G^{-1}$ and $E$ are smooth slow functions times harmonics in angle, with tails to any fixed power of $e$ after retaining sufficiently many harmonics. This follows by the Taylor expansion of the gauge flow, the correction \eqref{eq:iteration-14}--\eqref{eq:iteration-15}, and matrix inversion in the angle-dependent small part. Each Taylor coefficient has finite angular degree by the polynomial shape on the core. One can choose the radial cutoff identically one on a neighborhood of the cores. Smooth slow factors preserve the assertion by nonstationary phase. Use \eqref{eq:powers-2} to obtain the claim for $f'$, then divide by frequency off an arbitrarily small inverse polynomial neighborhood of zero, bounding the innermost part by the polynomial $L^1$ norm of $f$ on its polynomial interval. Equation \eqref{eq:powers-2} now gives the assertion for $Q$.

\subsection{Weak order and the low-frequency scales}

For use below, on a time coordinate $x$ with total scale $L$ (a fixed positive multiple of the interval length), call a test $T$-slow if supported in a fixed larger interval and
\[
\|\partial_x^j g\|_2\le e^{-o(1)}T^{-j}
                                      \quad(j\ge0).
\]
We only use $1\ll T\ll L$ separated by fixed powers. We denote the lower order of a tensor on such tests by $\mathcal W_T(b)$ if its pairings are $O(e^{b-o(1)})$, as in \S\ref{sec:laboratory}. Dilation of time coordinates for the $L^2$ convention always uses the unitary factor, that is, norms of a test or unknown are preserved on changing interval length. One can equivalently normalize the measure by the length and multiply all tests by the same constant. Orders here and below are along the selected sequence and apply to every family of tests. Frequency projection to $|\xi|\le C/T$ follows by duality and slow cutoff. Conversely one can allow a small power enlargement of this frequency interval at negligible error by taking many derivatives.

Pass to subsequences so that the limiting shear profiles in the orthonormal frozen frame have limits. There are two scales for the low measurement.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}In the weak interior and taper with limiting axial current positive use $x=d_* t$, $L=d_*/\eta$, including $d_*\to0$ subpower. Replacing $d_*$ by a comparable constant is harmless.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}Where the limiting current vanishes let $v=\sqrt{(2-d_1)/2}$, positive by restriction of the disk. Here $h=(-d_1,0)$ exactly and $M c=(0,o(1)v^2,2 v^2)$ by \eqref{eq:coordinates-1}. Use $x=v t$, $L=v/\eta$, if this grows at least as a fixed inverse power. Measure the tensor
\begin{equation}\label{eq:powers-4}
\widetilde Q= D_v Q^* D_v / W,\qquad
                          D_v={\rm diag}(1,v,1)
\end{equation}
against the \emph{covectors} $\tilde g=D_v^{-1}g$. In the previous case take $D_v=I$ in \eqref{eq:powers-4}. All these coefficients are on the trajectory. Use the unscaled tensor $Q^*/W$ whenever so indicated. The case of extremely small $v$ uses a direct rational calculation below instead.

In the two growing-length cases, consider covectors with positive uniformly nonzero radial drift in the $x$ clock. In the second case take tangential entries $(v a_1,a_2)$ with $a_1$ bounded above and below positively, $a_2$ bounded. In the first case take positive drift comparable to $d_*$ in fast time and $\tilde c\cdot(0,n,k)=O(d_*)$, allowing subpower losses when $d_*^{-1}$ is subpower. We will center $p=0$ at $x=u$ anywhere on the interval or a fixed small extension. In the first case keep the axial entry $O(d_*)$ when $d_*\to0$ for the low-frequency argument.

In the second case the absolute conclusion of \S\ref{sec:launch} still holds for these tangential entries. The angle accumulation proof applies directly using \eqref{eq:powers-1} in scaled covector variables. To check this, in the $x$ clock set
\[
H=h/(v W),\qquad T_0=t_{\rm shear}e_z^t/(v W)
\]
in tangent rows, writing $T_0$ as a two by two matrix. Use the corresponding factor $1/(d_* W)$ in case one. In case two $p'=-H\cdot(v a_1,a_2)=d_1 a_1/W$, and $a_1$ stays constant, $a_2$ varies slowly at rate $O(1/L)$. At $|p|\ge1$ take $n=(n_\theta,n_z)$ the actual tangential covector and set
\[
A_p=\begin{pmatrix}-n^t/p\\ I_2\end{pmatrix},\quad
 K=A_p^t G A_p,\qquad z=A_p^t g,\qquad y=A_p K^{-1} z.
\]
Eliminating the multiple of the covector in \eqref{eq:powers-1} gives, with $R_T$ the positive tangent quarter turn,
\begin{equation}\label{eq:powers-5}
z'=-T_0^t z+\frac1p\{n H^t-\lambda_0 R_T K^{-1}\}z,\qquad
       \lambda_0=\frac{M c_T\cdot n}{v W}
\end{equation}
using $d_*$ instead of $v$ in the first case. Indeed $n'=-T_0^t n$, and $-R_T c_T n^t+n(R_T c_T)^t=-(c_T\cdot n) R_T$. Conjugate \eqref{eq:powers-5} by $D_{v,T}={\rm diag}(v,1)$ on $z$. In case two $\lambda_0=O(v)$, $D_{v,T}^{-1}n$ and $H^t D_{v,T}$ are bounded, and the conjugated slow matrix is $O(1/L)$ since its original first column vanishes. At bounded $p$ use a quotient by the covector with one tangential component eliminated, or the two-plane basis of \eqref{eq:rays-3}. For example when $|a_2|$ is bounded below represent $g$ modulo $\xi$ by $(z_1,v z_2,0)$. The differential equation is obtained by applying $-B^t g+M(y\times c)$ in the $x$ clock to this representative and subtracting its last component times $\xi/a_2$. The physical representative with $\xi\cdot G^{-1}g=0$ is recovered by projection. All coefficients in the scaled equation and recovery of $\tilde g$ are bounded with slow derivatives, because the angular entry of the subtracted covector is $O(v)$, $M c=O(v^2)$ and the angular shear multiplies $v z_2$. We use only such $a_2$ in the second case. In case one the bounded-$p$ argument is ordinary plane projection with pairing $O(d_*)$, or use \eqref{eq:rays-3}. The slow derivatives in both cases preserve all these estimates at fixed elapsed angle. Thus the integrated growth exponent and its derivatives cost $O(1+H_{\log})$, $H_{\log}=|\log e|$. Although the scaling itself may vary rapidly in radius, allowing one radial derivative adds only a polynomial independent of the number of slow derivatives. This proves the extension by the argument of \S\ref{sec:launch} for initial covectors $g$ realizable with polynomial displacement cost, and for the zero pairing by continuity. Absolute smallness at one centering and arbitrary polarizations always permits recentering those solutions at any other point with polynomial transfer cost.

\subsection{Freezing and the far equation}

Use $G_s$ for the block diagonal slow part of $G$. We may take the exact mean of each diagonal block, discarding the radial-to-tangent block $O(\epsilon)$ and all nonconstant angular terms. Thus $G-G_s$ has expansions to every finite order as in the argument after \eqref{eq:powers-3}, with norm $O(\epsilon)$ including slow coefficient derivatives. Use $G_s$ first in the dynamics. In the first case an orthonormal change at the emission point, including a rotation in the tangent plane, gives the frozen equation \eqref{eq:waves-2}. More precisely in physical components for the constant metric let the tangent shear and gyro vectors be $h^p,c^p$ per unit angular time. Rotate the tangent axis so that $c^p-R_T h^p$ is axial, divide time by the corresponding normalization so its length is two, and write $h^p=(-d,-kd)$ in the resulting convention. The transformed $c^p$ is $(kd,2-d)$ by definition. The factor for normalization tends to one in our setting. This follows from \eqref{eq:powers-1} by the constant metric change (using the determinant factor on cross products). If the chosen $G_s$ has determinant not exactly $M^2$, use the additional factor $M/\sqrt{\det G_s}$ on $c^p$, also tending to one. We have $d\asymp d_*$ in the first case, and limiting $5.5\le k\le6.5$ for weak shear, allowing a slightly wider compact interval. In limiting positive shear with nonzero limiting current, $\alpha=1-(1+k^2)d/2$ is bounded below positively along the sequence, by the profile in \S\ref{sec:coefficients}. This calculation need not assume constant length or fixed material shear direction.

Choose $\gamma$ in an open interval strictly inside $(1/4,1/2)$. For the first case choose the real \emph{negative} $b$ solving $b(\alpha b-k)=\gamma(1-\gamma)$, using the direction of \S\ref{sec:spanning}. Then $F<0$, $|F|\asymp d_*$, the normalized tangential pair has bounded derivatives, and $L_{\rm gyro}$ is comparable in modulus to $d_*$ up to fixed factors. In case two use the limiting frozen formula with $k=0,\alpha=v^2$, $b=-\sqrt{\gamma(1-\gamma)}/v$. Equivalently keep $n=(v a_1,1)$ with $a_1$ near $1/\sqrt{\gamma(1-\gamma)}$. Use the actual slow frozen coefficients to adjust this $a_1$ so that the two exponents below are exact. Indeed the limiting scaled far system \eqref{eq:powers-5} after dividing by the drift has eigenvalues the roots of
\[
\lambda^2+\lambda+1/a_1^2=0
\]
in the limit $d_1\to2$, $G_s\to I$. To check, $H^t D_{v,T}\to(-2,0)$, $D_{v,T}^{-1}n=(a_1,1)$, and $D_{v,T}^{-1}\lambda_0 R_T G_{s,T}^{-1}D_{v,T}$ tends to the matrix with entry $-2$ in position $(1,2)$ and zero elsewhere. Trace after dividing by $2a_1$ is $-1$, determinant $1/a_1^2$. The nonzero derivative with respect to $a_1$ gives the adjustment, smoothly in the slow emission time. The trace remains exactly $-1$ since the product of the skew and symmetric matrices has zero trace. In both cases the tangential entries are initially chosen at $u$ and transported in both directions. The actual drift stays uniformly positive on the extended interval by the estimates in \eqref{eq:coefficients-1},\eqref{eq:coordinates-1} and the fixed limiting direction, passing to a subsequence with the needed limiting coefficients. For the weak interior $h_2/d_*$ can contain the small connection contribution $\omega/K_*$. One may use $K_*$ increasing to infinity with $K_*/H_{\log}\to0$ as in \eqref{eq:profiles-1}, or note that this variation does not affect the limiting weak drift with axial entry $O(d_*)$.

At bounded $\rho$ the limiting scaled frozen velocities also follow by taking the limit in \eqref{eq:waves-2} with $u_2=v U_2$ in case two. This gives $((1+\rho^2)u_1)'=\sqrt{\gamma(1-\gamma)}\,U_2$, $U_2'=-\sqrt{\gamma(1-\gamma)}\,u_1$. The angle variable in \eqref{eq:waves-2} is the normalized radial frequency. The scaled velocity entries tend to $(u_1, U_2-a_1\rho u_1,-\rho u_1)$. This convergence can be seen directly from the bounded-$p$ representation for \eqref{eq:powers-1}, continuous even at $v=0$ with the indicated scaling. The shear and current errors there enter as $o(1)$ in the scaled coefficients. In case one with $d_*\to0$ the ratios in \eqref{eq:waves-2} are finite by construction.

In particular the leading matrix in \eqref{eq:powers-5} in the far region has exponents
\begin{equation}\label{eq:powers-6}
-\gamma,\quad -(1-\gamma),\qquad
          \alpha_*=2\gamma,\quad b_*=1-2\gamma\in(0,1/2).
\end{equation}
For \eqref{eq:waves-2} this is also immediate by the equation $((1+\rho^2)u_2')'+\gamma(1-\gamma)u_2=0$. The solution decaying at the faster rate on the negative end has a nonzero component at the slower rate on the positive end. Indeed after writing $\rho=\sinh s$, $u_2=(\cosh s)^{-1/2}Z$, one has $Z''=((1/2-\gamma)^2+\operatorname{sech}^2s/4) Z$. The positive solution asymptotic to $e^{(1/2-\gamma)s}$ on the left stays positive with positive derivative and has a positive growing coefficient on the right, by variation of constants with the integrable potential. The same proof uses $U_2$ in the scaled limit.

The outgoing tangential directions in case one, in the frozen physical decomposition, are proportional to $e_T+(\gamma/a)n$ with $e_T=(0,\beta,-\nu)$ as in \eqref{eq:waves-2}. Their squares span the three tangent tensors as $\gamma$ varies on any open interval as above. Indeed the projective direction is analytic and nonconstant. At $k>0$ the negative branch $b=-\gamma/k+O(\gamma^2)$ gives angular component $-(1-d/2)\gamma/k+O(\gamma^2)$ with axial limit $-1$. At $k=0$ write the same direction as $n+(a/\gamma)e_T$. The angular-to-axial ratio for $k=0$ is a nonzero constant times $\sqrt{\gamma/(1-\gamma)}$ by substitution. In case two after scaling the ratio tends to $\sqrt{\gamma/(1-\gamma)}$. This supplies three fixed choices with uniformly independent squares in each limiting model and hence on a sequence with uniformly convergent profiles. In the weak limit where $k$ varies in a compact positive interval, a finite cover and smooth choice of left inverse of the resulting taller system suffice. All directions of the covectors used for observation are the images by invertible frozen metrics of these directions, with the identified limit in the second case.

\subsection{A one-sided power with moving coefficients}

Use a fixed larger slow interval when normalizing an observation. Beyond a small extension one may smoothly continue the rates with cutoff of their perturbations, retaining the drift and slow bounds. For \eqref{eq:powers-1} keep $p',n'$ and the transported pairing by extending $B,W$ and transporting the current. Only the original segment of each solution must be admissible. \S\ref{sec:launch} applies if its crossing is inside the interval or a small extension. Farther crossings use the no-crossing case. The same is true on the second scale with $v$ as drift rate.

Put $w=x-u$, $\upsilon=u/L$. First use $G_s$. With the indicated scaling the tangent equation \eqref{eq:powers-5} on $|w|\ge1$ is
\begin{equation}\label{eq:powers-7}
z_w=w^{-1}A(w/L,\upsilon)z+R(w,\upsilon)z,\qquad |R|\le C |w|^{-2}.
\end{equation}
The bounds hold with derivatives in $\upsilon$ at fixed $w$ and symbol estimates in $w$ (gain $|w|^{-1}$ per derivative). Indeed $p/w$ is the positive average drift and $n$ is transported on the slow scale. Replace $K$ by the tangent metric and include the slow $T_0$ in $A$ by multiplying it by $w$. The scaled bounds follow as for \eqref{eq:powers-5}. At $w=0$ the eigenvalues of $A$ are exactly \eqref{eq:powers-6}, independent of $\upsilon$. The measured covector after scaling is the tangent inclusion of $z$ up to $O(1/|w|)$. Its radial entry in the slow metric is $O(1/|w|)$ on unit $z$, and the tangent correction $n g_r/p$ satisfies the same bound after scaling.

The equation omitting $R$ has bases
\[
P_\pm(|w|/L,\upsilon)\operatorname{diag}(|w|^{-\gamma},|w|^{-1+\gamma})
\]
with $P_\pm$ smooth through zero and bounded with bounded inverses. For each column with exponent $\lambda$ solve for $P$ starting at the eigenvector at zero. The integral equation for the difference from that vector has kernel $(t/s)^{A(0)-\lambda I}$ for $0<s<t$ times the bounded matrix $(A(\pm s)-A(0))/s$. Its norm is bounded by $C(t/s)^{1-2\gamma}$, integrable with cost $O(t)$. This gives contraction near zero and, after substituting $s=t a$, the same estimate on the highest derivative at every fixed order. Continue by ordinary ODE bounds using determinant evolution.

At age $-CL$ start with the faster column of the leading basis. The exact slow solution is $O(|w|^{-1+\gamma})$ for $w\le-1$. Indeed the propagation toward the crossing costs $C(s/t)^{1-\gamma}$ on radii $s\ge t\ge1$ and Gronwall uses $s^{-2}$. The difference from the leading faster column is $O(t^{-2+\gamma})$. On the positive side use the forward comparison kernel $C(t/s)^{-\gamma}$ for $t\ge s\ge1$. The solution has size $O(t^{-\gamma})$. Its two coefficients in the leading basis have derivatives bounded by $C t^{-2}$ and $C t^{-1-2\gamma}$ respectively. Thus the coefficients are bounded and the first differs from its value at $CL$ by $O(t^{-1})$. These estimates persist with derivatives in $\upsilon$ since the exponents are constant. At bounded ages switch to the regular representation of \eqref{eq:powers-1}.

The first coefficient at $CL$ stays uniformly nonzero. Truncate both comparisons at a large fixed $A$ at error $O(1/A)$. The incoming data have relative error $O(1/A)$, propagated with bounded relative cost through the crossing, and we just estimated the outgoing error. At fixed $A$ continuous dependence reduces to the frozen limit, then use the positivity after \eqref{eq:powers-6}. Compactness makes this uniform using bounded choices of eigenvectors. Divide the launch amplitude by this coefficient.

The measured slow square in scaled covector components now has the form
\begin{equation}\label{eq:powers-8}
{\bf1}_{x>u}(x-u)^{-2\gamma} H_\gamma(x/L,u/L)+K_\gamma(x,u).
\end{equation}
Here $H_\gamma$ is a smooth bounded purely tangential matrix with bounded derivatives, the square of the slower column of $P_+$. The remainder has bound
\[
C_j\left({\bf1}_{|w|\le1}|w|^{-2\gamma}+{\bf1}_{|w|>1}/|w|\right)
\]
also with $(L(\partial_x+\partial_u))^j$. On the positive side the exponent sum of the mixed term is one, and the negative-side bound is even integrable.

Restore the metric with the same launch in the quotient representation at $-CL$ and the same normalization. To any fixed order the error in \eqref{eq:powers-8} is a finite sum
\begin{equation}\label{eq:powers-9}
e^{i j t_{\rm rec}} K_j(x,u),
\end{equation}
where the exponential denotes modulation by the receiver angle clock, $j$ ranges over finitely many integers and
\[
|(L(\partial_x+\partial_u))^m K_j|\le C_m \epsilon^{1-o(1)}
                                           (1+|w|)^{-2\gamma}.
\]
The remainder can have arbitrarily high power in place of $\epsilon$ at order zero. Express all angles by the receiver angle plus the relative angle at fixed ages and apply the Taylor expansion after \eqref{eq:powers-3}. The perturbation of the generator is $O(\epsilon/|w|)$ in \eqref{eq:powers-7}, and $O(\epsilon)$ on the bounded central interval. In Duhamel's formula each insertion costs $O(\epsilon\log(2+L))$ by the same two weighted kernels (the estimates hold also on subintervals). Gronwall controls the evolution in the final remainder. Differentiation with respect to the simultaneous slow variable gives the same bounds. The scaled estimate also holds on recovery of the covectors. In the far region the correction uses $n g_r/p$, and near the crossing the angular entry is $v z_2$ plus $v a_1$ times the subtracted scalar. No $O(\epsilon)$ error in an unscaled physical vector is treated as $O(\epsilon v)$.

\subsection{Testing the tangential block}

Write $\lambda_i=1-2\gamma_i$ for choices with independent tangential squares or a finite set with a smooth right inverse on the diagonal. Their maximum may be taken arbitrarily small and positive. For any tangential $T$-slow test $g$ there are emission weights $a_i$ supported on a fixed extension with
\begin{equation}\label{eq:powers-10}
\sum_i\int_{u<x}(x-u)^{\lambda_i-1} H_{\gamma_i}(x/L,u/L)a_i(u)\,du
       =g(x),\qquad
 \|\partial_x^m a_i\|_2\le \epsilon^{-o(1)} T^{-m-\lambda_i} .
\end{equation}
The equality is needed on the target interval. Use causal fractional integrals $I^\lambda$ with kernel $\mathbf1_{x>0}x^{\lambda-1}/\Gamma(\lambda)$ and take $a_i=(I^{1-\lambda_i}h_i)'/\Gamma(\lambda_i)$. The beta integral gives the diagonal contribution $\sum_i H_{\gamma_i}(x/L,x/L) h_i(x)$. For the rest subtract the diagonal, factor $(x-u)/L$ and move the derivative onto the kernel by parts. Compose with $I^{1-\lambda_i}$ and substitute $u=y+(x-y)t$ between the new input $y$ and $x$. This gives a Volterra kernel $L^{-1}K(x/L,y/L)$ with bounded derivatives by the weight $(1-t)^{\lambda_i-1}t^{-\lambda_i}$. Multiply by the smooth right inverse. The resulting second-kind system has bounded inverse by the Volterra series on a fixed rescaled interval (the $n$th iterate costs $C^n/n!$). Differentiating the equation gives the same $T$-slow estimates for $h$, initially zero before the support. Extend with a cutoff after the target interval. The multiplier of $(I^{1-\lambda}h)'$ has modulus $|\xi|^\lambda$ by exponential damping and passage to the limit. Interpolation gives \eqref{eq:powers-10}, also after cutoff on the far end.

Integrate \eqref{eq:powers-8}--\eqref{eq:powers-9} with these weights. The result is the desired test plus a $T$-slow tensor of norm cost $T^{-\lambda_{\min}}\epsilon^{-o(1)}$ and finitely many modulated $T$-slow tensors of cost at most
\begin{equation}\label{eq:powers-11}
\epsilon^{1-o(1)}(L/T)^{\lambda_{\max}}.
\end{equation}
The costs include all scaled test derivatives, by using simultaneous derivatives of the kernels and derivatives of the weights at fixed age and the $L^1$ bounds. There is no loss of the length $L$ from the leading terms of \eqref{eq:powers-8}.

\subsection{Local rows and the edge split}

Here and below $T=\epsilon^{-\kappa}$ for small fixed $\kappa>0$ with $T\ll L$ by a power. Let $a$ be a common lower order on the $T$-slow tests of the \emph{unscaled} $Q^*/W$, and $b$ on every fixed physical frequency band of that tensor, with $b\le a$. Error estimates below on modulations by a fixed angular harmonic times a $T$-slow test may use $b$, since $x/t$ is bounded and the test outside a slightly larger fixed frequency interval is negligible by integration by parts. Unmodulated errors with $T$-slow bounds use $a$. Choose $\lambda_{\max}<1/8$. Then \eqref{eq:powers-10}--\eqref{eq:powers-11} and the absolute smallness of the observations yield on the \emph{scaled} tangent block on these tests the order
\begin{equation}\label{eq:powers-12}
\min(a+\kappa\lambda_{\min},\ b+3/4).
\end{equation}
This includes case two where a component of $\widetilde Q$ may be much smaller than its unscaled value. In particular it applies to the unscaled $zz$ entry.

For the other local tests work initially at $c\cdot\xi=0$. In an orthonormal frozen frame, using the orientation $n$ perpendicular to the tangent current and choosing $F<0$, the two solutions are as in \S\ref{sec:spanning}.
\[
y_1=(e_r-\rho n)/(1+\rho^2),\qquad y_2=e_T-b_0\rho y_1,\qquad
 b_0=-h\cdot e_T/F .
\]
The integrals of the first square against the radial-containing components give $\pi S_{rr}/2$, and of the mixed row give $\pi(S_{re_T}+b_0 S_{rn})$, in the variable $\rho$ and on a constant tensor $S$. In this paragraph $S$ denotes the matrix in the orthonormal frame that pairs with the velocities there. Indeed the odd terms integrate to zero, and $\int \rho^2/(1+\rho^2)^2\,d\rho=\pi/2$. The second radial direction $e_T+b_0 n$ is perpendicular to $h$ in this frame. These local rows are independent on the two radial-containing entries left after removing $Q^*_{r\theta}$, in the first case. This follows since the radial shear has a nonzero angular component comparable to its length and the limiting metric is orthogonal in the chart. The Jacobian for the drift and the constant metric changes have bounded inverses. The other terms of the two tests see only the tangent block, and cost at most a logarithm on $T$-slow tests. Thus \eqref{eq:powers-12} gives a gain for the full unscaled tensor in the first case. This reasoning also applies in case two with $v^{-1}$ subpower, since the subpower losses in reverting \eqref{eq:powers-4} do not affect any orders. In case two use the raw angle clock for these two tests. $x_{\rm raw}=t$ and $T_{\rm raw}=T/v$ for the matching slow frequency range. In case one use $x$ and $T$.

Here are details of the variable-coefficient use of these rows. At zero pairing the two covectors before pressure projection may simply be transported, by \eqref{eq:powers-1}. For the first use the radial covector. For the second use the tangent covector at the crossing giving the indicated frozen $e_T$, transported to the receiver with a radial shift of size $O(|w|)$, $w$ the age in the selected raw clock. Indeed $n$ changes on the length scale and the radial shift integrates the shear. Its frozen slope gives the multiple of $\rho$ above. The drift remains bounded below in the selected clock by \eqref{eq:drift-3}. For slow metric and $|w|$ large the first physical velocity is $O(1/|w|)$ in norm, its radial component $O(1/|w|^2)$ and the second is $O(1)$ with radial component $O(1/|w|)$. These follow by projection as in \eqref{eq:drift-1}, or by applying $A_p^t$ to the transported covectors. The same decay holds for the paired covectors since the slow metric is block diagonal. The estimates persist with simultaneous derivatives on the slow scale. The radial-containing kernels have integrable tails $O(\langle w\rangle^{-2})$. Hence on these entries they can be replaced by their integrals in the frozen frame at the receiver. The cost on slow tests is $O(T^{-1/2})$ with the same type of derivative estimates, by truncating at $|w|\le\sqrt T$, using the translation bound $\min(2,C |w|/T)$ on tests and $O(|w|/L)$ variation of the coefficient arguments. Emission test weights use a cutoff on a larger interval. The distance to its outside boundary is comparable to the total length. For the tangential kernels use the $O(\log(2+L))$ bound from absolute integration, also with slow simultaneous derivatives. Restoring the metric harmonics costs $O(\epsilon^{1-o(1)})$ on modulated tests, by the exact projection formula and its smooth expansion (even if the radial component of the covector acquires a harmonic term of slower decay, the full mixed kernel costs only a logarithm). These arguments also justify taking arbitrary slow linear combinations of the limiting radial rows. The launch can be made in the instantaneous slow metric, not the full angular one.

\subsubsection{Power decay of the current parameter}

If $v\le\epsilon^\beta$ for some fixed $\beta>0$, do not divide \eqref{eq:powers-12} by $v^2$. Use the $zz$ assertion alone and three additional \emph{unscaled} square rows with different tangent slopes in the raw clock. In the limit $d_1=2,c=0$ every slope with positive angular entry gives the first solution $y_1$ above. Its full integrated square is proportional to $S_{rr}+S_{nn}$. Three slopes spanning the tangent squares give three independent equations, whose common kernel on the $rr$ and tangent entries is the line $\mathrm{diag}(1,-1,-1)$ in $(r,\theta,z)$. Together with the $zz$ row this determines all four entries. The zero-pairing mixed row above determines the remaining $rz$ entry. Uniform invertibility follows by continuity. In the square rows one uses the actual slow metric and frozen coefficients \emph{with current set to zero}, retaining the actual slowly varying drift, so the coefficients in this inversion can vary smoothly instead of losing a possibly nonpolynomial $o(1)$ to the right side. In the scaled regime $v$ is small and the three unscaled directions can be taken to have nonzero axial entry as well as angular entry, so the true pairing has a polynomial lower bound.

One must justify this use of the zero-current square on an interval much longer than $v^{-2}$. For each such direction use the \emph{mixed} product of two solutions of \eqref{eq:powers-1}, the incoming and outgoing ones with the radial covector prescribed modulo $\xi$ at opposite ends, say ages $-CL,CL$ in raw units (use $L_{\rm raw}=1/\eta$ here). They are both exactly the projected radial covector for zero current. Their product in the actual system differs on the slow metric by $O(v^2\log(2+L_{\rm raw})/\langle w\rangle)$, also with simultaneous slow derivatives, which gains a power even after integration. Here is a proof. On the far part for the zero-current equation the propagator of \eqref{eq:powers-5} is bounded by $C$ for increasing radii and by $C s/t$ for motion from larger radius $s$ to smaller radius $t$. Indeed on representatives with zero radial component at the starting point the tangent parts transport by the slow equation and a radial part grows by at most $C|s-t|$ before subtracting its multiple of $\xi/p$ at the receiver. This proof works also with simultaneous slow derivatives. On its own side the solution prescribed at a far end has size $O(1/\langle w\rangle)$ by projection. The additional generator on the far piece is $O(v^2/|w|)$, giving relative error in that bound $O(v^2\log(2+L_{\rm raw}))$ by the decreasing-radius comparison. On the other side it gives absolute error of the same size by the increasing-radius bound. Use the bounded system on the crossing interval. Each point has one solution on its own side. This proves the product estimate, including the derivative estimates by differentiating the comparisons. The same reasoning allows the finite harmonic expansion in the metric. The zero-current transported representative is independent of this metric, and each correction in the far generator has the extra factor $v^2/|w|$. The recovered product has modulated errors costing $O(\epsilon^{1-o(1)})$ in integrated norm. Thus these raw rows and \eqref{eq:powers-12} give a positive-power improvement bounded by the minimum of the gains in \eqref{eq:powers-12}, $1/2$ on $b$, and $\kappa/2,\,\beta$ on $a$. The mixed product avoids a nondecaying square of a small outgoing tail.

If $v/\eta$ does not grow by a fixed power, pass to a subsequence where $v\le\eta\epsilon^{-o(1)}$. On $T$-slow tests in the \emph{raw} time we can instead use both squares and the mixed row in all the preceding raw directions, setting the current to zero up to errors. For the second square we must subtract its plateau. The directions can be chosen fixed in the transported tangent plane. Since $h_2=0$ and $n_\theta$ is constant, the transported radial shift of any second representative is exactly $p$ times the ratio of its angular entry to $n_\theta$ if the two radial entries were zero at the crossing. Subtract this multiple of $\xi$ from the representative. The result is a pure axial covector, slowly transported with no radial component and independent of the radial frequency for the whole path. Use that representative for the second wave. The plateau as $p\to\infty$ is its projection onto the tangent plane, obtainable from observations at arbitrarily large polynomial initial radial frequencies. Choose the same transported tangent covector there. The zero-current limiting value is exact also for nonzero current in this radial-frequency limit since \eqref{eq:powers-5} loses its $1/p$ terms. It can be subtracted with negligible error by successively larger powers. Thus the second square after subtraction has at most $C/\langle w\rangle$ tails, and differs from the zero-current calculation by $O(v^2\log(2+L_{\rm raw}))$ uniformly by the increasing-radius comparison starting at the crossing. Its integrated cost is $O(\epsilon^{2-o(1)})$. In this formula take the actual tangent transport and \emph{actual} metric when subtracting the plateau, so even the harmonic terms have the decay after subtraction.

Here is the order of recovery when the scaled $zz$ row is unavailable. First use the three radial squares as above, so that the $rr$ and tangent entries are determined modulo one smooth line. At a fixed frozen block metric this line is the inverse congruence image of $\mathrm{diag}(1,-1,-1)$ in the orthonormal frame. Both its coefficient and $rz$ could still be unknown. Use the zero-current comparison with $h_2$ set to zero, including the errors of \eqref{eq:coefficients-3}. In raw angle time transport the three tangent covectors $n_j$ from $(1,j)$ at a common fixed time, for $j=-1,1,3$, and transport the common axial representative $Z$ from $(0,1)$ there. Thus $n_j=n_0+j Z$ with $(n_j)_\theta=1$, and $Z$ remains purely axial. Their changes from their specified values are $o(1)$ with all fixed slow derivatives by \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2}. Prescribe their values at each crossing, including for the actual measurements, using radial covector frequency zero and second representative $(0,Z)$ there. The nonzero axial entries give polynomial lower bounds for the actual pairings. The reference radial frequency $p$ is common to the three slopes, the integral of $-h_1/W$ from the crossing, comparable in absolute value to $|w|$. For the slow metric write $G_s^{-1}=\mathrm{diag}(A,H_T)$ and $b_j=n_j^t H_T Z$, $s_j=n_j^t H_T n_j$ at the receiver. In the reference evolution the measured second covector is exactly $g_j=(0,Z)-b_j(p,n_j)/(A p^2+s_j)$ and its plateau is $(0,Z)$. Subtract the plateau square and sum with weights $1,-2,1$ in the given order. The only order $1/p$ contribution is the symmetric sum from $(0,Z)$ and $-b_j e_r/(A p)$, which cancels identically because $b_j$ is affine in $j$ at the actual receiver. The combined kernel therefore costs $O(\langle w\rangle^{-2})$ on \emph{every} component, including $rz$, also with fixed simultaneous slow derivatives. Indeed $p/w$ is a smooth average bounded below, so the expansion with the affine term removed has the same bound with derivatives in the slow arguments. Restoring the metric perturbations costs $O(e^{1-o(1)})$ on modulated tests after integration, since the projected difference from its own plateau is $O(\langle w\rangle^{-1})$ with the same decay after metric differentiation. The true-current and axial-shear comparison of \eqref{eq:coefficients-3} costs $e^{-o(1)}(v^2+e^3)/\eta$ here, gaining a power. Thus for the slow kernel freeze at the receiver and integrate on the whole raw age line with the $O(T^{-1/2})$ test error as above. Its frozen $rz$ coefficient vanishes by oddness, since the radial projection entry is odd and the tangent entries even in age. Its integral on the outstanding line is uniformly nonzero. In the limit $A=1,H_T=I,p=2w$, put $N_j=\sqrt{1+j^2}$, $\rho=p/N_j$. The square of the second covector minus the plateau square paired with that line equals $(j^2/N_j^2)(1+3\rho^2)/(1+\rho^2)^2$, by the projection formula. The integral in $dw$ is $\pi j^2/N_j$. The weighted sum is $\pi(9/\sqrt{10}-1/\sqrt2)>0$, and uniform convergence follows by the combined integrable bound with the same bound for slow derivatives. Use the actual frozen integral and its smooth reciprocal, so no rate for convergence of the coefficients to their limits is needed. This determines the missing line with a positive power gain before using the mixed row to recover $rz$. All tangent terms of the mixed row now have improved order even paying their logarithmic cost. This proves the raw low-frequency gain also in this end case.

\subsection{Positive bands in the subpower-shear case}

We supply the complementary estimates needed to use \eqref{eq:powers-12}, working in raw angle time $t$ and writing $L_0=1/\eta$. There are two types of symbols in the proof. For a slow launch (initial data at the crossing depending smoothly on its slow time) at angle time $u$, the slow-metric tensors are kernels $K(t-u,u/L_0)$, with any finite number of derivatives in the second argument. On $|w|=|t-u|\ge1$ they satisfy
\begin{equation}\label{eq:powers-13}
|\partial_w^j\partial_2^k K(w,\cdot)|
                  \le C_{jk}\epsilon^{-o(1)}\langle w\rangle^{m-j}
\end{equation}
with a fixed finite $m$. The constants can depend on the fixed band. For bounded $w$ use just subpower bounds. The second type is \eqref{eq:powers-13} multiplied by $\exp(i h t+i h' u)$ with integers $h,h'$. Metric corrections, to any fixed power, are finite sums of the second type with an extra factor $\epsilon^{1-o(1)}$. We explain when these assertions hold, including when it is possible to take $m=-1$.

For bounded $b$ on compact parameters in \eqref{eq:waves-2} and drift bounded below relative to $d_*$, \eqref{eq:powers-13} with finite $m$ follows by the regular crossing system and \eqref{eq:powers-5} on the two tails. In fact the generator costs $C/\langle w\rangle$ outside bounded rescaled age, with ordinary symbol derivatives. $1/L_0$ also has this bound on the extended interval. For larger $b$ when $d_*\to0$ subpower, use the stable case $ab>1/4+c$ below. The constant $m$ can be common on any fixed compact sets used for the low positive frequency decisions, including the weak limit with bounded $a,b$. The slow-argument estimates follow by variation of constants on successive disjoint subintervals. The exponential of the bound for the integrated norm is paid once and the differentiated integrals cost powers of $\log(2+L_0)$ and subpowers from the scale change. For the harmonics expand by variation of constants with fixed orders of insertion as for \eqref{eq:powers-9}. On either far end an integral of a symbol $f(w)$ times $\exp(i h w)$ is a sum of a constant and that exponential times a symbol of the same order when $h\ne0$. To check it, integrate by parts to any fixed number of terms and estimate the final integral from the far endpoint for large $|w|$, putting its complete integral into the constant. Cut off smoothly beyond a larger fixed multiple of $L_0$ if needed. For $h=0$ integration raises order by one allowing logarithms. More explicitly, use the unperturbed propagator times its inverse at the insertion point. Their individual polynomial orders might be too large for a sharp bound. In the stable applications below one uses opposite half powers. For general finite order one can also reason directly from the forced equation. With source $\exp(i h w)f$ construct a particular expansion $\exp(i h w)\sum_{j=0}^{N-1}(i h)^{-j-1}(A-\partial_w)^j f$ for generator $A$ of order $-1$, and solve the remaining nonoscillatory homogeneous equation plus the order-$N$ error by variation of constants. For any required finite derivatives choose $N$ sufficiently large. For polynomial growth the bound on successive intervals using the norm integral gives an order independent of the number of insertions apart from logarithms. A fixed larger order suffices. This proves the asserted expansions and nonstationary estimates to any required finite number of integrations. The Taylor remainder is small to any required power since each perturbation insertion carries $\epsilon$ and at most subpowers in integrated norm on top of the one common polynomial majorant.

Here are the stable families used where the emission harmonics can resonate with the measured frequency.

\par\noindent\textit{1.}\enspace If the limiting axial current is positive choose $ab>1/4+c$ in \eqref{eq:waves-2}. One may choose any fixed smaller open interval of that set on which the orthogonal coordinates and drift are regular. In the weak-shear limit one may also use $\beta$ in compact positive inclination intervals with drift comparable to $d_*$. For these choices, on far ends of rescaled age $\tau=d_*|w|$ the tangent generator in \eqref{eq:powers-5} has leading matrix $A(\tau/(d_* L_0),u/L_0)/\tau$ with trace $-1$, up to the slow matrix of size $C/(d_*L_0)$. The determinant after removal of the half trace is positive and bounded below at the crossing, hence on the entire interval by the small variations of the coefficients. For the large inclinations relative to $d_*$ this uses the dominating skew gyro, of size comparable to $1/d_*$. Ratios of the matrix entries to the imaginary gap are uniformly bounded with slow derivatives. The traceless matrix admits a uniformly positive symmetrizer with bounded slow derivatives by multiplying by the quarter turn and normalizing by the imaginary gap, choosing its sign. The next term from $K^{-1}-G_{s,T}^{-1}$ is $O((1+1/d_*)/\tau^3)$. For $\tau\gtrsim (1+1/d_*)$ this is integrable uniformly. Up to that threshold the skew energy in \eqref{eq:rays-3} with the instantaneous restricted metric controls displacement by subpowers, using $\int d_*\cos\psi\,dq=O(1+\log(1+1/d_*))$ there and the bounded variation of $\psi$ on this monotone segment up to slow terms. Converting to velocity and covectors on this middle region costs subpowers. The pairing and its reciprocal there are subpower, and the cases of a zero pairing are avoided in these stable families. This gives a two-time bound on each end by $\epsilon^{-o(1)}(\langle w_2\rangle/\langle w_1\rangle)^{-1/2}$ for propagation from $w_1$ to $w_2$. Through the crossing use the product of the end bounds. Differentiations cost subpowers by \eqref{eq:powers-5}, with the two-time factors telescoping. Hence the square kernels have $m=-1$ in \eqref{eq:powers-13}, also for the harmonic expansions. For this last bound alone it suffices to use \eqref{eq:powers-9}'s simultaneous derivative estimates, without resolving the individual emission harmonics.

\par\noindent\textit{2.}\enspace When $d_1\to2$, use fixed raw directions with angular entry bounded below positively and axial entry nonzero, and the mixed data from opposite ends described above. These products have order $-1$ up to subpowers even when $v\to0$ only at subpower speed. Indeed the increasing-radius and decreasing-radius estimates for the zero-current equation now acquire at most $\exp(C v^2\log(2+L_0))=\epsilon^{-o(1)}$. Use the prescribed-end solution on its own side and the other across the crossing. The metric errors have the extra $\epsilon$ with these bounds. Normalize each slow-metric solution at the crossing by its coefficient on the radial solution there. This is bounded above and below by subpowers and the normalized solution tends on every bounded raw age interval to the projected radial solution of the zero-current limit. We give a justification since the crude exponential bound alone would not imply convergence.

On its own far end the zero-current equation has a fast column from radial projection with size comparable to $1/|w|$ in $z$, and a second column from a pure axial covector, transported in the tangent plane, with size comparable to one. Their normalized directions have uniformly bounded inverse matrix, since $n_\theta$ is constant nonzero and $h_2=0$. Use the radial column multiplied by $|w|$ and the other column unchanged as basis. In $\log|w|$ the system has diagonal $(-1,0)$ plus a bounded $O(v^2)$ matrix, by \eqref{eq:powers-5} and the exact zero-current solutions. When propagating toward the crossing start in the first column and use the ratio of the second coefficient to the first. In decreasing log radius its derivative is minus that ratio plus an error bounded by $C v^2(1+|\mathrm{ratio}|)^2$. Thus it stays $O(v^2)$ by the integral equation, and the first amplitude changes relative to the unperturbed power by a factor between $\exp(\pm C v^2\log(2+L_0))$. This holds down to fixed radius in age, with all simultaneous slow derivatives of the ratio bounded and those of the normalizing coefficients and reciprocals at most subpower. The bounded-age equation now proves the assertion. Each normalized product also has uniform tail estimates of order $-1+O(v^2)$ with fixed constants for raw age derivatives at large age, by comparison starting at the crossing and using the invariant ratio on the prescribed side. This gives convergence of localized Fourier transforms at frequency in compact subsets of $(0,\infty)$ by integration by parts, even if the large age length gives subpower losses in the global estimates.

For fixed positive raw frequency the limiting mixed rows of item 2 have full rank on the quotient $Q^*_{r\theta}=0$. Indeed with $n=(\nu,\beta)$, $\nu>0$, the first square now occurs for every such direction. At raw frequency $\xi>0$ its normalized row is
\[
S_{rr}+S_{nn}+\frac{\xi}{2\nu}(S_{rr}-S_{nn}+2i S_{rn}).
\]
If zero on an open arc, multiply by $\nu$ and separate parities on the tangent circle. Then $S_{rr}=S_{nn}$ for every $n$ and $\nu S_{rr}+i\xi S_{rn}/2=0$. The removed $r\theta$ component makes $S=0$. Item 1 has full rank at finite positive normalized frequency by \S\ref{sec:spanning}, since any open interval of $b$ suffices. For general symmetric tensors the annihilated line at positive frequency is precisely the time-change line in that proof, by rank on traceless matrices. It is transverse to $S_{r\theta}=0$ in the physical frozen coordinates whenever the shear has a nonzero angular component. This transversality persists for the corresponding chart condition by the leading metric and \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2} and \eqref{eq:coordinates-1}.

\subsubsection{Quantitative frequency localization}

We detail the inversion to clarify the costs near zero frequency and at angular aliases. Fix an arbitrary finite upper frequency. Uniform powers in this discussion can be chosen independently of the size of this \emph{fixed} upper bound. The constants and finite lists of directions may depend on it. Use positive frequencies and their conjugates.

First consider $\epsilon^\kappa\le\xi\le C$ in raw angle time, for $\kappa>0$ sufficiently small and fixed. On frequencies bounded below by a small fixed constant we use the stable families just described. In the first family freeze the slow coefficients at the point in question. In case of positive limiting shear use \S\ref{sec:spanning} on compact positive frequencies in the stable open interval. With $d_*\to0$ the frequency in units of the drift can diverge. For $\xi$ in a compact subset of $(0,4)$ in that limit use \eqref{eq:waves-5}--\eqref{eq:waves-6} with the physical inclination selected there and the physical gyro scaling of the frozen chart. The rows have inverse costs at most subpower. For higher \emph{fixed} raw frequencies with $d_*\to0$ the latter argument does not apply. In fact in the present disk such a shear may be only of order $1/|\log\epsilon|$ or smaller. We specify an important restriction on this part of the argument below.

For $\xi$ below the fixed constant (take it less than $1/4$) the amplitude with nonzero emission harmonics can be handled by nonstationary phase away from the diagonal. Instability of individual frozen waves at infinity is allowed at fixed polynomial order. When $d$ stays bounded below we can use bounded $b$ varying in a fixed real interval. The argument of \S\ref{sec:spanning} gives an inverse of polynomial cost in $1/\xi$ uniformly even when $\alpha\to0$ on the taper. Here are the details. In that case $k=O(\alpha)$ also in the frozen orthonormal frame. $h=(-d_1,0)$ in the chart and $c$ has size $O(2-d_1)$ and axial component comparable to $2-d_1$. Rotating to normalize $c^p-R_T h^p$ leaves the perpendicular component of $h^p$ along the new axis of order $O(2-d_1)$ and the projected component of $c^p$ along it comparable to $2-d_1$. Thus $\alpha\asymp 2-d_1$ and $b_0=k/\alpha$ remains bounded. The simple complex branch points in \S\ref{sec:spanning} remain in bounded sets separated from each other and the real axis, after taking compact subsets of parameters. Continue on fixed finite chains of disks from a real interval to $b_0$ and around a loop as in that proof. The rows are bounded by $C(1+\xi^{-1})^C$ there. Take bounded initial Fourier data and derivative at argument one using the uniform tail estimates for complex $b$, then solve the log-frequency ODE of \S\ref{sec:continuation} along a path of length $O(1+|\log\xi|)$. By the interpolation and three-circles argument of \S\ref{sec:energy}, sufficiently high power smallness on the interval would give any prescribed power smallness, also for the first derivative, at the two values over $b_0$. The elementary eliminations in \S\ref{sec:spanning} lose at most polynomial powers, and $c_*$ there has a uniform positive lower bound. Hence the interval sup controls the traceless tensor norm with inverse polynomial cost. The extension to the quotient has the same property by transversality. Ordinary real derivatives of all rows of fixed order in the slow parameters and frequency have polynomial bounds in $1/\xi$ by \eqref{eq:powers-13} on the frozen model (or differentiate the Fourier integral after enough integrations by parts). Consequently one may sample on a polynomially fine grid of $b$ values and invert by the Gram matrix.

For the remaining weak limit $d\to0$ and $\xi<1/4$, separate by the frequency divided by the positive frozen shear, denoted $\lambda$ up to bounded factors. For $\lambda$ above a sufficiently large constant use \eqref{eq:waves-5}--\eqref{eq:waves-6}. On compact subintervals of $(0,\infty)$ use \eqref{eq:waves-4} by continuity including the limiting zero-pairing row. At sufficiently small $\lambda$ another direct argument avoids uniform continuation to the escaping branch points. Use the frozen incoming solutions of \eqref{eq:powers-8}. As $\lambda\downarrow0$ the Fourier rows of their squares are, in the rescaled age coordinate, the outgoing tangential squares times a nonzero scalar of size $\lambda^{-\lambda_i}$ plus $O(1+|\log\lambda|)$. This follows by the Fourier transform of the one-sided power (exponential damping) and integrating the remainder with its symbol derivatives, splitting at $1/\lambda$. The local rows above on the radial-containing entries converge to the displayed integrals with error $O(\sqrt\lambda)$, while their tangent terms are $O(1+|\log\lambda|)$. After solving first for the tangent terms and substituting, the error on the two radial entries is $o(1)$ since $\lambda^{\lambda_i}(1+|\log\lambda|)^2=o(1)$. These estimates are uniform on the weak frozen profiles with bounded $b$. This proves the polynomial inverse bounds for the indicated frequencies.

Here and in using \eqref{eq:waves-4}, one may take all normalized launch components in the chart. A fixed-frame velocity at a crossing corresponds to a bounded physical covector. The limits at zero pairing for individual Fourier rows are allowed. In item 2 at frequencies bounded away from zero one can use the actual slow mixed kernels rather than frozen kernels for the frequency matrix. Integrate them against a smooth cutoff on $|t-u|\le R_*$, with $R_*=\epsilon^{-A\kappa}$ where $A$ is fixed sufficiently large. The uniform tail bounds in item 2 and the normalized limiting rows give a uniformly bounded inverse for these truncated symbols. Their derivatives on a compact nonzero frequency interval are at most subpower by \eqref{eq:powers-13}, integrating by parts off a fixed neighborhood of the origin. In this choice take their slow arguments frozen at the output \emph{only in the second argument} of \eqref{eq:powers-13}. On other frequencies or cases use the genuinely frozen solutions at the output. The replacement error in a bounded-radius window of size $R_*$ is bounded by $C\epsilon^{-o(1)}R_*^{C_1}/L_0$ by variation of constants, with fixed $C_1$, using the stable comparison or fixed polynomial growth on the two intervals. For \eqref{eq:powers-8} in the frozen frequency calculation one can use initial data of those frozen solutions at the crossing, smoothly depending on its slow coefficients, in the true observation. Truncation errors for Fourier transforms with $\xi\ge\epsilon^\kappa$ are $O_N(\epsilon^{-o(1)}R_*^{m+1}(\xi R_*)^{-N})$ by integration by parts. The same procedure through finitely many derivatives gives the polynomial bounds needed below. Smooth transitions between frequency regions are allowed by a partition of unity. The large-frequency interval in \eqref{eq:waves-6} is sampled by a sufficiently fine subpower grid, using its stated integrated lower bound and derivative estimates. Real polarizations and their mixed products implement the complex rows. Inverses and cutoffs needed for a fixed finite number of derivatives cost at most $\epsilon^{-C_2\kappa-o(1)}$, with fixed $C_2$ independent of $\kappa$. The order of $\epsilon^{-\kappa}$ in the symbol bounds for fixed derivatives is finite, and no inverse through a growing number of derivatives is required.

For precision about converting the symbols to tested estimates, write $K_j(t-u,u/L_0)$ for the slow kernels. Let $C_j(s,\xi)$ be right-inverse coefficients at slow argument $s$, including a smooth frequency cutoff as above, so the sum of the rows times $C_j$ is the identity on the retained band. A test $g$ of unit norm Fourier-supported there is obtained to small error by integrating the observed kernels against
\[
a_j(u)=\frac1{2\pi}\int e^{i\xi u}
                       C_j(u/L_0,\xi)\widehat g(\xi)\,d\xi .
\]
The sign in the Fourier row uses age $t-u$. Include a smooth cutoff on the extended interval and use an output cutoff equal to one on the original interval. The coefficient bounds through two frequency derivatives give the $L^2$ bound with polynomial loss $\epsilon^{-C_2\kappa-o(1)}$ by the integrable convolution majorant from two integrations by parts. On $|t-u|\le 2R_*$ replace $u/L_0$ by $t/L_0$ in these coefficients and the kernel, at cost at most $\epsilon^{-C\kappa-o(1)}L_0^{-1}$ in the output norm. This follows by Minkowski and the same two-derivative estimate, using the polynomial bounds in $R_*$ and $R_*/L_0$ in the coefficient differences. Metric corrections in this window cost at most $\epsilon^{1-C\kappa-o(1)}$. On the complement, for frequencies below $1/4$, each angular term has phase in $u$ with derivative $\xi+h'$, bounded below by $\epsilon^\kappa$ up to fixed constants. Integrate by parts as many times as desired by \eqref{eq:powers-13}, with $R_*\epsilon^\kappa$ growing by a power and $L_0\gg R_*$. Each derivative on $C_j$ in slow argument costs bounded powers of $1/\xi$ per derivative. Equivalently, by the inverse rule and \eqref{eq:powers-13} differentiated in the slow argument alone, these costs are at most $\epsilon^{-C_3(k+1)\kappa-o(1)}$ for $k$ derivatives, with $C_3$ fixed. Take $A>2$ large and then $\kappa$ small so that these losses with $L_0^{-k}$ are harmless. The tails are negligible even allowing the square root of the interval length and a polynomial number of angular tests. For the stable families at frequencies bounded below, omit the metric errors over the \emph{whole} interval at cost $\epsilon^{1-o(1)}$ times the test norm by their integrable-up-to-log estimates. The remaining slow terms have no harmonic shifts, so the tail argument applies there too. This proves a gain, say $1/2$ in order, on this positive-frequency part relative to an order $b$ on every fixed band, for small $\kappa$.

In this last inference the error norms must be paired against the band upper bound, not a larger uncontrolled norm. All nonnegligible errors above are confined up to negligible norm to fixed frequency enlargements, including the finitely many angular shifts. To see this use the oscillatory representation of $a_j$, at fixed $t-u$ in the receiver transform. Simultaneous derivatives cost $L_0^{-1}$ with bounded powers of $\epsilon^{-\kappa}$ per derivative after removing the harmonics and the test frequency. Integrating by parts across a fixed frequency gap gives arbitrary powers on choosing $\kappa$ sufficiently small, using the linear derivative cost just explained. For the truncated error expansions the bound on the number of harmonics need only be fixed for a prescribed final accuracy relative to the common polynomial norm. The same reasoning with a gap $\epsilon^\kappa$ is valid after increasing constants.

\subsubsection{Two remaining frequency ranges}

For $v$ decaying by a power with $v/\eta$ growing by a power, the low tests use raw cutoff $v\epsilon^\kappa$. In the remaining range $v\epsilon^\kappa\lesssim\xi\lesssim\epsilon^\kappa$ use dyadic intervals $\xi\asymp p$, with $O(1+|\log\epsilon|)$ intervals. Use the raw zero-current rows in the edge split above, including the plateau subtraction. Now prescribe the second and the first covectors at the crossing, using the radial and pure axial representatives. With actual current the difference from using the exactly transported representatives costs $O(v^2\log(2+L_0))$ pointwise on the entire trajectory, since the propagations from the crossing are toward increasing radii in age. This bound includes any fixed number of simultaneous slow derivatives and has symbol bounds as in \eqref{eq:powers-13}, with $m=0$. To see the latter, the equation for the difference uses the same zero-current propagator and a source $O(v^2/\langle w\rangle)$, and each metric insertion on the far equation has this same factor in addition to its power of $\epsilon$. The recovery of the measured tensor includes its own endpoint metric. The representative for the second wave can be chosen to agree with the frozen $y_2$ of \S\ref{sec:spanning} modulo the first wave and a bounded nonzero scale, since their nonradial tangential entries differ at most by a multiple of $n$. Keep the plateau subtraction for the actual metric as explained in the edge split. For zero current the remaining symbol has order $-1$ because of that subtraction. Its frozen limit at $p=0+$ has full rank on the quotient. Use the three first squares, then the mixed row at axial entry zero, then the last scalar calculation. For that mixed row the tangent coefficients stay bounded as $p\downarrow0$ (Fourier transforms of rational functions with at most odd $1/w$ tails). The slope with axial entry zero can be replaced by a nearby fixed nonzero one. The zero-current frozen formulas remain rational with the same bounds after constant metric changes. A slowly changing tangent basis only changes the coefficients. The limiting rank is therefore uniform with derivatives in $\xi/p$ on dyadic intervals and with slow coefficient derivatives. A constant tangent representative gives a plateau independent of the centering radial frequency for each launch, so its test can be subtracted for each choice of weights.

Use the preceding synthesis with window radius $R_*=\epsilon^{-\kappa'}/p$, for fixed $\kappa'>0$ sufficiently small relative to both power separations. On this window the errors have norm at most
\[
C\epsilon^{-o(1)}(v^2 R_*+R_*/L_0+\epsilon)
\]
on unit tests, by the $m=0$ perturbation and the $m=-1$ zero-current bound, and two frequency derivatives in the \emph{dyadic} coordinate. The latter cost $p^{-j}$ in ordinary frequency but the test convolution majorant is now $C p/(1+p^2 |u|^2)$. The errors gain a fixed power for $\kappa,\kappa'$ sufficiently small. Outside the window all harmonics are nonstationary with gap at least $c p$, and both $p R_*$ and $p L_0$ grow by powers. The preceding tail argument applies. This supplies the remaining positive-frequency gain. If $v$ is subpower, take $2\kappa$ in the previous positive-frequency estimate so the two regions overlap. If $v/\eta$ is at most subpower, only the raw cutoff is needed by the last case of the low test.

For the outer taper and any inside fibers with $d_*\ge |\log\epsilon|^{-1/4}$, the assertion at \emph{all fixed positive frequencies} also holds when $d\to0$. We give the missing argument above the gyro range, where \eqref{eq:waves-6} alone does not suffice. For $\xi$ in any fixed compact subset of $(0,\infty)$ choose an open interval of fixed negative values of $d b$. These rays are stable in item 1, with physical axial inclinations bounded below and positive drift comparable to $d_*$. The same monodromy argument as in \S\ref{sec:spanning} works quantitatively in the variable $d b$, whose two branch points have bounded separated positions since $k$ lies in a fixed compact interval. The basepoint $d b_0$ stays in a fixed bounded set. Use a fixed disk chain on the cover, starting from this fixed real segment. We justify a subpower bound on that chain. There $|a|+|b|\le C/d$. For the data of the log-frequency equation at argument one, on the real radial axis the complex ODE in $\operatorname{arsinh}\rho$ has coefficient at most $C/d$, giving a bound $[C(2+|\rho|)]^{C/d}$. In the far tails of the real axis use its holomorphic extension to disks of radius $c|\rho|$ to take $N=\lceil C'/d\rceil$ derivatives of the dyad or of $\rho$ times the dyad, with cost $N!(C/|\rho|)^N$ times this bound. This makes the differentiated tails integrable for $C'$ large, including their boundary terms at a fixed radius. It bounds the data and first log derivatives there by $\exp(C d^{-1}\log(2/d))$. The log-frequency ODE after \eqref{eq:continuation-1} on the chain has norm $O_C(d^{-2})$ up to the needed complex arguments of size $\asymp_C 1/d$, and path length $O_C(1+\log(1/d))$. Thus the cost on the chain is bounded by $\exp(C_C d^{-2}\log(2/d))=\epsilon^{-o(1)}$. Propagation by a fixed disk chain therefore gives a subpower reciprocal rank bound, since the eliminations at $b_0$ contain only powers of $d^{-1}$ and exponentials of $O_C(1/d)$. For example a contradiction sequence with interval sup bounded by a fixed positive power on unit traceless tensors would force all the continued rows and derivatives to be power small and contradict the last scalar equation of \S\ref{sec:spanning}. Finite sampling and Gram inversion cost subpowers by the real derivative bounds. This supplies the inverse without extrapolating across a frequency threshold at fixed real inclination.

\subsubsection{Consequence for the actual outer region}

For any sequence in the stated polynomial-radius and current support with $d_*\ge|\log\epsilon|^{-1/4}$, take the infimum $b$ of the lower orders of $Q^*/W$ on all fixed raw frequency intervals (in $L^2$). Here lower order means the liminf of $\log\|\cdot\|/\log\epsilon$, allowing $+\infty$. Equivalently use smooth multipliers or tests in these bands by duality. If $b$ is finite then the positive-frequency estimates improve this common lower order by a strictly positive constant independent of the fixed interval after the small exponents are fixed. The low tests also improve the order by \eqref{eq:powers-12} and the local rows, using $a=b$. Taking the real conjugate part covers negative frequencies. The Fourier projections and tests can be joined with fixed overlap at each cutoff, at subpower cost. Thus this contradicts the definition of $b$. In using subsequences first fix the limiting geometric parameters and polynomial separations as above. More formally if a band on the original sequence is not negligible, select a subsequence retaining its inverse polynomial lower bound, then take the parameter limits (including limits of logarithmic sizes for $v$ and $v/\eta$) and take the infimum over bands on that subsequence. This proves negligibility on every fixed band. By \eqref{eq:powers-2}--\eqref{eq:powers-3} the same holds for $Q$, hence for the adapted strains in \eqref{eq:coefficients-5}. Polynomial pointwise upper bounds permit the usual uniform version by choosing a sequence of exceptional fibers. In particular the entire taper, including the blending interval, satisfies this conclusion. It is conditional on the derivation of \eqref{eq:laboratory-24} and failure of \eqref{eq:observation-3}.

\subsection{The actual profiles and the limit of vanishing current}\label{sec:edgecurrent}

Throughout the polynomial restrictions on the angular radius and current use $r,\Lambda\ge e^{D_0}$ for arbitrary fixed sufficiently large $D_0$, adjusting the two exponents separately when needed. The remaining part is reached below in the energy argument. On the main positive-current part of the strip take $d_*=D_b$, on the blend $d_*=\mu$ and inside use \eqref{eq:profiles-1}. Formula \eqref{eq:coefficients-1} also implies $|t_1|=o(\eta)(D+\eta)$ through the innermost region by the inner $W_s$ bound. Consequently the hypothesis list in \S\ref{sec:launch} and \eqref{eq:crossings-2} holds with the same limiting pairs, including the $6$ at small shear and the transport estimates for $k$ (the axial covector). The $|\tilde c_\theta|=O(D+\eta)$ version near zero follows directly from $j_0$ and \eqref{eq:iteration-1},\eqref{eq:iteration-8}. The exact transport of the density, in particular the proportionality of the pairing on a trajectory, has not been replaced by a truncated relation. Thus launching, \eqref{eq:crossings-1}--\eqref{eq:crossings-4}, and the two-time calculations in \S\ref{sec:powers} with limiting current positive use the same estimates. For fixed $D$ in the main transition the frozen relation $c^p-R_T h^p\to(0,2)$ still holds, and $k$ in \eqref{eq:waves-2} tends to the limiting ratio from $B_1$. For small $D$ the rotation aligning this vector with the axis tends to the identity, so that the normalized shear has the limiting ratios in the interval used there.

The polynomial temporal regularity argument following \eqref{eq:powers-2} uses bounded first spatial derivatives with fixed material derivatives on short fast intervals. These follow from \eqref{eq:angular-1}--\eqref{eq:angular-4},\eqref{eq:iteration-14},\eqref{eq:coefficients-1}--\eqref{eq:coefficients-2}, also in Cartesian coordinates at the origin. In more detail, differentiate the short transitions of $s,\theta$ in \eqref{eq:iteration-15} once and use the product with the radius to estimate angle derivatives of the trajectories in Cartesian variables. At the axis use the smooth rotation formula. In the moving chart the first derivatives of the position have bounded slow derivatives and bounded angular derivatives in rotating components. The base boundary has bounded tangential derivatives at every fixed order, with a uniform normal collar for reflection because its position there is the bounded smooth perturbation in \eqref{eq:iteration-14} of the circular tube and its nonlocal separation follows from the chord bound. The higher fixed spatial derivative exponents are independent of how many additional fast material derivatives are taken by \eqref{eq:iteration-1}--\eqref{eq:iteration-2} with the scaled derivatives and \eqref{eq:iteration-15}. Exact cutoffs for zero extensions of the source are in the vacuum. Hence the quotient and time gauge of \eqref{eq:powers-2}--\eqref{eq:powers-3} apply on the outer region. In the interior the bound \eqref{eq:turning-3}, including the harmonic count, follows from the relative matrix estimate above. Indeed $e Q_d$ is at most $C(e r+\eta)$, the angle-mean cross term is covered by this same bound, and $\Delta/D\to0$ under \eqref{eq:turning-1} by $K_*\to\infty$. Thus \eqref{eq:turning-4}--\eqref{eq:turning-11} apply on the same data.

\subsubsection{The region of vanishing current}

Use $v=\sqrt\Lambda\to0$ throughout this paragraph. This is a label constant. There is now a nonzero axial gradient even when the leading axial gradient is zero. We give the necessary modifications. In angular time $t$ write $a=-h_1/W\to2$, $b=-h_2/W$ with
\begin{equation}\label{eq:coefficients-3}
|b|_*\le C v^2+O_*(e^3)=:b_*,\qquad
            |M c_T|_*\le C v^2,
\end{equation}
using fixed slow derivatives. For $n=(n_\theta,n_z)$ with $n_\theta$ positive bounded below, the drift $p'=a n_\theta+b n_z$ stays bounded below. All local rows at zero pairing, with representatives transported without the gyro, continue to use the true $h$ including $h_2$. Upper bounds on the radial shift at age $w$ only use $O(|w|)$ here. The frozen direction orthogonal to $h$ is close to axial. The radial projected solution always has $O(1/\langle w\rangle)$ size, irrespective of $b$.

When $v/\eta$ grows by a power, $b/v=o(1)$ with all slow derivatives. In the scaled $x=v t$ argument with $n=(v a_1,a_2)$, $p'=a a_1+(b/v)a_2$ in the $x$ clock. The term $H^t D_{v,T}$ in \eqref{eq:powers-5} is $(-a,-b/v)$ and still converges to $(-2,0)$. The other limits in \eqref{eq:powers-5} use $2rp=o(1)v^2$ for the current (here $p$ denotes the circulation density) and are unchanged. The same coefficient bounds hold at bounded age by the representation modulo $\xi$ there, since the axial shear times an axial covector costs at most $O(b_*/v)$. Thus \eqref{eq:powers-5}--\eqref{eq:powers-12} apply, with exact adjustment of $a_1$ as before, since the trace remains $-1$ after division by the actual drift. This includes the scaled recovery of the covector. The angular component of a covector correction by a multiple of $\xi$ is still $O(v)$ times the multiplier.

For unscaled directions with $n_\theta$ bounded below the opposite-end comparison uses the zero-current equation at the \emph{actual} shear, giving the same decreasing and increasing radius estimates from \eqref{eq:powers-5}. In particular its gyro perturbation costs $C v^2/\langle w\rangle$ on the far ends. For the normalized solutions of item 2 of \S\ref{sec:powers} use the radial column multiplied by $|w|$ and a second column equal to the transported pure axial representative \emph{including} its radial part $O(b_* |w|)$ before subtracting a multiple of $\xi$. In $z$ the first column is a uniformly scaled multiple of $n$ and the second differs from a nonvanishing pure axial vector by a multiple of $n$ bounded by $C b_*$. They have bounded inverses by $|n_\theta|\ge c$. Their unnormalized versions solve the true zero-current equation. In logarithmic radius this gives the same diagonal matrix plus $O(v^2)$ perturbation, so the normalization and the order $-1$ mixed kernels and their limits at positive frequency persist even when $1/v$ is subpower.

For $v$ decaying by a positive power, there are also tests using the second square with a plateau subtraction. In these calculations compare at the crossing with the reference evolution with both $M c_T$ and $h_2$ zero, keeping the same tangential transport, metric and $h_1$. Prescribe the two covectors there by the radial and pure axial representatives. On bounded ages the error is $O(b_*+v^2)$. At large ages the two radial frequencies differ by $O(b_*|w|)$ with symbol bounds \eqref{eq:powers-13} and all fixed simultaneous derivatives, since $n_z$ varies on the slow scale. Thus \eqref{eq:powers-5} in this raw clock differs between the two evolutions by $O((b_*+v^2)/|w|)$ with the corresponding symbol bounds. The reference propagator is bounded in the increasing-radius direction by the transport formula for the representatives. In particular comparison toward either end from the crossing gives
\[
O_*(v^2+e^{3-o(1)})
\]
error on the two covectors, also after recovering the projected representatives. This is shorthand for $O((v^2+e^3)e^{-o(1)})$. To check simultaneous derivatives, each ordered insertion in the far generator costs at most a logarithm times this small size, and the reference propagator has bounded simultaneous derivatives by its explicit transport and radial subtraction. For symbol derivatives of the slow part differentiate the equations on each end, paying $|w|^{-1}$ per derivative. Metric harmonics at the endpoint carry their usual powers. Those introduced into the generator of \eqref{eq:powers-5} all carry the factor $v^2/|w|$ in addition to their harmonic powers. Use the finite expansions of \eqref{eq:powers-13} for them, now of order zero. Thus the same error size holds in those estimates, separated into slow amplitudes with fixed modulations.

Subtract the plateau at arbitrarily large polynomial radial frequency on the actual evolution. Its limiting value is unchanged from the reference, since the tangential transport is identical, \eqref{eq:powers-5} loses every term containing $1/p$, and recovery uses the same instantaneous metric. In the reference the second covector before projection is exactly pure axial with fixed transported tangent part so that the subtracted formulas in \S\ref{sec:powers} apply. For $v/\eta\le e^{-o(1)}$ the integrated cost of the new error is at most
\[
e^{-o(1)}(v^2+e^3)/\eta,
\]
which gains a positive power. For $v/\eta$ growing by a power and the dyadic windows $p\gtrsim v e^\kappa$ in that section, the integrated comparison on the window costs at most
\[
e^{-o(1)}(v^2+e^3)e^{-\kappa'}/p.
\]
This still gains a power by taking $\kappa+\kappa'$ sufficiently small compared with the two positive separation exponents. Outside the window use the same nonstationary bounds of \eqref{eq:powers-13}, with order zero for this error. Thus no unremoved plateau accumulates at any required frequency. These comparisons justify the unchanged conclusions on all fixed bands on the taper, including $2\Lambda$ as small as the fixed inverse polynomial cutoff. They do not assume a polynomial rate in a mere $o(1)$ difference of metrics.

\section{Rapidly turning waves in the interior}\label{sec:turning}

The shear may tend to zero well inside the tube. Its ratio $L=D/\eta$ to the slow rate can still be large. Here $L$ is local to the frequency calculation. The estimates in this section depend on the frequency band and will be used in the tangential dual norm of \S\ref{sec:transfer}.

Use the family with the increasing $K_*$ of \eqref{eq:profiles-1}. We discuss a necessary estimate under failure of \eqref{eq:observation-3}, on interior material fibers with
\begin{equation}\label{eq:turning-1}
D=d_0\to0,\qquad L=D/\eta\ge\epsilon^{-a}\quad(a>0).
\end{equation}
The subpower case of $D$ has a separate argument below. Work sequentially, retaining the polynomial hypotheses of \eqref{eq:observation-2}, and write $D=\epsilon^{\alpha+o(1)}$, $0\le\alpha<2$. The time here is the angular clock $t=\int W\,dq$ along the specified fiber. All fields are extended by zero in time. In this section let
\[
R=G^{-1}DX^t S_V DX G^{-1}/W .
\]
The estimate sought is the following, for fixed $0<b<3.90$, with $n$ a positive integer such that $b+n-1<3.90$.
\begin{equation}\label{eq:turning-2}
\|{\bf1}_{|\omega|<b}\widehat R\|_2
 \le \epsilon^{\min(n,\,2+\alpha)-o(1)} \|R\|_2+\text{negligible}.
\end{equation}
Hats use the time on this fiber. The negligible term can be taken at any fixed power when the data and negligible observations have the bounds of \S\ref{sec:launch}. This is different from absolute negligibility of every fixed band on the outer strip. The profile of the right side is designed to tolerate unobserved signals above the doubled gyro range. In particular $b=2.87$ gives a second power. First we discuss this norm for scalar fibers. Use of a spatial norm with negative derivatives and treatment of the small remaining central disk require separate arguments.

\subsection{Removing the null direction in all frequency ranges at once}

Use $B$ for the three by three shear per unit angle (divide the $B$ of \eqref{eq:powers-1} by $W$). Write
\[
H=G^{-1},\quad E=H(B^tG+GB)H-H',\quad
       K f=H f'-E f,\qquad (\ )'=d/dt .
\]
With real symmetric matrices the observation pairs $R$ with $g\otimes g$, $g=G y$ as in \eqref{eq:powers-1}. Equations \eqref{eq:powers-1}--\eqref{eq:powers-2} give zero pairing with $K f$ and $\mathrm{tr}(G K f)=3 f'$ for compact $f$. Use the block-diagonal slow metric $G_s$ of \S\ref{sec:powers}, with subscript $s$ also on $H,E,K$ for this replacement. We have
\begin{equation}\label{eq:turning-3}
\begin{gathered}
\|H-H_s\|+\|E-E_s\|\lesssim\epsilon r+\eta=:\Delta,
 \quad \Delta=o(D),\\
H_s=I+o(1),\quad E_s/D\to -(e_r\otimes h_0+h_0\otimes e_r),\quad
 h_0=(0,1,6).
\end{gathered}
\end{equation}
For the limit of $E_s$ use \eqref{eq:coefficients-1}, \eqref{eq:crossings-2} and slow metric variation. The cross block of the angle mean of $G$ can be charged to $\Delta$ by \eqref{eq:iteration-14}, the slope bound $R_z=O(\epsilon r)$ on the deformed radius, and rotation of the frame. The harmonic expansion of every matrix in \eqref{eq:turning-3} to arbitrary accuracy consists of smooth slow terms with shifts $j\in\mathbb Z$, whose size for $j\ne0$ is at most $\epsilon^{|j|-o(1)}$, and at most $O(\Delta)$ in sum. Indeed use the spin count of \S\ref{sec:iteration} and the metric estimates after \eqref{eq:coefficients-2}. Products add shifts, rational inversions use Taylor expansion in the angle-dependent small part. Differentiation in angle or Cartesian slots expressed in the rotated basis does not raise spin. Slow derivatives at fixed harmonic have the same bounds, gaining $\eta$ per $t$ derivative. The exponents for a fixed nonzero shift can be used with an arbitrarily small fixed loss. All estimates in \eqref{eq:turning-3} are valid on a fixed slow extension as in \S\ref{sec:launch}.

Choose the extension to preserve the trace identity wherever the compact gauge below can be nonzero. On a common slightly larger slow interval extend the rates and transport densities as in \S\ref{sec:launch}. In particular $M$ solves $(\partial_\sigma+d\partial_s)M=-d_s M$, $d=S/\delta$, with the original values on the given interval. It stays positive, angle independent and $1+o(1)$ with fixed slow derivatives since $d_s=o(1)$, by integration along the slow flow. For an initial extension $\bar G$ of the metric with the bounds just stated take instead $G=\bar G (M^2/\det\bar G)^{1/3}$. This agrees exactly on the original interval. The scalar is $1+o(1)$ with fixed slow derivatives. Its nonconstant angular part is $O(\Delta)$, with the same spin powers as above, by expanding the smooth determinant factor around the positive mean metric. Thus all the estimates in \eqref{eq:turning-3} persist after forming the slow block and inverse anew. The mixed block stays $O(\Delta)$, the new slow metric derivatives per unit angle cost $O(\eta)$ and the nonconstant parts and their angular derivatives cost $O(\Delta)$. The same bounds hold after the label derivatives used in \eqref{eq:transfer-1} by the product rule and slow transport. On the extended trajectory $(\log\det G)'=-2\,\mathrm{tr} B$ in angular time because $\eta d_s/W=\mathrm{tr} B$. Consequently the trace identity is exact throughout the support of the cutoff, including in the variant \eqref{eq:turning-11}. No chart immersion outside the original interval is required for the covector equations. Continue coefficients to the rest of the line as below only beyond this larger interval. Replace $R$ by $Z=R+Kf$ satisfying
\begin{equation}\label{eq:turning-4}
K_s^* Z=0.
\end{equation}
Here the adjoint is for the flat $L^2$ norm on symmetric matrices. Extend the slow coefficients smoothly to the line, continuing their limits, and extend the small harmonic perturbations with cutoff. Use the associated $K$ on the line even where no geometry is needed. The form $\langle K_s f,K_s f\rangle$ is uniformly equivalent to $\|f'\|^2+D^2\|f\|^2$. The two leading matrices in \eqref{eq:turning-3} are orthogonal and nonzero. Thus \eqref{eq:turning-4} has a unique $H^1$ solution with
\[
D\|f\|+\|f'\|+\|Z\|\le C\|R\| .
\]
Indeed $\|K-K_s\|$ from the indicated scaled norm is $o(1)$. These estimates hold also with a weight $\exp(cD\,\mathrm{dist}(t,I_t))$, $I_t$ the original time interval in this clock, for small absolute $c>0$, by conjugating the two factors in the form (opposite derivative shifts of modulus at most $cD$). One can first bound the weight by truncating its logarithm and pass to the limit. Absorb the resulting $O(c)$ form error. Hence on a slightly larger fixed slow interval we may cut $f$ off at negligible cost by \eqref{eq:turning-1}, leaving negligible error in \eqref{eq:turning-4} in the dual of the scaled norm. The observation remains negligible, by extending the original wave a little on both ends, using \eqref{eq:powers-1} exactly on this extension and integrating $K f$. For the low-argument incoming solutions whose launch is farther away, only their behavior on the support of this cutoff is used in the integration by parts. All extension propagations used here cost at most polynomials. This uses test functions vanishing outside the extension, avoiding any assertion about cancellation at a hard artificial endpoint.

Thus in time $x=Dt$ the tensor we measure satisfies an independent first-order row
\begin{equation}\label{eq:turning-5}
-\partial_x(H_s:Z)-(E_s/D):Z=0
\end{equation}
modulo negligible dual error. At zero frequency this eliminates the radial entry in the shear direction. At nonzero frequency the row is the Hermitian dual to the frozen gauge line, up to a slow derivative error. In a genuinely frozen row one uses $E_s$ without $-H_s'$ and without the column of slow axial shear, making a difference $O(1/L)$ in \eqref{eq:turning-5}. In particular at large frequencies in $x$ the equation determines the trace to leading order.

All lower orders in what follows can be taken relative to $\|R\|=1$ by division on any sequence with an inverse polynomial lower bound for that norm. The complementary case is trivial by Plancherel. Orders always use Fourier $L^2$ norms. Multipliers and gluing cutoffs are smooth on a fixed slow extension, chosen to be one on the support in question. As in \S\ref{sec:powers} use intervals with a little spare room and neglect leakage smaller than every fixed power across a fixed frequency gap.

\subsection{A transform on a band above the drift frequency}

Suppose first $0<\alpha<2$. Write $B_0$ for a positive \emph{frequency scale}, $M=B_0/D\ge\epsilon^{-c_0}$ for a fixed $c_0>0$. We want a local inverse on a fixed relative neighborhood of frequency $B_0$ or its negative. For a scale bounded below one may narrow to any fixed neighborhood. Assume $\lim B_0<3.90$. Choose $\beta=B_0 b$, with $b$ in a bounded open interval with compact closure above $1/4$, taking $\beta<.98$. If $\lim B_0>0$ choose $4\beta$ just above $\lim B_0$, satisfying the exclusions in \S\ref{sec:crossings}. One may impose any fixed positive upper slack on $4\beta-\lim B_0$ here. Keep the launch of \eqref{eq:crossings-2}, with radial frequency zero at $t=u$. The admissible launches cover the original interval and a fixed small extension, containing the support of $Z$ with a margin. Integrate over $u$ there, with smooth cutoff on the slow scale. We can also choose smaller supports in $b$. All observations for these launches are negligible.

In \eqref{eq:rays-3} as in \S\ref{sec:crossings} use the slow plane energy metric and the scalar normalization. Diagonalize the two leading circular polarizations there, or take their symmetric products, denoting the three states by $+,0,-$. For the moment keep only the slow coefficients, including all mean corrections, and consider a wave in the positive oscillatory state. Up to an arbitrarily small power error it can be chosen to give the measured row
\begin{equation}\label{eq:turning-6}
\mathcal T A(u,b)=
       \sqrt{D B_0}\int e^{i\phi(t,u,b)}
            a(t,u,b):A(t)\,dt,\qquad
        \phi(t,u,b)=\int_u^t \Lambda(s,u,b)\,ds .
\end{equation}
The input $A$ will be $Z$ or a frequency portion thereof. The normalization includes division by $B_0^2$ in recovering the velocity square. The signs in the phase may be exchanged by conjugation. At bounded $x=D(t-u)$ the amplitude is the circular dyad of \eqref{eq:waves-6} up to a nonvanishing smooth complex scalar and $o(1)$, evaluated with $\rho=F x$, $\nu=\sqrt{1-\beta^2}$. It includes the conversion to covectors. Here and below row norms have bounded factors independent of $\epsilon$ on compact ages and parameters, with uniformly positive modulus for the indicated leading scalar. One may use complex launch weights by polarization of the absolute observations. The slow diagonalization uses only the zero-harmonic part, with all denominators bounded below in modulus by $c M$ in the $\operatorname{arsinh} x$ equation, as in \S\ref{sec:crossings} before \eqref{eq:crossings-4}. The correcting bases are within $O(M^{-1})$ of identity. Absorb the bounded diagonal terms in the amplitude. On the tails $|a|\lesssim\langle x\rangle^{-1}$ and $b$ derivatives have this bound with logarithmic losses, by the energy, determinant and symbol estimates there. At fixed $u,b$ a $t$ derivative of a slow amplitude costs $C D/\langle x\rangle$ relative to this bound. These follow by \eqref{eq:rays-3} and the estimates on $\dot\psi$ with the normalized factor extracted. Higher fixed derivatives satisfy the product versions. In stating the tail estimate we use $H^{C/M}=O(1)$ and also $\exp(C H/M)=O(1)$.

There is a useful global monotonicity of the phase derivative.
\begin{equation}\label{eq:turning-7}
c B_0/\langle x\rangle\le\partial_b\Lambda
       \le C B_0/\langle x\rangle,\qquad
   |\partial_b^j\Lambda|\lesssim_j B_0/\langle x\rangle .
\end{equation}
Indeed \eqref{eq:crossings-3} and its relative derivative bounds hold also on segments based at fixed launch. The leading normalized derivative has factor $1-\beta F'\,F x^2/(1+F^2x^2)$ and $F-\beta F'=1/\sqrt{1-\beta^2}$. The estimates are unchanged by any smooth order $M^{-1}$ relative corrections to frequency with the same derivative bounds. We keep only the leading frequency in the exponential. For the compact-age amplitudes the bounds in all fixed $b$ derivatives are uniform without logarithms.

For every transform \eqref{eq:turning-6} with these bounds and a smooth $b$ cutoff the norm in $L^2(t)\to L^2(u,b)$ costs at most logarithms. To see this, use the adjoint times the transform and decompose each occurrence into smooth age pieces $\langle x\rangle\asymp R_*$ dyadic. For a single piece the kernel at $t_0,t$ is bounded by
\[
C_N H^C (B_0/R_*)(1+B_0|t-t_0|/R_*)^{-N}.
\]
Indeed the $u$ integration has length $O(R_*/D)$, and the two amplitudes cost $R_*^{-2}$. In the $b$ integration the derivative of the phase difference has modulus comparable to $\int_{t_0}^t B_0/\langle D(s-u)\rangle\,ds$ in absolute value. Higher derivatives have at most the same order and the lower bound gives the claimed estimate by integration by parts. Schur and summation prove the bound. The same estimate holds for an arbitrary endpoint truncation in $t$, even if the endpoint is a function of $u,b$. Indeed on a polynomial interval partition into dyadic time intervals down to length $\epsilon^A$. An interval ending at the selected point is a union of at most two such intervals per level, up to two remainders of length at most $\epsilon^A$. At each level use the sum of squared norms of all the dyadic pieces by disjointness on the input and bound a variable choice by this square function. The small remainders cost arbitrarily little by Cauchy--Schwarz for large $A$. This proves also the maximal truncation estimate. By integration by parts in $t$ it allows a further multiplier of uniformly bounded variation in $t$ at each $(u,b)$, costing its sup plus total variation with \emph{no} derivative in $u,b$.

\subsection{Backprojection}

For our positive row apply the conjugate phase with a smooth amplitude supported at bounded positive $D(t_0-u)$, and the same normalization $\sqrt{D B_0}$. This operator is bounded by the preceding argument. We give the leading convolution explicitly. Write $\tau=B_0(t-t_0)$ and $x_0=D(t_0-u)$ and take a matrix-valued output weight $c(x_0,b)$ (and the chosen slow cutoff). In the composed integral the factors $D B_0$ are canceled by the two Jacobians. At each $t_0$ put
\[
\gamma_b(x_0)=\Lambda(t_0,t_0-x_0/D,b)/B_0 .
\]
The resulting row on $A(t_0+\tau/B_0)$ has, to leading order, kernel
\begin{equation}\label{eq:turning-8}
\int e^{i\tau\gamma_b(x_0)}
                c(x_0,b)\otimes a(t_0,t_0-x_0/D,b)\,dx_0\,db .
\end{equation}
Output weights can depend smoothly on $t_0$ through the indicated slow data. On $|\tau|\le M^{1/8}$ replacement of the phase costs $O(\tau^2/M)$ and the amplitude costs $O(|\tau|/M)$, by the compact-age bounds. The Schur error here is $O(M^{-1/2})$. For larger $\tau$, while the age is bounded use the $b$ derivative in \eqref{eq:turning-7}. For ages beyond any fixed large constant that derivative of the phase difference is bounded below by $c M$. Arbitrarily many integrations give negligible tails even on the polynomial length. This applies to \eqref{eq:turning-8} itself by ordinary Fourier decay. All these errors apply on the output support, with the cutoff equal to one through the time window to be measured.

On the frequency side of \eqref{eq:turning-8} change $b$ to $\gamma_b$ using \eqref{eq:turning-7}. On a smaller open interval of $x_0>0$ the image contains a fixed neighborhood of one. Indeed at the limit it is $4 b/\sqrt{1+F^2x_0^2}$ and for each allowed interior $b$ it crosses one at positive $x_0$. On a level of the limiting function the azimuth varies over an open interval as seen from
\[
\frac{(F x_0,\nu,\beta)}{\sqrt{1+F^2x_0^2}} .
\]
Its vertical coordinate on that level is fixed and the radial coordinate varies strictly. The five traceless components are spanned by the circular dyads as in \eqref{eq:waves-6}, also at $\beta\to0$. This is a complex-linear statement on symmetric tensors. Consequently the inverse on traceless matrices, obtained by integrating the conjugate Gram matrix in $x_0$ against a smooth nonnegative interior weight before inverting, has bounded smooth coefficients. The same holds using the actual amplitudes restricted to the traceless domain by convergence. This chooses $c$ in \eqref{eq:turning-8} to implement any smooth relative band cutoff on that domain, including the factor from the Fourier convention. The missing column is a bounded smooth multiplier acting on the Euclidean trace. Row coefficients and the weight have bounded derivatives in $b,x_0$ and on the simultaneous slow time scale at fixed $x_0$, by the construction. For a fixed lower-bound frequency the same proof gives cutoffs in any sufficiently small fixed neighborhood by a finite cover.

By \eqref{eq:turning-5} on this relative band the norm of the trace costs
\[
o(1)\|A\|_{\rm enlarged}+O(M^{-1})\|A\|_{\rm enlarged}
\]
for $A=Z$, up to negligible errors. A quantitative contraction should \emph{not} use the first, possibly only logarithmically small term on a succession of enlarged bands. Instead use $H_s(t_0):A=0$ as the five-dimensional domain in \eqref{eq:turning-8}, and move this coefficient at $t_0$ to the input at cost $O(\eta/B_0)$ in the norm by the Schwartz majorant from \eqref{eq:turning-8}. Then \eqref{eq:turning-5} costs just $O(M^{-1})$ on a slightly larger band, since all the other coefficients are slow. Backprojection of the pure transform therefore gives the desired portion of $Z$, with an error gaining a power on a slightly larger frequency range. When taking that range bounded above by a fixed positive constant, it is enough to include all lower frequencies. Indeed for frequencies above the peak plus a fixed slack the pure transform has negligible norm by integration by parts in $t$ using \eqref{eq:crossings-3} and the slow derivative bounds, with a smooth receiver cutoff. The same is true of \eqref{eq:turning-8} across a fixed frequency gap. No relative leakage estimate from a dyadic band into all frequencies below it was assumed.

\subsection{What the changing angular metric costs in the oscillatory rows}

The following estimates concern \eqref{eq:turning-6} before backprojection. "Cost $p$" below means a norm bounded by $\epsilon^{p-o(1)}$. Use a small extension for the receiver cutoff. We claim

\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}For $B_0\to0$ the actual observation operator can be chosen to be \eqref{eq:turning-6} plus terms gaining a power on the whole line.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}For $B_0$ bounded below the error gains a power on $|\omega|\ge c$ for every fixed $c>0$, and has at worst cost zero on the rest.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}For any of these bands, on $|\omega|\ge \sup(4\beta)+j-1+c$ the actual operator has cost at least $j$, for fixed integers $j\ge1$ and $c>0$.

First take $B_0\to0$. Use the all-age diagonalization in \S\ref{sec:crossings}, starting in the transformed positive state. In \eqref{eq:rays-3} the nonzero harmonics of the generator in $\operatorname{arsinh}x$ are bounded by $C M\Delta$ with the stated slow estimates. They are removed by denominators comparable to $|j|\langle x\rangle/D$ on nonzero shifts. The basis correction for such a harmonic costs at most $C B_0\Delta$ initially. All additional steps cost a power $M^{-1}$ on bounded remainders. Thus the leading unmodulated amplitude has the same limiting circular form, with scalar propagation as above. A mixed diagonal correction from a harmonic costs $O((M\Delta)B_0\Delta)$, and is harmless in the amplitude also over logarithmic age length. The additional measured amplitudes with nonzero shifts gain a power by the same construction and \eqref{eq:turning-3}, and have the same slow bounds after shift removal. The estimates of \eqref{eq:turning-6} apply after modulation. Arbitrary accuracy here and in \S\ref{sec:crossings} is for every fixed requested power, since $M$ grows by a power.

Otherwise, first apply the slow diagonalization only. Write $\tau=D(t-u)$ with sign. Relative to the three pure phases, the exact state satisfies the diagonal equation plus a matrix of harmonics with entries of size $C\Delta/(D\langle\tau\rangle)$ per unit $\tau$, up to arbitrarily small power remainders. In this description use the exact zero harmonic of the generator as the slow part, and do not differentiate the oscillating metric to diagonalize it. In particular even if the angle mean of the inverse restricted metric differs from the inverse restricted mean, the difference costs $O(\Delta)$ and is included in the slow propagation. Its leading gyro part is still skew in a nearby positive metric and traceless. We may alternatively absorb its mean difference by using the block matrix from \eqref{eq:turning-3} plus the average of the correction to the plane generator. The skew normalization uses the inverse of that averaged positive matrix. The closeness and the derivative assertions in \eqref{eq:crossings-3} persist.

In the $\tau$ equation use one additional change of basis $I+C$ with $C$ a sum of harmonics. For each entry divide the numerator (in ordinary angle time) by $i(j+(m'-m)\Lambda)$ with the sign for cancellation, except in windows of size $\sqrt D$ in $\tau$ at each simple zero, inserting a smooth cutoff zero within that distance and one beyond twice it. This convention agrees with \eqref{eq:crossings-4} up to the choice of time sign. The unmodulated coefficients of $C$ have sup and total variation in $\tau$ bounded by $C_1\Delta/\sqrt D$. Indeed away from the finitely many windows on bounded ages differentiate the reciprocal of the distance to a simple zero. On large ages every shifted denominator used in this step is uniformly separated, and the numerator and its derivative are bounded by $C\Delta/\langle\tau\rangle$ and $C\Delta/\langle\tau\rangle^2$. The new error has integral of the norm at most $C H\Delta/\sqrt D$. For the unremoved terms this follows by the width of each window. For the commutator calculation the slow derivative of $C$ uses its total variation, and the products with the bounded diagonal slow generators and the original harmonic remainder use $\Delta/D=O(1)$ and $\int d\tau/\langle\tau\rangle=O(H)$. The inverse basis is uniformly bounded. Use the exact pure diagonal propagations to pass into interaction variables. Both these propagations and inverses in normalized coordinates are uniformly bounded. Real logarithmic growth was removed in \eqref{eq:rays-3}. Thus one may choose the initial state so the positive component in interaction variables differs from one, and the other two from zero, by functions with sup and variation $O(H\Delta/\sqrt D)$, by Gronwall. All these assertions allow the two halves of the age interval simultaneously by prescribing the data at zero.

Returning to the measured tensor gives terms with one of the three unshifted phases (positive, negative and constant), times harmonics and bounded-variation multipliers in time after removing those phases and shifts. Infinite products can be truncated at arbitrarily high accuracy by $\Delta/\sqrt D\le\epsilon^{1/2-o(1)}$. The two oscillating components differ from the leading positive row by terms of cost at least $1/2$ in operator norm, by maximal truncation for \eqref{eq:turning-6}. For an entry with the constant phase the crude Schur bound on the transform with slow coefficient $\langle\tau\rangle^{-1}$ is $C H/\sqrt D$, including the normalization. Thus the cost of the errors from this entry on general inputs is at worst zero, by $\Delta/D=O(1)$. On $|\omega|\ge c$ examine instead the \emph{untransformed} constant-phase component in the slow basis. Its scalar coefficient relative to its pure propagation is $O(H\Delta/\sqrt D)$ in sup norm. Its ordinary time derivative is bounded by $C\Delta/\langle\tau\rangle$ by the original equation after the slow diagonalization, since diagonal propagation is factored out. Angular perturbations of the measurement matrices themselves have an extra factor $O(\Delta)$ and can already use the crude norm. For the remaining unmodulated measurement write the input as the derivative of a function of norm at most $c^{-1}$ times its norm and integrate by parts once. The derivative of the slow amplitude or cutoff costs at most $O(D)$ and that of the scalar coefficient has just been estimated. This gains a power even with the crude Schur loss. These arguments prove the first two claims. They apply as well with any smooth slow receiver coefficients satisfying the same derivative estimates inserted in the rows, by the same proofs. In particular all three components launched in the \emph{positive} state as just prescribed define transforms of cost zero with such coefficients. No assertion of that norm for launching in the zero state is intended.

Here is a frequency argument for the third claim that avoids any loss of half a power at a shifted resonance. In a slow basis use the actual normalized state $X(t)$ with the prescribed launch, before the cutoff transformation at resonances. It satisfies in ordinary time
\[
X'=i\,\mathrm{diag}(m\Lambda)X+C_0 X+
                  \sum_{k\ne0} e^{ik t} C_k X
\]
where $C_0$ is $O(D)$ after retaining the leading frequency in $\Lambda$, and $C_k$ costs $|k|$ with arbitrary slow symbol derivatives, in the sense of \eqref{eq:turning-3}. The slow basis can be the one before higher-order diagonalization. The observation has row coefficients that are slow times $e^{ik t}$ with the same costs and bound $O(\langle\tau\rangle^{-1})$ after normalization. The norm-zero estimate in the preceding paragraph holds also for a general slow row on $X$ with that decay, including derivatives, by the near-identity slow changes of basis. This is true for small $B_0$ as well by the all-age diagonalization.

Represent the input by its Fourier integral in $t$, with exponent $i\omega t$. For a term of accumulated harmonic $k$ and accumulated cost less than $j$ the denominator $\omega+k+m\Lambda$ is bounded below in modulus by $c'(1+|\omega|)$. Use integration by parts dividing by its imaginary multiple, differentiating the slow coefficient including that denominator and using the displayed equation on the remaining factor. Each iteration either costs $D$ or adds a harmonic and costs its absolute shift power. The denominator and all its differentiated slow coefficients satisfy the slow symbol bounds, with the inverse-frequency factor retained, by \eqref{eq:crossings-3}. Stop each branch as soon as the sum of absolute shifts has reached $j$, or the total power including the $D$ factors has reached $j$. There is a finite uniform depth since $\alpha>0$. The negligibly small Taylor truncations can be made first at a sufficiently high power, using the polynomial time support and an extra integration by parts for large frequency, or estimating their input norms directly. For a terminal term with no frequency-dependent coefficient apply the norm-zero estimate after shifting the input by $k$. In all other terms one has at least one factor of inverse-frequency decay and uniform smooth bounds in $\omega$. To justify the same estimate use a smooth cutoff to the stated region with half the gap. Expand the coefficient on dyadic $\omega$ intervals in a Fourier series in the normalized interval variable. Two derivatives there give summable series with a further dyadic factor $O(1/|\omega|)$ at infinity. The exponentials act isometrically on the Fourier data and the coefficients have the required slow bounds including the decay in $\tau$, by the same integrations for their derivatives. Apply the norm-zero estimate and sum. Cutoffs in receiver time have been included in the slow rows for these steps. This proves the third claim. In particular a shift of two angular units cannot be charged as merely one small off-diagonal scattering error.

\subsection{The low and intermediate rows}

Define $b(R_*)$ to be the infimum over fixed $0<c<R_*$ of the lower orders of $Z$ on $|\omega|\le c$. It is nonincreasing and nonnegative. To avoid endpoint conventions all orders below are on a selected sequence with the indicated logarithmic scale limits, and claims for open intervals are tested strictly inside those intervals. We give the following low-frequency rule for any sufficiently small fixed $c_1>0$. If the portion of $Z$ on the whole line has order at least zero and observations vanish, then for each $0<c<c_1$ its norm on $|\omega|\le c$ has lower order at least
\begin{equation}\label{eq:turning-9}
\min_{j\ge1}\{j+b(c_1+j)\}.
\end{equation}
Here $c_1$ may be arbitrarily small and one can, for example, take $c_1<1/10$. It suffices to use finitely many $j$ through the desired finite order. We give details because treating all perturbations in \eqref{eq:powers-9} as just one power, without retaining their harmonic shifts, would lose \eqref{eq:turning-2}.

For \eqref{eq:turning-1} use $x=Dt$ and the first scale of \S\ref{sec:powers}, with $L=D/\eta$. Keep $G_s$ for the low-argument model and take the actual factors of $R$ and $Z$ in the angular clock, that is, no additional $1/W$ on $Z$. For $\lambda=|\omega|/D\le\epsilon^\kappa$ use \eqref{eq:powers-6}--\eqref{eq:powers-12}, with $T=\epsilon^{-\kappa}$, and the two local radial rows of that section, adjoining \eqref{eq:turning-5}. On $T$-slow tests the derivative in this row gains $T^{-1}$ and the leading radial shear component has size bounded below after division by $D$. Hence this row gives just the missing radial linear combination, as the zero-pairing mixed row measures the component perpendicular to the shear. More precisely, if $p$ is the lower order on these slow tests, $a$ on all the bounded raw bands under consideration, and all fixed spatial parameters are as in \eqref{eq:turning-1}, the leading errors without coefficient perturbations gain $\kappa\lambda_{\min}>0$ over $p$ by \eqref{eq:powers-10} and the local estimates. In \eqref{eq:powers-9} the unshifted perturbations have at least one power, and every nonzero shift $j$ has at least $|j|$ powers before charging $L^{\lambda_{\max}}$. This follows by expanding the Duhamel insertions there with \eqref{eq:turning-3}, adding absolute harmonic costs. In the first regime of \eqref{eq:powers-5} all the small-inclination inputs have $\lambda_0=O(1)$ also after dividing by $D$, so no factor $1/D$ is paid for a metric perturbation. Thus, for any $\varepsilon_0>0$, take $2\lambda_{\max}<\varepsilon_0$ and then $\kappa$ sufficiently small. The order $p$ improves to at least the minimum of
\[
p+\kappa\lambda_{\min},\qquad a+1-\varepsilon_0,\qquad
                 |j|+b(c_1+|j|)-\varepsilon_0\quad(j\ne0).
\]
Here $a$ can be the order for a small fixed raw neighborhood of zero, since all the unshifted errors are slow there. The slow parameter derivatives needed for \eqref{eq:powers-9} are uniform by \eqref{eq:coefficients-1} with $D/\eta$ large and the transported small inclination. At fixed elapsed angle the metric amplitudes alone are differentiated. The observation at a zero pairing uses the polynomial approximation and polarization in \S\ref{sec:launch}. These applications use compactly extended weights and do not divide by $D$ after unitary conversion of the norms.

For $\epsilon^\kappa\lesssim\lambda\lesssim\epsilon^{-\kappa}$ with $\alpha>0$ the finite-window synthesis in \S\ref{sec:powers} applies in the $x$ coordinate, now with the additional row \eqref{eq:turning-5}. To spell out uniformity, normalize this row in frequency by $\langle\lambda\rangle^{-1}$. The quantities $h/D$ have bounded slow derivatives. For bounded $b$ in \eqref{eq:waves-2} the small physical inclination is $O(D)$ and the scaled age bounds of \eqref{eq:powers-13} have fixed polynomial growth. At $\lambda\downarrow0$ the frozen determinant can be obtained from the tangent incoming rows and the local rows as in \eqref{eq:powers-8}--\eqref{eq:powers-12} for the frozen transforms, or directly from \eqref{eq:waves-4} with polynomial costs in $1/\lambda$ since $D$ is a fixed power and $\kappa$ can be taken sufficiently small. For the latter argument $k$ varies in a compact neighborhood of 6, and $\Omega,\ell$ and the metric transformation may be retained exactly when normalizing the frozen column. Then only the small normalized shear $O(D)$ perturbs \eqref{eq:waves-4} at that same normalized $\lambda$. The constant rotation used to align the physical axis in the frozen problem has axial tilt $O(D)$. Equation \eqref{eq:turning-5} is uniformly transverse to the gauge line, after normalization, so the additional cost in passing from a traceless test to a general tensor is at most polynomial in $1/\lambda$. At $\lambda$ large in this range use \eqref{eq:waves-5}--\eqref{eq:waves-6} with inclination of order $D\lambda$ and drift comparable to $D$, in the exact frozen metric. To ensure availability of those observations when $\lambda$ grows, note that sequences with $\lambda$ subpower use \S\ref{sec:launch}, and sequences with $\lambda$ growing by a power use \S\ref{sec:crossings} with $\beta\to0$. The same holds for intermediate sequences by subsequence selection, proving uniform availability. One can choose the large-$\lambda$ inclinations positive as in \S\ref{sec:crossings}. The small tilt and metric rescalings preserve positivity, and the field of launch data can be chosen in the actual chart at each launch. The aperture is open and can be slightly narrowed in \eqref{eq:waves-6}.

For the scaled symbol bounds in this last range the age equation on $\operatorname{arsinh}(x-u)$ has a skew leading part of order $\lambda$ in the slow energy metric. The real remainder costs a fixed constant per unit logarithmic age, by \eqref{eq:rays-3} with $B_0/D=O(\lambda)$ and $\lambda\Delta=o(1)$. For the frozen transform use the zero harmonic only. For the actual kernel at fixed elapsed angle the Duhamel argument of \eqref{eq:powers-13} permits a polynomial in $\lambda$ per simultaneous derivative as the skew generator is differentiated, and a fixed polynomial in age \emph{independent of derivative count} by splitting propagation into disjoint segments. The first estimate here uses $\int \eta\,dt=O(1)$ and $d_*/D=1$. Insertions of angular shift $j$ cost $\epsilon^{|j|-o(1)}$ times fixed powers of $\lambda$ per insertion, by \eqref{eq:turning-3} and \eqref{eq:rays-3}. Age derivatives of the unperturbed smooth kernels have symbol bounds with a power of $\lambda$ per derivative. For the tails in the synthesis of \S\ref{sec:powers} one must remove the fast shifts \emph{in both variables}. At fixed reception, write all phases as receiver angle plus insertion ages relative to reception. Differentiating the integrals with respect to the launch age at fixed reception introduces endpoint terms with the angle at launch. More explicitly, for a finite Duhamel term use the age derivative identity at fixed launch position in the slow argument. Varying the terminal age in a generator integral with phase based at launch produces a harmonic at that terminal point and one generator factor there of size $O((1+\lambda)/\langle x-u\rangle)$. Simultaneous slow derivatives at fixed angles have no such phase. By iterating this identity the derivatives fall either on a smooth amplitude with one inverse age gain (or $L^{-1}$), on the end of an integral with that gain, or on an explicit terminal harmonic. Move the latter into the phase before integrating by parts. The resulting divisors in the launch age are $\pm\lambda+j/D$ on the near-zero raw band, so the smallest is at least a constant times $\epsilon^\kappa$. The same reasoning applies to derivatives in the launch endpoint rather than the terminal endpoint, by writing $K(t,u)$ in age and simultaneous slow position and applying the chain rule with the two endpoint harmonics. This is \eqref{eq:powers-13} with polynomial powers of $\epsilon^{-\kappa}$ per derivative. Truncation errors use as many angular insertions as required for a fixed final accuracy by $\Delta\lambda=o(1)$ with a power. The same estimates on compact ages follow directly from the scaled equation.

Consequently the window $|x-u|\le\epsilon^{-A\kappa}$ in the synthesis can be taken with $A$ a sufficiently large fixed constant, then $\kappa$ sufficiently small relative to $2-\alpha$ and the desired losses. The finite-window replacement by the slow frozen matrix costs a positive power relative to the band enlarged by a fixed slack. For \eqref{eq:turning-5} the adjoint row on a synthesized weight differentiates the weight in $x$ and multiplies by the two matrices. Freezing across the window or using the slow dependence of the weight costs $L^{-1}$ times at most powers of $\epsilon^{-\kappa}$, by the same symbol bounds. Smooth bounded inverse weights use the enlarged matrix. The terms with nonzero net harmonic $j$ in this testing cost $|j|-\varepsilon_0$ in order relative to the enlarged band shifted by $j$, taking $\kappa$ small enough. Terms with zero net shift from metric corrections cost at least $1-\varepsilon_0$. Their localization follows by simultaneous differentiation at fixed age, after removing harmonics. Here the truncation order can first be fixed sufficiently large using $\kappa$ small so each harmonic insertion gains at least half a power, and then $\kappa$ decreased for the required final finite number of bounds. These estimates allow the small raw bandwidth below $D\epsilon^{-\kappa}$ regardless of the change of the section radius with time.

Above $D\epsilon^{-\kappa}$ up to $c_1$ take the oscillating transform. For a positive fixed limiting $B_0<c_1$ choose the peak just above it but below $1/2$. All nonzero harmonics are then separated even from twice the maximum covariance frequency. There is no resonance and the small-$B_0$ diagonalization and norm estimates apply without change, since the zero-shift denominators still have size at least $c M$. For a selected sequence of windows the error gains a positive power on the enlarged centered input, and on each exterior band the third cost estimate after \eqref{eq:turning-8} holds. This suffices on all these frequencies. Choose a dyadic interval retaining the lower order at issue (only logarithmically many), and take subsequences for its scale divided by its dyadic center, using a fixed finite relative cover of that interval if the center tends to zero. At a positive limiting frequency a fixed finite cover of each compact interval with fixed peak slack suffices. The same procedure applies to an assertion about all fixed raw frequencies up to $c_1$ by testing on compact subintervals below $c_1$.

For clarity in taking infima, the positive gain in this reasoning is independent of the chosen fixed slacks inside $(0,c_1)$. Only constants may depend on them. One may argue by contradiction on a subsequence retaining the lower order defining $b(c_1)$ to within less than this gain. The three parts just proved then imply
\[
b(c_1)\ge\min_{j\ge1}\{j+b(c_1+j)\}-\varepsilon_0 .
\]
For the first part use $p\ge b(c_1)$ and the order on $T$-slow tests also controls the Fourier projection below $1/T$ as in \S\ref{sec:powers}. For the other parts all same-band errors improve over $b(c_1)$ by a fixed positive amount. Since $\varepsilon_0$ may be taken arbitrarily small, this proves \eqref{eq:turning-9} for positive $\alpha$.

\subsection{Descending through the harmonics}

For $c_1<R_*<3.90$ the positive-frequency argument \eqref{eq:turning-6}--\eqref{eq:turning-8} applies on $[c_1/2,c]$, $c<R_*$, taking all peaks strictly below $R_*$ with fixed slack. Errors on the enlarged central band with $|\omega|\ge c_1/3$ improve over $b(R_*)$ by a fixed power (choose the fixed power in the compact-age estimate using $\alpha>0$). On the lower band they have cost zero before use of \eqref{eq:turning-9}. On the bands reaching from $R_*+j-1$ to $R_*+j$ they cost $j$. When applying the infimum definition take the two endpoints down by one common sufficiently small fixed slack, chosen smaller than the slack on the peak, so that the inputs use $b(R_*+j)$ without a convention at the right endpoint. Frequencies above the last such interval can use the whole norm. It follows by the same infimum argument, and $b(c_1+j)\ge b(R_*+j)$, that
\begin{equation}\label{eq:turning-10}
b(R_*)\ge\min_{j\ge1}(j+b(R_*+j))
                  \qquad(0<R_*<3.90).
\end{equation}
For $R_*\le c_1$ use \eqref{eq:turning-9} with the small cutoff chosen to be $R_*$ itself. Only an arbitrarily small \emph{fixed} lower bound was needed in the high-frequency estimates. Induction from order zero gives order $n$ on every interval $b+n-1<3.90$, using slightly larger $R_*$ if necessary.

When $\alpha=0$ and $D\to0$, use the proof in \S\ref{sec:powers} with three changes. First use \eqref{eq:turning-5} instead of suppressing $Z_{r\theta}$. The low-argument rows and the frequency synthesis use this constraint exactly as above. Second, only use compact positive frequencies strictly below $3.90$. Thus \eqref{eq:waves-4},\eqref{eq:waves-6} and \eqref{eq:powers-8} suffice, with subpower inverse losses away from zero and powers of the small cutoff allowed at zero. In particular in this case the aperture for \eqref{eq:waves-6} near 3.90 can be kept below $\beta=.98$ by taking a shorter interval just above the onset $4\beta=\omega$, still with the azimuth open and the two stationary points separated. This adjustment is only invoked with frequencies in compact sets below the strict upper bound. Third keep the count $|j|$ from \eqref{eq:turning-3} for each nonzero \emph{net shift} in \eqref{eq:powers-9},\eqref{eq:powers-13}. In the stable families the error on the whole interval before pairing has norm bounded by the cost of that shift up to subpowers, since an order $-1$ kernel has only logarithmic integral. It takes an input test supported in a band to a test supported within any fixed enlargement of its shift by $j$, up to negligible terms, by simultaneous differentiation at fixed age. For near-zero frequencies use the same cutoff $\epsilon^\kappa$ in scaled units as above and \eqref{eq:powers-13}, now with only subpower costs from $D^{-1}$. In this part $\lambda$ may grow up to $c_1/D$ with subpower loss. The proof of \eqref{eq:turning-9} by finite windows for the small frequencies is unchanged, since there is no stationary tail at any launch harmonic on this raw band, except for the slow zero-shift frequency already bounded below by $D\epsilon^\kappa$. As in \S\ref{sec:powers} use the incoming rows for $\lambda\to0$, \eqref{eq:waves-4} on compact intervals and the stable rows \eqref{eq:waves-6} above them. Thus \eqref{eq:turning-10} applies unchanged, with no need for continuation to frequencies above 4.

\subsection{Recovering the measured strain}

By the trace identity $3 f'=\mathrm{tr}(G Z)$, so \eqref{eq:turning-10} and the shift count give order $n$ for $f'$ under the same conditions $b+n-1<3.90$. To estimate $f$ split at a small fixed neighborhood of zero. For the low-frequency part with cutoff supported in $|\omega|<.8$ the derivative has order four. The function has order at least two there. Convolve the compact $f$ with the Schwartz kernel, discard the negligible tails past another slow extension using the polynomial norm, and integrate the derivative on that interval of length $O(1/\eta)$. Off zero use division by frequency. In $K f$, $H f'$ and the part of $E f$ away from low input therefore satisfy the same orders $n$. The remaining low input to $E f$ has order two and is multiplied by $O(D)$ by \eqref{eq:turning-3}, giving $2+\alpha$. This proves \eqref{eq:turning-2}. For the original $q$ variable one can keep $b$ strictly inside the allowed band and use the same nonstationary enlargement as in \S\ref{sec:powers}.

One can also multiply the tensor by slow bounded axisymmetric matrices and by matrices with the harmonic count in \eqref{eq:turning-3}, transferring \eqref{eq:turning-2} by the same strict band inclusions. In particular it applies to the adjusted tensor \eqref{eq:coefficients-5}. The argument does not use axial Fourier isolation, a frozen length, a special shear direction at every radius, or a zero first harmonic of the metric. It still needs a way to use the unfiltered norm on the right of \eqref{eq:turning-2}, and does not cover all sequences from the axis.

\subsection{Approaching the inner disk}

There is a variant in the part of the interior where
\begin{equation}\label{eq:turning-11}
L=D/\eta\longrightarrow\infty,\qquad
                             L=\epsilon^{-o(1)} .
\end{equation}
We claim that on each fixed band strictly below 3.90 the gain in \eqref{eq:turning-2} can be replaced by $L^{-N}$ for \emph{every fixed} $N$. This claim does not cover bounded $L$. We detail the changes because the two small parameters cannot be interchanged without controlling the number of scales.

The gauge construction and \eqref{eq:turning-5} still work, with cutoff error $O(\exp(-cL))$ in dual norm, because $\Delta/D=o(1)$ by the choice $K_*\to\infty$ and \eqref{eq:turning-11}. The observation itself has no cutoff error since the compact $f$ is used in $Kf$. The shear estimates \eqref{eq:crossings-2} still hold with derivatives, now on the scale $L$ in $x$. For inclinations with $\beta/D=\epsilon^{-o(1)}$ the absolute observations are available by the second regime of \S\ref{sec:launch} also for this $L$. Indeed in its proof the positive-drift integral is $O(\log(2+L))$, and for a zero of $p$ outside the extension the lower bound by a constant times $L$ suffices for all the parameter derivative estimates. For $\beta/D$ growing by a power and $\beta\to0$ use the same diagonalization as in \S\ref{sec:crossings}, with errors to every prescribed power of $\epsilon$. For a positive limiting inclination use \eqref{eq:crossings-4}. The derivative bounds on the compact age segment, the simple crossings and the stationary test there require only convergence as $L\to\infty$. Integration away from stationary points gains $D$ per step, and the transition expansion gains $\sqrt D$ per two integrations. On large ages the phase derivative estimates still hold by uniform convergence with the stated relative derivatives and the $O(1/L)$ dependence of the start. Thus absolute negligibility on the original $\epsilon$ scale persists. One can choose radial neighborhoods of inverse polynomial size using the original polynomial bounds, with all these limits. In an argument by subsequences these cases exhaust all required inclinations including the large scaled frequencies tending slowly to infinity.

Use the small parameter $1/L$ for the order argument \emph{in the scaled variable} $x$. For $|\omega|/D\le L^{-\kappa}$ take $T=L^\kappa$ in \eqref{eq:powers-10}. Unperturbed slow kernels and their derivatives have the bounds in \eqref{eq:powers-7}--\eqref{eq:powers-8} without any powers of $H$ since every logarithmic estimate there uses only the scaled interval length. Omit angular perturbations in this part entirely, at costs $O(\Delta L^C)$ in norm by \eqref{eq:powers-5} and the bounded-age equation at inclination $O(D)$, using absolute integral bounds. Large powers in the original polynomial bounds do not occur on the error side after normalization of $R$. The negligible absolute observations can afford the original polynomial scaling when passed into any of these test calculations. The low row improvement now gains a power of $1/L$ over the input order. On $L^{-\kappa}\lesssim|\omega|/D\lesssim L^\kappa$ use the same window in scaled age with $L$ in place of $\epsilon^{-1}$. All constants in the slow kernel proof are bounded by powers of the scaled frequency and interval, independently of negative powers of $D$. The metric perturbations cost $O(\Delta L^C)$ on the whole interval also here. In particular the $m=0$ estimate in \eqref{eq:powers-13} is not needed. Fixed polynomial growth for the low columns suffices. The spectral tail estimates on this part are to any power of $1/L$ by integrations in scaled time. Orders on tests are here taken relative to $L$ as well, with the dual error of \eqref{eq:turning-5} negligible.

For $M=B_0/D\ge L^\kappa$ and $B_0$ small, the estimates in \eqref{eq:turning-6}--\eqref{eq:turning-8} now use at most powers of $1+\log L$ over all \emph{age} scales. The oscillatory tails beyond compact age at cost $M^{-N'}$ may carry a fixed power of $L$ in Schur bounds since one works with measure $dx$ and normalization $\sqrt M$ there. Take $N'$ sufficiently large. In the nonresonant case with $4\beta$ below a fixed constant less than $1/2$ one may omit the metric harmonics by direct variation at cost $C M\Delta(1+\log L)$ before the transform, whenever $M\le\epsilon^{-1/4}$. The crude norm for the transform in scaled variables costs at most $C\sqrt M(1+\log L)$, so the resulting errors still gain a fixed power of $\epsilon$ there. For larger $M$ use the all-age diagonalization and the original estimates, with power errors in $\epsilon$. Sum the errors in the small-$M$ part using $\sum_{M\ge L^\kappa}M^{-c}\lesssim L^{-c\kappa}$ for dyadic scales and fixed $c>0$, \emph{not} a logarithm of the original fast-time length. The same applies to the row \eqref{eq:turning-5}, with its cutoff dual error used after division by the frequency on each band, summed in squares by Plancherel. For the moving-amplitude error costs uniformity of derivatives here uses the integrated norm of the normalized skew-free remainder $O(1+\log L)$ with the real trace as in \S\ref{sec:crossings}. The angular terms omitted at small $M$ do not require any large time derivatives in $x$.

In this part all pure backprojections can be tested using the input on a slightly larger \emph{fixed} raw band. One way to verify this with a very small $D$ is to cut the slow row off smoothly on the extension and integrate in ordinary time above its maximum frequency plus fixed slack. Each derivative on the slow amplitudes costs $D$ times logarithms, giving arbitrary powers of $\epsilon$. For the small band centered at zero these arguments prove any power of $1/L$ by the same improvement of the infimum over its open subbands, since all actual shifts have been charged to errors negligible on that scale. At positive limiting frequency away from the nonresonant part use \eqref{eq:turning-6}--\eqref{eq:turning-8} and the estimates on the three states. The error on the unshifted zero-state input on a small fixed band is at worst
\[
C(1+\log L)^C\Delta/D
\]
in norm. Use the pure sup estimate on this state followed by the absolute integral of $\langle\tau\rangle^{-1}$ on an age interval of length $O(L)$. The other errors gain powers of $\epsilon$, including any maximal-truncation logarithms. Thus this input is negligible on the $L$ scale by the already proved small-band bound. This proves the claimed orders on $Z$. In the last trace calculation the loss for $D f$ is at most $C L$ on the low input, using the compact support and integrating the derivative. This proves the claim for $R$. If the family has only polynomial $\epsilon$ bounds, apply the normalized argument along a subsequence with norm bounded below by a fixed power of $\epsilon$ whenever discarding an additive negligible error would be an issue. Equivalently the assertion for any $N,A$ is a bound $C_{N,A}L^{-N}\|R\|+O(\epsilon^A)$.

The bounds just obtained include the subpower case. In the following transfer $f=O^t V(X)$ is the displacement in physical rotating components. The choice of strain rows in \eqref{eq:coefficients-5} avoids a second radial derivative of the metric on the strip.

\section{Strain estimates in the moving tube}\label{sec:physical}

We pass from the frequency calculations on a single trajectory to the tangential derivatives of the displacement. The choice of the components to be measured matters at the narrow transition to vacuum.

\subsection{Tangential duality and the radial equation}\label{sec:transfer}

We work with \eqref{eq:observation-2} and failure of \eqref{eq:observation-3} as in \S\ref{sec:turning}. Normalize by
\[
\|u\|_{L^2(I\times\mathcal D_*)}=1
\]
on the region of \S\ref{sec:primitive}. This costs at most a polynomial by the nonzero test before \eqref{eq:primitive-3}. The polynomial exponent is independent of the cutoff exponent $D_0$ once this is large enough. Increase it to make terms from outside $\mathcal D_*$ on the right side of \eqref{eq:primitive-1} as small as required at any fixed accuracy below. In particular $\|y\|+\|D_q u\|\le C$ with $y$ from \eqref{eq:laboratory-1}, on this entire region. All norm bounds on the pressure gradient follow by the same projection, using only the $L^2$ bound on the source. We address high derivatives on interior radii $r<1-\rho$. In the outer strip \S\ref{sec:powers} gives absolute negligible estimates on every fixed band for the strain, regardless of derivative size.

\subsubsection{Spatial norm}

Use material angle time $t=\int W\,dq$ based at zero, material reference position $(\theta_0,z_0)$ and the original $r$. At each $r$ let $\mathfrak n_r$ be the $L^2$ time norm on fields with values in the dual of the tangent space of tests of norm
\[
\left(\|g\|^2+\|\partial_{\theta_0}g\|^2+
                                     \|r\partial_{z_0}g\|^2\right)^{1/2}.
\]
Use the prescribed twist in the two coordinates. For a physical chart field in polar components write the same symbol for the norm after composition, with no Jacobian in the input. The material and instantaneous $L^2$ norms are uniformly equivalent also after this time change. We claim that \eqref{eq:turning-2} and its variant for \eqref{eq:turning-11} continue to hold with this norm, at each radius, retaining negligible \emph{additive} errors at any fixed powers. The frequency projections in this assertion are in $t$. A change back to $q$ for filtered fields is discussed below.

Here are details of this lifting of a fiberwise estimate. The proofs use operator identities on all the observations, rather than selecting an extremizing frequency at a parameter-dependent point. Use ordinary $L^2$ in the auxiliary time and launch variables and consider all operators between these spaces acting pointwise at material labels. A family with uniform operator bound through one derivative in $\partial_{\theta_0},r\partial_{z_0}$ maps the corresponding negative norms with the same bound up to constants, by the product rule on dual tests. This applies also to a negligible operator error (choose the order before taking the one derivative). Additive negligible observations themselves need no derivatives since one can bound them directly in $L^2$ at polynomial volume cost. Frequency selections, scale cutoffs, test weights in \eqref{eq:powers-10}, and inverse matrices are the ones in the proof for each fiber, varying smoothly in the two label coordinates. We specify why the bounds hold uniformly here.

\par\noindent\textit{1.}\enspace The material position at fixed $t$ has angle $\theta_0+t$. The slow variables solve $d(\sigma,s)/dt=\eta(1,d)/W$ with $d=S/\delta$ as in \eqref{eq:means-2}, so $r\partial_{z_0}$ of any smooth slow argument costs $C\epsilon r$. This statement applies at fixed launch time in angle as well. The inverse clock has $|\partial_{z_0} q(t)|\lesssim1$. Indeed, $W_s=O(\delta)$ and $\epsilon\delta/\eta=1$, and the same estimates for the coupled slow evolution follow by Gronwall (in slow time the derivative of $\sigma$ in the initial $s$ variable is $O(\delta)$). Thus one may take a common slow extension of all the moving time intervals, since $\sup|W-1|=o(1)$, using the cutoff in \eqref{eq:turning-4} a fixed slow distance from their union. All other launch cutoffs can be taken in the same way. The slow matrices and their derivatives in \eqref{eq:turning-3} have the stated estimates also in the two generators on labels. Hence the coercive equation \eqref{eq:turning-4}, differentiated in one label parameter using its bounded inverse, has the same estimates including the negligible weighted cutoff error. For this last claim choose a common weight based on an interval containing all the time supports with a margin to the cutoff. These arguments do not differentiate the time endpoint in the unknown $R$.
\par\noindent\textit{2.}\enspace The low rows of \eqref{eq:powers-8} and \eqref{eq:powers-13} have the same bounds on differentiation in a label parameter. Use smooth choices of eigenvectors in the limiting model (here the shear ratio tends to 6), the same fixed $\gamma_i$, and the fixed intervals for the transform. Where the frequency matrices use directions varying with the frozen parameters, prescribe these separately at every launch, with smooth weights. In the finite-window synthesis it is convenient instead to take a finite grid of inclinations in the chart, together with a basis of the two launch polarizations and all products. The frozen estimates give a bound at one of the grid points with the inverse powers stated there by continuity with polynomial derivative bounds. Grid changes with frequency can be avoided by taking the union of the grids. For the low bounded-argument part use $k/D$ for the launch axial entry relative to its scale, varying on at most a polynomial interval in the \emph{scaled} upper frequency. For the high-argument rows keep an open relative range with positive drift. The grid sizes and spacing then cost only the powers already allowed in the window argument by decreasing $\kappa$. A direction at zero pairing may be perturbed smoothly by the transported pairing, using the velocity extension of \S\ref{sec:launch}. Equivalently one can cover by a polynomial number (in scaled frequency parameters) of smaller frequency windows with fixed launch choices adapted at the central frequencies. Smooth Gram inversion and the integral equations \eqref{eq:powers-7},\eqref{eq:powers-10} commute with the required differentiability in label. In the latter two equations this follows by differentiating the bounded Volterra inverses. Subpower factors in \eqref{eq:turning-11} on the low rows refer only to $L$, since the slow metric argument there omits the exponentially smaller angular terms altogether.
\par\noindent\textit{3.}\enspace The important high-phase estimate following \eqref{eq:turning-7} is
\begin{equation}\label{eq:transfer-1}
|r\partial_{z_0}\partial_b^j\phi|
          \le C_j\epsilon r\,M\big(1+\log(2+|D(t-u)|)\big)
          \lesssim_j 1+\log(2+L).
\end{equation}
Indeed \eqref{eq:crossings-2}--\eqref{eq:crossings-3} have relative bounds through the required slow derivatives. $M=B_0/D$ and $\epsilon r\lesssim D$. The phase is independent of $\theta_0$. Differentiated phase factors therefore obey the bounds used in the $b$ integrations up to logarithms. The compact-age linearization error satisfies the same estimates since differentiation of the residual uses exactly the same slow derivatives there. For a difference of phases its derivative can also be bounded by $C\epsilon r B_0|t-t_0|$ directly. On the resonant windows differentiating a zero location costs at most $C\epsilon r\lesssim D$, harmless after division by $\sqrt D$. This preserves both the sup and variation estimates for the unmodulated coefficients of the one-step basis. The interaction propagation there differentiates at cost at most logarithms, by \eqref{eq:transfer-1} and the same integral remainder bound. Derivatives of harmonic phases in the angle parameter just cost their shifts. For the untransformed constant-state estimate after \eqref{eq:turning-8}, differentiation of its equation in a label parameter still gives the bound for its time derivative with the same logarithmic losses, by \eqref{eq:transfer-1}. In the off-band argument the slow-symbol estimates hold also for the differentiated coefficients and for the Fourier series in the ordinary frequency parameter. Thus all operator estimates there persist with this one derivative. For \eqref{eq:turning-11} the absolute bound on the constant-state term uses no maximal truncation, and the logs in \eqref{eq:transfer-1} are only logarithms of $L$. In the part with small $\beta$ where harmonics are dropped and $M\le\epsilon^{-1/4}$, differentiated slow evolution has the same bounds, by \eqref{eq:transfer-1} or directly by the variational equation. Thus no extra $\log(1/\epsilon)$ is required on the errors measured only by powers of $L^{-1}$.
\par\noindent\textit{4.}\enspace In \eqref{eq:powers-10} and the use of slow errors one can either use this operator argument or take slow tests valued in the tangent test space. The bounds hold by the same product rule on those tests. A time derivative commutes with the label derivatives. The normalized input norm is now $\mathfrak n_r(R)$, dividing only at a \emph{single radius}, not at individual angles or axial positions. All negligible errors used in the observation arguments remain negligible under this normalization on any sequence with an inverse polynomial lower bound. The pointwise upper norms still cost at most a polynomial, as required in discarding tails. This proves the asserted version. The subpower and polynomial scale bounds are uniform along all sequences of the specified kinds by extracting the limiting logarithmic parameters. No spatial derivative in $r$ of the frequency inverse is involved.

For use at a fixed angle-independent $q$, denote by $\mathfrak m_r$ the analogous dual norm with material labels and ordinary time $q$. For any fixed $C^\infty$ compact frequency cutoff in $q$, the filtered norm $\mathfrak m_r$ is controlled by the $\mathfrak n_r$ norm on any slightly larger fixed angle band plus negligible errors for the polynomial input fields. On low input, the coordinate change between $t$ and $q$ costs a bounded factor by the label derivative estimate in item 1. On the dual side the test has bounded time derivative after filtering. On the complement the change of frequency is nonstationary by $W=1+o(1)$, with slow derivative gains $\eta$, as in \S\ref{sec:powers}. One can use the polynomial full $L^2$ bound directly for this negligible part, so no derivative on the transformed test is needed there. The $\mathfrak m_r$ norm also agrees up to uniform factors with the corresponding instantaneous norm since the transition at fixed $q$ has triangular derivative in $(\theta,z)$ with diagonal $(1,1+o(1))$, off-diagonal $O(1)$ by \eqref{eq:coefficients-1} and \eqref{eq:primitive-2}, and Jacobian with bounded first tangential derivatives. Multipliers with bounded derivatives in the indicated generators are harmless.

\subsubsection{An unfiltered radial derivative bound}

For a set of interior radii $\mathcal A$ use $\mathfrak n$ for the norm integrated in $r\,dr$ there, and $N_{\mathcal A}=\|u\|_{\mathcal A}+\|y\|_{\mathcal A}$ in ordinary $L^2$. We claim that for $0<c<1$, a fixed small constant, one has
\begin{equation}\label{eq:transfer-2}
\mathfrak n(r R)\le C_c\left(N_{\mathcal A}
             +\mathfrak n({\bf1}_{|\omega|\le 2c}\widehat{r R})\right)
             +\text{negligible} .
\end{equation}
Here $R$ denotes the tensor of \S\ref{sec:turning}. We explain the estimate carefully, because a direct radial differentiation of \eqref{eq:primitive-1} costs the inverse width of the pressure layer. In this proof write $R_c=\sqrt x$ for the section radius of \eqref{eq:laboratory-8}, $G=DX^tDX$, and use subscripts $T$ for the two angular-axial rows and columns. Define the radial flux $l=M u_r$, the tangent covector $g=(G u)_T$ and
\[
C=G_{TT},\qquad p=G_{Tr}/M .
\]
Then $g=C u_T+p l$. The polar distance factors are included in $G$ as always. The following bounds hold all the way to the axis in the weighted sense.
\begin{equation}\label{eq:transfer-3}
\begin{aligned}
 & |C-I|+|p|+|D_q(C,p)|=o(1),\\
 & |r\partial_r(C,p,D_q C,D_q p)|\lesssim1,\\
 & \left|r\partial_r\left(
             [C h+(-2,2r\epsilon b)^t]/M\right)\right|\lesssim 1 .
\end{aligned}
\end{equation}
The bounds are also valid with one angular or axial derivative, and through a fixed number of material derivatives for the first line. The first two follow by writing $X=\Phi(s,R_c\nu)$ and using that $(R_c)_r/M=r/(\ell R_c)$. In the polar tangent columns there is no $(R_c)_r$, and in $p$ it is canceled by $M$. Thus the radial derivative in the second line only uses bounded derivatives of $R_c$ and its slow derivatives and the $r\partial_r$ derivatives of the normalized radius $R_c/r$. The time derivatives of the angle harmonics are included here. For the last line use
\[
C=\operatorname{diag}((R_c/r)^2,\ell^2)+O(\epsilon),\quad
       rW_r=r(r^2/R_c^2)_r+O(\epsilon),\qquad
       \ell^2 S_r=-2r\epsilon b+O(\epsilon).
\]
Here and throughout \eqref{eq:transfer-3} $\epsilon b$ means $p_{\rm cur}$, the $p$ of \eqref{eq:means-2}, distinct from $p=G_{Tr}/M$. For the first two rows with the corrections to the position, and for the derivatives of the three errors in the last row, use the direct estimates in \S\ref{sec:strain} at \eqref{eq:coefficients-4}. In particular the radial correction is estimated after dividing the radial column by $M$. The leading angular coefficient simplifies before taking a derivative.
\[
\big[(R_c/r)^2\,r(r^2/R_c^2)_r-2\big]/M
                                =-2(r^2/R_c^2)/\ell .
\]
This proves \eqref{eq:transfer-3}. Also the $z$ shear column $(rW_z,S_z)$ is small and its $r\partial_r$ derivative bounded by \eqref{eq:coefficients-1} and differentiating the rates in $z$ and $r$ in either order. The same is true of $D_q\log M=-S_z$.

We use two elementary consequences of the spatial norm. Any $L^2$ scalar $v$ with $D_q v$ in $L^2$ has
\[
\mathfrak n(\partial_\theta v)+\mathfrak n(r\partial_z v)
                 \lesssim \|v\|+\|D_q v\|.
\]
Indeed at fixed $q$ one has the tangent change of labels above with inverse derivative bounded including a further tangent derivative, and at fixed $t$ one more term, a bounded multiple of $r\partial_{z_0}q$ times the material derivative. If $v$ is merely $L^2$, the same right side with $\|v\|$ alone holds in the \emph{time $H^{-1}$} version of $\mathfrak n$, that is, after multiplying the time transform by $\langle\omega\rangle^{-1}$. Use integration by parts on the time derivative. All coefficient time derivatives in the change of variables are uniformly bounded. For these two statements extended functions are used. When $v$ has no endpoint bounds the first estimate is not used. Equivalently for the second estimate work with the weak derivative of the extended function. The tangential vector field at fixed $q$ is tangent to the two time endpoints, so there are no terms there from moving the derivative to the test.

Divergence implies $\mathfrak n(r\partial_r l)\lesssim N_{\mathcal A}$ by applying the first observation to the derivatives of $M u_T$, since $D_q u$ has the indicated local bound. Up to negligible errors \eqref{eq:laboratory-1} gives
\[
D_q g=C h\, l/M+C t_{\rm shear} u_z
         +(-2,2r\epsilon b)^t\,l/M-\nabla_T P_{\rm full}
         +(D_q G)_{T\cdot}u ,\qquad \nabla_T=(r^{-1}\partial_\theta,\partial_z).
\]
In the last term write $(D_qG_{Tr})u_r=(D_qp+pD_q\log M)\,l$. Thus $D_qg$ is a bounded coefficient times $l$, a small matrix times $g$, and the pressure gradient with minus sign. Both coefficients have bounded $r\partial_r$ derivatives by \eqref{eq:transfer-3} and smallness of the second holds with its first tangent derivatives. On differentiating by $r\partial_r$, the commutator gives bounded multiples of $\partial_\theta g$ and $r\partial_z g$. These are bounded in $\mathfrak n$ by $C N_{\mathcal A}$ as above. The differentiated pressure uses the second observation on $\partial_r P_{\rm full}$ plus the original gradient. The pressure gradient has the local $L^2$ bound $C N_{\mathcal A}$ by \eqref{eq:laboratory-1}, with no derivative of the projected field. Write $v=r\partial_r g$. In the time $H^{-1}$ version of the norm we obtain
\[
\|\langle\omega\rangle^{-1}\widehat{\partial_t v}\|_{\mathfrak n}
                         \le C N_{\mathcal A}+o(1)\mathfrak n(v).
\]
Indeed $D_q=W\partial_t$ in material variables, with $W^{-1}$ a bounded multiplier there. All needed endpoint terms of $v$ are negligible by \eqref{eq:observation-2} and interpolation. The same estimate for high frequencies is valid directly on $rR$ up to errors of $O(N_{\mathcal A})$. To see it, in physical Cartesian coordinates
\[
(V\circ X)=X_r\, l/M + X_T C^{-1}(g-p l).
\]
The radial derivative of $X_r/M$ is bounded after multiplication by $r$, again by cancellation of the warp. All tangent derivatives of $V\circ X$ in the two scaled slots are bounded in $\mathfrak n$ by $C N_{\mathcal A}$. Thus $r R$ is a bounded matrix applied to $v$, plus terms of norm $O(N_{\mathcal A})$. The leading matrix is obtained by symmetrizing $(X_T C^{-1}v)\otimes(DX^{-t}e_r)$ and applying the two metric factors and frame change in $R$. It has a uniformly bounded smooth left inverse by the uniform ellipticity, since symmetrization against a nonzero real vector is injective. The leading matrix and this inverse have bounded first tangent derivatives. In material polar components their nonzero time harmonics are $O(\epsilon)$ and their zero harmonics have slow derivatives, since all leading rotations in the physical contraction cancel. Hence the norm of $v$ at $|\omega|\le c$ is bounded by $C N_{\mathcal A}$, the indicated low norm of $rR$ and $o(1)\mathfrak n(v)$ by the fixed frequency gap. The high norm of $v$ has the same bound by the preceding derivative estimate. Absorb the last term. This proves \eqref{eq:transfer-2}.

In particular, on any set of interior radii where $\inf L\to\infty$, the rightmost low term of \eqref{eq:transfer-2} can be absorbed using \eqref{eq:turning-2},\eqref{eq:turning-11}, taking $2c<1$, so
\begin{equation}\label{eq:transfer-4}
\mathfrak n(r R)\lesssim N_{\mathcal A}
                              +\text{negligible}.
\end{equation}
One may apply this with arbitrary subsets or individual radii, with the local right-hand norm and an additive error at any prescribed fixed power. For example if the proposed estimate with a prescribed additive power fails along some radii the left side there is bounded below by that power, allowing normalization as above. Thus after integration the result holds even without a lower bound at individual radii. For a fixed band cutoff supported in $|\omega|<2.89$ the resulting filtered negative norm on $D/\eta\ge\epsilon^{-a}$, any fixed $a>0$, is bounded by $\epsilon^{2-o(1)}$ times $N_{\mathcal A}$ up to that error, also in ordinary material time $q$ with fixed slack. On $D/\eta\to\infty$ subpower the corresponding factors are $C_N L^{-N}$. The assertions on individual radii concern only the interior through $1-\rho$ and the last estimates hold equally for \eqref{eq:coefficients-5} by the multiplier argument. The bounds do not assert a differentiated smallness of the trial velocity defect in \eqref{eq:observation-4}.

\subsection{Position derivatives and the choice of strain components}\label{sec:strain}

The parameter-differentiated versions in \S\ref{sec:transfer} need no new radial derivatives of the frequency inverse. In particular $W_s=o(\delta)$, so the change of clock on the tangent norm is bounded as required there. Equations \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2} give all the indicated estimates for the scaled parameters with their slow derivatives. The exponent in a polynomial bound after one additional fixed transverse derivative is independent of the number of slow derivatives, by \eqref{eq:iteration-2},\eqref{eq:iteration-14},\eqref{eq:iteration-15}. The rates have the same property. The differentiated phase estimate \eqref{eq:transfer-1} uses $e r\lesssim D$ on \eqref{eq:turning-1}, and at finite positive $L=D/\eta$ uses this estimate and $\Delta=O(D)$. The finite-$L$ argument of \S\ref{sec:annulus} uses the specific limiting ratios and $t_1/(\eta D)=o(1)$, both supplied by \eqref{eq:coefficients-1} and not merely by an absolute bound on $t_1$.

\subsubsection{Radial derivative estimate}

In \eqref{eq:transfer-3}, strictly before the strip, use $R_c=R$ of the construction and replace $\epsilon b$ in its density row by $p$ of \eqref{eq:means-2}. No derivative on the scale $\rho$ is used here. We spell out the only new second derivative issue in the position. Uniformly on the outer half before the strip we have
\begin{equation}\label{eq:coefficients-4}
|\delta\partial_r R_r|+|\delta\partial_r M|
    +|\delta\partial_r S_r|+|\delta\partial_r\Omega_R|\le C,\qquad
 |\delta\partial_r(U_r,Z_r,(w_0)_r)|\le C e .
\end{equation}
These bounds include fixed slow and angular derivatives. The first estimates use \eqref{eq:profiles-1}--\eqref{eq:profiles-3},\eqref{eq:iteration-1} and the formula for $S$ with $J_b=0$ here. In particular the terms of size $O_*(e q_0)$ are $o(1)$ even after this scaled derivative. For the second group use \eqref{eq:iteration-10}--\eqref{eq:iteration-11} with one further $\delta\partial_r$ as in \eqref{eq:iteration-2}. Every $O_*(e^2)$ remainder costs $o(e)$ after this derivative. The term of $g_A$ containing $e\Omega_R$ and the two terms for $Z_r$ containing $S_r L_3$ cost $C e$ after it, by the first estimates and the explicit leading factors of \eqref{eq:iteration-7}. The determinant data $f_A$ are $O_*(e^2)$ through it. In \eqref{eq:angular-6} on the outer half, $D_1=ij t-w$ so that its first derivative is bounded by \eqref{eq:iteration-14} for each fixed mode. Differentiate the two equations once to obtain \eqref{eq:coefficients-4} in these modes, using $U=O(\eta)$, the bounded inverse of $R_r$ and the first line. The mean radial correction uses the integrated divergence formula. For the other harmonics use the summed remainder estimate of the spin convention with one scaled derivative. The corresponding inner bound needed is just $r\partial_r(U_r,Z_r,(w_0)_r)=O(1)$ on fixed inner disks, immediate from \eqref{eq:iteration-2} with $q_0=O(e)$, including the $e$-scale estimates at the origin.

Thus $r\partial_r(X_r/M)$ is bounded. In the radial column of $P^m$ cancel $R_r/M=r/(\ell R)$ before differentiating, and in the corrections use \eqref{eq:coefficients-4}, \eqref{eq:iteration-14}, $e/\delta\le 1$. In tangent columns $r\partial_r$ needs only first derivatives of positions with additional angular or slow derivatives. This proves the second line of \eqref{eq:transfer-3} for the metric ratios, including when $D_q$ acts first. For the last line use $C=\operatorname{diag}((R/r)^2,\ell^2)+O(e)$, $rW_r=r\Omega_r+rN_r-e r\omega S_r$, $\ell^2 S_r=-2rp-2e r\omega-(T_*)_r$. Errors have bounded $r\partial_r$ by \eqref{eq:iteration-8} with scaled derivatives, \eqref{eq:coefficients-4} and the inner bounds. The terms $rN_r,(T_*)_r$ here cost only $O_*(e^2)$ even through the additional scaled derivative. All gauge errors with one power of $e$ have the sharp bound $C e$ through it from the bounded scaled coefficients and tangent columns. On dividing by $M$ use \eqref{eq:coefficients-4} and the same derivative bounds. Simplify the leading coefficient exactly as in \eqref{eq:transfer-3}. This proves \eqref{eq:transfer-2}--\eqref{eq:transfer-4} on the required interior region.

\subsubsection{A choice of measured rows avoiding second derivatives on the strip}

In \eqref{eq:annulus-1}--\eqref{eq:annulus-8},\eqref{eq:collar-3} make the following choice of measured tensor. Let $O=(E\nu,E\nu_\theta,T)$ be the orthogonal frame and set $f=O^t(V\circ X)=O^t DX\,u$. Write $A=O^t DX$ with orthonormal polar columns in the label. Let $\nabla_* f$ have columns $\partial_r f,\ (\partial_\theta f+\mathsf J f)/r,\ \partial_z f+O^t O_z f$, where $\mathsf J$ rotates the first two coordinates by a quarter turn and has zero last row and column. Then
\begin{equation}\label{eq:coefficients-5}
O^t S_V(X)O/2=\operatorname{sym}\big((\nabla_* f) A^{-1}\big),
       \qquad \operatorname{sym} P=(P+P^t)/2.
\end{equation}
This is a measured row by the definition of the tensor in \S\ref{sec:turning}, using the matrices $A,G,W$ with the spin bounds proved above. It uses no differentiated column of $DX$ on the right side when acting on $f$.

More precisely, on $J$ take $A_0=I$, and for \eqref{eq:annulus-7} take $A_0=\operatorname{diag}(a_0,a_0,\ell)$ where $a_0=(\ell\Gamma(0))^{-1/2}$. Write $D_A v=\operatorname{sym}(v\otimes A^{-t}e_r)$ and let $P_r$ take entries $rr,r\theta,rz$. The matrix $P_rD_A$ is uniformly invertible by the diagonal limit. Multiply \eqref{eq:coefficients-5} as a symmetric tensor by
\[
I+(D_{A_0}-D_A)(P_rD_A)^{-1}P_r .
\]
The coefficient of $\partial_r f$ is now exactly $D_{A_0}$. The difference from the straight symmetric gradient of $f$ with scales $A_0$ consists only of coefficients on $f,r^{-1}\partial_\theta f,\partial_z f$, including the connection $O^t O_z=O(e)$ and the polar term with $\mathsf J$. On $J$ these errors are $o(1)$ with one tangent derivative. On $r<2r_a$, after multiplication by $r$, their coefficients on $f,\partial_\theta f,r\partial_z f$ are $O(K_* e)$ with the scaled tangent derivatives. Indeed the oscillation of $M$ on this inner disk is $O(K_*e)$ by \eqref{eq:profiles-1}--\eqref{eq:profiles-3},\eqref{eq:iteration-1}, up to the spatially variable $O_*(e^2)$ perturbation, and $R/r,R_r$ differ from $a_0$ by $O(K_*e)$. This avoids approximating the length change by an error of that size. It also avoids taking radial derivatives of the multipliers in \eqref{eq:coefficients-5}. In particular all the straight gradient errors have the claimed tangent-dual norm bounds by tangential integration by parts. The matrix multiplying the measured rows has the same spin expansion to fixed orders by smooth inversion near its diagonal part. The transfer of \eqref{eq:turning-2} through it follows by the shift count following \eqref{eq:turning-10}. To get two powers below $2.89$ use one power on the slightly enlarged shifts of magnitude one below $3.90$, and charge the larger shifts to the whole norm. Slow matrices preserve the bounds by localization across a fixed gap. When $L$ grows at most by subpowers, shifted coefficients are smaller than all needed fixed inverse powers of $L$ for $L\to\infty$, and negligible relative to unity on compact positive $L$. The same statements hold with the one label derivative. On the taper use the negligibility on every fixed band directly. In these comparisons $\|f-u\|=o(1)\|u\|$ on every radial subset. This proves precisely the row estimates used in \eqref{eq:annulus-1},\eqref{eq:annulus-7},\eqref{eq:collar-3}. Commuting straight gradients with the filter uses only the rates, the fixed scales and first tangential derivatives as in \S\ref{sec:annulus}.

\section{Energy and the four sectional moments}\label{sec:localization}

Small symmetric derivative permits infinitesimal rigid motions. We use local estimates modulo such motions and the energy of the full displacement to locate what can survive on a fixed annulus.

\subsection{The symmetric gradient in a negative norm}\label{sec:rigidity}

Use $H^{-j}=(H^j_0)^*$ for $j=1,2$ and $\mathcal E(g)=(\nabla g+\nabla g^t)/2$. Take the zero-moment space determined by pairing with the six rigid fields (or an interior equivariant dual family). For annuli and disks times a fixed interval these moments can be chosen equivariant by inverting their Gram matrix with a smooth axisymmetric weight positive on an open set.

On the zero-moment space $\mathcal E$ admits a bounded equivariant left inverse from $H^{-1}$ into $L^2$. Indeed the identity
$\partial_i\partial_j g_k=\partial_i\mathcal E_{jk}+\partial_j\mathcal E_{ik}-\partial_k\mathcal E_{ij}$
and the negative-order Nečas inequality~\cite[Theorem 2.7]{Necas} at orders $-1,0$ give
$\|g\|_2\le C(\|g\|_{H^{-1}}+\|\mathcal E(g)\|_{H^{-1}})$.
Remove the first term by compactness and the rigid kernel identity. Uniformity holds by scaling the whole window by its radius (one can choose $A$ a fixed multiple of the radius), or by the $o(1)$ affine domain perturbation as bounded operators on the reference spaces. Orthogonal extension of the inverse by zero on the complement of the closed range is equivariant using rotation-invariant Hilbert norms.

Explicitly, apply the order $-1$ estimate to $\nabla g$, whose $H^{-2}$ norm is bounded by $C\|g\|_{H^{-1}}$ and whose derivative in $H^{-2}$ costs $C\|\mathcal E(g)\|_{H^{-1}}$ by the displayed identity. Then apply order zero to $g$. Failure of
\begin{equation}\label{eq:rigidity-1}
\|g\|_2\le C\|\mathcal E(g)\|_{H^{-1}}
\end{equation}
on the indicated complement would give unit fields converging along a subsequence in $H^{-1}$ and thus in $L^2$ by the first bound. The limit has vanishing second distributional derivatives, hence is affine on connected windows by local convolution, and its gradient is skew. Its moments are zero, a contradiction. On windows changed by $o(1)$ in $C^2$ maps one pulls back this estimate, absorbing the $o(1)$ operator difference in $L^2\to H^{-1}$ by integrating by parts once.

\subsection{Localization to an annulus}\label{sec:annulus}

We reduce \eqref{eq:observation-3} to a laboratory signal on a \emph{fixed annulus}, avoiding measurements on the polar axis and on any bounded $D/\eta$ disk. In particular the unmeasured shrinking region cannot cause failure of the sign test on its own. Use the $L^2$ normalization of \S\ref{sec:transfer} and fixed $r_a=1/4$, with $r_*$ the endpoint of $\mathcal D_*$ in \S\ref{sec:primitive}. Let $J=[r_a,r_*]$ and
\[
E=\sqrt\eta+\|u\|_{J}.
\]
All unmarked spatial norms use $r\,dr\,d\theta\,dz$ with time $dq$ in space-time. A material filter with scalar multiplier $K$ means Fourier multiplication on the zero extension of polar components in material labels, then return to the instantaneous chart, as in \S\ref{sec:primitive}. Continue the rates smoothly on a slow extension and flatten to constant rotation outside it with uniformly bounded tangential distortion. This can be done by continuing the small perturbations of the rates with cutoff on a bounded slow interval. The bound on $\int |S_z|$ and $\int |W_z|$ persists. Denote the filter by $L_K$. On this extension use the transported measure density from $M$ at time zero, so these identifications are isometric in the corresponding norms, and the relative difference from the flat norm is $o(1)$.

\subsubsection{Near-rigidity on the annulus}

For every smooth $K$ supported in $(-2.89,2.89)$ the filtered field $v=L_K f$ of \eqref{eq:coefficients-5} on $J$ satisfies
\begin{equation}\label{eq:annulus-1}
\|\mathcal E(v)\|_{L^2_{q,z,\theta,r}
                        \ {\rm with\ tangent\ order}\ -1}=o(E).
\end{equation}
Here tangent order $-1$ uses $\langle(m,\xi)\rangle^{-1}$ at each $q,r$ (with the screw lattice). In particular the bound holds on sliding windows in the full spatial $H^{-1}$ norm, integrated over centers.

First $L_K\mathcal E(f)$ has this bound. Indeed \eqref{eq:transfer-4} and \eqref{eq:turning-2} give $O(\epsilon^{2-o(1)})=o(E)$ in the interior, since $D\gtrsim K_*\epsilon$ on $J$ before the strip. On the strip use the negligible result of \S\ref{sec:powers}. In \eqref{eq:coefficients-5} the errors in going to flat symmetric derivatives are $o(E)$ in the tangent order $-1$ norm by \eqref{eq:coefficients-5}, since the only differentiations in those errors are tangential and their coefficient errors are small also after a tangent derivative. Filtration at fixed $r$ preserves the norm up to a constant by the bounded tangent change of variables of \S\ref{sec:transfer}. On $J$ we have $\|u-f\|=o(E)$ and $\|v\|\le C_K E$.

The axial commutator costs $o(E)$ in this norm. On the radial commutator the same holds off the taper. On the strip one has, up to $o(E)$ in this norm, a bounded linear combination with slowly varying coefficients of tangent derivatives of fields $L_{K'}f$, with only the same target component of $f$. To check this with our extension, differentiate the angular and axial trajectories in the radial direction. For bounded time differences they give the two slopes times the time difference up to uniformly $o(1)$, because the slopes are slow at fixed radius. The assertion persists with one tangent derivative on coefficients. For general time differences growth is at most polynomial by the same triangular system, including that derivative. The approximations are valid on the whole time line by the smooth extension, rapid decay, and the restriction of input times to $I$. In passing the tangent derivatives from the input to the filtered field, the additional errors have the same estimates. This proves \eqref{eq:annulus-1} except for the strip commutators and already bounds both $\partial_r v$ in tangent order $-1$ and $v$ in order zero by $C_K E$. All assertions are simultaneous for fixed filters and their derivatives.

Here are the details for the strip. At any bounded set of tangent frequencies the last bounds give ordinary radial $H^1$ estimates of size $O_K(E)$ there, hence $o(E)$ in $L^2$ on the strip of vanishing width. On frequencies $N=|(m,\xi)|>A$ the tangent-tangent rows already give
\[
\|v_T\|_{N>A}\le C_K E/A+o(E)
\]
on all of $J$. This is the two-dimensional symmetric gradient symbol estimate, the remaining term being $v_r/r$. Thus the mixed strip commutators cost $o(E)$ by using these statements for $K'$ and then letting $A$ go to infinity. Consequently
\[
\partial_r v_T=-(r^{-1}\partial_\theta,\partial_z)v_r+(v_\theta/r,0)
                             +o(E)
\]
in tangent order $-1$. Average over lengths $\sigma/N$ to one side to the right on the lower half and to the left on the upper half, $0<\sigma<1$. Dividing by $N$, the averaged derivative on the left costs $C\|v_T\|/\sigma$ on the mode. The pointwise difference in the average of the divided first term on the right costs $C\sigma(\|v_r\|+\|\partial_r v_r\|/N)$ there. The $o(E)$ term summed in squares is unchanged up to a constant. Taking $A$ large then $\sigma$ small gives $\lim_{A\to\infty}\limsup\|v_r\|_{N>A}/E=0$. Using this also for $K'$ removes the last strip commutator. This proves \eqref{eq:annulus-1} and uniform tightness in tangent frequency at scale $E$.

The negative-order Korn inverse of \eqref{eq:rigidity-1} applies to each fixed annular window with the same proof on a bounded connected Lipschitz annular cylinder. The constants are uniform under the $o(1)$ change of the outer radius by the radial affine map on the annulus (uniform $C^2$ convergence). It follows  with $o(E)$ in $L^2$ and without any full first-derivative conclusion, that
\begin{equation}\label{eq:annulus-2}
v_\perp=a(z,q)+\beta(z,q)\mathsf R y_\perp+o(E),
           \qquad v_z=d(z,q)+o(E),
\end{equation}
and the three sectional coefficients have negligible mass \emph{relative to $E$ in the limit} outside any fixed axial neighborhood of zero. Here $y_\perp=(r\cos\theta,r\sin\theta)$ and $\mathsf R$ is the planar quarter-turn. For detail, take windows of length $A$ between the gluing boundaries or on the cover. The slope of an approximating rigid motion has norm in the axial derivative at most $C/A$ times its $L^2$ norm by integrating the affine dependence. Hence a fixed axial translation $h$ changes the field by at most $C |h| E/A+o_A(E)$ in the summed norm, using overlapping windows in which both points are interior. The transverse slope of the axial component has the same bound by skew symmetry. Send $A$ to infinity and apply Plancherel to an average of these translations on a fixed interval. These facts give the assertion with the actual four sectional projections. Moments supported in a fixed interior subannulus dual to these four modes work as well.

In \eqref{eq:annulus-2} the filter can be replaced in $L^2(J)$ up to $o(E)$ by the constant unit rotation filter $L^0_K$ on $u$ \emph{on any fixed bounded tangent range}. Indeed the flow difference has $o(1)$ size in the two variables for bounded time differences. Test the difference against the projected output, moving the maps onto tests, so no derivatives of unprojected inputs are needed. The inverse maps and their Jacobian differences have the same convergence. The tails are bounded by rapid decay. Consequently \eqref{eq:annulus-2} with a nonvanishing norm relative to $E$ forces a signal of comparable size on some $|m|\le1$, $|\lambda|\le4$, $|\xi|\le c$ laboratory box in the original $u$, for every small fixed $c>0$, detected on a fixed interior annulus. Here $\lambda$ denotes the $q$ frequency. The convention is that a signal means a subsequence with an inverse constant lower bound on the indicated relative norm. This implication uses only the replaceability on the bounded output range and the exact Fourier shift $m$ of the unit rotation.

\subsubsection{Energy and filtering, including the whole-space exterior}

We need a commutator estimate only on sources in $r<r_a$, and only on bounded time differences up to an integrable polynomial in that difference. We also need an energy bound with no spurious shear of order one in the far vacuum.

For any instantaneous solenoidal flux $X$ in the entire reference disk of radius $r_b$ close to one, let $X_{\rm ext}$ be its minimizing exterior flux in the actual geometry of \eqref{eq:laboratory-4}. We may use either radius one or $r_*$ for this assertion (the latter has the same position and slow derivative bounds at its edge. Rescale the reference radius to one). Put $\mathcal W(X)=\int r |X|^2$ with the usual cylindrical volume. Then
\begin{equation}\label{eq:annulus-3}
\int_{\rm ext}\min(\epsilon R_{\rm loc},1)|X_{\rm ext}|^2
                \le C\epsilon\mathcal W(X)+C\eta\|X\|^2 .
\end{equation}
Here use actual energy density, and $R_{\rm loc}$ denotes the reference collar radius, comparable to scaled distance to the curve, putting the weight one outside the collar. For the flat metric the first radial moment on the exterior is at most $C\mathcal W(X)$. In fact for $|m|\ge1$ and for axial frequency $p\ge1$ the first moment is controlled by the exterior energy by \S\ref{sec:metric}. The trace bound for that energy uses only the outer half of the disk. Test the normal trace against its scalar mode with a radial cutoff decaying on scale $\langle m,p\rangle^{-1}$ into that half. The gradient norm is at most $C\langle m,p\rangle^{1/2}$, which suffices by $\beta_m\gtrsim |m|+p$. For $m=0,0<p<1$ the exterior first moment costs at most $C|b_0|^2/p$ by the $K_0$ formula in \S\ref{sec:metric} and substitution $x=p r$. The normal flux $b_0$ is the integral of the axial divergence on the disk, bounded by $C p\,\mathcal W(X)^{1/2}$ on that mode by Cauchy--Schwarz with the extra weight $r$. The zero pair has zero trace. Uniform constant factors from the axial and normal scaling do not change these bounds. In \eqref{eq:laboratory-5} the difference of the actual minimizing field from the flat cutoff field has unweighted energy norm at most $C\sqrt\eta\|X\|+C\delta\|X^f\|_{\rm ext}$ by the displayed gradient residual preceding \eqref{eq:laboratory-6}. The cutoff itself costs $O(\sqrt\eta)\|X\|$ beyond cutting down the flat field, by the cutoff bounds of \S\ref{sec:metric}. Since $\delta^2=O(\epsilon)$ the asserted estimate follows. This argument applies also to minimizing extensions of projected fields supported by sources inside the tube.

Write $b_{\rm tr}$ for the true transport of the trial. For the energy of $V$ extend its motion beyond the edge by taking the exterior coordinates of \eqref{eq:laboratory-5}, with their boundary values of $W,S$ extended independently of radius. In the last part of the large collar cut the resulting physical velocity smoothly to zero on distances of order $\epsilon^{-1}$. The field matches continuously and is Lipschitz. On the exterior its symmetric derivative is bounded by $C\min(\epsilon R_{\rm loc},1)$. Indeed the variation of the coordinate frame and its axial derivative on transverse vectors of size $R_{\rm loc}$ cost $O(\epsilon R_{\rm loc})$, the rate derivatives in $z$ cost $O(\epsilon)$, the leading rotation is skew and the radius scaling cancels in that rotation. Close to the boundary the shape corrections and their first derivatives cost $O(\epsilon)$, the center velocity has derivative $O(\eta)$, and derivatives of the section radius in fast time are $O(\eta)$. At the outer cutoff the field is $O(1/\epsilon)$, as allowed. On the inside \eqref{eq:powers-1} and \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2} and \eqref{eq:coordinates-1} bound the symmetric derivative by $C(D+\eta)$ before the taper and by $C$ on it.

Let $\mathcal E_*(q)$ be the minimum energy of the solenoidal extension of $V$ on $r\le r_*$. The comparison \eqref{eq:laboratory-4} bounds it between uniform positive multiples of the interior squared norm. We have, up to errors of arbitrarily high fixed order in integrated norm,
\begin{equation}\label{eq:annulus-4}
|\dot{\mathcal E}_*|
 \ \le\ C\eta\mathcal E_*+
       C\int_{r\le1-\rho}D |u|^2+C\int_{1-\rho<r\le r_*}|u|^2 .
\end{equation}
For the derivative use the Piola pushforward by the extending motion to identify all solenoidal spaces. The derivative of its kinetic metric is bounded pointwise by a constant times the symmetric gradient of the velocity, including the determinant term. By minimization only its value on the minimizer enters, together with twice the energy pairing against the derivative of the prescribed interior data lifted by \emph{any} solenoidal extension. This follows by differentiating the variational equation on the fixed zero-interior subspace. The uniformly elliptic form is invertible there. Equivalently use the minimizing property for difference quotients and continuity of the minimizer under the pulled metric. The piecewise smooth motion preserves the boundary between the two charts, and the pullbacks on either side have bounded time derivatives locally. The interior derivative is exactly the solenoidal projected velocity from \eqref{eq:primitive-1} in physical coordinates, up to negligible terms whose minimizing lifts have comparable norm. One can use the full projected field for its lift. The pairing then vanishes by orthogonality, since its unprojected input is $V\times\Omega$ on this disk. The discarded vorticity contributes as little as desired by choice of $D_0$. Apply \eqref{eq:annulus-3}, using $\epsilon r\lesssim D+\eta$ before the strip. This proves \eqref{eq:annulus-4}. In particular the exterior, though not a prescribed Euler motion there, does not require a time cutoff in this argument.

Next let $\mathcal A$ be the instantaneous operator on the right of \eqref{eq:primitive-1} with core input, now in the \emph{actual material} polar frame as in \eqref{eq:primitive-1}, conjugated by the material coordinate flow. It has norm at most $2\sqrt2+o(1)$ by \eqref{eq:primitive-2}--\eqref{eq:primitive-3}, including on the interval extension by constancy in this frame at both ends. Put $P_i={\bf1}_{r<r_a}$ and $\mathcal A_i=\mathcal A P_i$. For fixed smooth filters with compact multiplier, or identity plus such a filter, we claim
\begin{equation}\label{eq:annulus-5}
\|[L_K,\mathcal A_i]\|\le C_K K_*\epsilon
                                         =o(\sqrt\eta).
\end{equation}
The assertion is in the space with fixed transported measure. It suffices to bound its time derivative in norm by $C K_*\epsilon$ before extension. For sources and receivers both within $r<1/2$, extend their generating physical velocity by smoothly flattening the rates and chart perturbations from $1/2$ to $2/3$ into a rigid cross-sectional rotation and axial drift, then continue with those constant-in-radius rates out the large collar as above. This auxiliary motion is needed only at a given instant, and its symmetric derivative on the fixed disk is $O(K_*\epsilon)$. In the inner region $h=O(K_*\epsilon)$ and the uniform axis rotation can be chosen to be the value of $W$ at zero. The axial drift can likewise be chosen at zero. The difference of these rates from their inner values and its needed first derivatives costs $O(K_*\epsilon)$, and the center velocity can be retained through the collar. On the exterior use the previous symmetric derivative bound plus $O(K_*\epsilon)$, with a smooth cutoff. The auxiliary motion need not transport the boundary of the actual tube. Apply the Piola comparison for conjugation of the \emph{full} projection between the inner inputs and outputs. Under the auxiliary map projected fields are obtained by inverse of the kinetic form on solenoidal fields, testing the input covector against solenoidal fields. The derivative of this inverse contributes the derivative of the metric evaluated on the two projected fields (one from each test). Its operator bound is $C K_*\epsilon$ by Cauchy--Schwarz, the interior bound and \eqref{eq:annulus-3} on the outside, since both projections are minimizing there. The factors converting the inner polar input and output to these Piola variables have material derivative cost $O(K_*\epsilon)$ relative to their bounded norms. The derivative of the polar material pushforward differs from the Lie transport by just the columns $h,t_{\rm shear}$ of \eqref{eq:primitive-1}, with determinant constant in physical coordinates. The local current factor in covector variables is $M(u\times c)$, with transformed coefficients of the same derivative bound by \eqref{eq:coefficients-1}. The local shear part of the operator satisfies the bound directly. This gives the derivative bound on inner receivers.

For $r\ge1/2$ the input is separated by a fixed distance. Write the physical projection kernel as its smooth homogeneous degree $-3$ part between those two regions. In each lifted axial separation $d_z$ it has size $C\langle d_z\rangle^{-3}$, with one spatial derivative gaining another inverse distance by the chord estimate. The differentiation on polar components \emph{does not differentiate the shear at the receiver}. The derivative of the kernel with its frame changes costs at most
\[
C\langle d_z\rangle^{-3}
     \left[K_*\epsilon+\epsilon |d_z|
            +\delta\mu(1+Y)^{-3}+O(\eta)\right]
\]
before the strip. In the strip replace the last two terms by $C\delta$. Here $Y=(1-r^2)/\delta$ at the receiving radius. To see the bound, remove the common rigid rotation about the source axis with the inner angular rate and the common translation of the source center, by rotation and translation covariance of the kernel and both vector frames. A difference of axes, and relative center displacements divided by $\langle d_z\rangle$ from their linear tangent approximations, cost $C\epsilon |d_z|$. The axial rate differences and rotation differences are bounded by the displayed terms by integrating \eqref{eq:profiles-1} and \eqref{eq:coefficients-1} in radius and using the pressure decay. Changes in $DX$ along the material trajectory after common rotation cost the same, using its angle harmonics and slow derivatives, without a radial derivative. These estimates allow $|d_z|\gtrsim1/\epsilon$ since then the second term already gives a fixed bound. The material Jacobian is constant. All input factors have the inner derivative estimate. The radial $L^2$ norm of the last two terms is $O(\delta^{3/2}+\eta+\delta\sqrt\rho)=o(\epsilon)$. Integrate the kernel estimate by Minkowski in axial separation and Cauchy--Schwarz in the compact cross sections (return to instantaneous variables at the given time). This proves \eqref{eq:annulus-5}, including its adjoint in the fixed material measure.

\subsubsection{Consequence if the annular signal is absent}

Suppose the conclusion after \eqref{eq:annulus-2} about a laboratory signal fails. The four moment outputs there are $o(E)$ on the box $|\lambda|\le4$, $|\xi|\le1$ (the spatial bound can be any fixed positive number). Choose smooth nonnegative even multipliers $P_l=\cos\chi, P_h=\sin\chi$ with $\chi$ equal to zero through $2.84$ and $\pi/2$ above $2.88$. Use the letters also for the corresponding convolution operators in material variables. By \eqref{eq:annulus-1}--\eqref{eq:annulus-2},
\[
\|P_l u\|_J=o(E).
\]
There is no requirement that the commutator of $P_h$ with $\mathcal A$ on the \emph{taper} be small. Indeed set $\mathcal A_o=\mathcal A(1-P_i)$. The row operator $[P_h\mathcal A_o,\mathcal A_i]$ from two copies of the space has norm at most $2\sqrt2+o(1)$. For a test $g$ the sum of squared norms of its two adjoint outputs equals
\[
\|\mathcal A^* P_h g\|^2-\|\mathcal A_i^* P_h g\|^2+
                               \|\mathcal A_i^* g\|^2
 =\|\mathcal A^*P_h g\|^2+\|\mathcal A_i^* P_l g\|^2+o(1)\|g\|^2
\]
by \eqref{eq:annulus-5} and $P_l^2+P_h^2=1$. This proves the claim. Applying $P_h$ to \eqref{eq:primitive-1} after zero extension now gives
\[
2.84\|P_h u\|\le
    (2\sqrt2+o(1))(\|u\|_J^2+\|P_h P_i u\|^2)^{1/2}+o(\sqrt\eta).
\]
The discarded terms are from \eqref{eq:annulus-5}, the negligible endpoint traces and the chosen vorticity cutoff. The difference between the square root and $\|P_hu\|$ is at most $\|P_l u\|_J=o(E)$ in the transported norm, and changing norms costs only a relative $o(1)$. Since $E\le\sqrt\eta+\|P_hu\|+o(E)$, the strict inequality $2.84>2\sqrt2$ gives
\begin{equation}\label{eq:annulus-6}
\|P_hu\|+\|u\|_J=o(\sqrt\eta).
\end{equation}

We next bound the energy contribution from $0<r<r_a$. Use $v=P_l f$ as before. For $L=D/\eta\ge A$ the following bound holds.
\begin{equation}\label{eq:annulus-7}
\lim_{A\to\infty}\limsup
 \eta^{-1}\int_{r<2r_a,\,L\ge A}
 D\ \|\mathcal E(v) r\|_{\mathfrak m_r}^2\, r\,dr=0.
\end{equation}
Indeed first use \eqref{eq:transfer-4} at each radius together with \eqref{eq:turning-2},\eqref{eq:turning-11} for $P_l B$ in scaled negative norm. On any sequence $L\to\infty$ the gain times $\sqrt L$ tends to zero. For $L$ growing by a power use $\sqrt L\le C/\epsilon$ and the $2-o(1)$ power, and for \eqref{eq:turning-11} use $N>1$. Thus by selection of exceptional radii one has \eqref{eq:annulus-7} for this term, using the integrated norm bound on $N_{\mathcal A}$ and retaining an additive $O(\epsilon^5)$ at each radius. The tangent norm with $r$ as axial scale, and its instantaneous counterpart, have uniformly comparable bounds as explained before \eqref{eq:transfer-2}.

For \eqref{eq:annulus-7} use the scales $a_0,\ell$ of \eqref{eq:coefficients-5} evaluated at output time, and the field $f$ and measured rows there. The errors on $f,\partial_\theta f,r\partial_z f$ after multiplying by $r$ are $O(K_*e)$ in coefficients through the requisite tangent derivatives as proved there. The derivative with respect to radius has been matched exactly.

The high-to-low commutator of $a_0,\ell$ with the temporal filter costs $O(\eta)$ on the undifferentiated field by the time difference estimate. The radial commutator on $r\partial_r$ costs $O(K_*\epsilon)$ in the scaled negative norm since $|rW_r|+|S_r|=O(K_*\epsilon)$ there. The axial commutator on $r\partial_z$ has the same bound. This follows by the short-time expansions of \eqref{eq:annulus-1}, retaining the actual size, with polynomial bounds in the time difference for the normalized derivatives of the trajectory. The core rates have the same scaled bounds on their fixed slow extensions. These errors suffice since $\sup_{r<2r_a}D\lesssim K_*\epsilon$ and $(K_*\epsilon)^3=o(\eta)$. Thus \emph{in \eqref{eq:annulus-7} and its use below the gradient means this constant-section scaled gradient at each output time}. This change does not alter \eqref{eq:annulus-1}, for which the unweighted $o(E)$ estimate on the fixed annulus was enough.

For completeness a dyadic negative Korn estimate now gives
\begin{equation}\label{eq:annulus-8}
\lim_{A\to\infty}\limsup \eta^{-1}
         \int_{r<r_a,\,L\ge A}D |v|^2=0 .
\end{equation}
All integrals without a displayed measure include space and time. Take annuli $B_j=[2^{-j}r_a,2^{-j+1}r_a]$, $j\ge0$, ending with the last one intersecting $L\ge A$. On the union of each adjacent pair within this list $r\asymp R_j=2^{-j}r_a$, $D\asymp K_*\epsilon R_j$ and in fact $D/(K_*\epsilon r)=1+o(1)$ uniformly for fixed $A\ge1$ as $\epsilon\to0$, by $H/K_*\to\infty$. Include an enlargement down to $L\ge A/4$ in \eqref{eq:annulus-7}. On such a union work in axial windows of length $R_j$ and rescale all three spatial coordinates by $R_j$, using the straight scales $a_0,\ell$ just specified. The full $H^{-1}$ norm of the rescaled gradient on each window is controlled in summed squares by the corresponding integrated scaled tangent dual norm in \eqref{eq:annulus-7}, with the volume normalization of the rescaling. Indeed a compactly supported $H^1_0$ test in the rescaled window extended by zero controls the two indicated tangent test derivatives, and one may sum over disjoint windows by duality or use bounded overlap. The harmless basis rotations are smooth with bounded derivatives on the rescaled annulus. Negative Korn modulo one rigid motion in each such window thus estimates the error in approximating $v$ by these rigid motions in ordinary $L^2$. The constants are uniform since after scaling the annular aspect ratios are fixed and $a_0,\ell\to1$. Windows may partition the axial period with lengths from $R_j$ to $2R_j$.

At each axial position the norm of a rigid motion on the smaller annulus is at most half its norm on the larger one. The integral of a constant times a transverse linear entry vanishes, and their squared norm ratios are $1/4$ and $1/16$. Hence
\[
\|v\|_{B_j}\le \tfrac12\|v\|_{B_{j-1}}+
                 C\|r\mathcal E(v)\|_{-1,B_{j-1}\cup B_j}
\]
where the last norm is the scaled tangent one, with the agreement on the gradient made after \eqref{eq:annulus-7}. Multiply by $\sqrt{K_*\epsilon R_j}$ and sum squares using the geometric convolution bound for the recursion. The initial norm on $B_0$ is $o(\sqrt\eta)$ by \eqref{eq:annulus-6}. This proves \eqref{eq:annulus-8}. To return to $u$ note that $\|f-u\|=o(1)\|u\|$ on every radial subset and the filter preserves these radial weights up to bounded volume factors. Use $(1-P_l)u$ bounded by $P_h u$ in norm, also with radial weights, and absorb the relative $o(1)$ on the left for each fixed cutoff. Thus \eqref{eq:annulus-8} holds for $u$.

Finally \eqref{eq:annulus-4} yields
\[
\dot{\mathcal E}_*\le C(1+A)\eta\mathcal E_*+F_A,\qquad
           \lim_{A\to\infty}\limsup\eta^{-1}\|F_A\|_{L^1}=0 .
\]
Gronwall would introduce a factor $\exp(CA)$. Even decay faster than every power of $A$ need not absorb this factor. We shall keep $A$ fixed by treating the central scale separately.

\subsubsection{The finite central scale resolves the exponential loss}

We take the \emph{bounded} positive $L$ limit in the measurement problem, without any exponential weight. This makes the fixed-$A$ tail go to zero, avoiding a dependence of the observability constant on the exponential rate.

Suppose $L=D/\eta\to L_0\in(0,\infty)$. Then $r/\epsilon\to\infty$ and on a fixed slow extension
\[
h/D\to(-1,-6),\quad M c_\theta/D\to6,\quad
        M c_z=2,\quad t_{\rm shear}/\eta=o(1),\quad
            (t_{\rm shear})_1/(\eta D)=o(1).
\]
The last bound follows from the improved inner estimate $rW_s=O(\eta r)$ and $\epsilon r/D=O(1/K_*)$. All these estimates follow with slow derivatives by the inner calculation in \eqref{eq:coefficients-1}, also when $D\le\eta$ since $r\sim L_0\epsilon H/K_*$. The same extension of the small perturbations of the constant coefficients works here. On each bounded age interval in $x=Dt$ the coefficients in \eqref{eq:crossings-2}--\eqref{eq:crossings-3} converge to the stated limiting ones in all the slow derivatives at fixed angular phase, when $\beta/D\to\infty$. In particular all dependence on the start of the limiting coefficients vanishes with those derivatives, even though $1/L$ does not go to zero. For relative estimates on $\beta$ use the triangular tangential frequency evolution with the last two displayed bounds. The material interval in $x$ tends in length to $2T L_0$.

We claim that the norm gain of \eqref{eq:turning-2} takes the form of an $o(1)$ bound on this sequence for each fixed band below 3.90, in $\mathfrak n_r$ of \S\ref{sec:transfer}. As before allow additive errors at any fixed power of $\epsilon$. Normalize $R$ in that norm, using a unitary change to $x$, and use the \emph{original} trace constraint $\mathrm{tr}(G R)=0$, without \eqref{eq:turning-4}. In particular the Euclidean trace has norm $o(1)$ by the uniform metric convergence with the label derivatives. If $T=0$ the original existence question is immediate at time zero, so take $T>0$.

On bounded frequency intervals in $x$ the norm tends to zero. To see this, launch with bounded radial frequency $p$ at time zero and tangential entries $(1,D\gamma)$ for arbitrary fixed $\gamma$. The low-inclination absolute assertion holds by regime 1 of \S\ref{sec:launch}. For nonzero limiting scaled pairing, displacement solutions in \eqref{eq:rays-3} converge uniformly after normalization, along with their covector velocity products after dividing the velocities by $D$, to the frozen weak-shear solutions in \eqref{eq:waves-2} with $d\to0$, $k=6$, $\beta/D\to\gamma$. Indeed on the bounded $x$ interval their equations use $h/D$, $t_{\rm shear}/D$, the scaled gyro pairing and the \emph{undifferentiated} metric. No estimate on $G'/D$ is needed. The scalar pressure projection for velocity is the same algebraic map. The convergence holds also in the one label derivative of \S\ref{sec:transfer}, since the angular terms and their angle derivatives are small in sup norm and the start dependence has the slow estimates just proved. The limiting velocity rows at zero pairing follow by continuity of \eqref{eq:waves-2} after the passage to the limit with the nonzero pairing. The launch cost is polynomial for each fixed nonzero scaled pairing.

These limiting rows and scalar trace rows span a dense subspace of the symmetric $L^2$ tensors on a fixed slightly larger $x$ interval. Indeed a tensor annihilating them has compact time support after zero extension and zero trace. Vary $p$ on the entire real line. In the weak limit the normalized radial frequency is $p+x$, the parameter $b$ of \eqref{eq:waves-2} ranges through $\mathbb R$ and $a=b-6$. Testing against the translates of the polynomially growing rows of \S\ref{sec:waves} and taking the distributional transform as in \eqref{eq:waves-3} gives \eqref{eq:waves-4} at every positive scaled frequency, hence zero Fourier transform there. The negative frequencies follow by the conjugate or real argument. This proves density. For each of the fixed limiting rows the integrals against our normalized inputs tend to zero in the spatial negative norm by convergence of the row multipliers and the absolute observations. Finite linear combinations thus approximate any fixed scalar time test separately in each component. Restriction of the Fourier transform to a bounded frequency interval in $x$ has a square-integrable kernel on the fixed time interval. Approximating that kernel by finite sums of such tests gives convergence of the norms even with the varying spatial Hilbert spaces. The error estimate uses the scalar squared kernel integral times the squared norm of the input. This avoids an inference from weak to strong compactness in the label directions.

For clarity the same measurements also control \emph{unbounded} scaled frequencies up to the specified raw cutoff. Here are the changes to the large-$M$ argument of \S\ref{sec:turning}.

\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}For $\beta/D=\epsilon^{-o(1)}$ the absolute measurements follow again by regime 1. For $\beta/D$ growing by a power, the proof of \S\ref{sec:crossings} works on the fixed compact age interval. All its limiting stationarity and ordering assertions concern just \eqref{eq:crossings-3} on a compact set. In \eqref{eq:crossings-4} the dependence of the bounded-age frequencies on the terminal parameter through the starting data is now $o(1)$ with all derivatives, by the displayed inner bounds and convergence of the gyro metric, which is sufficient for the change of variables at a terminal resonance. No unbounded-age argument is necessary. The harmonic perturbation $\Delta/D$ is bounded. The simple-zero estimate, the finite expansion, and the gain of $D$ per integration off the stationary neighborhoods are unchanged. This supplies the same open intervals excluding the thresholds and discrete critical inclinations. At small inclinations the all-age diagonalization for the power-separated case has the same bounds. Absolute estimates for zero radial frequency launches are available everywhere on a fixed slow extension. Propagation at these central radii on the extension costs a bounded factor in the normalized variables by the skew energy and the bounded integrated remainder.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}In \eqref{eq:turning-8} one may choose a sufficiently small fixed \emph{positive} age aperture to stay in this extension uniformly at every receiver. Indeed one can select the peak just above the desired frequency in an open set arbitrarily close to onset, and then select a smaller relative band. The constants may depend on $L_0,T$. Monotonicity \eqref{eq:turning-7} is unchanged. On the bounded age interval the operator bounds for the pure phases now cost constants. The $b$ phase derivatives in \eqref{eq:transfer-1} with one label derivative still cost constants. The derivative of the metric in the leading energy normalization here is a slow derivative only. Slow propagation coefficients are constant to $o(1)$ on bounded ages or have the usual smooth shear dependence on $x$. The real amplitude bounds remain uniform. In \eqref{eq:turning-8} use the Euclidean traceless domain. The missing trace can be put on the enlarged \emph{relative} input band with cost $C$ by the Schwartz kernel \eqref{eq:turning-8}, since its frozen-in-output Fourier multiplier is supported on that band. The sum in squared norm over relative bands costs $o(1)$ by bounded overlap and the small trace. This uses no derivative condition \eqref{eq:turning-5}.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}For the nonresonating family with $M$ above a large fixed number $M_0$ and $M\le\epsilon^{-1/4}$ keep the pure slow equation. The angular perturbation costs $O(M\Delta)$ on this interval by variation of constants in normalized variables. The norm after the crude integral estimate costs $O(M^{3/2}\Delta)$, also with one label derivative by \eqref{eq:transfer-1}. Slow diagonalization can be used to fixed order with remainder $O(M^{-3})$ before the crude $\sqrt M$ norm loss. Its expansion and derivative estimates are on bounded ages. The pure backprojection error $O(M^{-1/2})$ in \eqref{eq:turning-8} is valid with $M$ large instead of growing by a power. On bounded ages the part $|\tau|\ge M^{1/8}$ is bounded by arbitrary powers of $1/M$ after the $b$ integrations with $\tau=B_0(t-t_0)$. Summing over dyadic windows above $M_0$ costs $O(M_0^{-1/2})+o(1)$ on the unit input. For larger $M$ within the nonresonating family the diagonal argument to arbitrary power applies unchanged. It follows by the bounded-interval result, then taking $M_0$ arbitrarily large, that the norm on a small fixed raw band tends to zero.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}On the remaining compact positive raw bands take the resonant estimate following \eqref{eq:turning-8}. The unmodulated zero-state error on the small band now has bounded cost $C\Delta/D$ with no logarithms since the entire age interval is bounded. All other errors gain powers of $\epsilon$ as before. This proves the claim by a fixed finite cover. All uses of operator estimates permit the label derivative as in \S\ref{sec:transfer}, with $\epsilon r\lesssim D$ and $\Delta=O(D)$.

By \eqref{eq:transfer-2} this gives $o(1)N_{\mathcal A}$ plus negligible error for the filtered strain norm on each compact range $0<c\le L\le C$, by selecting convergent subsequences. Therefore \eqref{eq:annulus-7} holds with the ordinary limit zero for each fixed $A\ge1$. Split at a large fixed $C$ and then let $C\to\infty$ using the original tail estimate. The same is true of \eqref{eq:annulus-8} by the dyadic argument, allowing the fixed enlargement of the annuli. In \eqref{eq:annulus-4} take $A=1$. Now Gronwall from the zero initial condition gives $\sup_q\mathcal E_*(q)=o(\eta)$, contradicting $\|u\|=1$ on the interval $Q=2T/\eta$.

We conclude the following necessary condition for failure of \eqref{eq:observation-3} on the actual moving trial. Under the preparatory estimates used above, a normalized sequence \eqref{eq:observation-2} with negligible positive observations must have a nonvanishing annular signal as after \eqref{eq:annulus-2}, of size at least $c(\sqrt\eta+\|u\|_J)$ along a subsequence. It is detected by four smooth sectional moments on a fixed interior annulus with $|m|\le1$, $|\lambda|\le4$ and $|\xi|\le1$ in laboratory coordinates. The argument works with any fixed smaller positive axial cutoff. In particular neither hidden central shear nor waves confined to the taper can by themselves explain a one-sided obstruction. The necessary condition alone leaves a gap between frequency scales. The estimate \eqref{eq:laboratory-24} uses subpower frequencies in the \emph{slow} variables only, whereas the remaining signal has only a fixed box in fast variables at this point.

\subsection{Energy estimates for the constructed velocity}\label{sec:actualenergy}

The shear and current bounds \eqref{eq:primitive-2} follow from \eqref{eq:coefficients-1}--\eqref{eq:coefficients-2} and $B_1^2\le D_b(2-D_b)$, with $|W_r|$ bounded by \eqref{eq:iteration-6},\eqref{eq:iteration-8} including at the axis by smooth scaling. Only the order-zero estimate \eqref{eq:primitive-3} is used to obtain \eqref{eq:annulus-6}. The projection is changed by relative $o(1)$ factors in the same pointwise two-input argument. The exterior metric \eqref{eq:annulus-3} uses only \eqref{eq:laboratory-5} and the interior ellipticity. The trial velocity has symmetric derivative bounded by $C(D+\eta)$ off the strip by the exact formula $\dot G+B^t G+GB$ in \eqref{eq:powers-1}, the metric estimate and \eqref{eq:coefficients-1}. On the strip the bound is $C$. For the extension in \eqref{eq:annulus-4} use the actual boundary at $\Lambda=e^{D_0}$, which has the same boundary estimates as for \eqref{eq:laboratory-5} by \eqref{eq:iteration-14}. No radial derivative is matched there, only position and time evolution of the boundary with its tangential rates. In \eqref{eq:annulus-5} the inner auxiliary motion may equally be constructed by cutting the physical trial velocity smoothly to the rigid section formula between radii $1/2$ and $2/3$, since their difference and first derivatives are $O(K_*e)$ there. This follows by the rate differences from \eqref{eq:profiles-1}--\eqref{eq:profiles-3},\eqref{eq:means-2},\eqref{eq:iteration-1}, the uniform gauge derivative bound, \eqref{eq:iteration-14}, and the cancellation of the angular derivative of the radial scale against the instantaneous rigid rotation. For separated inputs and outputs the same kernel bound applies with an additional $O_*(e^2)$ term, harmless in radial $L^2$. Indeed the new changes of the rates in \emph{value} from \eqref{eq:means-2},\eqref{eq:iteration-1},\eqref{eq:iteration-8} after the length and center changes are $O_*(e^2)$, and the extra first-column changes along trajectories have fast derivative at most $C e$ after subtracting the common rotation, by \eqref{eq:iteration-14}. Axisymmetric mean changes have only slow evolution. This proves the bound needed on sources $r<r_a$ and all receivers. Thus \eqref{eq:annulus-4}--\eqref{eq:annulus-8} and the finite central scale argument apply, forcing \eqref{eq:collar-3}.

\section{Exclusion of the rigid motions}\label{sec:boundary}

The annular reduction uses only fixed bands in the fast variables. To exclude the four remaining moments we pass to the collar using \eqref{eq:collar-1}, recover the translation by \eqref{eq:translation-1} and \eqref{eq:translation-2}, and apply \eqref{eq:collar-2} to the lower bound \eqref{eq:collar-3}.

\subsection{Transport from the annulus into the collar}\label{sec:collar}

\subsubsection{Conventions and scope}

Use the diagonal smooth family with $K_*=C_*\log(2+H)$, large fixed $C_*$, as in \S\ref{sec:profiles}. In particular $K_*\epsilon=o(\sqrt\eta)$ as required in \eqref{eq:annulus-5}. A weaker assumption merely $K_*=o(H)$ would not suffice there. In \eqref{eq:annulus-6} and in using any strong time derivative of a zero extension, take the primitive in material components with $q u(Q)/Q$ subtracted before zero extension, or use the smooth negligible endpoint modification of \S\ref{sec:powers}. By \eqref{eq:observation-2} and interpolation this changes all necessary terms on $\mathcal D_*$ by negligible errors. The terminal trace does not have to vanish exactly before this adjustment.

Assume failure at every inverse polynomial threshold along the sequence of \eqref{eq:observation-2} in \S\ref{sec:sequence}. Normalize and use $E,J$ of \S\ref{sec:annulus}. The thin collar below means
\[
\mathcal C=\{1-2\delta\le r\le r_*\},\qquad
                          \rho=\epsilon^4,\quad r_0=1-\rho .
\]
Here $r_*$ is the radius with $\Lambda=\epsilon^{D_0}$ chosen in \S\ref{sec:primitive}, inside the monotone transition of the strip. All these radii are material and independent of the angular and axial variables. On the part below $r_0$, $D\ge c\mu$ and hence $D\ge H^{-1/4}$ eventually. Use the strong and subpower-shear result of \S\ref{sec:powers} on the collar. In particular the strain and all the bounded chart variants of \eqref{eq:coefficients-5} are negligible there on \emph{every fixed material frequency band}, as functions on each single trajectory, with uniform polynomial full bounds. Nothing in this statement says that the physical strain itself is small in all frequencies.

All coordinates for differentiation in the collar below are $(r,\theta,z)$ with $z=s/\epsilon$, \emph{coordinate} rather than orthonormal columns unless indicated. Put $X$ for the chart and $\mathcal J=Mr$ for its positive volume in these coordinates. Use a time-smooth choice of frame with the fixed screw identification, as in \S\ref{sec:coordinates}. Use $U$ for the instantaneous Biot--Savart velocity, $b$ for the physical trial velocity and $V$ for the moving displacement of \eqref{eq:primitive-1} (the scalar drift formerly denoted by $V$ is $S/\delta$). Thus
\[
b(X)=X_q+W X_\theta+S X_z,\qquad
           \Omega(X)=\frac{2p}{M}X_\theta+\frac{2\Lambda}{M}X_z .
\]
Time subscripts on functions of physical position refer to \emph{fixed physical position}, while $X_q$ is at fixed chart position.

\subsubsection{Laboratory negligibility}

Write $f\simeq0$ on the collar if for every fixed $C$ and positive integer $N$ the norm of the chart components at $|m|,|\xi|,|\lambda|\le C$ is $O_{C,N}(\epsilon^N)$, uniformly in radius. Here $m,\xi$ are the angular and axial indices in the reference chart (with the prescribed gluing), and $\lambda$ the frequency of $q$, using zero extension as above. Use normalized area on the $(\theta,z)$ torus. This convention only changes polynomial factors. All fields so tested have polynomial full bounds in the needed fixed orders.

The strong band bound implies $S_V(X)\simeq0$ also in fixed Cartesian components, by the nonstationary argument below applied at a fixed radius with an arbitrarily large finite material band. Indeed any bounded lab mode has material phase rate $\lambda+mW+\xi S$ uniformly bounded, and the time derivatives of the rates on the trajectory are slow. One can take arbitrarily many integrations by parts across the fixed frequency gap on the test, paying a polynomial once for the measure and the field. The changes of components have the angular expansions of \eqref{eq:turning-3}, through fixed orders to arbitrary accuracy. More generally the following rules apply.

\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}Fixed radial derivatives of an $\simeq0$ term are $\simeq0$ by one-sided difference quotients with a sufficiently small inverse polynomial step, using the polynomial higher derivatives. The collar width is bounded below by a power. Angular, axial and time derivatives preserve the conclusion by the Fourier support, with negligible endpoints for the latter. We use time differentiation only on fields with the endpoint adjustment or in distributions.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}A multiplier with arbitrary fixed slow $(s,\sigma)$ derivatives bounded by a common polynomial (fixed angular and radial orders) preserves the conclusion if it has an angular expansion through arbitrary powers with finitely many angular shifts at each order. Indeed truncate the angular series to the required accuracy. In each retained mode convolve in $(q,z)$ with a fixed Schwartz cutoff of sufficiently small Fourier support equal to one near zero after smooth extension. Taylor's formula at any fixed order gives arbitrary accuracy by the gains $\eta,\epsilon$ per derivative. Use enlarged input boxes for the truncated multiplier. This argument also applies on the shifted lattice after a slow untwisting. It works through any specified fixed spatial derivatives when these bounds are available. In particular it applies to $X,DX$ and its inverse, the velocities above, their fixed chart derivatives, and to Cartesian rotation of components. The fixed angular expansions follow from \eqref{eq:iteration-14}--\eqref{eq:iteration-15} and \eqref{eq:turning-3}, and the scalar label rates and densities are angle independent. A radial derivative can cost an additional fixed polynomial without changing the rule.
\par\noindent\hangindent=1.25em\hangafter=1\makebox[1.25em][l]{\(\bullet\)}For scalar or vector functions of time alone, $\simeq0$ denotes the analogous conclusion for all bounded $q$ frequencies. On such functions define order $p$ to mean the corresponding bounds $O(\epsilon^{p-o(1)})$ on every fixed band. Time differentiation preserves order. A smooth matrix-valued multiplier with bounded slow derivatives through each fixed order sends these functions of order $p$ to functions with those same bounds after filtering \emph{in time}, including with values in a spatial Hilbert space if the bounds on the coefficient use that norm. This follows by the same convolution argument. A common factor of $\epsilon^{j-o(1)}$ gives a gain of $j$ in order. In particular the space average of a product of such a coefficient with a time vector obeys this rule, whether or not the unaveraged time vector has any bounds outside fixed bands other than polynomial ones.

The spatial jet of the displacement is now rigid in this sense. Namely, there are Cartesian vectors $B(q)$ and skew matrices $J_0(q)$ with polynomial full bounds such that
\begin{equation}\label{eq:collar-1}
V(X)\simeq K(q,X),\quad (\nabla V)(X)\simeq J_0,\qquad
                          K(q,x)=B(q)+J_0(q)x .
\end{equation}
To see this, use
$2\partial_i\partial_j V_k=\partial_i(S_V)_{jk}+\partial_j(S_V)_{ik}-\partial_k(S_V)_{ij}$.
All Cartesian second derivatives evaluated on the chart are $\simeq0$. Thus the skew spatial derivative of $V$ in Cartesian components has all three chart derivatives $\simeq0$. At $r_0$ its nonconstant modes on any bounded lab box are negligible. For $m\ne0$ divide by $im$, and at $m=0$ divide by $i\xi$ except for the mean, losing at most $C/\epsilon$. Take $J_0$ to be the actual spatial mean there. Uniform radial integration gives the desired statement for the gradient on the collar, since its symmetric part was already negligible. Apply this reasoning again to $V(X)-J_0 X$ to get $B$. No point evaluation of a function known only on bounded angular and axial modes has been made. In particular $\partial_q V$ at fixed physical position equals $K_q$ in this sense, by subtracting $(\nabla V)X_q$ when differentiating \eqref{eq:collar-1}.

We show in \S\ref{sec:translation} that these same coefficients satisfy
\begin{equation}\label{eq:collar-2}
B,J_0\simeq0,\quad V(X)\simeq0
                            \quad(r\in\mathcal C).
\end{equation}

\subsubsection{From the moment annulus into the collar}

Suppose a nonvanishing signal as after \eqref{eq:annulus-2} persists. In that argument choose exactly the low filter $P_l$ used in \eqref{eq:annulus-6}. Its output must have norm bounded below relative to $E$ along some subsequence, since otherwise \eqref{eq:annulus-6}--\eqref{eq:annulus-8} give a contradiction. Consequently for some $|m|\le1$ the input has norm at least $c E$ on the fixed annulus $J$, on the lab box
\begin{equation}\label{eq:collar-3}
|\lambda+m|\le 2.88,\qquad |\xi|\le1 .
\end{equation}
Here the moment extraction after \eqref{eq:annulus-2} used a looser bound on $|\lambda|$, but the exact support is \eqref{eq:collar-3} by the support of $P_l$ and the constant-rotation replacement on bounded output modes. We can take the field $f$ of \eqref{eq:coefficients-5} since $\|f-u\|_J=o(E)$.

On this same box all the rows $B$ of \eqref{eq:coefficients-5}, including the stated corrections, have norm $O(\epsilon^{2-o(1)})=o(E)$ over $J$. To see this take a fixed material cutoff equal to one through 2.885 and supported strictly below 2.89, and use \eqref{eq:transfer-4} with \eqref{eq:turning-2} on the interior, \S\ref{sec:powers} on the strip. The lab projection of this filtered output costs a bounded factor in the tangent dual norm on $J$ because the output modes are bounded and the instantaneous and material tangent norms are uniformly comparable. On the complement use nonstationary testing in the material variables against \eqref{eq:collar-3}, with $|\lambda+mW+\xi S|\le 2.88+o(1)$. The input here has full polynomial norms, so any sufficiently large fixed number of integrations gives negligible leakage. This proves the bound. The replacement of $B$ by $\mathcal E(f)$ uses the row errors in \eqref{eq:coefficients-5}. They cost $o(E)$ on the box by integration by parts only in the tangential variables when needed. In particular no large radial derivative of the metric multiplies $f$.

In the fixed lab variables the $rr,r\theta,rz$ flat equations express the three radial derivatives as
\[
\partial_r f_r=\mathcal E_{rr},\quad
   \partial_r f_\theta= 2\mathcal E_{r\theta}
                        -(im f_r-f_\theta)/r,\quad
   \partial_r f_z=2\mathcal E_{rz}-i\xi f_r .
\]
Fourier projection commutes here. Their coefficients are bounded on $J$ and the inhomogeneous terms cost $o(E)$ in the box. At $r_0$ the trace of the projected $f$ is negligible by \eqref{eq:collar-2} and the angular expansions. Integrating toward both ends in radius, or ordinary Gronwall in this interval of length at most one, shows $\|f\|_{J,\text{\eqref{eq:collar-3}}}=o(E)$. This contradicts \eqref{eq:collar-3}.

\subsection{The exterior trace and the rigid translation}\label{sec:translation}

Use the following hypotheses for this supplement. The annular transfer through \eqref{eq:collar-1} and \eqref{eq:collar-3} is valid on a family of comparisons, with the uniform polynomial bounds, fixed-band conclusions, derivative rules and geometry stated there. Let the center and collar have the charts of \eqref{eq:jets-2} up to bounded deformations with the same finite angular expansion property on the boundary. More explicitly write a boundary section as
\[
X(r_*,\theta,z)= C(s)/\epsilon+R_b(s) E(s)\nu(\theta)
                                      +d_b(s,\theta),\qquad s=\epsilon z ,
\]
where the second term has radius bounded above and below, all these coefficients have bounded fixed slow derivatives, and $d_b=O(\epsilon^a)$ with these derivatives for some $a>0$, admitting expansions in finitely many angular harmonics up to every power in the sense of \S\ref{sec:collar}. Take the same assumptions with a first angular derivative. The required derivative assumptions on the interior up to $r_*$ are just those of \eqref{eq:collar-1}, including the multiplier rules. One can use successive $r_*$ with $\Omega$ smaller than any prescribed power outside, as in \eqref{eq:primitive-1}. The position of $r_0$ used to define $\mathbf a$ must be independent of these choices. Assume that the discrepancy $\mathcal R=b-U$ is negligible in $C^2$ in physical coordinates on the collar. This is the diagonal limit appropriate when disproving the existence of a sufficiently high fixed power condition with fixed polynomial losses.

\subsubsection{Trace identity}

At fixed time put
\[
F=\mathbb P((V-K)\times\Omega)
\]
on all of space, using the true compactly supported current and the affine $K$ of \eqref{eq:collar-1}. By rigid covariance
\[
\mathbb P(K\times\Omega)=J_0 U-(\nabla U)K.
\]
This follows by translating and rotating both the current and its velocity and differentiating at the identity, or by the pushforward formula of \S\ref{sec:variation}. Consequently \eqref{eq:primitive-1} and \eqref{eq:collar-1} give
\begin{equation}\label{eq:translation-1}
F(X)\simeq K_q(X)-(\nabla\mathcal R)K(X)+J_0\mathcal R(X)
                     \simeq B'+J_0' X
\end{equation}
on this collar. The product with $\mathcal R$ is estimated by the polynomial full bounds. Taking curl before restricting, $\mathrm{curl}\,F=\mathrm{curl}((V-K)\times\Omega)$ is negligible in the laboratory sense on the collar, by the derivative and multiplier rules. Therefore $J_0'\simeq0$, since the curl of a rigid motion is twice the vector of its skew part. Thus $F(X)\simeq B'$ at the boundary. No rate or trace bound on the unknown interior pressure was used.

Let $\mathcal B$ be the bounded tube enclosed by the boundary at $r_*$ with physical outward normal $n$. For $y$ in its interior let $G_y(x)=1/(4\pi|x-y|)$, $g_y=\nabla_yG_y$. Define
\begin{equation}\label{eq:translation-2}
\mathcal T_y f=\int_{\partial\mathcal B}
            \big(g_y(n\cdot f)-g_y\times(n\times f)\big)\,dS .
\end{equation}
Then $\mathcal T_y a=a$ for every constant Cartesian vector $a$, while $\mathcal T_y F=0$ if $F$ is div- and curl-free throughout the exterior and decays sufficiently at infinity. Indeed
$Z=\mathrm{curl}(-\Delta)^{-1}\mathrm{curl}\, Z-\nabla(-\Delta)^{-1}\mathrm{div}\,Z$
for $Z$ equal to a constant times the interior indicator or $F$ times the exterior indicator. This follows by the Fourier formula on $L^2$, with distributional derivatives, followed by evaluating the smooth kernel away from the singular supports. The interior indicator has distributional gradient $-n\,dS$, giving the displayed sign, and the exterior has the opposite one. The exterior derivative of $F$ here has a curl source only from the remaining tail of $f=(V-K)\times\Omega$. Its contribution is at most a polynomial times the supremum of that tail at $y=C(s_0)/\epsilon$. Integrate the derivative in $\mathrm{curl}\,f$ by parts, retaining the tail boundary term, using the polynomial surface area and volume and the lower distance bound to the center. Thus any fixed desired power can be attained by increasing $D_0$. The projected field is in $L^2$ and smooth for fixed $\epsilon$, as required for the calculation. This uses no assumption on the topology of the exterior.

\subsubsection{Which boundary data enter the averaged functional}

Apply \eqref{eq:translation-2} with $y=C(s_0)/\epsilon$ and average in $s_0$ on the whole period. This average still recovers any constant vector exactly. Applied to boundary data $\simeq0$ it gives a time function $\simeq0$. We justify carefully the latter assertion, which could fail for individual point evaluations on an uncontrolled rough boundary.

Parameterize $n\,dS$ by $X_\theta\times X_z\,d\theta\,ds/\epsilon$. Set $\sigma=\eta q$ and write $d=s_0-s$ with shortest lift. At fixed $d$ let $P=(C(s)-C(s+d))/\epsilon$. Uniform chord and derivative bounds give $|P|\asymp |d|/\epsilon$, all fixed slow derivatives bounded by $C_j |d|/\epsilon$. Its normal projection onto the plane spanned by $E(s)$ is $O(d^2/\epsilon)$ including slow derivatives, by Taylor expansion after subtracting the tangent term. In the squared denominator relative to $|P|^2+R_b^2$, the cross term $2P\cdot R_b E\nu$ is therefore $O(\epsilon)$ with all fixed slow derivatives. The additional terms from $d_b$ are $O(\epsilon^a)$. Expand the inverse power $-3/2$ about that angle-independent expression, using the binomial Taylor formula at any fixed order. The same angular expansion property follows for the kernel of \eqref{eq:translation-2} after multiplying by the numerator and area elements. The coefficients and errors have the corresponding slow derivative bounds at fixed $d$, with a common integrable majorant $C_j\epsilon^{-1}(1+|d|/\epsilon)^{-2}$ before the $d$ integration. Thus the averaged test is exactly of the multiplier type of \eqref{eq:collar-1}. This is why the averaging is over centers and not a reconstruction of the whole pressure at an offset point. Applying it to \eqref{eq:translation-1}, and then using the arbitrarily small exterior source bound, gives $B'\simeq0$. Since the same $B,J_0$ are used at every cutoff, this proves temporal negligibility to all powers. For the individual time vectors themselves use compact time support and negligible endpoint corrections. On a bounded band divide by frequency away from an arbitrarily small inverse polynomial neighborhood of zero and use the polynomial $L^1$ bound on the innermost interval. We recover \eqref{eq:collar-2}, hence the contradiction via \eqref{eq:collar-3}, without a mismatch across any layer.

\subsubsection{Normalization convention for the tail}

The exponent $D_0$ selecting the cutoff may be increased \emph{without renormalizing the primitive} in \eqref{eq:translation-1} and \eqref{eq:translation-2}. Indeed begin with unnormalized \eqref{eq:observation-2}, choose one large cutoff exponent for the normalization of \S\ref{sec:transfer}, and keep this one normalization. The inverse polynomial lower bound on the norm being divided out follows from the projection identity preceding \eqref{eq:primitive-3}, with constants independent of any subsequent larger cutoff. The resulting fields still have fixed polynomial bounds on the whole disk. The fixed-box negligibility needed for \eqref{eq:collar-1} on the slightly longer collar follows from the fiberwise result of \S\ref{sec:powers} before any normalization, valid for any chosen fixed larger exponent. Lower bounds on spatial distance and current there can depend polynomially on that exponent. The chart and full primitive polynomial bounds entering the ignored exterior source in \eqref{eq:translation-2} do not depend on the exponent. All recovered affine coefficients are always taken at the same $r_0$. Thus \eqref{eq:translation-1} and \eqref{eq:translation-2} give negligibility to every fixed accuracy, and the contradiction at \eqref{eq:collar-3} applies on the originally normalized annulus.

\subsection{Proof of the observation inequality}\label{sec:closure}

On the collar of \eqref{eq:collar-1} all multiplier expansions needed there hold through any fixed derivatives by \eqref{eq:iteration-2}--\eqref{eq:iteration-15} and the spin convention. For fixed radial derivatives there is a fixed extra polynomial independent of the cutoff of the harmonic expansion. Use exactly the prescription of \S\ref{sec:translation}, with rigid coefficients averaged at $r_0=1-\rho$ independent of $D_0$ and the boundary taken at $\Lambda=e^{D_0}$. By \eqref{eq:iteration-14} its deformation from the radius $R(r_*)$ circle has size $O(e)$ with the indicated tangential and slow derivatives. The tail estimate on the density is \eqref{eq:coefficients-2}. The uniform ordinary polynomial exponents are independent of $D_0$. The residual assumption on the whole collar is supplied by \eqref{eq:iteration-15}. Consequently \eqref{eq:translation-1} and \eqref{eq:translation-2} give \eqref{eq:collar-2} on the collar. The trace of $f$ in \eqref{eq:coefficients-5} is negligible on \eqref{eq:collar-3} by its definition, and the radial equations in \S\ref{sec:collar} give the same contradiction there.

Recall that on the hypothetical sequence above the velocity pairings are negligible by \eqref{eq:primitive-1}, \eqref{eq:laboratory-24} and the two launch arguments. The fixed-band result of \S\ref{sec:powers} applies on all of the taper and on the outer portion with $D\ge H^{-1/4}$. On the remaining interior the bounds of \S\ref{sec:turning} apply when $D/\eta\to\infty$ and the finite positive scales are treated in \S\ref{sec:annulus}. At the still smaller scales the energy argument only uses the upper bounds, not inversion down to the axis. These cases exhaust all sequence limits by taking subsequences (including limits of logarithmic ratios of scales). The nonzero normalization in \eqref{eq:primitive-3} and the estimates from \eqref{eq:transfer-1}--\eqref{eq:transfer-4} and \eqref{eq:annulus-1}--\eqref{eq:annulus-8} force the lower bound on a laboratory box in \eqref{eq:collar-3} for some subsequence. In obtaining \eqref{eq:collar-2} from \eqref{eq:translation-1} one increases the tail exponent only after fixing this normalization, as in \S\ref{sec:translation}. The three radial equations after \eqref{eq:collar-3} contradict the lower bound. Hence \eqref{eq:observation-3} holds with some finite exponents for every sufficiently small $e$ and every permitted choice of the spectral cutoff. This gives both signs, by also applying it to $-w$.

\section{Correction to an exact Euler flow}\label{sec:correction}

We return to Proposition~\ref{prop:correction}. A rapidly oscillating displacement has a small linear residual. Its quadratic contribution has a nonoscillatory part with the sign in \eqref{eq:observation-3}. We first identify this contribution and then choose finitely many displacements to correct the residual in the small spectral subspace.

The extension used for \eqref{eq:observation-6} is local in space. All smoothing of the final initial vorticity will be done at a fixed tube radius.

\subsection{Variation of the initial vorticity and the second derivative}\label{sec:quadratic}

In flat reference pairing, changing the initial curl density by the curl of an arbitrary covector $p$ supported in the initial tube adds $-B(q)(J_Yp)$ to the pulled-back residual. Indeed curl is transported as the differential of a one-form, and the Biot--Savart velocity of the curl of a compact covector is its Leray projection. Here $p$ is in reference coordinates, so the physical covector is $(DY)^{-t}p$ on the moving tube. This gives precisely the formula by \eqref{eq:observation-1} for $p$ supported where $\chi=1$. Thus these controls in the adjoint estimate see
\[
\int_0^Q B(q)w(q)\,dq=v(Q)
\]
on the admissible support (with the corresponding fixed density). The compact trace $w(0)=w(Q)=0$ and $\dot w=C B w+e$ already give $\|C v(Q)\|\le\sqrt Q\|e\|$. New information from free initial vorticity is therefore principally in directions close to the kernel of $C$.

\subsubsection{A symmetric second variation}

Use a smooth divergence-free transport velocity $b$ and a divergence-free compact vorticity $\Omega$ transported as a closed two-form. In this paragraph all fields are smooth, solenoidal, with sufficient decay or periodicity for the displayed integrations by parts. Define
\[
\begin{gathered}
D_t X=\partial_qX+[b,X],\quad [X,Z]=X\cdot\nabla Z-Z\cdot\nabla X,\\
Y_X=\mathbb P(X\times\Omega),\quad R_X=D_t X-Y_X,\\
S_X=\nabla X+(\nabla X)^t,\quad
 \omega(X,Z)=\int (X\times\Omega)\cdot Z .
\end{gathered}
\]
Vary the motion by composing it at each $q$ with the flow of a time-dependent generator $d(q,\cdot)$ through an auxiliary parameter $\rho$. At zero its transport velocity varies by $D_t d$, and its vorticity by $\mathrm{curl}(d\times\Omega)=\mathrm{curl}Y_d$. The second variation of the Eulerian velocity residual at fixed spatial positions is
\begin{equation}\label{eq:quadratic-1}
[D_t d,d]-\mathbb P(d\times\mathrm{curl}Y_d)
    =\mathbb P(S_d Y_d)+[R_d,d].
\end{equation}
Indeed $d\times\mathrm{curl}Y_d$ equals $-(\nabla d)^t Y_d-(d\cdot\nabla)Y_d$ modulo gradients. The bracket of solenoidal fields is solenoidal.

A compact adjoint witness for the homogeneous displacement operator has the form $V\times\Omega$ modulo gradients when $D_t V=Y_V$ and the initial value is zero. For the pairing of \eqref{eq:quadratic-1} the identity of interest is
\begin{equation}\label{eq:quadratic-2}
\begin{aligned}
\int_0^Q\langle Y_V,S_dY_d\rangle\,dq
 &=\int_0^Q\langle Y_d,S_V Y_d\rangle\,dq
  -[\omega(d,[d,V])]_0^Q\\
 &\quad+\int_0^Q\{\omega(R_d,[d,V])+\omega(d,[R_d,V])+
                        \omega(d,[d,R_V])\}\,dq.
\end{aligned}
\end{equation}
For a verification, the time derivative of $\omega(d,[d,V])$ is obtained by applying $D_t$ to each slot by transport, incompressibility and the derivation identity for $D_t$. Residual terms give the three displayed errors. Closedness of the two-form and solenoidality give the cyclic identity $\sum_{\rm cyc}\omega([X,Y],Z)=0$ by integrating the exterior derivative. With $a=Y_d$ this gives
\[
\omega(a,[d,V])=\omega(V,[d,a])+\omega(d,[a,V]).
\]
Thus the other terms in the derivative sum to
$\langle Y_V,[d,a]\rangle+2\langle a,[a,V]\rangle+\langle a,[d,Y_V]\rangle$.
The identity $\langle z,S_d y\rangle=-\langle[d,z],y\rangle-\langle z,[d,y]\rangle$ gives \eqref{eq:quadratic-2}. This is a full-space identity. The boundary term is zero if $V=0$ at both ends even just on an open neighborhood of the curl support. If $V$ is only approximately zero there one needs bounds on traces. In the errors $[R_d,V]$ and $[d,R_V]$ one may integrate the derivatives off the residuals, using $\omega(d,\cdot)=\langle Y_d,\cdot\rangle$. Costs for a rapidly oscillating $d$ must still be paid.

\subsection{The nonlinear equation and its oscillatory solutions}\label{sec:packets}

On the working chart put $Y'=Y+DY\,u$ and transport the density $c_0+\mathrm{curl}_{\ell}(\chi_0 p/J)$ by $Y'$, denoting its Biot--Savart field by $U'$. Define on the whole torus
\begin{equation}\label{eq:observation-4}
\begin{aligned}
 \mathcal F(u,p)={}&\dot u+\psi(DY)^{-1}
                      (\mathcal R+D_\ell\mathcal R\,u)\\
 &-\chi(DY)^{-1}\bigl(U'\circ Y'-U\circ Y-
                                  (\nabla U\circ Y)DY\,u\bigr).
 \end{aligned}
\end{equation}
Outputs involving the chart are extended by zero using the indicated cutoffs. A zero of this map solves the full sampled equation wherever the new current can be supported. There multiply by $DY$ and use $\partial_q DY=D_\ell\mathcal R+(\nabla U\circ Y)DY$. Volume need not be imposed as an independent equation, since on a neighborhood of the new support $Y'_q=U'\circ Y'$ preserves its own initial volume. At zero the map is $f_0=\psi(DY)^{-1}\mathcal R$, and the derivative is $T+E$ where $E u=\psi(DY)^{-1} D_\ell\mathcal R\, u$. For \eqref{eq:observation-1} this uses the two first-variation identities \eqref{eq:frequencies-1} and \S\ref{sec:quadratic}. We have
\[
\|f_0\|_Z+\|E\|_{X\to Z}\le P\epsilon^M.
\]

On an inverse polynomial ball in $X$ the map has its first three derivatives bounded by polynomials. For the nonlocal part use \eqref{eq:projection-2} of \S\ref{sec:projection} on the whole space in $H^{s-1}$, now with smooth compact current. In more detail, extend $d=DY\,u\circ Y^{-1}$ (with the products in label coordinates) through a cutoff equal to one on a neighborhood of $\operatorname{supp}\chi$, supported on the chart. Its $H^s$ norm is at most $P\|u\|_{H^s}$ uniformly at each time. $H^1_I$ controls the time supremum. Set $\Upsilon=I+d$ on physical space and $W=U'\circ\Upsilon$. The right side of the curl equation in \eqref{eq:projection-2} is the old physical vorticity plus the pushforward by $Y$ of the added curl density, followed by the same terms polynomial in $\nabla d$ times $\nabla W$. The divergence equation is unchanged. This follows by the covector and Piola identities of \S\ref{sec:projection} also when $Y'$ changes the material Jacobian. Both sources have $H^{s-1}$ bounds at polynomial cost from the $X$ input. The double Riesz multipliers for $\nabla W$ are bounded on global $H^{s-1}$ and this space is an algebra. The Neumann series for the gradient converges uniformly on an inverse polynomial ball by smallness of $\nabla d$, matching the actual gradient by uniqueness in $L^2$. The low-frequency $L^2$ bound for $W$ uses integrability of $|\xi|^{-2}$ near zero and $L^1$ bounds on the compact right sides of \eqref{eq:projection-2}, as before. These series prove the derivative bounds claimed, including the required $L^2$ time integration with only a polynomial cost. Let $\mathcal N_2$ denote one half the bilinear second derivative of \eqref{eq:observation-4} at zero.

\subsubsection{An approximate homogeneous packet to arbitrary fixed order}

Use a real smooth amplitude supported in a material ball about the label of \eqref{eq:observation-3}, well inside $\{\chi_0=1\}$, with all needed derivative bounds polynomial. Work on a Euclidean lift of that ball in the torus. For a frequency $n$ large and fixed unit covector $\xi$ put $\phi(\ell')=\xi\cdot\ell'$ in the lift. We construct a displacement $u_n$ of exactly the given support constraint with
\begin{equation}\label{eq:observation-5}
\|u_n\|_{H^1_I H^s}\le P n^s,\qquad
  \|D u_n\|_{L^2_I H^s}\le P_j n^{-j},\qquad
  \operatorname{div}_\ell(J u_n)=0 .
\end{equation}
Here $j$ is an arbitrary fixed integer, and every cost can depend on it. The leading amplitude is the given real cutoff $g$ times the principal displacement in \eqref{eq:observation-3} with the same initial vector at each nearby label, times $\cos(n\phi)$. All amplitudes used with powers $n^{-k}$ have polynomial bounds in any required fixed derivatives. The estimate for $D u_n$ can also be imposed in any prescribed fixed higher spatial norm.

For details, complexify first. For one input $a e^{in\phi}$ form the compact physical field $f e^{in\phi_{\rm ph}}$ of \eqref{eq:frequencies-1}, $\phi_{\rm ph}=\phi\circ Y^{-1}$ locally, and $m=\nabla\phi_{\rm ph}$, whose norm is bounded below by an inverse polynomial. Approximate its projection by subtracting the gradient of
\[
e^{in\phi_{\rm ph}}\sum_{k=0}^K n^{-1-k}p_k .
\]
Choose the coefficients successively to cancel the divergence of the remaining field through the power $n^{1-K}$, since the leading Laplacian coefficient after conjugation is $-n^2|m|^2$. The $p_k$ and their derivatives are compactly supported with polynomial bounds. The velocity error equals a gradient projection of the remaining field, so is controlled by its divergence in $\dot H^{-1}$ and the corresponding inhomogeneous derivative norms. The compact-support bound from \S\ref{sec:frequencies} or a direct low-frequency $L^1$ bound on that divergence gives $O(P_{K,m_*}n^{m_*-K})$ in $H^{m_*}$ including the full-space exterior. This computation gives a local differential expansion on amplitudes for $B C$, starting with $A_0$ and with remainders of arbitrarily high fixed order. Pullback and cutoffs cost only polynomials.

Insert $e^{in\phi}\sum_{k=0}^K n^{-k} a_k$ in $D$, solving successively
$\dot a_k=A_0 a_k+\text{known lower-index terms}$. Take initial amplitudes to agree through these orders with the expansion of
\[
J^{-1}\mathrm{curl}_{\ell}
        \left[(in)^{-1}e^{in\phi} J g (-\xi\times u_0)\right] .
\]
The leading initial amplitude is $g u_0$. The two-time principal estimate and differentiated equations on the fixed support give the asserted polynomial bounds, since convolution in $q$ costs at most $Q$. In the ball the expansion of $B C$ is divergence free with the factor $J$ to successive orders, by its physical construction and the Piola identity. Time independence of $J$ and the initial curl therefore give
$\xi\cdot J a_0=0$, $i\xi\cdot J a_{k+1}=-\mathrm{div}(J a_k)$ through the successive orders computed. For exact divergence choose vector potential coefficients $b_k$ of the expansion $e^{in\phi}\sum n^{-1-k} b_k$ to give those coefficients of $J u_n$ through order $K$. Indeed $i\xi\times b_k$ must equal $J a_k-\mathrm{curl}\, b_{k-1}$ with $b_{-1}=0$, which is perpendicular to $\xi$ by the divergence recursion and the previous choice. Invert on that plane. Taking the curl adds just one last term $n^{-K-1}\mathrm{curl}\, b_K$ to the density. Increasing $K$ as necessary gives \eqref{eq:observation-5} for the real part. In particular the physical velocity $Y_d=\mathbb P(d\times\Omega)$, $d\circ Y=DY u_n$, has the leading term $g\cos(n\phi)y$ on the ball, an $O(P/n)$ error in spatial $L^2$ uniformly in time there, and $O(P_j n^{-j})$ exterior error outside the packet support, using the same expansion. The symbol and real cutoff are exactly those in \eqref{eq:observation-3}.

\paragraph{Local extension of the displacement}

When using \eqref{eq:quadratic-2} after cutting off $V$ include the following error. Although $a=Y_d$ is globally solenoidal, $[a,V]$ need not be, because $\operatorname{div}V$ may not vanish off the packet neighborhood. In replacing $\omega(d,[a,V])$ by $\langle a,[a,V]\rangle$ write $[a,V]=[D_t d,V]-[R_d,V]$. The first bracket is solenoidal by the support of $D_t d$ in the good region. The second is $O(P n^{-10})$ in $L^2$ by the higher-order version of \eqref{eq:observation-5} and the full-space projection tail estimate there. The pairing error with $(1-\mathbb P)(d\times\Omega)$ is therefore absorbed. Use the same split in any occurrence of $[R_d,V]$, bounding the bracket itself before projecting. Brackets involving $d$ as a bracket entry are supported where $V$ is solenoidal. This supplements the separate divergence tail term already listed.

\subsubsection{The observed second derivative}

Identify $W$ also with the corresponding subspace of the output $Z$ by inverse conjugation, using orthogonal projection $\Pi$ in that metric. A pairing with the unit vector $z\in W$ in the conjugated picture is testing against $w=\Lambda^s z$ in flat pairing. Write $P_n=(u_n,0)$. For a normalized real $g$ with $\int g^2=1$, the following estimate is uniform over the unit sphere of $W$.
\begin{equation}\label{eq:observation-6}
\begin{aligned}
 \langle w,\mathcal N_2(P_n,P_n)\rangle
    ={}&\frac14\int_I\int Jg^2 S_V(q,Y):y\otimes y\,d\ell\,dq\\
       &+O\big(P(n^{-1}+\kappa^{1/2} n^2+\epsilon^M)\big).
 \end{aligned}
\end{equation}
For distinct packets with $N\le n_i,n_l\le2N$ and $|n_i-n_l|\ge N/P_0$ for a fixed polynomial $P_0$, the mixed pairing is $O(P(N^{-1}+\kappa^{1/2} N^2+\epsilon^M))$. We take sufficiently many terms of \eqref{eq:observation-5}, for example with errors below $P n^{-10}$ in spatial $H^6$ for this part of the argument.

Here are details including the endpoint contributions. In physical space let $\widehat w$ denote $(DY)^{-t}\chi w/J$ at $Y$ and zero off the chart. By \eqref{eq:observation-2} and integration from zero in time, $\widehat w=V\times\Omega+O(P\kappa^{1/2})$ in $L^2_I H^4$. Use $C v=J(v\times c_0)$ and $\chi=1$ on the support. On the interior $\chi=1$ neighborhood of the packets and current, $D_t V=\mathbb P\widehat w$. The divergence of $V$ there is zero by construction ($\mathrm{div}_{\ell}(J B w)=0$ there), and its terminal value on the packets is $O(P\kappa^{1/2})$ in $H^4$ by the second term of \eqref{eq:observation-2}. The initial value is zero. Thus the hypotheses on the errors $R_V$ and endpoints in \eqref{eq:quadratic-2} hold on that neighborhood. Extend $V$ by a spatial cutoff outside it, with polynomial bounds, keeping equality on a slightly smaller neighborhood. Extend $b$ the same way for identities there. Both remain smooth in space, with the time regularity for integration by parts by the graph bounds. Neither needs to be solenoidal on the distant cutoff. In \eqref{eq:quadratic-2} closedness and transport use only the region of $\Omega$, including all brackets involving $d$. In the final integration by parts the one term integrating $V\cdot\nabla |Y_d|^2$ can incur an error bounded by $\|\mathrm{div}V\|_\infty$ times the squared $L^2$ tail of $Y_d$ off that neighborhood. This costs $O(P n^{-10})$ by \eqref{eq:observation-5}.

The second derivative of \eqref{eq:observation-4} in this packet is the negative of $\chi(DY)^{-1}$ times the second derivative of the sampled Biot--Savart velocity along the straight displacement $Y+\rho d\circ Y$. It equals $\chi(DY)^{-1}$ times the second derivative of the sampled velocity \emph{difference} there, since the sampled material velocity is affine in $\rho$. For the straight displacement the variation generator at a fixed point has derivative $e=-(\nabla d)d$. Thus \eqref{eq:quadratic-1} gains the additional term $D_t e-\mathbb P(e\times\Omega)$. This identity for the derivative with generator $e$ does not require its divergence to vanish, by the pushforward density variation in \S\ref{sec:variation}. The sampled derivative further adds $2(\nabla R_d)d+\nabla^2(b-U)[d,d]$ on the packet. But $D_\ell^2\mathcal R$ need not enter. In this formula the last term is exactly offset if one computes the second derivative of the sampled \emph{material} part separately from that of the sampled Biot--Savart part, \emph{only after} including all the Eulerian terms for the material part. For the estimates here we simply keep the last term and bound it by $P\epsilon^M$ from the hypothesis. The $O(P\epsilon^M)$ term in \eqref{eq:observation-6} and the mixed estimate accounts for this contribution. This avoids any reliance on cancellation with smaller terms. All of the displayed Eulerian formulas use $b$ only on the packet or in brackets supported there. Transport is needed on $\operatorname{supp}\Omega$.

The $e$ term in the pairing is $\langle w,D[(DY)^{-1}(e\circ Y)]\rangle$ because the transported term is supported where $\chi=1$. By the adjoint equation its size is $O(P\kappa^{1/2} n)$. Indeed the dual traces vanish, so integration by parts pairs the pulled back generator derivative with $-\dot w+CBw$. Use the $L^2_I L^2$ bound $P\kappa^{1/2}$ from the interpolation following \eqref{eq:observation-2}, not the negative-norm estimate alone. The other factor has $L^2_I L^2$ norm at most $P n$, by the bounded amplitude expansion for $d$ and its first derivative bound $P n$. The same estimates hold with $N$ in place of $n$ for the sum of two packets with frequencies in $[N,2N]$. This cost is included in $\kappa^{1/2}n^2$ in \eqref{eq:observation-6} for $n\ge1$ and likewise in the mixed estimate. At $\kappa=N^{-12}$ the latter costs only $O(PN^{-4})$. The terms with $R_d$ cost $O(P n^{-8})$ by \eqref{eq:observation-5} and first derivative bounds on $d$. The main term tests $\mathbb P(S_dY_d)$ against $\widehat w$, hence $S_d Y_d$ against $Y_V$ up to $O(P\kappa^{1/2} n)$. Apply \eqref{eq:quadratic-2} on the neighborhood as above. All remaining errors cost at most $P(n^{-8}+\kappa^{1/2} n^2)$ by the estimates for the traces and residuals. This leaves one half the integral of $S_V:Y_d\otimes Y_d$. Replacing $Y_d$ by its principal wave costs $O(P/n)$ in that integral. Changing variables and averaging the squared cosine by one integration by parts in labels proves \eqref{eq:observation-6}, with the indicated extra small residual error. For mixed terms apply the same steps to the sum and use polarization. On an overlap the sum and difference of the local phase gradients have norms at least $N/P_0$, so one integration by parts still costs at most $P/N$. All amplitude and test derivative bounds required were obtained before choosing $N$.

For precision about the material contribution in this calculation, the separate zero identity is
\[
[D_t d,d]+D_t e+2(\nabla D_t d)d+\nabla^2 b[d,d]=0 .
\]
It follows either by differentiating the sampled material velocity twice or by direct expansion with $e=-(\nabla d)d$. Only the $b$ contribution cancels in this identity. The second derivative of $U$ in the sampled term is included when estimating the combined $\nabla^2(b-U)$ by the hypothesis. No estimate on that combined term follows from small sup norm alone.

\subsubsection{Choosing packets and correcting the full residual}

First choose $N=\epsilon^{-B_*}$ with an arbitrarily large fixed $B_*$ as specified below, and $\kappa=N^{-12}$. For $B_*$ sufficiently large \eqref{eq:observation-2} holds with the required smallness on the whole unit sphere of $W$, by the form definition. For $m=\dim W>0$ identify the conjugated subspace with $\mathbb R^m$ in an orthonormal basis. The leading expression on the right of \eqref{eq:observation-6} defines a vector $A$ in this space for each choice of parameter and bump. The integrand of \eqref{eq:observation-3} has polynomial spatial Lipschitz bounds from the spectral estimates and the principal propagator bounds uniformly for unit tests. Therefore one fixed inverse polynomial bump scale suffices to attain $\langle z,A\rangle\ge\epsilon^{a_0}/2$ for every unit $z$ by a suitable choice. All costs are independent of $N$ once the upper threshold for $\kappa$ holds. Bumps can use one smooth rescaled profile. By separation, the convex hull contains the points $\pm r_* e_j$ for $1\le j\le m$ and $r_*=\epsilon^{a_0}/4$, since even the support function of the hull is at least $2r_*$. One can take the compact parameter set using a uniform closed minimum distance for the centers, and the hull is compact in finite dimension. Use at most $m+1$ vectors for each point by removing affine dependences in finite convex combinations.

This gives a list of polynomial length. For $|z|\le r_*/(2m)$ it represents $z$ by continuous nonnegative coefficients $\alpha_i(z)$ summing to one. Take the combinations just found with weights $(1/m\pm z_j/r_*)/2$. Choose frequencies $n_i$ equally spaced from $N$ to $2N$ with separation at least $N/P_0$ for a polynomial $P_0$ independent of $N$. On each lifted ball no integrality of $n_i$ is needed. For $j=100$ in \eqref{eq:observation-5} form
\[
P(z)=\sum_i\sqrt{\alpha_i(z)}P_{n_i},\qquad
        \rho=N^{-50}.
\]
The bounds become, with different polynomial costs independent of $B_*$,
\begin{equation}\label{eq:observation-7}
\begin{aligned}
  \|P(z)\|_X&\le P N^4,\quad \|T P(z)\|_Z\le P N^{-100},\\
  \|\Pi\mathcal N_2(P(z),P(z))-z\|_Z&\le P(N^{-1}+\epsilon^M).
 \end{aligned}
\end{equation}
Here the identification with the orthonormal coordinates on $W$ is understood.

Let $R_*$ be the linear right inverse on the complement of $W$. For each $z$ solve by contraction
\begin{equation}\label{eq:observation-8}
h=-R_*(1-\Pi)
       \{\mathcal F(\rho P(z)+h)-T h\}.
\end{equation}
If $\epsilon^M\le N^{-160}$, the right side at zero is bounded by $P N^{-80}$, since $\rho^2 N^8/\kappa=N^{-80}$. On the ball of radius $N^{-78}$ the Lipschitz constant is at most $P N^{12}(N^{-160}+N^{-46}+N^{-78})$, below $1/2$ with the indicated choices. Thus \eqref{eq:observation-8} solves the complementary equation continuously in $z$. Importantly $\Pi T h=0$. After division by $\rho^2$ the remaining equation is $z+\mathcal E(z)=0$. The bound on the continuous error is $P(N^{-1}+N^{-20})$. Use \eqref{eq:observation-7}, $\rho N^{-100}/\rho^2=N^{-50}$, the mixed term of size at most $P N^{-46}N^{-78}/\rho^2$, the cubic term of size $P N^{-138}/\rho^2$ and the small constant and linear errors. Choose $B_*$ so all these estimates hold and the last bound is below $r_*/(2m)$. This is possible since the dimension, bump and all fixed derivative costs have polynomial bounds independent of $B_*$. No WKB order has to be increased with $B_*$. Brouwer's fixed point theorem applied to $-\mathcal E$ gives a zero. For $W=0$ take no packets and simply apply \eqref{eq:observation-8} with $P(z)=0$. This proves the conditional existence assertion in $X$.

\subsection{The corrected current in physical variables}\label{sec:current}

For a family of trial orbits meeting the hypotheses, choose the power in the correction sufficiently large that pushforward, support and evaluation of smooth tests all change by $o(1)$ in physical units. Explicitly, the physical current acts by
\[
\frac{\epsilon}{2\pi}\int
       D Y'\,[c_0+\mathrm{curl}_{\ell}(\chi_0 p/J)]\cdot
                         \phi(\epsilon Y')\,d\ell .
\]
For its mass at time zero put the absolute value on the vector and omit the test. Differences are bounded by polynomial costs times $\|(u,p)\|_X$ for every fixed test, using Sobolev embedding. The closed core at time zero still lies within $C\epsilon$ by the chart bound and small sup displacement. The vorticity is compact with $H^3$ regularity for fixed $\epsilon$, continuously in time, by composition, inverse maps with Jacobian bounded below and the pushforward law. This can also be seen by approximating the chart and current by smooth ones in $H^4,H^3$ on the compact support and using the product and change-of-variable estimates there. It is exactly transported by its own $H^4$ Biot--Savart velocity, by \eqref{eq:observation-4} on the support. Pairing with tests and differentiating the current gives the Euler equation as detailed in \S\ref{sec:smoothing}. The velocities have finite energy by the compact curl and low-frequency integrability in three dimensions.

Finally at each fixed $\epsilon$ mollify the initial physical vorticity by smooth compact convolution at scales smaller than $\epsilon$, preserving zero divergence, the support bound with a fixed enlarged constant and convergence in $H^3,L^1$. The velocities converge initially in $H^4$. As detailed in \S\ref{sec:smoothing}, bootstrap a uniform $H^3$ velocity difference by the difference energy estimate with the given $H^4$ solution, then use Lipschitz continuation and persistence of higher norms. Choose initial $L^1$ and uniform-in-time physical velocity $L^2$ differences below $\epsilon$ at each fixed $\epsilon$. Testing the latter against $\mathrm{curl}\,\phi$ proves the required transfer.

\subsection{Exact transport and smooth approximation}\label{sec:smoothing}

Now the polynomial losses of the chosen trial are fixed. Choose $B_*$ in \eqref{eq:observation-7}--\eqref{eq:observation-8} large enough for those estimates and any needed small polynomial size after pushforward, then choose the error power $M>160 B_*$ sufficiently large. The negligible-error property already holds for this same family and all such fixed powers. Thus \eqref{eq:observation-4} has a zero with the small changes in \S\ref{sec:packets}. All corrections are real. Work at fixed $e$. On a neighborhood of the support in labels, $Y'$ follows its own velocity $U'$. It is orientation preserving, with positive material Jacobian, by smallness and the ambient diffeomorphism used in \eqref{eq:observation-4}. Its transported current is the pushforward of a compact solenoidal density. Consequently $\Omega'$ is continuous in time in $H^3$, by \S\ref{sec:basics}, on a common compact spatial support. $U'$ is continuous in $H^4$ by the div-curl estimate. The sampled equality on the neighborhood holds in the time Sobolev sense and hence by integration there. Differentiating the current against a smooth test in the same calculation as in \S\ref{sec:variation} gives
\[
\partial_q\Omega'=\mathrm{curl}(U'\times\Omega'),\qquad
       \partial_q U'=\mathbb P(U'\times\Omega')=-\mathbb P(U'\cdot\nabla U').
\]
The last equality uses $U'\times\mathrm{curl}\,U'=\nabla|U'|^2/2-U'\cdot\nabla U'$. The equations also hold after returning to physical units. The pressure is recovered with gradient the negative of the complementary gradient projection of the convective term. For smooth velocities it is smooth, for example integrate the smooth curl-free gradient on segments from a fixed point, which gives the claimed gradient by differentiating and symmetry of derivatives.

We detail persistence under mollification on this entire interval. Denote the physical velocity just obtained by $v$ on $[0,S]$, $S=4\pi T/H$ now fixed. Let $v^h_0$ be obtained by mollifying its initial curl with a smooth nonnegative compactly supported unit-mass kernel of radius $h$, then applying Biot--Savart. These data are in every $H^m$, converge to $v(0)$ in $H^4$, and have initial curl converging in $H^3$ and $L^1$, by translation continuity, compact support and the low-frequency estimate. Use the orthogonal Fourier ball projection $P_n$ at radius $n$ and solve
\[
(v_n)_\tau=-P_n\mathbb P(v_n\cdot\nabla v_n),\qquad v_n(0)=P_n v^h_0
\]
on its real solenoidal range. This is an ordinary locally Lipschitz equation there in $L^2$ by bounded frequency and Fourier inversion. Its $L^2$ norm is conserved by orthogonality and divergence, integrating by parts first with large compact cutoffs. Thus it continues for all finite times at each fixed $n$.

For any $m\ge3$, use the Fourier weight $\langle\xi\rangle^m$. Its difference at $\xi,\zeta$ has modulus bounded by
$C_m|\xi-\zeta|(\langle\xi-\zeta\rangle^{m-1}+\langle\zeta\rangle^{m-1})$.
Thus the commutator of this weight operator with $a\cdot\nabla$ on $b$ has $L^2$ norm bounded by
\[
C_m(\|a\|_{H^m}\|b\|_{H^3}+\|a\|_{H^3}\|b\|_{H^m})
\]
by the convolution estimate of \S\ref{sec:basics} and $\||\xi|\widehat b\|_1\le C\|b\|_{H^3}$, and the same for $a$. The transport term has zero real pairing with the transported field by solenoidality. For $w=v_n-P_n v$ write the convective difference as
$v_n\cdot\nabla w+w\cdot\nabla P_n v$ plus the difference between the convective terms of $P_n v$ and $v$. The latter is bounded in $H^3$ by $C_v\sup_\tau\|(I-P_n)v\|_{H^4}=o(1)$, uniformly by compactness of the path image. On $\|w\|_{H^3}\le1$ the product and commutator estimates give
\[
\frac{d}{d\tau}\|w\|_{H^3}\le C_v\|w\|_{H^3}+o(1)
\]
in integrated form (regularize the norm at zero). Gronwall first with $h$ small and then $n$ large closes this bound strictly on the whole interval. The same commutator with $a=b=v_n$ bounds the growth rate of every $\|v_n\|_{H^m}$ by $C_m\|v_n\|_{H^3}\|v_n\|_{H^m}$. Hence for fixed small $h$ all such norms are bounded on the interval independently of large $n$.

The residual of the untruncated projected equation is now $O_h(n^{-1})$ in $H^3$ by the $H^4$ bound of its convective term. The same $H^3$ difference argument for two such approximations gives a Cauchy sequence in $C([0,S],H^3)$, hence by interpolation in every fixed higher order. Taking limits in the integral equation and differentiating successively gives a smooth solution with data $v^h_0$, including up to both endpoints. By the preceding estimate these solutions converge to $v$ uniformly in $H^3$ as $h\downarrow0$. Thus we can impose the two errors below $e$ specified in \S\ref{sec:current} and take $h<e$ for every sufficiently small $e$. This last choice is independent of the eventual test field. The initial support bound is enlarged by at most one in units of $e$. The initial mass error is at most the $L^1$ error in curl, and the uniform tested error is at most $e\|\mathrm{curl}\,\phi\|_2$ by integration by parts. Together with the estimates of \eqref{eq:iteration-15} and \S\ref{sec:current} and $\sigma=2t$, this proves all conclusions of Theorem~\ref{thm:main} for positive $T$.

For $T=0$ convolve the initial oriented curve current with the same type of kernel of radius $e$. It is divergence free by periodicity and its smooth compact curl data give finite-energy smooth velocity by Biot--Savart. The truncated construction above gives a local smooth solution. The $m=3$ estimate alone gives a common positive interval for the truncations at this fixed $e$, then the higher bounds and Cauchy argument apply. Restrict to time zero. Support and tested convergence follow by convolution, and the mass is at most $L$ by positivity. Extend the unit tangent smoothly along the normal tube with cutoff to a compact field of norm at most one using the uniform tube coordinates of \S\ref{sec:basics}. Testing against this field gives a lower limit at least $L$, proving equality in the limit. This completes the construction and proves Theorem~\ref{thm:main}.
\hfill\(\square\)

\paragraph{AI disclosure.}
OpenAI Codex developed the argument, drafted the manuscript and checked the mathematical reasoning.

\end{document}